\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=6.38in,textheight=9.02in,centering,
  headheight=14pt,headsep=14pt,footskip=26pt]{geometry}
\usepackage{booktabs,array,tabularx}
\usepackage{titlesec,fancyhdr}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{linkbordercolor={0 0 0},citebordercolor={0 0 0},
  urlbordercolor={0 0 0}}
\titleformat{\section}[block]{\normalfont\large\bfseries\centering}
  {\thesection.}{.55em}{}
\titleformat{\subsection}[runin]{\normalfont\bfseries}
  {\thesubsection.}{.5em}{}[.]
\titlespacing*{\section}{0pt}{2.1ex plus .6ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus .4ex}{.6em}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\allowdisplaybreaks[1]
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Op}{Op}
\newcommand{\id}{\mathrm{id}}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\Act}{\mathcal A}
\newcommand{\Nstar}{N_*}
\newcommand{\Kline}[1]{K_{#1}}
\newcommand{\Jjet}[1]{J_{#1}}
\newcommand{\Hmark}[1]{H_{#1}}
\newcommand{\Eword}[1]{E_{#1}}
\newcommand{\Jmeas}[1]{\mathcal J_{#1}}
\newcommand{\Emeas}[1]{\mathcal E_{#1}}
\newcommand{\Hmeas}{\mathcal H}
\newcommand{\SqCl}[1]{\mathcal S(#1)}
\newcommand{\wsec}{\omega_{\mathrm{sec}}}
\newcommand{\Ddir}{D_{\mathrm{dir}}}
\newcommand{\Bim}{B_{\mathrm{im}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\BookTitle}{The two-term Weyl law and\texorpdfstring{\\}{ }%
periodic billiard trajectories in Euclidean domains}
\title{\BookTitle}
\author{Qian Peng\thanks{Corresponding author.
  \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
  \and Peiwei Wu}
\date{December 30, 2026}
\hypersetup{pdftitle={\BookTitle},pdfauthor={Qian Peng and Peiwei Wu}}
\begin{document}
\maketitle
\setcounter{section}{-1}
\begin{abstract}
We prove the two-term Weyl law for the ordinary Dirichlet and Neumann
counting functions on bounded Lipschitz domains in \(\RR^d\), \(d\ge2\),
whose boundaries are covered up to surface measure zero by relatively
open \(C^{1,1}\) patches. This includes every bounded \(C^2\) domain.
On any bounded Lipschitz table let \(G\) be a countable union of
measurable boundary pieces lying on \(C^2\) graphs.
Regular states admitting a period with all hits in \(G\) apart from
at most two cyclically consecutive visits have measure zero.
If such regular periodic returns of positive length occupied a set of
positive measure, they would yield a formal model whose return map is
the identity on oriented lines and whose central action is positive.
Yet every formal identity has zero optical action. For smooth walls
this gives a uniform bound on the order of contact with the identity
for each fixed iterate.
On arbitrary bounded Lipschitz domains we obtain a two-term formula
for the spectral projector diagonal integrated against the inverse
\(\alpha\)-th power of boundary distance, \(0<\alpha<1\).
\end{abstract}

\section{Results and proof}\label{sec:results}
The diameters of a disk form a one-parameter family of periodic
billiard trajectories. Their outgoing states trace a single curve in
the two-dimensional collision section. Can the periodic states of a
smooth table ever occupy a set of positive measure?

By Ivrii's theorem, a negative answer gives the second term in Weyl's
law on smooth domains. The difficulty is particularly acute for the
ordinary count. The known remainder estimates for averaged spectral
sums cannot simply be differentiated.

Even at a single periodic state the derivative of the return map
can be the identity. One can arrange this by prescribing the wall
curvatures at the vertices of an equilateral triangle. It is natural
to look next at higher derivatives, but a \(C^2\) wall gives only a
\(C^1\) collision map in regular charts. In the absence of a full
Taylor series we shall use the relations among successive contacts
on a set of returns of positive measure.

Let \(\Omega\subset\RR^d\) be a bounded domain, \(d\ge2\), and put
\(\Gamma=\partial\Omega\). For \(X=D,N\) let \(A_X=-\Delta_X\) be
defined by the gradient form on \(H^1_0(\Omega),H^1(\Omega)\),
respectively. Write \(N_X(R)=\#\{j:\lambda_{j,X}\le R^2\}\),
counting eigenvalues with multiplicity, and \(c_j=|\mathbb B^j|/(2\pi)^j\)
for the unit ball \(\mathbb B^j\).

\begin{mainthm}[Two-term Weyl law]\label{main:count}
Suppose \(\Gamma\) is \(C^2\), or more generally that \(\Omega\) is
Lipschitz and relatively open \(C^{1,1}\) patches cover \(\Gamma\)
up to a set of surface measure zero. As \(R\to\infty\),
\[
 N_X(R)=c_d|\Omega|R^d+
 \epsilon_X\,\frac{c_{d-1}}4|\Gamma|R^{d-1}+o(R^{d-1}),
 \qquad \epsilon_D=-1,\quad\epsilon_N=+1 .
\]
The same formula holds with \(\lambda_{j,X}<R^2\).
\end{mainthm}

Reflection in a half-space gives the two signs. The interior remainder
brings us back to periodic rays. Whenever the next hit is regular, let
\(B\) send the outgoing state to the outgoing state at that hit. A regular trajectory has positive flights with open
segments in \(\Omega\), transverse first hits at differentiability
points of the boundary and specular reflections. Periodicity requires
return to the same position and unit velocity. With \(\nu\) the outward
normal, we use \(|\nu(x)\cdot v|\,dS_x\,dS_v\) on the outgoing section
and \(dx\,dS_v\) in the interior.

\begin{mainthm}[Periodic nullity]\label{main:null}
Under the hypotheses of Theorem~\ref{main:count}, the regular periodic
states, taken over all finite periods, have measure zero on the section
and in the unit interior phase space. More generally, on any bounded
Lipschitz domain let \(G\subseteq\Gamma\) be a countable union of
measurable pieces lying on \(C^2\) graphs. The same nullity holds for
regular states admitting a period in which every hit belongs to \(G\)
apart from at most two cyclically consecutive visits.
\end{mainthm}

Two visits to the same point count separately. When \(G\) has full
surface measure, almost every trajectory avoids its complement at
every hit. The distinction between measurable agreement and open
patches matters in the spectral proof, where a packet of positive
width needs a neighborhood of each reflection. Neither theorem
requires convexity.

\noindent\begin{minipage}{\linewidth}
For smooth walls, how many derivatives at one state distinguish a
return from the identity? A uniform bound holds for each fixed
iterate, including multiples of the least period.

\begin{mainthm}[Finite-order nondegeneracy]\label{main:smooth}
Suppose \(\Gamma\) is \(C^\infty\). For every integer \(q\ge1\) and every regular
fixed point \(z\) of \(B^q\), in local coordinates
\[
 D^\alpha(B^q-\id)(z)\ne0\quad
 \text{for some }\alpha\text{ with }1\le|\alpha|\le\Nstar(d,q).
\]
The least positive uniform bound \(\Nstar(d,q)\) over all such tables
is computable. For this iterate the bound, section nullity and the
covers below persist for \(C^{\Nstar(d,q)+1}\) walls, with \(C^1\)
hypersurfaces. On smooth tables the regular periodic
sets lie in countable unions of smooth hypersurfaces on the section
and in the unit interior phase space, with sharp Hausdorff dimension
bounds \(2d-3\) and \(2d-2\), respectively, attained even at each
least period \(q\ge3\).
\end{mainthm}
\end{minipage}\par

The two dynamical results rest on a property of formal reflections. For a closed
billiard polygon the optical action below is simply the perimeter.
\begin{mainthm}[Formal optical action]\label{main:action}
Let \(d\ge2\) and \(q\ge0\) be integers. Reflect an oriented line
successively at \(q\) real formal hypersurface graphs, choosing transverse
contacts by implicit substitution at compatible centers. No convergence
is assumed. Allow separate jets at each occurrence, coincident
marks and signed travel, including zero. If these reflections followed
by a fixed isometry \(x\mapsto Ox+t\), \(O\in O(d)\), act identically as a
formal series in all \(2d-2\) independent initial line coordinates, then
\[
 \Act=\sum_{i=1}^q(u_{i-1}-u_i)\cdot P_i-(Ou_q)\cdot t\equiv0 ,
\]
where \(P_i\) is the mark and \(u_{i-1},u_i\) are its incoming and
outgoing unit directions. For the empty list only the motion contributes.
\end{mainthm}

\begin{table}[ht]
\centering\small
\caption{Scope on bounded Euclidean domains, \(d\ge2\)}\label{tab:scope}
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xcccl@{}}
\toprule
Boundary hypothesis & Order & Nullity & D/N laws & Earlier work\\
\midrule
\(C^\infty\) & \ref{main:smooth} & \ref{main:null} & \ref{main:count}
 & \cite{PWsmooth,PWquant}, \cite{HHZ} (plane)\\
\(C^2\), \(d=2\) & \textendash & \ref{main:null} & \ref{main:count}
 & \cite{WPuniform,WPrough}\\
\(C^2\), \(d\ge3\) & \textendash & \ref{main:null} & \ref{main:count}
 & \cite{PWcontact,PWhigher}\\
Lipschitz, relatively open \(C^{1,1}\) patches a.e.
 & \textendash & \ref{main:null} & \ref{main:count}
 & \cite{WPrough,PWhigher}\\
Lipschitz, countably many measurable \(C^2\) agreement pieces a.e.
 & \textendash & \ref{main:null} & \textendash
 & \cite{WPuniform,PWhigher}\\
Lipschitz alone & \textendash & \textendash & \textendash
 & Conditional \cite{WPmatched,WPaverage}\\
\bottomrule
\end{tabularx}
\par\smallskip\raggedright
Letters denote results proved here. A dash means no internal result
is asserted in that entry. Order
concerns every regular return of every iterate. Here a.e. refers to
surface measure. Theorem~\ref{main:action} concerns formal words.
The references in the last row assume regular periodic nullity.
If \(G\) in Theorem~\ref{main:null} has full surface measure, interior
nullity gives both counts in
Theorem~\ref{main:count}, with either cutoff, by~\cite[Theorem~3]{WPmatched}
or~\cite[Theorem~3]{WPaverage}. For Dirichlet data~\cite[Theorem~2]{WPrough}
suffices. Our proof in \S\S\ref{sec:windows}--\ref{sec:counting} uses
relatively open \(C^{1,1}\) patches.
\end{table}

A singular spatial weight changes the scale at which we see the
boundary. For \(\operatorname{dist}(x,\Gamma)^{-\alpha}\) with
\(0<\alpha<1\) the second asymptotic scale is \(R^{d-1+\alpha}\).
On any bounded Lipschitz domain we may include a bounded real factor
with interior trace. Its boundary integral can vanish for a signed
weight. At \(\alpha=0\), under the boundary hypotheses of
Theorem~\ref{main:count}, the formula holds for
\(w\in BV(\Omega)\cap L^\infty(\Omega)\) and for weights Dini
continuous on \(\overline\Omega\) (Theorem~\ref{thm:weighted}).
Kersten~\cite[Theorem~1.1 and Corollary~1.10]{Kersten} treats weighted
Dirichlet heat traces and Riesz means. For \(0<\alpha<1\), his
corollary at Riesz order zero gives the volume term.

\subsection{Proof guide}
\emph{Why must the action vanish?}
By the first variation formula an identity on oriented lines makes
the action constant. Now write the initial line as \(X=b+az\) and
reflect \(w=(a,1)\) without normalizing it. The rescaled action can
be computed rationally from the line and the marked contacts, including
their graph jets. Up to sign it equals the original action times
\(\sqrt{w\cdot w}\). A nonzero constant would therefore recover this
square root in a field from which we deliberately omitted the unit
direction. Which rational functions of the line can acquire square
roots when we adjoin the marks? After reduction their square classes
are generated by the discriminants of the quadrics that can be
brought to the end in question. The class of \(w\cdot w\) lies outside
this span. These two assertions, Theorem~\ref{thm:ch13-reduced-words}(4)
and Lemma~\ref{lem:ch03-direction}, give Theorem~\ref{main:action}.

\emph{Where does a formal identity come from for a \(C^2\) wall?}
At a smooth return of infinite order we could take Taylor series
directly. At lower regularity we use the relations among successive
contacts on a set of returns of positive measure. Write \(m=d-1\).
In the plane, \(m=1\), the two phase derivatives extend to commuting
derivations. The essential choice is to use a single extension of
individual differentiation on each selected field for both phase
directions. For \(m\ge2\) we construct a common section of the contact
equations. Both constructions give formal mirrors with the required
flight signs, possibly at a new center
(\S\ref{sec:lifts} and \S\S\ref{sec:contacts}--\ref{sec:integration}).

For two consecutive exceptional hits the endpoints of their chord
serve as independent variables. Fixing either endpoint recovers the
normal at the other, and symplecticity forces both slope derivatives
to be symmetric. Section~\ref{sec:trajectories} applies the two
constructions to actual trajectories. Appendix~\ref{app:order}
determines the uniform order for smooth walls.

\emph{Where does periodic nullity enter the ordinary count?}
The signed boundary term comes from the wavelength scale: we first
take \(R\to\infty\) in a collar of thickness \(O(M/R)\) with \(M\)
fixed, and then let \(M\to\infty\).
Farther inside, the error in removing a frequency average could be
of the same size. To control it we test translated frequency windows
at nonzero times. A packet following a nonperiodic ray then separates
from its initial state. This is the only place in the spectral argument
where we need periodic nullity. In the formulation of
\S\ref{sec:windows}, Theorem~\ref{main:null} supplies the hypothesis of
Theorem~\ref{thm:ch22-spectral-implication}.

\subsection{Earlier work}
Weyl proposed the boundary term in 1913~\cite{Weyl}. In 1980
Ivrii~\cite{Ivrii} proved the formula for smooth domains under the
measure hypothesis on periodic rays. Vasil'ev~\cite{Vasilev} treats
piecewise smooth boundaries. For smooth tables one can deduce the
count either by applying Ivrii's theorem as in~\cite[p.~11]{PWquant}
or by estimating weighted near returns
as in~\cite[Theorems A and C, p.~34]{PWquant}.

For rough boundaries Netrusov and Safarov~\cite{NS} study Weyl
remainders, and Safarov and Filonov~\cite{SF} estimate the difference
of the two counts. Baur's exact Dirichlet formula for rectifiable
Jordan domains~\cite{Baur} retains a sum of eigenphases.

On bounded Lipschitz domains Frank and Larson treat Dirichlet eigenvalue
sums~\cite{FLD} and prove two-term laws for Dirichlet and Neumann Riesz means
at every positive order~\cite[Theorem 1.1]{FL}. The endpoint of order
zero is precisely the ordinary count. Under regular periodic nullity,
both ordinary counts follow from~\cite[Theorem~2]{WPrough}
if the slope has a quadratic-mean expansion almost everywhere. For
Dirichlet data a measurable \(C^2\) cover of full surface measure,
with tangent agreement almost everywhere, also suffices. The conditional
laws in~\cite[Theorem~3]{WPmatched} and~\cite[Theorem~3]{WPaverage}
require no further boundary regularity.

A frequency window can be tested by propagating an ensemble
as in~\cite[Theorem~2]{WPaverage} or a single filtered packet
as in~\cite[\S\S22--24]{PWhigher}. We use the latter on open patches.

The dynamical question becomes quite different if the table may be
perturbed. Petkov and Stojanov~\cite{PS} prove finiteness at each fixed
period for generic smooth domains. For a given table even nullity
has proved delicate. Gutkin announced planar nullity for
piecewise \(C^3\) walls in~\cite[Theorem~3]{Gutkin} and later reported
an error in that argument in~\cite[\S5.2 of the arXiv text]{GutkinSurvey}.
Glutsyuk~\cite[Theorem~1.9 in the arXiv text]{GlutsyukOdd} excludes
odd reflectivity for complex algebraic planar mirrors avoiding both
isotropic points at infinity.

For period three Rychlik \cite{Rychlik} treated smooth strictly convex
planar tables and Stojanov~\cite{Stojanov} treated \(C^3\) planar tables.
Wojtkowski \cite[\S4]{Wojtkowski} excluded interior, and Vorobets
\cite{Vorobets} proved nullity for piecewise \(C^1\) boundaries in all
dimensions. Merenkov and Zharnitsky \cite[Theorem 1.1]{MZ} give the
sharp bound one for the dimension in the \(C^3\) planar case. Glutsyuk and
Kudryashov \cite[Theorems 2--4]{GK} prove planar period-four nullity for
piecewise \(C^4\) walls. Jandhyala
\cite[Theorem 1.2 and Corollaries 1.3--1.4]{Jandhyala} excludes complex
analytic five-reflective planar billiards and reports period-five nullity
for finite unions of real analytic or smooth arcs, using Fierobe's
reduction \cite[Theorem 3.40]{Fierobe} in the smooth case.

Weinreich \cite{Weinreich} treats all periods on bounded planar components
defined by a polynomial with algebraically independent coefficients over
\(\mathbb Q\). Shmalo \cite[Theorem 1]{Shmalo} proves finiteness at each
period for strictly convex rational images of the disk of degree at least
two under a univalence hypothesis. As the diameters of the ball show,
finiteness cannot hold for all tables. There is also a distinction
between fixing the iterate and allowing it to vary.
Callis~\cite[Theorem~1]{Callis} constructs smooth strictly convex
planar tables with returns agreeing with the identity through any
prescribed finite order; Theorem~\ref{main:smooth} makes the actual
orders finite and forces the iterates to be unbounded as the prescribed
order increases, whereas its uniform bound fixes \(d\) and \(q\).

We bring together the results of Peng and Wu~\cite{PWsmooth,PWhigher}
for \(d\ge2\). The smooth finite-order and formal action
theorems~\cite[Theorems A, B, A.1]{PWsmooth} combine with the \(C^2\)
construction for \(d\ge3\) and the measured reduction for \(d=2\)
given here. Both the contact reduction
in~\cite[Theorem~1 and Corollary~1]{PWcontact} and the joint treatment
in~\cite[Main theorem]{PWhigher} concern \(d\ge3\).
Independently, Hu, Huang and Zou prove smooth planar nullity
\cite[Theorem 1.1 and Lemma 5.1]{HHZ} and apply Ivrii's theorem~\cite{Ivrii}
to obtain both counts \cite[Corollary 1.2, proof on p.~38]{HHZ}.

The planar \(C^2\) result of Wu and Peng
in~\cite[Theorem~1.1 and Corollary~11.2]{WPuniform} assumes five
formal-optics hypotheses. The scalar commutation argument under
these hypotheses already appears in \emph{Uniform}~\cite[\S4]{WPuniform}.
Its Corollary~11.2 allows one exceptional visit in the plane.
We allow a consecutive pair in all dimensions
(Proposition~\ref{prop:adjacent}) and separated visits under a rank
condition on one arc and its terminal subarcs
(Corollary~\ref{cor:nonfocal}). In the plane any placement of two
exceptions is allowed through period five
(Proposition~\ref{prop:single-focus}).
Appendix~\ref{app:exception} retains
an independent algebraic argument for one exceptional visit.
The application of the planar result to both ordinary counts appears in
\emph{Rough}~\cite[Theorem~2, \S1.4(ii), \S\S8.2--8.3]{WPrough}.

In the planar reduction, the pencil of rays transported through the
preceding reflections recovers the omitted contacts. Once their
first data are known, a single derivation on each selected field
serves both phase partials. A separate issue arises in the planar
spectral calculation. The square-root singularity at the endpoints
of the cross section of the frequency disk affects the decay estimate
for the reflected kernel.

For Theorem~\ref{main:action} we use the local arc argument and
the corrected descent of~\cite[\S\S12.5, 17]{PWhigher}.

Part~\ref{part:optics} uses the marked fields and sign characters
in~\cite[\S\S1--4, 6--11]{PWsmooth} and~\cite[\S\S9--14]{PWhigher}.
In \S\ref{sec:descent} we refine the tower before base change,
using the correction in~\cite[\S17]{PWhigher} to the hypothesis
in~\cite[Lemma 5.2]{PWsmooth}.

Throughout, \(q\) counts visits along the path, whereas \(n\) counts
letters in a reduced word. A nonzero quadric power counts as one
letter, however many visits it represents.
\clearpage
\tableofcontents
\clearpage
\part{Formal optical action}\label{part:optics}
\section{Oriented rays and fields}\label{sec:rays}

We begin by separating the data needed to reflect a ray from the
square root needed to normalize its direction. Once the marks are
given, reflection can be followed by rational operations alone.

\emph{Fields in Part~\ref{part:optics}.}
For a line with slope \(a\) and intercept \(b\), the rational field
\(\Kline L=\CC(a,b)\) omits the unit direction. The position and all
individual graph jets generate \(\Jjet P\). Thus
\(\Hmark P=\Kline L\Jjet P\) describes one incidence, and \(\Eword W\)
contains the line and all marks of the word.
Field dimensions are transcendence degrees over the indicated base.
Ranks of conormal tensors refer to linear maps.
\subsection{Action and rescaling}
Fix \(2m\) independent coordinates on the initial oriented line, where
\(m=d-1\). At each reflection the prescribed real formal graph is
centered at the chosen intersection with the preceding line.
Transversality at the center
determines the mark by formal implicit solution. Reflection at \(P\)
has linear part
\[
 R_P=I-2N_PN_P^t/N_P^2
\]
for any graph normal \(N_P\). Products are bilinear after complexification.
The reflected line passes through \(P\), and the same construction recovers
the entering line. Thus every cut gives local coordinates. On a smooth
table these coordinates apply to actual first hits near a regular finite
orbit. Transversality controls both ends of each flight by the implicit
function theorem, and the remaining compact subsegment has positive
distance from the boundary.

Write \(u_i=R_{P_i}u_{i-1}\) for unit directions and
\(P_{i+1}-P_i=\ell_i u_i\). The unit normal \(n_i\) is chosen with
\(\gamma_i=n_i\cdot u_{i-1}>0\) at the center, so
\(u_{i-1}-u_i=2\gamma_i n_i\). At a physical hit \(n_i=\nu(P_i)\)
is outward. The inward normal is \(-n_i\), and its differential has
the opposite sign as well. We allow signed travel, including
\(\ell_i=0\), and independent graphs even at coincident centers.
A motion \(g(x)=Ox+t\) contributes
\(u\cdot x-(Ou)\cdot g(x)=-(Ou)\cdot t\), independently of \(x\).
These contributions add under composition, also pointwise for moving
tangent reflections, where one takes \(x=P\). A fixed plane reflection
can therefore be moved to the end by conjugating the intervening mirrors.
For a nonempty word followed by \(g\),
\begin{equation}\label{eq:ch01-action}
\begin{aligned}
 \Act&=\sum_{i=1}^q (u_{i-1}-u_i)\cdot P_i-(Ou_q)\cdot t,\\
 d\Act&=P_1\cdot du_0-g(P_q)\cdot d(Ou_q).
\end{aligned}
\end{equation}
The position differentials pair with normals and the interior direction
differentials with multiples of their unit vectors. On an oriented
identity \(Ou_q=u_0\) and \(P_1-g(P_q)\) is parallel to \(u_0\).
Thus the action is constant. For \(g=\id\) it equals the sum of the
signed flights including closure, by telescoping. A motion alone fixing
generic lines fixes their intersections and is the identity.

Choose axes in which a line \(L\) has equation \(X=b+az\) and the
next graph is \(z=f(X)\). Both conditions on the axes are open.
In these coordinates we set
\[
 \Kline L=\CC(a,b),\qquad w=(a,1),\qquad
 \Ddir=w\cdot w,\qquad \iota=[\Ddir]\in\SqCl{\Kline L}.
\]
We write \(\SqCl F=F^\times/F^{\times 2}\) additively.
The path field \(\Eword W\) is generated over \(\CC\) by one such line
and all individual marks, including their jets. Rational reflection in
either direction gives the same field at every cut. Unit directions are
excluded from the generators. Reflection preserves the squared norm and
a change of rational representative multiplies it by a square. Thus the
classes \(\iota\) agree on the path. Propagating \(w\) in place of
\(u_0\) gives \((w\cdot u_0)\Act\in\Eword W\), including the translation
term. A nonzero constant action would give \(\sqrt{\Ddir}\in\Eword W\).

For a reduced word \(W\), let \(V(W)\) be the span of the signs of the
quadrics available at the entering line, those that interchange with
every predecessor (\S\ref{sec:words}). Theorem~\ref{thm:ch13-reduced-words}(4)
will identify \(V(W)\) with the kernel of
\(\SqCl{\Kline L}\to\SqCl{\Eword W}\) without assuming closure, so
Lemma~\ref{lem:ch03-direction} excludes \(\iota\) from the kernel.
To prove this at one end we shall vary the mark at the other.

\subsection{Marks and labels}
We work in the fraction field of complex formal series in the initial
coordinates with its phase derivatives. Their common constants are
\(\CC\), by embedding in iterated Laurent series. This persists under
algebraic extension by differentiating a monic minimal polynomial.
The real fraction field is orderable by the same embedding. We can
diagonalize real symmetric forms over its real closure and transfer
finite polynomial tests, including strict inequalities, to \(\RR\)
by real closed field transfer.

For a mark \(P=(X,y)\) put \(f_I=\partial^I f(X)\), including \(f_0=y\),
and \(\Jjet P=\CC(X,f_I:I\ge0)\), with multi-indices understood.
The label of the mirror is the ideal of all polynomial relations on
these entries, with changes of graph axes by rational implicit
differentiation. A label can have several germs. The relations
\[
 d_{\rm ph} f_I=\sum_j f_{I+e_j}\,d_{\rm ph}X_j,\qquad
 y_{b_j}=\frac{f_j}{1-a\cdot\nabla f},\qquad y_{a_j}=y\,y_{b_j}
\]
are for phase derivatives, distinct from unrestricted field
differentials. In particular
\begin{equation}\label{eq:ch01-free-jac}
 \det D_b X=\det(I+a(\nabla_b y)^t)
 =1+a\cdot\nabla_b y=(1-a\cdot\nabla f)^{-1}.
\end{equation}
The full rank of \(X\) lets the individual derivatives
\(\partial_jX_i=\delta_{ij}\), \(\partial_j f_I=f_{I+e_j}\)
descend through the ideal. They commute and have constants \(\CC\)
since phase derivatives restrict to combinations of them.
All phase derivatives preserve the path field, using inverse line
Jacobians over that field to change cuts.

At a generic center we keep the entries with precisely their field
relations and expand in fresh increments by the Taylor homomorphism.
Each nonzero determinant becomes invertible there. No evaluation of
the original series away from its center is involved.
The phase rules recover substitution into the individual Taylor graph,
degree by degree. This also defines reflection at a transported mark
satisfying those rules with transverse ray and nonisotropic normal.
Two consecutive positions equal as functions have identical recentered
graphs by full positional rank. The two reflections then cancel with
zero action. Distinct position functions may have the same initial value.

\subsection{Independent Taylor shifts}
In recentering a graph we enlarge the coefficient field. We need to
know that this does not introduce new linear relations among its
independent Taylor translates.

\begin{theorem}\label{thm:ch01-taylor-indep}
In a field of characteristic zero with commuting derivations, the
Taylor translates of a finite list independent over the joint constants
remain linearly independent over every extension of the coefficient
field, acting as scalars on the new series.
\end{theorem}
\begin{proof}
If the matrix of all mixed derivatives, including order zero, had
dependent columns, we could choose a relation of least support and
normalize one coefficient to one. Differentiating each row and
subtracting the corresponding shifted row would give a relation of
smaller support unless every coefficient were constant. The row of
order zero rules this out. A nonzero maximal minor persists over the
enlarged field.
\end{proof}

Testing monomials gives exactly the extended ideal at each finite jet
order. With independent increments for two graphs one obtains their
product by expanding in independent first factors and comparing
coefficients. This applies at consecutive distinct positions. Their
graph coordinates are parameters by the inverse construction taking the
chord, then intersecting transversely at its ends at the generic center.
For real labels these product calculations may be made over independent
real Taylor parameters and then complexified.
At a single position the graph coordinates and free slopes are likewise
parameters. In particular
\(\Hmark P=\Kline L\Jjet P=\Jjet P(a)\), with \(a\) independent,
and reversal changes the pencil by a projectivity over \(\Jjet P\).
When the mark on \(M\) is specified we also write \(\Jjet M,\Hmark M\)
for these two fields.

Since \(X\) has full rank, its entries are algebraically independent
over \(\CC\). The position has transcendence degree \(m\) or \(m+1\).
In the first case it defines an irreducible hypersurface \(M\).
Conjugation gives a real equation, and transfer of each finite
nonvanishing test gives a Zariski dense set of smooth real points.
Separability and implicit differentiation
give \(\Jjet P=\CC(P)\). We call this mirror algebraic. In the
second case we call the mirror nonalgebraic. This refers only to
the position over constants.

\subsection{Free incidence}
Let \(D\) contain \(\Kline L\) and be stable under its line derivatives
in the phase field. We say a mark is free over \(D\) if multiplication
embeds \(D\otimes_{\Kline L}\Hmark P\) in the compositum.

\begin{proposition}\label{prop:ch01-free}
If \(y\) is algebraic over \(D\), then \(D\Hmark P=D(y)\).
Otherwise the mark is free and \(D\Hmark P/D\) is regular.
\end{proposition}
\begin{proof}
In the finite case derivations extend by separability. Recover
\(f_j=y_{b_j}/(1+a\cdot\nabla_b y)\), then all higher derivatives by
\eqref{eq:ch01-free-jac}.

For a fresh scalar \(t\) fixed under the phase derivatives we claim
\begin{equation}\label{eq:ch01-constants}
 \bigcap_j\ker(\partial_{a_j}-t\partial_{b_j})|_{D(t)}
     =\CC(t,b+at).
\end{equation}
Write the Taylor operator on \(h\) in the kernel by shifts of the
arguments. Replacing the \(a\)-derivatives before translating \(t\) gives
\[
 h(a+A,b+B,t+U)=h(a,b+B+(t+U)A,t+U).
\]
In particular for fresh \(c,w'\), vector and scalar respectively,
\[
 h(a,b+cw',t+w')=h(a+c,b-tc,t+w').
\]
The right side is rational in \(w'\) over
\(\operatorname{Frac}(D(t)[[c]])\) with degrees bounded by the degrees
in \(t\). At \(w'=0\) the denominator is nonzero since \(c=0\)
recovers the original one. The left side has coefficients polynomial
in \(c\). Rationality with these bounds descends to \(D(t,c)\).
Indeed, requiring the denominator to have constant term one and the
product coefficients above the numerator bound to vanish gives a
linear system. A finite basis of its augmented rows gives the same
system, solvable over the base.

Substitution \((V,U)=(cw',w')\) records every coefficient of each
homogeneous part and has inverse \(c=V/U,\ w'=U\) on rational functions.
Thus translation in \(V,U\) is rational, and so is the full translation
by the first identity. When we express increments as differences from
independent new coordinates and hold the latter fixed, every coefficient
derivative including \(\partial_t\) kills the result. On the Taylor series
it agreed with the corresponding increment derivative. Coprimality forces the
derivatives of numerator and denominator to be the same scalar multiple
of each, and normalizing one denominator coefficient makes the scalar
zero. The coefficients thus lie in \(\CC\). Returning to \(a,b,t\) is
legitimate by their algebraic independence. In \(\CC(a,b,t)\) use
\(b+at\) in place of \(b\) to obtain \eqref{eq:ch01-constants}.

Set \(t=y\) in the transcendental case. The modified derivatives kill
\(y,X\) and all individual jets. A basis of \(\Jjet P\) over
\(k_0=\CC(y,b+ay)\) stays independent over \(D(y)\). Differentiating
a shortest normalized dependence would put its coefficients in
\(k_0\) by \eqref{eq:ch01-constants}. To test multiplication clear common
denominators in \(\Hmark P=\Kline L(y)\Jjet P\), then expand in this
basis. The remaining relations in \(D(y)\) are trivial in the tensor
product since \(y\) is transcendental over \(D\). The argument applies
over every finite algebraic extension of \(D\), with unchanged constants.
Expanding in the same basis preserves independence of an extension
basis over \(D(y)\) after adjoining \(\Jjet P\). This proves regularity,
equivalently geometric integrality in characteristic zero, tested on
finite lists.
\end{proof}

For a nonalgebraic mirror \(\trdeg_\CC\Hmark P\ge 2m+1\), so the mark
is free over the bare line. If two such marks at possibly different
cuts are separately free over \(D\) and one becomes finite after the
other, their joint field is finite over each single adjunction.
Freeness in the reverse order would give the iterated tensor injection
in both orders by associativity and localization.
\section{Common rays}\label{sec:common}

Suppose that adjoining one mark makes a second one algebraic. To
compare the two marks we let the ray approach tangency at the first.
The point of working with conormals in line space is that a rank-one
conormal remembers both the point of contact and its tangent plane.
\subsection{Ordinary grazing}
A projective line \(L\) corresponds to a two-plane \(U\subset
V=\CC^{d+1}\). The tangent space to the Grassmannian is
\(\operatorname{Hom}(U,V/U)\). A nonzero rank-one covector has the form
\(\dot L\mapsto h(\dot L(P))\). Factorization recovers the projective
point \(P\in L\) and hyperplane \(h\supset L\) uniquely, even for \(m=1\).
In affine coordinates this gives \(\xi\cdot(db+y\,da)\), or
\(\xi\cdot da\) at infinity. Along ordinary tangency to a hypersurface,
incidence gives this conormal with the contact and its tangent plane.
The \(2m-1\) tangent parameters are immersive. If the line is stationary
the contact can move only along it, and differentiating tangency excludes
this motion by nonzero second fundamental form in the given direction.

At a nonlinear graph \(M\) choose axes with \(f_m\ne0\) and solve for
\(a_m\) in \(\nabla f\cdot a=1\). The remaining \(m-1\) slopes are free
over \(\Jjet P\), giving the tangent field \(T_M^{\rm fld}\).
The Hessian is nonzero and \(a\) ranges over an open projective chart,
so \(a^t f''a\ne0\) generically. For \(m=1\) this chart is
\(\mathbb P^0\). If \(M\) is nonalgebraic the tangent line is algebraically
generic. Indeed, the first-jet variety admits arbitrary position
variations by dominance and separability. A normal displacement of
the position, with the solved slope adjusted to preserve tangency,
supplements the \(2m-1\) variations above. The conormal detects this
extra variation. The graph variations
are tangent to this variety by the individual differentiation rules.

To separate the two nearby hits we replace the tangent equation by
\(\nabla f\cdot a=1-\eta\), keeping the free slopes fixed and \(b=X-af_0\).
Then
\(\Hmark P=T_M^{\rm fld}(\eta)\). The second nearby hit has graph
coordinates \(X+sa\). Division by the known root gives
\begin{equation}\label{eq:ch02-near}
 -\eta+\tfrac12(a^tf''a)s+O(s^2)=0,\qquad
 s=2\eta/(a^tf''a)+O(\eta^2).
\end{equation}
The two individual fields have the product relations. For a nonzero
tensor \(\sum u_i\otimes v_i\) choose the \(v_i\) independent over
\(\CC\). By Theorem~\ref{thm:ch01-taylor-indep} the series
\(\sum u_i v_i(X+h)\) is nonzero. Its initial homogeneous part is over
\(\Jjet P\), independent of the free slopes, so it survives at \(h=sa\).
Individual denominators are units at the generic first jet.
For a nonalgebraic mirror the second position therefore contributes
\(m+1\) independent entries over \(\Jjet P\). The line through the
first contributes only \(m\), so the second height is transcendental
over \(\Hmark P\).

\subsection{Coefficient fields}
Let \(D\) be a differential background containing the line field with
its commuting coordinate derivatives. For a nonalgebraic \(M\), join
\(D\) to \(T_M^{\rm fld}\) over the tangent line by independent relative
transcendence bases, then any compatible algebraic embeddings. Translate
\(D\) by the line increments in \(\eta\).

\begin{lemma}\label{lem:ch02-coefficients}
This expansion embeds the free incidence over \(D\), and also the
product of two free incidences represented by the nearby hits. The
relative basis of \(D\) stays independent over
\(T_M^{\rm fld}((\eta))\) and its algebraic extensions.
\end{lemma}
\begin{proof}
A relation among the lifted basis elements would already be visible
in the residue field. Indeed, after clearing denominators, the terms
of least coefficient order would give a nontrivial polynomial relation
on the independent residue basis. Algebraic extension of the scalar
field preserves independence. With several formal variables the same
argument uses least total degree, or first the Puiseux order in the
distinguished variable followed by clearing denominators in the others.

For a truncation of individual transcendence degree \(h\) including
position and first jets, and background degree \(b_0\) including the
line, the residue has degree \(h+m-1+b_0-2m\). Independent residues
lift to independent elements and \(\eta\) adds one, by dividing a
relation by its lowest power of \(\eta\) and reducing. With two
independent leading linear forms the same test uses the lowest
homogeneous part. The tensor product localized at the individual
denominators is a domain by regularity. A nonzero prime kernel on a
finite generating algebra would lower the transcendence degree.
Taking truncations large enough for each expression proves the
injection. For two hits the line is their chord, and before adjoining
the background the degree is \(h_1+h_2=(h_1+m)+(h_2+m)-2m\) by
\eqref{eq:ch02-near}. The independent background basis gives the full
degree again.
\end{proof}

For example, the envelope of \(y=t^2x+e^t\) has
\(X=-e^t/(2t)\), \(Y=e^t(1-t/2)\), \(Y'=t^2X'\).
Here \(t,e^t\) are algebraically independent by exponential growth,
and the first jet recovers \(t=(t^2-Y/X)/2\) from the slope and position.
The tangent slope and intercept are independent, yet a square root of
the slope admits both identifications \(\pm t\) in residue. At fixed
mark \(t^2+\eta\) is nonsquare in \(\Jjet P(\eta)\) by its simple
zero. Both residue roots lift in the completion at \(\eta=0\).
The special fiber need not be integral.

The graph and free slope derivatives on the tangent field induce
line changes on \(D\). The resulting Taylor translations agree on the
common line and extend together by independence of the bases and
uniqueness of the lifts of algebraic elements with prescribed residues.
Composition adds the graph and free slope increments, by the chain
rule on the line and the same uniqueness. In particular, denote the
line by \(L(\theta,\eta)\) in these coordinates. Under a change
to \((\theta',\eta')\) fixing the line, the two increments for
a background element add to
\[
 \big(L(\theta',0)-L(\theta,0)\big)
 +\big(L(\theta',\eta')-L(\theta',0)\big)
 =L(\theta,\eta)-L(\theta,0).
\]
We take center changes with zero constant increment. Thus the induced
substitution fixes the translated background to all orders.
The \(2m-1\) coefficient
derivatives commute. Together with \(\partial_\eta\) they give full
line rank off \(\eta=0\) by transversality. Finite extensions embed by
Newton--Puiseux over algebraically closed coefficients, and the
derivatives agree with termwise derivatives by separability. Only the
original individual fields require the Taylor rank test over \(\CC\).

\subsection{Transport of a dependent contact}
Let \(P,Q\) be nonalgebraic marks separately free over \(D\) on rays
related by an invertible formal map \(\Phi\) over \(D\). The differential
coordinates on \(D\) change by its line Jacobian. Suppose that
\(D\Jjet P\Jjet Q\) is finite over each single adjunction. Both marks
obey the phase differentiation rules of \S\ref{sec:rays}. For a path
with these end marks, the ray entering \(\Phi\) leaves \(P\) and the
ray leaving \(\Phi\) enters \(Q\). The ray entering the reflection
at \(P\) is obtained by reflecting the first of these rays at \(P\).

\begin{proposition}\label{prop:ch02-transport}
At ordinary grazing of the first graph, with independent relative bases
and any compatible algebraic sheets as above, \((d\Phi)^{-t}\) carries
the marked conormal to a rank-one covector.
\end{proposition}
\begin{proof}
The expansion at \(P\) of Lemma~\ref{lem:ch02-coefficients} extends
to the finite composite. In a regular projective chart at the residue
\(Q_0\) of \(Q\) there are just two possible ranks. Indeed, the
transported line has tangential rank \(2m-1\). Since a pencil has
dimension \(m\), the rank of \(Q_0\) is at least \(m-1\), and it is
at most \(m\) since the larger position minors vanish before reduction.
At rank \(m-1\) the kernel of position variation supplies
all \(m\) variations through \(Q_0\). The conormal factors through
evaluation there.

At rank \(m\) write \(Q=(x,y)\) with \(x_0\) of rank \(m\). Inverting
one minor of the coefficient derivatives normalizes just those \(m\)
directions to \(D_i x_{0,j}=\delta_{ij}\). They commute since their
span is involutive and brackets kill \(x_0\). Then
\begin{equation}\label{eq:ch02-graph}
 y=\sum_{\alpha}\frac{D^\alpha y_0}{\alpha!}(x-x_0)^\alpha .
\end{equation}
Every coefficient direction killing \(x_0\) kills \(y_0\) by rank
and kills its successors by commuting past the \(D_i\), as each such
bracket still kills \(x_0\). Thus the coefficients obey the graph
differentiation rules and the right side satisfies
\(dy\wedge dx_1\wedge\cdots\wedge dx_m=0\). Correct \(\partial_\eta\)
by the \(D_i\) to kill \(x\), using the minor which remains invertible.
If \(x-x_0\) has order \(\rho>0\), the correction coefficients have
order at least \(\rho-1\), and vanish if \(x=x_0\). On a difference
of order \(\sigma>0\) the derivative has order \(\sigma-1\) and the
correction order at least \(\sigma+\rho-1\). This proves uniqueness.

A full-rank residue at infinity would allow the infinity coordinate as
\(y\) with \(y_0=0\), forcing \(Q\) itself to infinity. In affine axes
regular at both points all individual jets now have regular limits by
\eqref{eq:ch02-graph} and the invertible minor. If the limiting line
is tangent, incidence gives the asserted conormal without a second-order
condition there.

In the transverse case switch to the other root in \eqref{eq:ch02-near}.
This translates the graph coordinates by \(sa\), keeps the free slopes
and changes \(\eta\) to \(-\eta+O(\eta^2)\). Taylor translation of the
coefficients and a compatible root of the new parameter give an
injection of Puiseux fields by leading order. The background stays
fixed since the line is unchanged. The coefficients \(D^\alpha y_0\)
translate by the increment of \(x_0\) by the graph rules just proved.
Reexpanding \eqref{eq:ch02-graph} therefore gives the same graph.
The transverse lift with the given residue is unique, so \(Q\) and all
its jets stay fixed. Finiteness over \(D\Jjet Q\) would make the other
height algebraic over \(D\Jjet P\), contrary to \eqref{eq:ch02-near}
and the independence in Lemma~\ref{lem:ch02-coefficients}.
\end{proof}

\begin{lemma}\label{lem:ch02-common-ray}
Under the transport hypotheses, marks on the identical ray with
\(\Phi=\id\) coincide. For general \(\Phi\) one has
\begin{equation}\label{eq:ch02-two-copy-id}
 D\Jjet P=D\Jjet Q .
\end{equation}
\end{lemma}
\begin{proof}
On the identical ray the conormal already marks \(P\), so \(Q_0=P\)
has rank \(m\), also for \(m=1\). Formula \eqref{eq:ch02-graph}
recovers the first graph. Division by the known root leaves just the
simple small solution in \eqref{eq:ch02-near}, transcendental over
\(D\Jjet P\). Thus \(Q=P\), with equal jets by full rank.

For general \(\Phi\) a distinct conjugate of \(Q\) over \(D\Jjet P\)
satisfies the same differential identities by separability and is free
over \(D\). Its composite with \(Q\) is finite over either single
adjunction by the two given finiteness hypotheses and conjugacy.
The identical-ray assertion precludes this. Reversing the roles gives
\eqref{eq:ch02-two-copy-id}.
\end{proof}

In particular a nonalgebraic next hit algebraic over a preceding path
field belongs to it with all its jets. Indeed, the shortest suffix
making the height algebraic is nonempty by Proposition~\ref{prop:ch01-free}.
Over the path remaining after removal of its first hit, both end heights
are transcendental since a finite first step cannot change algebraicity.
The two-order argument of \S\ref{sec:rays} gives both finiteness
hypotheses, so Lemma~\ref{lem:ch02-common-ray} applies.

\begin{lemma}[Two-copy descent]\label{lem:ch02-two-copy}
If a differential subfield \(D_0\subset D\) contains both rays and the
change of derivatives, then under the transport hypotheses
\(D_0\Jjet P=D_0\Jjet Q\).
\end{lemma}

For the choice of the two copies see~\cite[\S10.3]{PWhigher}.

\begin{proof}
We compare the two expressions for the second mark after varying
the background field alone. For copies \(D_1,D_2\) over \(D_0\) with
independent relative bases and compatible algebraic parts, the
derivatives extend together to their compositum \(D'\) by independence
and separability. Regularity allows us to adjoin one free incidence
of \(P\) over \(D'\). The two rational expressions from
\eqref{eq:ch02-two-copy-id} give marks \(Q_j\) on the same ray with
\(D'\Jjet{Q_j}=D'\Jjet P\). Each is free over \(D'\). A relative basis
of \(D'/D_j\) stays independent over \(D_j\Jjet P=D_j\Jjet{Q_j}\)
by the tensor injection, and the remaining algebraic extension stays
disjoint by regularity of the free incidence after this base change.
The differential rules agree on generators. Thus
Lemma~\ref{lem:ch02-common-ray} gives \(Q_1=Q_2\).

Over \(D_0\Jjet P\) the two bases are still independent by freeness.
The intersection of the two algebraic closures is algebraic over
this field. A transcendental common element algebraic over finite
subsets of sizes \(a_0,b_0\) would bound their joint degree of
transcendence by \(1+(a_0-1)+(b_0-1)\). Thus the height of \(Q\)
is algebraic over \(D_0\Jjet P\), and all jets lie in that same finite
adjunction by \eqref{eq:ch01-free-jac}. Reverse the ends to obtain
the other finite adjunction. Freeness restricts to \(D_0\), so
\eqref{eq:ch02-two-copy-id} over \(D_0\) proves the claim, without
a restriction on the constants of \(D'\).
\end{proof}
\section{Interchanging marks}\label{sec:interchange}

We allow two changes of order for distinct nonlinear labels. Each gives
a rational bijection on generic marked paths, preserving the outer
oriented lines and the action. Across a fixed mark the choices on the
other mirror correspond rationally in both directions. For algebraic
choices this identifies the splitting fields and their permutation
representations over the fixed incidence.

\subsection{Tangent primes and flats}
For a nonlinear algebraic mirror \(A\) of degree \(e\) let
\(\mathcal T_A\) denote the divisor of tangent lines and \(\delta_A\)
the square class of the discriminant of the binary restriction to a
line. Its representative changes by a square under change of basis.
The incidence of one point and a line through it is irreducible.
The ordered distinct pair cover is irreducible by the chord map from
\(A\times A\), so the group is doubly transitive. The ordinary tangent
flags form an irreducible family of dimension \(2m-1\) immersive in
line space by \S\ref{sec:common}. Its general image has just one such
flag by uniqueness of the conormal factors. Special smooth contacts
and higher tangencies have smaller image.

Lines meeting a stratum of the projective singular set contribute a
divisor only for ambient codimension two, including at infinity.
Differentiating incidence
gives the conormal evaluated at that point against the hyperplane
spanned by the line and the stratum tangent space. Its marked point
ranges over a smaller set than that of any nonlinear tangent divisor.
Thus a general tangent gives just one simple fold and hence a
transposition. By double transitivity its conjugates give all
transpositions, so the splitting group is \(\mathfrak S_e\).
Away from tangents and singular incidences all roots are simple.
The odd support of \(\delta_A\) contains \(\mathcal T_A\) and no other
nonlinear tangent divisor. These divisors distinguish the mirrors by
their marked points, so the classes are independent. A quadric has
only its tangent prime in odd support since its homogeneous rank, the
ambient codimension of its singular locus when nonempty, is at least
three.

At a generic point \(P\) of any nonlinear mirror \(M\) write \(n\)
for a unit normal, \(S=dn\) on the tangent plane, extended by zero on
\(n\), and \(r_G=\rank S\ge1\). Its kernel on the tangent plane will
be denoted by \(U_P\). Our homogeneous lifts have last coordinate one
for positions and zero for displacements. The Gauss map of tangent
hyperplanes has formal rank \(r_G\). Independent coordinates \(s\) of
this map extend to graph coordinates. The remaining derivatives vanish
at fixed \(s\), so a local lift \(x(s)\) satisfies
\begin{equation}\label{eq:ch03-flat}
 x(P)=x_i(P)=0,\qquad x_{ij}(P)=-x_i(P_j),\qquad x_i=\partial_{s_i}x .
\end{equation}
The \(r_G+1\) independent linear equations cut out the projective
closure of \(F_P=P+U_P\). The fiber fills this flat formally by
dimension and has tangent space \(U_P\). Its annihilator is the vector
tangent space of the Gauss cone. The matrix in \eqref{eq:ch03-flat}
is nonsingular since the normal changes separate tangent vectors
modulo \(U_P\), where the \(P_j\) give a basis. In unit normal-change
coordinates the matrix represents \(-S^{-1}\) on the image, using
orthogonal splitting at a real generic point.

Rational projective normalization and inversion of a full minor give
all Gauss jets rationally. Conversely the equations solve for \(s\)
and one position coordinate by the same nonsingular matrix and the
nonzero graph normal. They recover graph jets rationally at a new
generic point of the flat. The flat coordinates are free over Gauss
data by translating on this formal fiber with the Gauss germ fixed.
Hence continuation preserves every label relation. It preserves the
phase rules too, since graph translation shifts the Gauss germ by the
change of \(s\) and the envelope equations have unique implicit lifts.
For an algebraic mirror the dual has dimension \(r_G\) by separability.
A nonalgebraic mirror cannot have Gauss image in a fixed algebraic
curve. Its position would lie in a family of dimension at most
\(1+(d-2)=d-1\) by \eqref{eq:ch03-flat}.

\subsection{Rotations}
Suppose for independent individual jets of \(M\) at \(P\) and \(A\)
at \(Q\), with \(N\) normal to \(A\), that
\begin{equation}\label{eq:ch03-rotation}
 N\in U_P+\langle Q-P\rangle .
\end{equation}
Either ordering of the names is allowed. This says that infinitesimal
rotations fixing \(F_P\) pointwise are tangent to the translated graph
of \(A\). The converse follows by orthogonal decomposition. The normal
space to the flat has dimension \(r_G+1\ge2\) and the radial projection
of \(Q-P\) there has nonzero square by genericity and reality.

A tangent vector field preserves the principal graph ideal by formal
division, so its exponential preserves the germ at the moving center.
The resulting polynomial jet relations extend from rotations near the
identity to the special orthogonal group by the rational Cayley chart.
For the opposite component use a determinant-minus-one element fixing
the radial vector. In coordinates along the flat, squared radius and
angles, rotations span the angular derivatives. Solving for a
nonangular coordinate gives an equation independent of angles, so the
radial stabilizer preserves the germ. In particular the affine tangent
reflection \(\mathcal R_P\) acts on the second label. When \(P\) varies,
\((d\mathcal R_P)\mathcal R_P^{-1}\) fixes the flat infinitesimally.
Its linear part is \(2((S\,dP)n^t-n(S\,dP)^t)\), and it vanishes at
\(P\) since \(n\cdot dP=0\). Thus the moving jets obey the phase rules.

Let \(L=PQ\) be the \emph{middle} line. The entering line is
\(\mathcal R_Q L\). By \eqref{eq:ch03-rotation} it lies in the span
of \(Q,F_P\), meeting \(F_P\) at \(P'\). The two orders are
\[
 A(Q),\,M(P) \qquad\text{and}\qquad M(P'),\,A(\mathcal R_P Q).
\]
If instead \(PQ\) denotes the \emph{entering} line, put
\(P'=F_P\cap\mathcal R_Q(PQ)\). The two orders in that convention are
\(A(Q),M(P')\) and \(M(P),A(\mathcal R_P Q)\), since
\(\mathcal R_{P'}=\mathcal R_P\).

Return to the middle-line convention. At fixed \(Q\) and Gauss data,
projection from \(Q\) identifies the projective flat with the
directions in that span.
The reflection of directions induces a projective involution on the
flat, with finite affine image at its generic point.
This change and then the reflection of \(Q\) preserve the product
of labels by flat continuation and the rotation calculation.
Thus the new chord is transverse at both ends.
The reflection at \(P'\) is \(\mathcal R_P\) and that at the new
\(A\) mark is \(\mathcal R_P\mathcal R_Q\mathcal R_P^{-1}\).
The products of affine isometries agree, hence so do the actions.
The two transports across a fixed mark are the flat projectivity and
the tangent reflection, inverted on recrossing.

The criterion cannot hold for independent copies of one label. At
fixed generic flat the tangency identities, cleared of denominators,
specialize to the entire recentered first germ by
Theorem~\ref{thm:ch01-taylor-indep}. Rotations fixing its center would
preserve its tangent plane, whereas the normal space of the flat has
no common real invariant line under these rotations.

\subsection{Confocal parameters}
Write \(G\) for the contravariant metric on homogeneous hyperplanes,
the squared norm of the affine normal part. On the quotient by a fixed
vector kernel take quadrics with symmetric matrices satisfying
\begin{equation}\label{eq:ch03-confocal}
 B_t^{-1}=B_0^{-1}+tG
\end{equation}
with \(G\) restricted to the annihilator of the kernel. Invert only
on this quotient. After pullback, differentiation and subtraction give
\(B_t'=-B_tGB_t\) and \(B_t-B_b=-(t-b)B_tGB_b\).
For distinct nonsingular parameters on the quotient we use the two
signed choices on a unit line \((X,u)\),
\[
 s_t^2=q_t=(u^tB_tX)^2-(X^tB_tX)(u^tB_tu),\qquad u^t B_tP=s_t .
\]
The linear equation picks the root \(P\) of the quadratic restriction.
Carry \(s_t\) unchanged. At a \(B_b\) contact \(P\) put \(n=B_bP\),
\(C=B_t\). From \(CP=n-(t-b)CGn\) and
\(P^tCP=-(t-b)P^tCGn\) we obtain
\[
 (CP P^t C-(P^t CP)C)Gn=(P^t CGn)n .
\]
Thus tangent reflection preserves \(q_t\) as a quadratic in direction.
At its own reflection the pairing changes sign, so retaining the
signed value on the output advances to the other root. The opposite
choices give inverse maps.

On unit lines use \(\wsec=-d(u\cdot dX)\). Sliding \(X\) by \(\ell u\)
adds \(d\ell\) to \(u\cdot dX\). The form is nondegenerate by taking
the perpendicular foot as cotangent variable on the direction sphere.
Each fixed map \(F_t\) is symplectic by evaluating at the contact.
For varying \(t\), with reflected direction \(u'\),
\[
 2(B_tP)^t dP=((B_tP)^tG(B_tP))\,dt,\qquad
 (u'-u)\cdot dP=-s_t\,dt .
\]
Exterior differentiation gives
\(\wsec(\partial_tF_t,dF_t\,\cdot)=-d_{\rm line}s_t\).
On the output sheet the Hamiltonian is the carried signed function.
A fixed \(F_b\) preserves this equation by symplecticity and invariance
with that sign. Thus \(F_bF_t\) and \(F_tF_b\) solve the same equation
and agree at \(t=b\) for both germs, equal and inverse. Local uniqueness
gives equality. Each component of the algebraic double cover of the
parameter line for a generic input meets these germs, so the identity
continues to the given parameters. Transversality and independence of
the two discriminants exclude generic poles.

Scaling \(u,s_t\) together leaves the root unchanged. Thus transport
and its inverse are rational on unoriented marked lines. In either
interchange, reversal at a given contact and advance to the other are
distinguished under iteration since the bijections undo each other.

\begin{lemma}\label{lem:ch03-direction}
The direction class \(\iota\) is outside the span of all real nonlinear
quadric signs with smooth real points.
\end{lemma}
\begin{proof}
For \(m\ge2\), \(1+\sum a_j^2\) is irreducible by homogeneous rank.
For \(m=1\) both \(1+ia_1\) and \(1-ia_1\) have valuation one.
A quadric sign has only its tangent prime in odd support, and an
ordinary real tangent has nonzero direction norm. None of these signs
has odd valuation at any of the indicated primes.
\end{proof}

Closing one confocal order with the reverse of the other shows that
the difference of actions is constant by \eqref{eq:ch01-action}.
Both marked paths lie over the biquadratic extension of the initial
line field by the two discriminants. Its three quadratic subfields
correspond to their three nonempty products. A nonzero difference would
recover \(\sqrt{\Ddir}\) by rescaling, contrary to
Lemma~\ref{lem:ch03-direction}. Thus the actions agree.

\begin{lemma}[Quadratic graphs]\label{lem:ch03-graph}
If the graph Hessian \(B=f''\) has rank at least two and the third
differential vanishes on \(B(v,v)=0\) over \(\CC\) at generic points,
the graph lies on a quadric.
\end{lemma}
\begin{proof}
The quadratic is square-free. Division and polarization give
\(f_{ijk}=p_i B_{jk}+p_j B_{ik}+p_k B_{ij}\), with \(p\) regular by
linear solution at a generic point. Set \(C_{ij}=\partial_i p_j-p_i p_j\).
Commuting the next derivatives gives
\[
 (C_{li}-C_{il})B_{jk}+C_{lj}B_{ik}-C_{ij}B_{lk}
                  +C_{lk}B_{ij}-C_{ik}B_{lj}=0 .
\]
By congruence put \(B=\operatorname{diag}(I,0)\). Taking \(j\) outside
the identity block, \(k=i\) inside and \(l\ne i\) gives zero outside
columns of \(C\). Contract \(j,k\) inside for zero remaining mixed
entries and symmetry inside. For distinct \(l,i\) inside use
\((j,k)=(l,i),(i,i)\) to get equal diagonals and zero off-diagonals.
Thus \(C=bB\). Since \(p\) is closed, solve \(dg=-gp\) formally with
\(g\) a unit. Then \(g_{ij}=-gb f_{ij}\). Commutation and rank at least
two imply \(gb\) constant. Write \(g=\ell+a f\) with \(\ell\) affine
and \(a\) constant. All third derivatives of \(\ell f+a f^2/2\)
vanish, giving a quadratic relation with height derivative \(g\).
Theorem~\ref{thm:ch01-taylor-indep} descends the relation to the label.
\end{proof}

\subsection{Optical equation and common dual space}
For commutation on nested strictly convex hypersurfaces compare
\cite{GlutsyukCommute}. Here the hypothesis concerns conormals.

\begin{proposition}\label{prop:ch03-optical-interchange}
Let \(M\) be nonlinear, formal or algebraic, and \(A\) a distinct
nonlinear algebraic mirror. At generic \(P\) on \(M\) suppose on every
component of the cone of tangents to \(A\) that the general line is
transverse to \(M\) at \(P\) and reflection there transports the
conormal of \(\mathcal T_A\) to a rank-one covector. Then
\eqref{eq:ch03-rotation} holds in one order, or the mirrors are
confocal as in \eqref{eq:ch03-confocal}, or both Gauss ranks are one
and both Gauss images lie in a common projective plane.
\end{proposition}

\begin{proof}
We first examine how a hyperplane section of the dual \(Y=A^*\)
moves with \(P\). Every component of \(Y\cap P^\perp\) sweeps a dense
subset of \(Y\) as \(P\) varies. A proper
fixed subset would lose dimension since each \(y\) imposes a
nontrivial condition on \(P\), whether its closure is nonlinear or
the whole ambient space. The sections have the expected dimension
and are generically reduced. Tangency on the smooth dual would put
\(P\) in \(A\) by biduality.

For a general \(y\) choose \(Q\) general on its full contact flat
of dimension \(d-1-\dim Y\). The directions \(PQ\) have dimension
\(d-2\) since the line meets \(A\) finitely. For
algebraic \(M\) each resulting incidence has dimension \(2d-3\) and
dominates \(\mathcal T_A\). Lines contained in \(M\) have dimension
at most \(d-3\) in the pencil by the tangent and quadratic conditions,
with none for \(d=2\). For ambient generic \(P\) use the incidence
with a free point on the line. Thus these are ordinary contacts with
nonisotropic normals on all full components.

Taking \(P=0\) temporarily and splitting by \(n\), we write
\(u=(v,1)\) and \(Q=P+t u\). A normal \(N=(\alpha,b)\) to \(A\)
then satisfies \(b=-\alpha\cdot v\). The incoming conormal on
tangent motion \(h\) of \(P\) and direction change \(k\) is
\(N\cdot(h+t k)\). Unfolding the output by the reflection fixed
at the center gives the direction variation
\(k+2(v\cdot Sh)n-2Sh\). The coefficient of \(k\) puts the new mark
away from \(P\), possibly at infinity, and fixes the unfolded hyperplane
normal up to scale since it annihilates \(u\). Comparing coefficients
of \(h\) gives
\begin{equation}\label{eq:ch03-optical-eq}
 S\big(\alpha+(\alpha\cdot v)v\big)=\lambda\alpha .
\end{equation}
Here \(\alpha\ne0\) is the normal to the direction hypersurface in \(v\).

If \(\lambda=0\) on any component, \(N-bu\in U_P\) pairs with \(N\)
to \(N^2\ne0\). Thus \(y(P)=0\) cuts the flat transversely. Solving
one flat coordinate leaves the Gauss data of \(M\) and the contact
on \(A\) independent by \eqref{eq:ch03-flat}. Condition
\eqref{eq:ch03-rotation} is independent of the point on that flat,
so it holds at independent jets. This case requires a positive
dimensional flat.

For the vector span \(W=\langle Y\rangle\), the section spans
\(W\cap P^\perp\). Indeed, on the projective normalization of \(Y\)
consider the quotient of a linear form vanishing on the section by
the section equation.
There is no divisorial pole since the section is generically reduced
and contains no fixed singular stratum. Normality and projectivity
make the quotient constant. If \(b=0\) on every component this gives
\((n,0)\in\langle P\rangle+W^\perp\). The annihilator \(W^\perp\)
lies in every homogeneous contact flat of \(A\), giving
\eqref{eq:ch03-rotation} in reverse.

Otherwise \(\lambda\ne0\) on every component. On a component with
\(b\ne0\), if \(r_G\ge2\), \(\lambda\) cannot generically be an
eigenvalue of \(S\). Projection to its eigenspace would force \(v\)
orthogonal to that space, making the hypersurface a hyperplane
through zero, contrary to \(\alpha\cdot v\ne0\). Thus
\[
 \alpha=(\alpha\cdot v)(\lambda-S)^{-1}Sv,\quad
 v^t(\lambda-S)^{-1}Sv=1,\quad
 \lambda v^t(\lambda-S)^{-2}Sv=N^2/b^2\ne0 .
\]
The middle expression has partial gradient in \(v\) normal to the
hypersurface and nonzero partial derivative in \(\lambda\), so
\(\lambda\) is constant on the component at fixed \(P\).
The directions fill the irreducible quadric of rank \(r_G+1\).
Its dual in the projectivized annihilator of \(\widehat F_P\), the
homogeneous flat, is the nondegenerate quadric
\[
 \lambda\alpha^t S^{-1}\alpha-N^2=0,\qquad
 \alpha\in\operatorname{im}S .
\]
This follows by substitution or by inverting on the image. Its
dimension \(r_G-1\) gives \(\dim Y=r_G\). It is a component of the
intersection of \(Y\) with that projective \(r_G\)-space, since \(Y\)
is nonlinear. For \(r_G=1\), \(\alpha\) has fixed projective direction
by \eqref{eq:ch03-optical-eq}. Tangent derivatives kill the corresponding
linear coordinate, so the component is an affine hyperplane, a point
when \(m=1\). It gives just one \(y\) at fixed \(P\), again
\(\dim Y=r_G\).

On every component, including those with \(b=0\), we have
\(\alpha\in\operatorname{im}S\). By section spanning and nonlinearity,
\[
 W\cap P^\perp\subseteq(\widehat F_P)^\perp,\qquad
 r_G+2\le\dim W=1+\dim(W\cap P^\perp)\le r_G+2.
\]
Thus \(W\) contains the whole vector tangent space to the Gauss cone
of \(M\), including \(x\). This proves the plane alternative in rank one.

In higher rank the selected quadric stays fixed as \(P\) varies on
its flat, since the tangent space is fixed and there are only finitely
many components. Normalizing its value at the unit representative of
\(x\) to \(-1\) thus fixes \(\lambda S^{-1}\) there in normal-change
coordinates. By \eqref{eq:ch03-flat} the scalar second form of the
Gauss hypersurface in \(\mathbb P W\) is represented up to scale by
\(-S^{-1}\). Write \(F\) for the degree-one homogenization of an affine
graph equation of that hypersurface, \(B=F''(x)\). On the tangent
lift \(B\) has radical \(\langle x\rangle\). The incidence reads
\[
 F'(x)y=0,\qquad c(x) B(y,y)=G(y,y),\qquad c\ne0 .
\]
The second relation holds on a full branch of the first on the product
with \(Y\), by the dimension of the section. The first is regular in
\(x\) since \(y\) is not proportional to \(x\). Equivalently, after
solving a full minor in the generically reduced section, the nonzero
\(x\)-derivative allows us to vary \(x\) at fixed \(y\), also for formal germs.

Write \(y=v+a x\) with \(v\) an affine tangent lift. Its projective
direction varies dominantly since the quadric avoids the projection
center \(x\). Upon differentiation at fixed \(y\) in a tangent direction
\(w\) with \(B(v,w)=0\), homogeneity cancels terms involving \(x\).
Thus, with \(p=dc/c\),
\[
 F'''(x)(v,v,w)+p(w)B(v,v)=0\qquad(B(v,w)=0).
\]
In graph coordinates the two tensors are the graph derivatives up to
a common sign. The covector on the left is \(q(v)B(v,\cdot)\) for a
linear polynomial \(q\), since the linear components of \(B(v,\cdot)\)
are relatively prime. Polarization and symmetry give
\((q_i+2p_i)B_{jk}=(q_k+2p_k)B_{ji}\), forcing \(q=-2p\).
Lemma~\ref{lem:ch03-graph} makes the Gauss image a quadric, nondegenerate
by its second form. Its envelope is algebraic by \eqref{eq:ch03-flat},
excluding a nonalgebraic \(M\).

We may now take \(F\) quadratic, changing \(c\) accordingly. The Hessian is
constant, so differentiation at fixed \(y\) gives \(dc(w)=0\) for
\(B(v,w)=0\) and generic \(B(v,v)\ne0\). These hyperplanes span since
\(r_G\ge2\). Thus \(Y\) lies on a fixed member of the pencil of the
dual equation and \(G\). This equation is nonzero since \(G(x,x)\ne0\).
By dimension and nonlinearity \(Y\) is that quadric. Degeneracy in
its span would give a dual of codimension greater than one, impossible
by biduality. Inversion on the common quotient yields
\eqref{eq:ch03-confocal}.
\end{proof}
\section{Transport across a nonquadric}\label{sec:transfer}

We next ask when a square class of the entering line can also be read
from the reflected line. Away from quadrics the odd poles and zeros
on a pencil impose a strong restriction on the mirrors that can
contribute to such a class.
\begin{theorem}\label{thm:ch04-nonquadric-transfer}
Let \(M\) be a nonlinear nonquadric, possibly nonalgebraic. Suppose
a conjugation-invariant square class \(f\) of the entering line agrees
on the marked incidence with a class \(g\) of the reflected line.
Identifying the line spaces by ambient coordinates, \(g=f\).
For algebraic \(M\), \(\mathcal T_M\) is absent from the odd support.
If every odd prime has rank-one conormal, each nonlinear algebraic
mirror \(A\) with \(\mathcal T_A\) in the support interchanges with \(M\).
\end{theorem}

\subsection{Pencil divisors}
The map on square classes from either line is injective. For a
nonalgebraic mark use regularity, and for degree \(e\ge3\) the point
stabilizer in \(\mathfrak S_e\) contains an odd permutation. Thus \(g\)
is also real as a class. Odd support determines the class by unique
factorization on the affine big cell.

A prime divisor lifts to a prime on pairs of independent homogeneous
columns by local triviality with irreducible fiber
\(\mathrm{GL}_2\), and the omitted matrices have codimension \(d\ge2\).
The irreducible equation of its closure transforms by a character of
\(\mathrm{GL}_2\), hence a determinant power. For a reduced support
we take the product of these equations once each, with real equations
for stable products. On columns \((P,1),(u,0)\) this gives a polynomial section
homogeneous in \(u\), unchanged by sliding \(P\) along the line.

On the pencil at a generic \(P\) of \(M\), a reduced divisor cuts a
reduced section with one possible exception. For algebraic \(M\)
the marked projection is \'etale at transverse smooth contacts and has
index two at ordinary grazing. No divisor over generic \(P\) is
contracted, since directions of contained lines have dimension at
most \(d-3\), the empty case included. Passing to the generic fiber
by separability leaves just a double tangent hyperplane if the support
contains \(\mathcal T_M\). For a nonalgebraic mirror \(P\) is ambient
generic and point-on-line incidence is a smooth bundle over lines.
There is no exception. In either case disjoint supports have no common
residual pencil divisor, even over enlarged jet coefficients.

Equality of classes exchanges the two reduced residual divisors by
reflection. Their union and intersection are separately invariant.
For each take the full section of the corresponding support, restoring
the fixed double tangent factor whenever present. The scalar under
reflection is one by comparison of leading terms at a generic fixed
tangent vector, of order zero or two. Call a polynomial line section
invariant on unnormalized vectors an \emph{integral}.

We shall exclude \(\mathcal T_M\) from the integral of the union when
\(M\) is algebraic. Once excluded, remove the common part. The disjoint
remaining sections \(F,G_1\) have equal degree and satisfy
\begin{equation}\label{eq:ch04-pencil-ratio}
 F(P,u)=c(P)G_1(P,R_Pu),\qquad I=FG_1\quad\text{an integral}.
\end{equation}
Comparison of coefficients gives \(c(P)\in\Jjet P^\times\).
If \(c\) is constant, \(F-cG_1\) is anti-invariant. A nonzero such
section would have odd order on the tangent hyperplane, impossible by
ramification in the algebraic case and dominance of the tangent line
in the nonalgebraic case. Constancy therefore suffices.

\subsection{Third-order contact}
At a generic point of a graph call \(v\) an ordinary flex direction if
\(f''(v,v)=0,\ f''v\ne0,\ f'''(v,v,v)\ne0\).
A nonzero integral cannot vanish at general flags of this kind on any
component of the quadratic cone where they occur.

To prove this take a coordinate \(t\) along the chosen direction,
remaining tangent coordinates \(X\), and normal coordinate \(z\).
The tangent basis need not be orthonormal. Write lines as
\(X=b'+a't,\ z=b+at\). At fixed \(a',b'\) let \(h(t)=f(t,b'+a't)\).
The implicit zero \(t_*\) of \(h''\) gives the flex tangent with
slope and intercept \(a_*,b_*\). Normal coordinates to this smooth
codimension-two locus are
\[
 A=a-a_*,\qquad B=b-b_*+t_*(a-a_*) .
\]
Give them weights two and three. On the locus \(dB\) measures normal
displacement at the moving contact, by differentiating the height
discrepancy. Thus adapted changes replace \(B\) by a unit times \(B\)
modulo the squared ideal, and \(A\) by a unit times \(A\) modulo
\(B\) and that square. The filtration is intrinsic. At the chosen
line \(t_*=0\) and \(db_*=0\) by horizontality.

Suppose the first weighted term \(P_0(A,B)\) has positive weight at a
generic flag. Lower terms vanish along the whole generic locus.
After scaling \(z\) to give cubic coefficient one, we consider contact
at \(\varepsilon t\) with slope \(\varepsilon^2 A\). The intercept is
\(\varepsilon^3(t^3-At)+O(\varepsilon^4)\). The normal discrepancy
is \(\varepsilon^2(A-3t^2)+O(\varepsilon^3)\), the tangential part
of the normal \(O(\varepsilon)\). Reflection therefore gives scaled
slope \(6t^2-A\) to leading order. Transverse slopes and intercepts
change by \(O(\varepsilon^3)\) and \(O(\varepsilon^4)\), respectively.
Since \(db_*=0\) and the new \(t_*\) is \(O(\varepsilon^3)\), these
changes do not affect the initial terms. Direction normalization tends
to one. Hence
\[
 P_0(A,t^3-At)=P_0(6t^2-A,t^3-(6t^2-A)t).
\]
At \(A=3t^2\) the derivative along \((1,-t)\) vanishes. This direction
is tangent to the cusp \((3t^2,-2t^3)\), so \(P_0\) is constant there,
hence zero by positive weight. Write
\(P_0=(4A^3-27B^2)^j H_0\) with maximal \(j>0\) and \(H_0\) of
weight \(w_0\ge0\). At \((3t^2+x,-2t^3-tx)\) the cusp factor is
\(x^2(9t^2+4x)\). The logarithmic derivative of \(H_0\) in \(x\)
at zero is \(w_0/(6t^2)\) by differentiation along the cusp.
Evenness after removing \(x^{2j}\) requires \(4j/9+w_0/6=0\),
a contradiction.

When \(r_G\ge2\), Lemma~\ref{lem:ch03-graph} supplies such a component.
Applying the test to the union excludes \(\mathcal T_M\).
At a generic flex the ratio \(F/G_1\) in \eqref{eq:ch04-pencil-ratio}
is defined and nonzero. Moving \(P\) along \(v\) keeps the line fixed
to first order in tangent incidence since \(f''(v,v)=0\). Thus
\(dc(v)=0\). These directions span unless \(r_G=2\) and the cubic
vanishes on exactly one of the two hyperplanes.

\subsection{One ruled component}
In this exception both components are real by conjugation. Write \(W\)
for the hyperplane field on which the Hessian and cubic vanish.
Differentiate \(f''|_{W\times W}=0\) along a section of \(W\).
By polarization the cubic term vanishes. The transverse coefficient
of the derivative of sections of \(W\) has zero symmetric product with
the nonzero form \(f''(\cdot,v)|_W\) for a complement \(v\). Hence
the coefficient vanishes. The field is integrable and constant on
each leaf. Formally, normalize its fields to coordinate projections.
Their brackets lie in \(W\) with zero projection, so their commuting
Taylor flows give the leaves. The graph is affine on these leaves,
yielding a one-parameter family of \((d-2)\)-flats.

Along a generic real line in one leaf with affine parameter \(t\),
the velocity of the moving leaf projected onto its orthogonal two-plane
is \(A(t)=a+tb\). The vectors \(a,b\) are independent, since otherwise
the extra tangent direction would be constant on generic lines of the
leaf, giving Gauss rank at most one. Lines in the leaves form locally
an immersed family of codimension three. Modulo motion within the leaf
there are four free projected coordinates \(x+t y\). The map
\[
 (x,y)\longmapsto Z(t)=\det(A(t),x+t y)
\]
onto binary quadratics has kernel exactly the multiples of \(A(t)\),
the one motion of the leaf. Thus \(Z\) gives normal coordinates.

For lines through the fixed point at \(t\), displacement at \(T\)
is \((T-t)y\). The two roots are \(t\) and \(s\) with
\(A(s)\parallel y\). Varying both roots and scale fills the normal
space, as do the reflections of \(y\) in \(A(t)\). Consequently
the first normal forms \(F_0,G_0\) have equal orders, possibly zero,
and satisfy \eqref{eq:ch04-pencil-ratio} with the same \(c(P(t))\).
Even for formal leaves this identity extends rationally along the
projective line, since reflection uses \(a+tb\) and the scalar is
a quotient of nonzero coefficients.

The ratio of the complex null components of \(A(t)\) gives a projective
coordinate in which reflection has a simple form. Denoting the root
coordinates again by \(t,s\), we find that reflection sends \(s\)
to \(t^2/s\). The divisor of \(F_0G_0\) on
ordered roots is invariant under this operation and exchange.
Their composition iterates in geometric progression. A component in
the torus with varying ratio would meet a dense set of fibers on
which \(s/t\) is not a root of unity. Each such fiber would contain
an infinite orbit, so the invariant divisor would fill the surface.
All components in the torus thus have constant ratio.

For \(F_0\) alone multiplicities at reciprocal ratios agree by exchange.
Those at zero and infinity agree by reality, which interchanges the
null directions. At fixed generic real \(t\) the form in \(y\) therefore
has invariant divisor and changes at most by a sign under the linear
involution. The same holds for \(G_0\). The signs are constant on a
generic branch. By \eqref{eq:ch04-pencil-ratio} the ratio \(F_0/G_0\)
depends only on the first root, hence is constant by symmetry.
Thus \(c\) is constant on each leaf. The other component supplies
the remaining derivatives, so \(c\) is constant by the individual
constant field.

\subsection{Nonplanar Gauss curve}
In rank one write the tangent hyperplanes as \(H_s=\{n_s\cdot X=h_s\}\)
with unit normal and regular Gauss parameter \(s\). The contact flat
\(D_s\) has the additional equation \(n_s'\cdot X=h_s'\).
Suppose the Gauss image spans at least a projective three-space.

For algebraic \(M\) two generic tangent lines to its dual curve are
skew. Otherwise all meet pairwise and, by considering two intersecting
lines and irreducibility, lie in one plane or pass through a point.
Concurrence forces a line by differentiating projection from that
point. Thus the four forms \(H_s,H_s',H_t,H_t'\) are independent for
independent generic \(s,t\). A general line in \(H_s\cap H_t\) has
distinct ordinary contacts with \(D_s,D_t\). The sections of \(D_s\)
by \(H_t\) vary and sweep it, since a fixed section would put the
dual curve in a plane. The same holds at \(t\), giving finite regular
contacts. Transversality to the flats within the respective hyperplanes
gives ordinary tangency by rank one. Real parameters in one interval
show generic nonisotropy of the line and nonorthogonality of the normals.
The family has dimension \(2+2(d-3)=2d-4\), with finite generic choices
by ordinary contact.

At such a bitangent use the two local discriminant equations \(x,y\)
as normal coordinates, independent by their distinct conormal marks.
Write \(z\) for the others. The first reflection gives
\begin{equation}\label{eq:ch04-bitangent}
 x'=x+O(x^{3/2}),\quad y'=y+C(y,z)\sqrt{x}+O(x),\quad
 z'=z+O(\sqrt{x}),\qquad C(0,z)\ne0 .
\end{equation}
The signed normal incidence is a parameter times a unit on the fold.
It reverses sign while the grazing mark stays fixed. The first line
change is a normal turn about that mark detected at the second since
the normals are nonorthogonal. For weights \(2,1\) the initial normal
term of an integral is invariant under translation of \(y\) by
\(C(0,z)\sqrt{x}\), since the scale tends to one. It must be a single
monomial in \(x\). The other reflection gives a single monomial in
\(y\) for weights \(1,2\). Positive exponents \(a,b\) would force
\(2a<b\) and \(2b<a\). Thus the integral of the union is nonzero
here, excluding \(\mathcal T_M\), and \eqref{eq:ch04-pencil-ratio}
gives equal values of \(c\) at the two contacts.

For either algebraic or nonalgebraic \(M\), identify the moving
\(H_s\) isometrically with a fixed space by integrating, also formally,
\[
 V_s(X)=(h_s'-n_s'\cdot X)n_s+(n_s\cdot X-h_s)n_s'.
\]
This affine field has skew linear part, the required normal velocity
and zero value on \(D_s\). A generic line in \(H_s\) turns normally
about its point on \(D_s\). Reflection reverses this variation, so the
derivative of \(I\) is zero. The restricted polynomial is nonzero by
the bitangent test or by dominance in the nonalgebraic case. In fixed
coordinates it is independent of \(s\), so each factor is fixed up to
scale by unique factorization over algebraically closed coefficients.

On intrinsic lines through \(P\in D_s\), \(c(P)\) is therefore a
scalar in \(s\) times a fixed rational function of the line. The
intrinsic flats sweep full dimension since the identifying velocity
vanishes at their points and the contact parametrization has full rank.
This function is constant on pencils through generic points. Clearing
denominators and joining two such points shows it is constant. Thus
\(c\) is constant on the flat, and in the algebraic case the bitangents
give constancy in \(s\).

For nonalgebraic \(M\) let \(Z\) be the Zariski closure of the Gauss
image. By \eqref{eq:ch03-flat} its dimension is at least two.
If \(\dim Z=2\), the nonplane surface has degree at least two and a
general codimension-two section consists of \(\deg Z\) distinct points
by generic smoothness in characteristic zero.
If \(\dim Z>2\), that section is positive dimensional. Thus the
annihilator of a generic line meets \(Z\) in at least two distinct
points. The incidence of distinct pairs in \(Z\) and a line common
to the corresponding hyperplanes is irreducible by its Grassmannian
bundle description, hence dominant over lines. On a generic such line
neither factor vanishes. Their ratio, already constant on all intrinsic
lines as a rational identity at fixed \(s\), gives \(c\) for two
independent sets of Gauss data. This makes \(c\) constant.
The planar Gauss case and the interchange assertion are proved in
\S\ref{sec:arcs}.
\section{Active plane and sphere}\label{sec:arcs}

The remaining rank-one case has a planar Gauss curve. The position
of the common base of its hyperplanes will reduce the problem either
to a plane curve or to a curve on the sphere.

\subsection{Pencil involution}
Suppose the Gauss curve in rank one lies in a projective plane.
It cannot lie in a line, since \eqref{eq:ch03-flat} would give a fixed
contact flat. The plane descends from a recentered germ by
Theorem~\ref{thm:ch01-taylor-indep} and has a real vector span of dimension
three. Its hyperplanes have a common projective base of dimension \(d-3\).
For \(d=2\) the vector kernel is zero, the projective base empty and
the entire plane active. If the base lies at infinity, orthogonal
projection gives a cylinder over a curve in two active Euclidean
coordinates. Otherwise translate to an affine point of the base.
There remain three active orthogonal coordinates, with a cone over a
curve on the unit sphere. In both cases the other coordinates are free
along the base directions by \eqref{eq:ch03-flat}. We call them passive.
A geodesic or a conic in the active space would give degree at most
two for the original mirror.

For the classification of polynomially integrable complex billiards
see Glutsyuk \cite[Definition 1.30 and Theorem 1.36]{GlutsyukInt}.
We prove the local assertion used here, following the branch argument
in~\cite[\S12.5]{PWhigher}.

\begin{lemma}[Arc test]\label{lem:ch05-arc-test}
On the plane or the unit sphere take a nonlinear active arc as above,
neither geodesic nor conic. A homogeneous polynomial in line coordinates
in the plane, or in angular momentum on the sphere, invariant on the
pencils under reflection at the arc, is constant on unit rays.
For an irreducible complex algebraic arc with dual of degree greater
than two it suffices that the generic tangent representative be
nonisotropic and the generic pencil nondegenerate.
\end{lemma}

For the plane and the sphere, respectively, the ray coordinates and
metric forms are
\[
 (-v_2,v_1,x_1v_2-x_2v_1),\quad Q(Z)=Z_1^2+Z_2^2,
 \qquad x\times v,\quad Q(Z)=Z_1^2+Z_2^2+Z_3^2 .
\]
At fixed \(x\) these maps are isometries from the velocity plane onto
the pencil lift. On the sphere the angular momentum transforms by
\(-R\) for reflection \(R\) in the tangent great-circle plane. In each
case the pencil involution fixes the tangent representative \(X\)
and negates its orthogonal complement within the pencil. The projective
pencil is tangent to the dual at \([X]\). The real ordinary locus
ensures the nondegeneracy conditions.

If the polynomial is nonconstant on \(Q=1\), so is its square by
irreducibility, even for the conic cylinder. Dividing the square of
degree \(2N\) by \(Q^N\) gives a quotient whose derivative along the
dual is zero, since the projective involution has derivative \(-1\)
at \([X]\). Thus the quotient is constant on the dual germ.
For a nonalgebraic arc the individual constant field and the density
in the dual plane proved by \eqref{eq:ch03-flat} would make the
quotient constant everywhere. In the algebraic case, subtracting
this constant times \(Q^N\) from the numerator gives a nonzero
homogeneous form \(J_{\rm arc}\) of degree \(2N\) that vanishes on
the nonlinear irreducible dual \(C\) and is invariant on its tangent pencils.
Clearing denominators extends these identities from a dense ordinary
arc to the curve.

\subsection{Branch equation}
At any projective branch, including one at infinity, choose a new frame,
transforming \(Q,J_{\rm arc}\) with it. Write \(X=(1,x,f(x))\),
\(q=Q(X)\). The involution sends \(X'\) to \(q'X/q-X'\). As a
meromorphic identity we have
\begin{equation}\label{eq:ch05-pencil-inv}
 J_{\rm arc}(X+vX')=(1+v q'/q)^{2N}
 J_{\rm arc}\left(X-\frac{vX'}{1+v q'/q}\right).
\end{equation}
Let \(m_0\) be the multiplicity of \(C\) in \(J_{\rm arc}\) and write
\(J_{\rm arc}(1,x,y)=(y-f(x))^{m_0}H_0(x,y)\).
The coefficients \(B_0,B_1\) of orders \(2m_0,2m_0+1\) on the left
satisfy
\[
 B_0=(-f''/2)^{m_0}H_0(x,f(x))\ne0,\qquad
 B_1=(2N-2m_0)(q'/q)B_0-B_1
\]
at the generic point. Expanding \(f+vf'-f(x+v)\) gives
\begin{equation}\label{eq:ch05-log-deriv}
 \frac{B_1}{B_0}=\frac{m_0 f'''}{3 f''}
 +\frac{d}{dx}\log H_0(x,f(x))=(N-m_0)\frac{q'}q .
\end{equation}
Here the logarithmic derivatives mean meromorphic differentials
divided by \(dx\).

Center the frame with tangent \(y=0\). In a primitive normalization
parameter take \(x=t^b\), \(f=x^r+\cdots\), \(r>1\), by extracting
a root of a unit and scaling \(y\). The \(b\) expansions under
\(t\mapsto\zeta_b t\) are distinct by primitivity, even if leading
terms coincide. Each other expansion contributes \(m_0\) factors to
\(H_0\) with contact at least \(r\) in \(x\)-order. Monic division
over the valuation ring leaves no pole. Taking residues in
\eqref{eq:ch05-log-deriv}, with \(\nu=\operatorname{ord}_x\) and
\(\tau=\nu q\), gives
\[
 m_0(b-1)r\le\nu H_0(x,f)=(N-m_0)\tau+m_0(2-r)/3 .
\]
Off the metric divisor this forces \(b=1\) and then \(r=2\) by
integrality.

\subsection{Metric divisor}
Suppose \(\tau>0\). Write \(r=p/s\) in lowest terms, \(s\mid b\).
The initial form of weights \(1,r\) is, up to a scalar,
\[
 x^l y^h\prod_{i=1}^k(y^s-c_i x^p),\qquad
 c_i\ne0,\qquad A=l+rh+kp .
\]
Indeed equal-weight exponents differ by multiples of \((p,-s)\),
so after removing monomials one factors a binary form. Let \(M\)
count the \(c_i=1\) with multiplicity. Vanishing on the branch gives
\(M\ge1\). After the substitution \(v=x(z-1)\) in
\eqref{eq:ch05-pencil-inv}, with \(L=1+r(z-1)\),
\(D=1+\tau(z-1)\), the leading coordinates are
\(xz,x^rL\) and the multiplier base has initial term \(D\).
Comparison over \(\CC(z)\) gives the polynomial identity
\begin{equation}\label{eq:ch05-weighted-poly}
 P(z)=z^l L^h\prod_i(L^s-c_i z^p)
     =D^{2N}P\left(1-\frac{z-1}{D}\right).
\end{equation}
Since \(p>s\), its degree is \(l+h+kp\le2N\) by the extreme monomial
\(x^{l+kp}y^h\). Each factor with \(c_i=1\) has quadratic coefficient
\(-p(r-1)/2\) at \(1\), hence order exactly two.

The first two relevant coefficients are those of orders \(2M\) and
\(2M+1\) in \(z-1\). Writing \(P(1+t)=t^{2M}(A_0+A_1t+\cdots)\),
we have \(A_0\ne0\). The right side gives \(A_1=(2N-2M)\tau A_0-A_1\),
also when \(A_1=0\). We compare the ratios after division by \(A_0\).
For the initial form at \(y=x^r\) near \(x=1\), removing \((y-x^r)^M\)
leaves a restriction
proportional to \(x^{A-rM}\). The expansion used in
\eqref{eq:ch05-log-deriv} gives the ratio
\(M(r-2)/3+A-rM\), while the involution gives \((N-M)\tau\).
Consequently
\begin{equation}\label{eq:ch05-weight}
 A-N\tau=M\big((2r+2)/3-\tau\big).
\end{equation}
Here the initial multiplicity \(M\) can a priori exceed \(m_0\).

\emph{Transverse smooth point, \(\tau=1\).}
Inversion in \eqref{eq:ch05-weighted-poly} gives
\(2N=2l+h+kp\) by degree and order at zero. Thus
\[
 (r-1/2)h+kp/2=M(2r-1)/3 .
\]
For \(s\ge2\) this contradicts \(3p>4p/s-2\) and \(k\ge M\).
For \(s=1,\ p\ge3\), the sum of nonzero roots must equal their
reciprocal sum. Each \(L\) contributes \((r-1)/r\) and \(r/(r-1)\),
respectively, and each \(L-c_i z^p\) contributes zero and \(r/(r-1)\)
by the penultimate and linear coefficients. Equality is impossible.
Thus \(r=2\), \(h=0\), \(k=M\), \(A=N+M\). Since
\(H_0(x,f)=\partial_y^{m_0}J_{\rm arc}(1,x,f)/m_0!\), the weight
bound gives \(N-m_0=\nu H_0\ge A-2m_0\), hence \(M\le m_0\).
In \(x^{-A}J_{\rm arc}(1,x,x^2Y)\) all \(b\) scaled conjugate roots
are integral and reduce to one. Before reduction, divide by the
\(m_0\)-th power of each monic factor. The nonzero reduction has multiplicity
\(M\ge b m_0\) at one, so \(b=1\).

\emph{Orders \(\tau=r\) and \(\tau=2\).}
For \(\tau=r\) the involution inverts \(L\), with order \(h\) at
\(L=0\) since \(z=(r-1)/r\ne0\) there. Thus \(2N=l+2h+kp\) and
\[
 (1-r/2)(l+kp)=M(2-r)/3 .
\]
Since \(kp\ge2M\), this forces \(r=2\).
For \(\tau=2\), \(u^{2N}P(1/u)\) is invariant under \(u\mapsto2-u\).
Its degree \(D_0=2N-l\ge2M\) equals its root sum. From the two
lowest coefficients of \(P\) this sum is
\(r(h+sk)/(r-1)=(A-l)/(r-1)\). Hence
\((r-2)D_0=A-2N=2M(r-2)/3\), again forcing \(r=2\).

At a smooth metric point tangency to a line gives order \(r\), and
tangency to a smooth conic gives \(\min(r,2)\) when \(r\ne2\).
For \(r=2\) higher osculation still gives \(\tau\ge2\).
At the intersection of the two metric lines, transversality to both
gives \(\tau=2\).

\emph{Node with one tangent component, \(\tau=r+1\).}
In this chart \(Q\) may be taken proportional to \(xy\). The substitution
sends \((z,L)\) to \((L,z)/D\), inverting \(u=z/L\). The polynomial
\[
 (ru-1)^{2N}P\left(\frac{(r-1)u}{ru-1}\right)
 =\mathrm{const}\,u^l(ru-1)^{2N-l-h-kp}
   \prod_i\big((ru-1)^{p-s}-c_i' u^p\big),\qquad c_i'\ne0 ,
\]
is reciprocal of weight \(2N\). Degree \(2N-h\) and order \(l\)
at zero give \(h=l\). Writing \(j=2N-2l-kp\ge0\), we compare the sums
of the nonzero roots and of their reciprocals.
For \(s\ge2\) each product factor has zero penultimate coefficient
and reciprocal root sum \(r(p-s)\). Equality of sums requires
\(j/r=jr+kr(p-s)\), impossible. For \(s=1\) equation
\eqref{eq:ch05-weight} gives \(N-l=kp/(p+1)+M/3\). Thus
\(kp(p-1)/(p+1)\le2M/3\), possible only for \(p=2\).
This exhausts both metric ranks since \(C\) is generically off \(Q=0\).

\subsection{Normalization}
We have \(r=2\) everywhere and \(\tau\ge2\) whenever \(b>1\).
On the normalization of genus \(g\) let \(\mathcal L\) be the pullback
of \(\mathcal O(1)\), of degree \(e=\deg C\). The determinant of a
lift and its first two derivatives is a section of
\(\mathcal L^3\otimes K_{\rm can}^3\) by the triangular chain and
product rules. Local orders \(0,b,2b\) give Wronskian order \(3b-3\)
with leading coefficient \(2b^3\) in the adapted lift. The metric
section in \(\mathcal L^2\) has order \(b\tau\). Counting branches
separately gives
\[
 \sum(b-1)=e+2g-2,\qquad \sum_{b>1}b\le e .
\]

If \(e>2\) there is at least one branch with \(b>1\), and their number
is at most \(2-2g\). Hence \(g=0\), and we may place them among
\(0,\infty\) on \(\mathbb P^1\), using an ordinary point if necessary. Then
\(b_0+b_\infty=e\) and \(2b_i\le e\) by tangent intersection. Both
multiplicities equal \(e/2\). The tangent sections give both pure
powers of degree \(e\). In the three-dimensional series the subspaces
vanishing to order at least \(e/2\) at the respective points have
dimension two, so their intersection gives the middle monomial.
The map is projectively \([1:t^{e/2}:t^e]\), contradicting
birationality. Thus \(C\) and its dual are conics. This proves
Lemma~\ref{lem:ch05-arc-test}.

\subsection{Polynomial factors}
An integral may be evaluated at any representative point and velocity
on a line. Reflection acts on these by the affine tangent isometry
at the chosen hit and its linear part, respectively. This operation
depends only on active data \((x,v)\) and fixes passive data. For a fixed
active hit and
displacement the passive hit and velocity, hence the passive
representative and velocity, are free. Comparing passive monomials
before fixing speed gives invariant polynomial coefficients in
\((x,v)\). The identities at formal contacts hold by the phase rules
of \S\ref{sec:rays}. Only polynomial data will be evaluated on real
fibers.

In the plane fix \(v^2=s>0\). Translation along the active line keeps
the chosen hit, so \(D=v\cdot\partial_x\) preserves invariants and is
locally nilpotent. Invariant elements of \(\ker D\) are constants.
Indeed replace \(x\) by \((x\cdot J_0v)J_0v/s\), with \(J_0\) a
quarter turn. This gives a polynomial in velocity and offset.
Separate parity under velocity reversal and homogenize each part with
powers of \(v^2/s\) to apply Lemma~\ref{lem:ch05-arc-test}.

If an invariant \(U\) has positive \(D\)-order \(j\), its last
derivative \(D^jU=c\ne0\) is constant. The invariant
\(\sigma_0=D^{j-1}U/c\) has \(D\sigma_0=1\), and we may take its
real part. Subtracting \(c\sigma_0^j/j!\) and inducting shows that
every invariant is polynomial in this one \(\sigma_0\). Otherwise
all are constants. Fix generic passive data, speed and the value of
\(\sigma_0\) if present. A nonzero integral is a nonzero constant on
this fiber. Its complex coordinate ring is polynomial in the offset
over the Laurent ring of the velocity circle, with one more polynomial
coordinate \(x\cdot v/s\) when \(\sigma_0\) is absent. When present
\(\sigma_0\) differs from this coordinate by a polynomial in velocity
and offset, so fixes it. Each factor is a unit, a scalar times an
angular monomial. Reality on the whole real circle forces exponent
zero for every real factor, including products of conjugate factors.

For the cone fix the positive definite Gram matrix of \((x,v)\).
Write the pair as fixed combinations of an orthonormal two-frame
\(e_1,e_2\) in three-space, with \(n=e_1\times e_2\).
The span determines the available generators. A chosen generator
meets the affine line except at parallel degeneracy. Right rotation
of the frame commutes with simultaneous reflection in the chosen
tangent plane. The identity extends around the circle by polynomiality.
Each of the finitely many Fourier modes of an invariant is therefore
invariant. Its zero mode is polynomial in \(n\), since equal numbers
of \(e_1+i e_2\) and \(e_1-i e_2\) pair into tensors given by the
plane projector and the skew matrix of \(n\). The rule \(n\mapsto-Rn\)
is spherical angular momentum reflection. Separating parity and
homogenizing by the squared norm gives constancy of the zero mode by
Lemma~\ref{lem:ch05-arc-test}.

The squared modulus of any mode is an invariant zero mode. Nonzero
constant modulus at nonzero frequency would give a map from
\(\mathrm{SO}(3)\) to the circle with nonzero winding on the frame
circle, impossible since \(\pi_1(\mathrm{SO}(3))=\mathbb Z/2\).
Thus the integral is constant at fixed Gram and passive data.
Generically this constant is nonzero. On every fixed-axis rotation
circle its real factors are Laurent polynomials with constant nonzero
product, hence constant by reality. Transitivity gives constancy on
frames, and therefore separate invariance.

An active algebraic tangent divisor would force vanishing on every
generic fiber. Slide a planar tangent of the prescribed speed to set
\(\sigma_0\) if present. On the sphere span the tangent great-circle
plane with vectors of the prescribed Gram matrix. Passive data remain
free, and polynomial continuation permits generic tangencies.
This excludes in particular the possible factor \(\mathcal T_M\)
for an algebraic nonquadric. In \eqref{eq:ch04-pencil-ratio} the two
real factors are separately invariant. Their residual divisors agree
on the pencil and have no common component, hence are empty.
A nonconstant section has positive degree on the pencil.

\begin{proof}[Conclusion of Theorem~\ref{thm:ch04-nonquadric-transfer}]
This proves equality of the classes in the last case. It remains to
read off the interchange assertion from the integral of their common
reduced support. For each \(\mathcal T_A\) in it the
general line of every viewing component at \(P\) is transverse to \(M\).
Otherwise the support would contain the whole tangent hyperplane of
directions, contradicting exclusion of \(\mathcal T_M\) or dominance
for a nonalgebraic mark. Exceptional loci of codimension at least two
in line space give no pencil divisor by \S\ref{sec:transfer}. Hence the
pencil involution takes generic points of each component to regular
points of the support with rank-one conormal. The transverse marked
line projections are locally invertible. Differentiating the invariant
section along the full recentered graph with its actual shape operator
gives the conormal hypothesis of
Proposition~\ref{prop:ch03-optical-interchange}. The common dual plane
would make \(\mathcal T_A\) an active tangent factor, just excluded.
The remaining alternatives give interchange.
\end{proof}

In the dual line plane with coordinates \([a:b:c]\) put \(I=a^2+b^2\),
dividing by a chart square to read its class. The rational direction
\((-b,a)\) gives \([I]=\iota\) and its pullbacks agree by reflection.

\begin{corollary}[Plane transport]\label{cor:ch05-plane}
For an irreducible complex plane mirror of degree at least three, two
line classes agreeing across its marked incidence are both zero or
both \(\iota\).
\end{corollary}

\begin{proof}
The dual has degree at least three by biduality. It is generically
off \(I=0\), and the pencil at a finite point is nondegenerate in
the two normal coordinates. On the generic pencil the only possible
multiple intersection with the reduced supports is the double root
of the dual, by the incidence argument of \S\ref{sec:transfer}.

Remove the two isotropic components from the reduced union.
Reflection exchanges the two null directions. The remaining product
\(U\) has invariant pencil divisor, including a possible fixed double
tangent. For \(h=\deg U>0\), \(U^2/I^h\) is invariant since the
constant multiplier is one by even order at the ordinary nonisotropic
fixed tangent. Thus \(U^2\) would give a nonconstant shell polynomial,
as no factor of \(I\) divides \(U\). Lemma~\ref{lem:ch05-arc-test}
on the generic complex pencil excludes this. Even total degree of
odd support on the projective plane leaves only the two stated classes.
They remain distinct on the marked sheet by the point stabilizer
argument of \S\ref{sec:transfer}.
\end{proof}
\section{Low-degree discriminants}\label{sec:signs}

In the descent argument below, a transposition fixing three specified
roots can be used to test a discriminant sign. For a cubic or a quartic
there are too few roots left for this test. We shall need two direct
calculations, a norm for the cubic and a relation on the ordered
two-root cover for the quartic.
\begin{proposition}\label{prop:ch06-cubic-quartic-signs}
Let \(M\) be a real algebraic mirror of degree \(e\), irreducible over \(\CC\), with a
smooth real open piece. Write \(P,Q\) for distinct marked intersections
of a generic line \(L\), \(K=\Kline L\), and
\(\delta_P=\delta_M(\mathcal R_P L)\). With norms on square classes
written additively in the target,
\begin{equation}\label{eq:ch06-sign-exclusion}
\begin{aligned}
 e=3&\quad\Longrightarrow\quad
    N_{K(P)/K}\delta_P\ne0 &&\text{in }\SqCl K,\\
 e=4&\quad\Longrightarrow\quad
    \delta_M(L)+\delta_P+\delta_Q\ne0 &&\text{in }\SqCl{K(P,Q)} .
\end{aligned}
\end{equation}
The second field marks an ordered pair of distinct roots.
\end{proposition}

\subsection{Ordinary triple contact}
The local calculation for both tests uses the three intersections
that coalesce at a flex. At a smooth triple contact with nonisotropic
normal we use the slice of \S\ref{sec:transfer}, with the remaining
transverse parameters zero on the input and normal graph
\(z=t^3+O(t^4)\). For slope and intercept
\(\varepsilon^2 a,\varepsilon^3 b\) the three contacts have parameters
\(\varepsilon t_i+O(\varepsilon^2)\), where
\(t_i^3-a t_i-b=0\) for generic \(a,b\). The prepared monic cubic
has discriminant with initial term of weight six proportional to
\(4a^3-27b^2\), by squared differences. In degree four the remaining
intersection is simple. This calculation also holds on an immersive
plane branch if the simple sheet is on another branch at the same
point. Separate the sheets on the normalization. The simple sheet
contributes a unit and cross differences occur squared.

At a root \(t\) the reflected leading slope is \(a'=6t^2-a\) and
\(b'=t^3-a't\). The extra slopes and intercepts of orders three and
four in \(\varepsilon\) leave the leading cubic unchanged. The affine
direction may be isotropic since only the normal and the first
direction coordinate enter the denominators. On the sphere at a real
contact use a regular central projection taking great circles to lines.
The pencil involution fixes the tangent slope with derivative \(-1\),
so expansion about that slope gives the same formula. From
\[
 4a^3-27(t^3-at)^2=(3t^2-a)^2(4a-3t^2)
\]
we obtain the reflected leading discriminant
\begin{equation}\label{eq:ch06-flex}
 (3t^2-a)^2(21t^2-4a).
\end{equation}

These local representatives suffice for a global square test. A change
of basis in the finite intersection algebra multiplies its discriminant
by a determinant square, whose norm is still a square. Thus we may use
the local normalized discriminants up to units and meromorphic squares.
For two marked roots near the triple contact take their two parameters
and the transverse line data as smooth coordinates. Obtain the slope
by the divided difference before restricting to the diagonal, and the
intercept by incidence. A holomorphic representative square in the
meromorphic field of a smooth chart has a holomorphic square root by
integral closedness. Restricting to the slice, any nonzero initial form
must then be square.

For the cubic norm, the determinant of multiplication in the basis
\(1,t,t^2\) gives
\begin{equation}\label{eq:ch06-resultant}
 \prod_i (U t_i^2+Va)=U^3b^2+V(U+V)^2a^3 .
\end{equation}
Taking \(U=21,V=-4\) leaves \(9261b^2-1156a^3\) modulo squares,
with a simple generic zero. For the quartic mark two near parameters
\(\varepsilon p,\varepsilon q\). Then \(a=p^2+pq+q^2\), and the
third leading root is \(-p-q\). The incoming leading discriminant is
square in \(p,q\). The reflected terms leave
\[
 (17p^2-4pq-4q^2)(17q^2-4pq-4p^2).
\]
Each quadratic has nonzero discriminant and their difference is
\(21(p^2-q^2)\). Neither \(p=q\) nor \(p=-q\) gives a common
projective zero. The four simple factors preclude a square.

\subsection{Infinity}
At a real immersive Euclidean flex at infinity whose tangent is an
affine line, reflection in that line extends projectively. On the
pencil of parallel lines it reflects offsets. The pencil map is
regular in the moving contact and slope, with derivative \(-1\) at
the tangent, so \eqref{eq:ch06-flex} applies.

When the tangent is the infinity line, use a real Euclidean similarity
to put the point at \([1:0:0]\). Write \(s=Y/X,\ z=Z/X\), with
\(z=f(s)=s^3+O(s^4)\) after signed uniform scaling. A line
\(z=a_0s+b_0\) has affine equation \(b_0 X+a_0Y=1\). At
\(s=\varepsilon t+O(\varepsilon^2)\) the incident and tangent normals
in this convention are
\[
\begin{aligned}
 l&=(\varepsilon^3 b,\varepsilon^2 a)
        +(O(\varepsilon^4),O(\varepsilon^3)),\\
 n&=(f-s f',f')=(-2\varepsilon^3t^3,3\varepsilon^2t^2)
        +(O(\varepsilon^4),O(\varepsilon^3)).
\end{aligned}
\]
Substituting the affine reflection gives the new normal
\((l-2\rho n)/(1-2\rho)\), \(\rho=l\cdot n/n^2\).
Its denominator has nonzero generic leading value \(1-2a/(3t^2)\).
Thus the reflected scaled coefficients and residual factor are
\[
 a'=\frac{3at^2}{2a-3t^2},\qquad b'=t^3-a't,\qquad
 4a'-3t^2=3t^2\frac{2a+3t^2}{2a-3t^2}.
\]

Both lines tend to the central line. In the scaling Laurent field,
substitution of \((\varepsilon^2a,\varepsilon^3b)\) is injective by
independence, as is substitution of \((\varepsilon p,\varepsilon q)\)
in the separate normalization parameters of the two marked positions.
A global square therefore remains square. The discarded normalized
units have nonzero constant leading terms, and for the cubic the
product of basis-change squares is a norm square over the line Laurent
field. For the quartic both reflected lines are defined over the field
of the ordered pair. Using \(U=\pm3,V=2\) in
\eqref{eq:ch06-resultant} gives for the cubic, modulo squares,
\[
 (27b^2+50a^3)(2a^3-27b^2),
\]
with coprime square-free factors. For the quartic the four quadratics
are \(2a\pm3p^2,\ 2a\pm3q^2\). The plus signs have discriminant
\(-36\), the minus signs \(12\), with nonzero end coefficients.
Opposite signs have disjoint nonreal and real roots. Like signs
would require \(p^2=q^2\) at a common root, which fails by substitution.

\subsection{Bitangencies}
For \(r_G\ge2\), Lemma~\ref{lem:ch03-graph} supplies an ordinary
triple contact since otherwise the cubic vanishes on the quadratic
cone. For rank one and nonplanar dual, \S\ref{sec:transfer} supplies
two distinct ordinary tangencies with nonisotropic nonorthogonal
normals. They exclude degree three and exhaust the roots in degree
four. Mark one sheet at each fold, writing \(x=a^2,\ y=b^2\) for
the transverse discriminant coordinates of \eqref{eq:ch04-bitangent}.
The incoming class is represented by \(xy\) up to a unit. At the first
mark, the reflected factors start with \(a^2,Ca\) and at the second
with \(C'b,b^2\), where \(CC'\ne0\). The product starts with a nonzero
multiple of \(a^5b^5\), impossible for a square.

For a planar dual, use the active projective plane of \S\ref{sec:arcs}.
A generic full line is the graph, after a linear splitting, of an
arbitrary linear map from its projected two-space to the vector
kernel. The degree is unchanged and intersections and reflections
project to the active ones. Thus the line and marked fields are purely
transcendental extensions of the active fields, by zero variables if
\(d=2\). Norms commute with this base change and nonsquares persist.

\subsection{Plane cubics and quartics}
For the local test on a real cubic it suffices to find a real smooth
flex of contact order three. The useful observation is that the number
of smooth complex flexes is odd in each case. On a smooth cubic the
condition is that \(3P\) represent the hyperplane class. Multiplication
by three on the genus-one torus has nine preimages, and the lines give
the complete degree-three system, so there are nine distinct flexes.

A singular irreducible cubic is rational by projection from the double
point. We use projective normal forms only to count contacts. For a
node with preimages at \(0,\infty\), the sections through it span
\(t,t^2\), leaving \(1+t^3\) after scaling and addition. For a cusp
with preimage at infinity we obtain \(1,t,t^3\) after translation.
The product or sum of the roots gives the residual tangent parameters
\(-1/t^2\) and \(-2t\), respectively. Thus there are three smooth
flexes in the nodal case and one in the cuspidal case. In all three
cases conjugation fixes a flex, whose contact is exactly three by
degree. This gives the required real contact.

For a quartic suppose the ordered class in \eqref{eq:ch06-sign-exclusion}
is zero. Let \(X\) be the normalization of genus \(g\), with branch
multiplicities \(m_t\), and \(e^*\) the dual degree. The tangent map
is birational since a generic contact is recovered from the tangent
and its derivative. The cross product of a position lift with its
derivative has entries in \(\mathcal L^2\otimes K_{\rm can}\), where
\(\mathcal L\) is the pulled-back hyperplane bundle. Their common order
is exactly \(m_t-1\) by setting one affine coordinate equal to one.
Hence
\[
 e^*=6+2g-\sum_t(m_t-1).
\]
Besides the dual, the odd primes are the pencils through singular
points where the sum of \(m_t-1\) is odd. Transverse change of the
intercept at a generic member cycles the \(m_t\) sheets of each
branch, and the sign detects the parity of the discriminant order.
This applies in projective charts at infinity too.

At a generic tangent mark the two simple residual sheets. Their
ordered pair is unramified, so the incoming order is odd. The two
reflected orders must have opposite parities. Conjugate residual
sheets would have identical parity, so the residual pair splits over
the generic tangent. Real conjugation preserves the distinction.
The two rational maps thus obtained extend on the smooth normalization
to real maps \(X\to X\), neither constant since tangents are not a
pencil. Their degrees \(p,q\) satisfy \(p+q=e^*-2\). The pencil at
a general curve point meets the dual twice at its own tangent and
simply elsewhere, with the other tangents counted by these maps.

A nonimmersed double point gives an odd pencil with two unramified
residual sheets conjugate by the connected degree-two projection from
the point. The same parity distinction rules this out. At multiplicity
three an odd pencil requires branch multiplicities two and one.
Projection is birational, so we may place the preimages at \(0,\infty\),
respectively.
Sections through the point span \(t^2,t^3\), and after scaling and
addition the third is \(1+bt+t^4\). Removing the double tangent root
at \(t\) gives the residual equation in \(u\)
\[
 t^3u^2+(bt+2)u+t=0,\qquad
 \Delta=-(2t^2-bt-2)(2t^2+bt+2).
\]
The factors sum to \(4t^2\) and neither vanishes at zero. Their
discriminants \(b^2+16,b^2-16\) cannot both vanish, contradicting
splitting.

A unibranch triple point is unique by B\'ezout, hence real. Projection
and a real parameter with its preimage at infinity give
\((1,t,f_4(t))\) with \(f_4\) a real quartic polynomial. At large
real \(t\), scale the residual parameter by \(t\) and remove the double
tangent root. The limiting equation \(z^2+2z+3=0\) has two nonreal
roots, contradicting real splitting. Multiplicity four would split
the quartic into lines.

All remaining branches are immersive. Thus \(p+q=4+2g\).
For \(g\ge2\) Riemann--Hurwitz gives \(p=q=1\), impossible. For
\(g=1\) choose a real origin. Each map lifts to a translation plus
a complex scalar by periodicity of its derivative. Preservation of
the real tangent line makes the scalar real and preservation of the
lattice makes it an integer. Two positive squares cannot sum to six.

For \(g=0\) the real smooth locus gives \(X\simeq\mathbb P^1\) over
\(\RR\). At a fixed point of a residual map the tangent has contact
order \(j=3\) or \(4\) on that branch. In a local graph coordinate
with leading term \(x^j\) the multiplier satisfies
\[
 \frac{z^j-1-j(z-1)}{(z-1)^2}=0 .
\]
The quotients are \(z+2\) and \(z^2+2z+3\). Every multiplier has
modulus greater than one. A nonidentity projectivity has reciprocal
multipliers or a single multiplier one, and the identity is excluded
by generic distinctness. Thus \(p=q=2\). A real degree-two map has
a real fixed point by its homogeneous cubic fixed-point equation.
Its real multiplier forces ordinary triple contact. The local
calculation contradicts the assumed square and proves
Proposition~\ref{prop:ch06-cubic-quartic-signs}.
\section{Quadric powers}\label{sec:powers}

On a quadric the two intersections of a line can be ordered by
adjoining a single square root. This also gives a convenient way to
follow several successive reflections in the same quadric. The norm
compares the two possible orders after an arbitrary nonzero advance.
\subsection{Ordered advance}
In this section \(B\) denotes a real quadric and its homogeneous
symmetric form. All mirrors are geometrically irreducible with smooth
real open pieces. Let \(K=\Kline L\). The determinant of \(B\) on the
line in any rational basis represents \(\delta_B\), whose sole odd
prime is \(\mathcal T_B\). The marked field
\(\Hmark P=K(\sqrt{\delta_B})\), using any representative, is the
function field of \(B\times B\) with the two intersections ordered.
Write \(\pi(X,P)=XP\), \(\sigma(X,P)=(P,X)\) and \(T(X,P)=(P,Y)\),
where reflection at \(P\) gives the chord to the other intersection
\(Y\). Then \(\sigma T\sigma=T^{-1}\). For \(k\in\mathbb Z\setminus\{0\}\)
put
\[
 N_k f=\operatorname{Norm}_{\Hmark P/K}(f\circ\pi\circ T^k).
\]

\begin{theorem}\label{thm:ch07-quadric-power-norm}
For any \(f\in K^\times\) and any \(k\ne0\), if \([N_k f]\) belongs
to the span of signs of real quadrics, then \([N_k f]=0\).

Suppose \([N_k f]=0\) and \(\mathcal T_A\) has odd order in \(f\)
for a nonlinear algebraic mirror \(A\ne B\). Then reflection in \(B\)
at either generic intersection preserves tangency to \(A\), and the
labels interchange, subject to the following qualification. If \(B\)
has homogeneous rank three and \(A\) comes from the same active plane,
assume either that \(A\) is a quadric or that \([f]\) comes from the
active plane line field.
\end{theorem}

In the plane the latter field is \(K\) itself. On \([1:-a_1:-b_1]\)
the metric section \(I=a^2+b^2\) represents
\(\iota=[(1+ia_1)(1-ia_1)]\). Each factor has order one and neither
prime is a smooth dual conic. Thus \(\iota\) survives modulo every
quadric sign span by Lemma~\ref{lem:ch03-direction}. This argument
concerns quadric signs. Singular strata of higher-degree mirrors can
contribute pencils.

\subsection{Local orbits}
For the local calculation we write \((X,P)=X^tBP\), \(K_0=GB\) with
\(G=\operatorname{diag}(1,\ldots,1,0)\), and set
\[
 D(P)=(P,K_0P),\quad D_2(P)=(K_0P,K_0P),\quad
 l=(X,P),\quad a=(X,K_0P).
\]
Then, suppressing the argument \(P\),
\begin{equation}\label{eq:ch07-advance}
 Y=X-\frac{2l}{D}K_0P+
       \left(\frac{2D_2 l}{D^2}-\frac{2a}{D}\right)P .
\end{equation}
The first two terms implement tangent reflection. Substitution gives
\((Y,Y)=(X,X)\), \((Y,P)=-l\), \((Y,K_0P)=-a\), so the linear
operation on \(X\) is involutive. This proves local invertibility
where \(D\ne0\), including at infinity. On \(V/\ker B\) of dimension
\(r_Q=\rank B\ge3\), \(B\) is nonsingular and indefinite. The induced
\(G\) on the active dual and \(D=BGB\) are positive semidefinite of
corank at most one. Formula \eqref{eq:ch07-advance} commutes with
projection and acts invertibly on lifts where defined.

On the good diagonal \(X=P,\ D(P)\ne0\), the differential is
\begin{equation}\label{eq:ch07-unipotent}
 dT(x,p)=(p,2p-x).
\end{equation}
At fixed \(P\) one has \(Y=-P\) at coincidence and the projective
derivative in \(X\) is minus the identity since \((x,P)=0\).
The diagonal is fixed pointwise, giving the other derivative.

\begin{lemma}\label{lem:ch07-good-diag}
At each good diagonal point \(T\) fixes the point with differential
\eqref{eq:ch07-unipotent}. A prime meeting the good diagonal whose
strict transforms have finite orbit is fixed by \(T\).
\end{lemma}
\begin{proof}
The passage from a power of \(T\) to \(T\) itself is local. Suppose
that \(T\) is an automorphism of a Noetherian local ring
\((R,\mathfrak m)\) fixing pointwise a coefficient field of characteristic
zero that maps onto the residue field. If \(T\) acts unipotently on
\(\mathfrak m/\mathfrak m^2\), it acts unipotently on each finite jet
\(R/\mathfrak m^j\), since the graded pieces are quotients of symmetric
powers of the cotangent space. For \(r\in\mathbb Z\setminus\{0\}\) the
binomial series in \(T^r-I\) with exponent \(1/r\) terminates on each
jet and recovers \(T\). An ideal fixed by \(T^r\) is therefore stable
under \(T\) and, by the same argument, \(T^{-1}\) on every jet.
Krull intersection modulo the ideal gives equality in \(R\).

At a point where the prime meets the good diagonal, all iterates
and their inverses are local isomorphisms, and
\eqref{eq:ch07-unipotent} gives the required unipotence. Since the
strict transforms have finite orbit, some positive power fixes the
local prime. Thus \(T\) fixes its germ, and taking the closure gives
equality of the primes.
\end{proof}

Pulling \([N_k f]\) up gives the sum of the two shifts of
\([f\circ\pi]\) by \(k,-k\), since \(\sigma T\sigma=T^{-1}\).
On an infinite two-sided orbit of divisors with generically invertible
maps at every step, this sum has even total parity by finite support.
If the norm class is zero, \([f\circ\pi]\) is invariant by \(T^{2k}\),
so any odd prime on such a regular orbit has finite orbit.
On \(l\ne0\) the ordered projection is the finite \'etale double cover
of lines with simple intersections. There each odd prime of a
pullback dominates an odd prime downstairs. The orbits used for parity
stay generically in this open set since \(l\) reverses sign.

At \(\mathcal T_B\) the norm order is even. The marked cover ramifies
simply, with root difference a transverse parameter. In the ordered
product the blowup of the diagonal records the limiting chord direction,
generically an ordinary tangent. The difference of roots has order one
there, and \eqref{eq:ch07-unipotent} preserves the ramification valuation.
For \(d=2\) the diagonal itself is Cartier and the blowup changes
nothing. The original pullback has even order by ramification.
At a different quadric prime \(\mathcal T_C\), nonsplitting gives
residue degree two and hence even norm order by the valuation formula.

\subsection{Split divisors}
At generic \(Q\in C\) one has \((Q,Q)\ne0\). On lines in its tangent
hyperplane \(H_Q\) through \(Q\), splitting off \(Q\) gives
\(\rank(B|_{H_Q})-1\) for the discriminant. Rank at least two excludes a square even
over algebraically closed coefficients. If \(H_Q\) misses some kernel
direction it projects onto the full active space. Otherwise \(C\)
descends to that quotient. In fact for any irreducible hypersurface
the derivative of its equation in such a kernel direction vanishes
on the hypersurface and hence identically by smaller degree.
On an active hyperplane the restriction has rank at least \(r_Q-2\).
Thus a split requires rank three with an active conic, or rank four
with the active tangent hyperplanes to \(C\) tangent also to \(B\).

In rank four the dual of the active \(C\) must be a plane conic
section of the dual quadric surface. The dual is the inverse form on
the annihilator of the kernel and equality of surfaces would give
\(C=B\). In Segre coordinates \((u,v)\) on the active \(B\), polarity
takes this conic to a smooth section \(h(u,v)=0\) of bidegree \((1,1)\).
Real tangents to \(C\) supply dense real points. Hence the section
meets \(D\ne0\) since \(D\) has at most one real projective zero on
the quotient. The two tangent planes to \(B\) containing the chord
from \((u,v)\) to \((u',v')\) are at \((u,v'),(u',v)\) by the rulings.
In a tangent plane of \(C\) a generic line meets its contact line.
The lifted primes therefore have equations
\[
 h(u,v')=0,\qquad h(u',v)=0 .
\]
Independent passive coordinates preserve both primes.

Their traces on the diagonal are the same section. At iteration \(j\)
the variations have indices \(j,j+1\), index \(i\) meaning
\((1-i)x+i p\). The first equation uses the \(u,v\) indices \(0,1\)
and the other uses \(1,0\), with both partial derivatives nonzero
generically. No nonzero common shift preserves or exchanges these
index pairs. A different section has a different trace since the
diagonal is fixed. Each orbit is thus infinite, regular at its generic
points by the good diagonal, and contains at most one candidate for
odd order of the pulled-back norm supported on quadrics. Even total
parity excludes it. Rank four cannot arise in ambient dimension two.

\subsection{Conic parameters}
In rank three use the active Euclidean or spherical plane of
\S\ref{sec:arcs}. Denote the dual quadratic equation of \(B\) by
\(d_B\) and the metric quadratic on line coordinates by \(I\).
The ratio \(\lambda=d_B/I\) is invariant. In a basis of the contact
and another spanning vector, reflection negates their \(B\)-pairing,
preserving the determinant and the metric expression in the same
scale. Call a curve vertical if contained in a pencil member.

In a projective conic parameter, the chord of \(p,q\) is given by
the binary quadratic with these roots, a base-point-free symmetric
quotient of bidegree \((1,1)\). Normalize \(d_B\) to pull back to
\((p-q)^2\), with homogeneous determinant understood. The advance
\((p,q)\mapsto(q,p_2)\) exchanges the roots of the level equation
at fixed \(q\), since reflection is nontrivial on the generic pencil.

Suppose the two dual forms meet transversely. In the Euclidean plane
this holds except for a circle or parabola. A real quadratic part
vanishing on one null direction vanishes on both and is proportional
to the metric. Otherwise the null points at infinity are off the conic,
and unless it is parabolic the infinity line is not tangent. This
gives two distinct simple intersections on each metric line, avoiding
their node. In the spherical case distinct eigenvalues give four simple
intersections by simultaneous diagonalization in the positive metric.

The three coefficients in \(q\) of
\[
 (p-q)^2-\lambda I(p,q)
\]
have bidegree \((2,1)\) in \(p,\lambda\) with no common zero on the
projective product. At \(\lambda=\infty\) a common zero would put the
whole pencil through \(p\) in the metric divisor. This is impossible
for a smooth conic and in the Euclidean case would put \(p\) at a
null point. At finite level it would make the metric section on that
pencil proportional to a double root at \(p=q\), giving a common
tangent at a base point.

On a complete normalized curve of ordered data let the degree of
the varying \(\lambda\) be \(d_0>0\), and denote by \(e_j\) the degree
of the successive parameter \(p_j\), zero for a constant. The map to
binary quadratics of the two neighbors of \(p_j\) has degree
\(2e_j+d_0\) by the coefficients and \(e_{j-1}+e_{j+1}\) by the two
linear factors. The equality of these morphisms extends from the
generic point, even at a parameter where the reflection formula has a
pole, since the coefficients have no common zero. Thus
\begin{equation}\label{eq:ch07-degrees}
 e_{j+1}+e_{j-1}=2e_j+d_0,\qquad
 e_j=e_0+j(e_1-e_0)+d_0j(j-1)/2 .
\end{equation}

For a circle use complex coordinates \((p,1/p)\) after scaling.
A repeated spherical eigenvalue gives this model in a chart
perpendicular to the axis. All eigenvalues cannot agree since there
are real points. The chord \(X+pqY=p+q\) shows that the pencil,
spanned by the product of the first two coefficients and the square
of the last, fixes the unordered reciprocal ratios \(q/p,p/q\).
Thus \(p_2=q^2/p\) and \(p_j=p^{1-j}q^j\).
For the Euclidean parabola take \((p,p^2)\). Restricting to a chord
gives the level \((p-q)^2/(1+(p+q)^2)\), or by a fractional linear
change
\[
 \kappa=\frac{2(1+2p^2+2q^2)}{1+4pq},\qquad
 p^2+q^2-\kappa pq=(\kappa-2)/4,\qquad
 p_{j+1}=\kappa p_j-p_{j-1}.
\]

Every point of nonconstant chord image on the normalized geometric
generic level has infinite orbit. On complete curves the birational
maps extend, allowing permutation of components. In the transverse
case a periodic point over a finite extension of the level field
would give periodic degrees on the corresponding parameter curve,
contrary to \eqref{eq:ch07-degrees}. For the circle the generic ratio
has infinite order. For the parabola the recurrence has reciprocal
eigenvalues which are not roots of unity, and the zero vector is off
the generic level. The two points at infinity have constant chord
image, as do the exceptional zero and infinity parameters of the circle.

A distinct smooth dual conic pulls back in bidegree \((2,2)\). If
split it gives two \((1,1)\) primes since a ruling would project to a
line. On a nonvertical \((1,1)\) prime the degrees start at \(1,1\)
and exceed one outside those indices by \eqref{eq:ch07-degrees} in
the transverse case. For a circle, \(p,q\) are M\"obius functions.
At least one zero or pole of \(q\) is unshared with the corresponding
one of \(p\), since the ratio varies. Thus \(p^{1-j}q^j\) has degree
at least \(j\) for \(j\ge2\). For a parabola an unshared pole of \(q\)
gives a pole of \(\kappa\) there and degree at least \(j\) by induction.
With a shared pole write \(q=a p+b\). Since the limiting \(\kappa\)
is \(a+a^{-1}\), the common simple pole persists with leading ratio
\(a^j\) to \(p\). Another pole of the nonconstant \(\kappa\) has finite
entries with \(4pq=-1\), contributing at least \(j-1\) by the recurrence.
Reverse the pair for \(j\le-1\).

All successive contacts thus vary, avoiding identically the finite
bad set \(D=0\). The transformations are generically locally invertible
also on passive lifts. The orbit is infinite and no nonzero shift
can take the prime to another \((1,1)\) prime. Even total parity
excludes this candidate for a norm supported on quadric signs.
For a vertical smooth conic distinct from the dual of \(B\), the one
or two lifted components have varying projections. Their level is
preserved and the image cannot contract since its first coordinate
varies. Thus \(T\) permutes them and opposite shifts give identical
parities. Together with the nonsplit and ramified valuations and the
rank-four calculation this proves the first assertion of
Theorem~\ref{thm:ch07-quadric-power-norm}.

For the second assertion suppose first that \([f]\) comes from the
active plane. Invariance by \(T^{2k}\) holds already in the active
field of ordered pairs by pure transcendence of the passive variables.
A nonvertical odd prime gives odd points of nonconstant chord image
on the normalized geometric generic level, by separability and the
simple cover away from the diagonal. Finiteness of the odd divisor
contradicts the infinite orbits just proved. Thus an active
\(\mathcal T_A\) must be vertical. A nonlinear dual contained in a
pencil member is a conic by degree and biduality, giving
\eqref{eq:ch03-confocal}.

For arbitrary \(f\) and active conic \(A\), the nonvertical split case
is already excluded by the infinite orbit of either prime. On an
irreducible nonvertical \((2,2)\) prime, \eqref{eq:ch07-degrees} starts
at \(2,2\). In the exceptional models \(\sigma\) preserves this prime
and exchanges \(p_j,p_{1-j}\). A constant entry would give the same
constant at both indices, impossible for the varying circle ratio
with generic nonzero finite entries. For a parabola all entries are
generically finite. Two prescribed entries at distance \(h\ge1\)
determine the sequence over the variable \(\kappa\), since the
coefficient of the first successor in the later entry is monic of
degree \(h-1\) in \(\kappa\). Reversal about the midpoint would
therefore force \(p=q\). Again all contacts vary. A finite prime
orbit upstairs would give a periodic point after a further power on
the finite intersection with the geometric generic level, impossible.

We shall also use the following consequence without a norm hypothesis.
If both duals lie in this active plane and reflection at both \(B\)
roots preserves \(\mathcal T_A\), then the active dual is vertical.
Otherwise the two choices and their inverses preserve a finite set of
nonconstant points on the generic level. They are regular generically
there, since a fixed intersection with \(B\) would place the nonlinear
dual in a line pencil. This contradicts the infinite-orbit calculation.

\subsection{Good diagonals}
Return to an odd \(\mathcal T_A\) with zero norm class, outside
the active plane case just treated. At a generic real \(Q\in A\),
\((Q,Q)\ne0\), seek a possibly complex projective point satisfying
\begin{equation}\label{eq:ch07-good}
 P\in H_Q\cap Q^{\perp_B},\qquad (P,P)=0,\qquad D(P)\ne0 ,
\end{equation}
where \(H_Q\) is the homogeneous tangent hyperplane of \(A\).
Then \(PQ\) is tangent to \(A\) by closure even if contained in it.
The restriction of \(B\) is nonzero and has a double root at \(P\).
The incidence is finite locally with just this limiting root and
recording both roots after ordering is regular there. Every dominating
component over \(\mathcal T_A\) therefore meets the good diagonal in
its closure. Each is odd in \(f\circ\pi\) since
\(\mathcal T_A\ne\mathcal T_B\), and its orbit is regular at generic
points by the diagonal. Invariance by \(T^{2k}\) gives a finite orbit.
Lemma~\ref{lem:ch07-good-diag} makes each prime fixed, giving
preservation at both contacts.

Suppose \eqref{eq:ch07-good} fails generically. If \(H_Q\) does not
contain \(\ker B\), the projection of \(Q\) is dominant by its
differential, and \(H_Q\cap Q^{\perp_B}\) projects onto the active
polar hyperplane. There \(B\) has rank \(r_Q-1\ge2\). Reducedness
of the null cone forces \(D=\lambda B\) on this hyperplane.
Thus \(D-\lambda B\) has a linear factor and rank at most two.
Only finitely many \(\lambda\) are possible by nonsingularity of
active \(B\), and none gives the zero form by the real signatures.
Their factors cannot include the moving polar hyperplane.
Hence \(A\) descends to the quotient, where we may assume \(r_Q\ge4\).

On a real patch we normalize \((Q,Q)=\pm1\) and write
\(H_Q=N^{\perp_B}\), \(W=\{Q,N\}^{\perp_B}\), with \((Q,N)=0\).
If \(N\) is null it supplies \eqref{eq:ch07-good} unless \(D(N)=0\),
which by real semidefiniteness and the corank bound would fix its
projective line, forcing \(A\) linear. We may therefore normalize
\((N,N)=\pm1\) as well. Then \(W\) is nondegenerate of dimension at least
two, and failure
implies \(D|_W=\lambda B|_W\) by reducedness. The scalar is real and
nonzero by the corank bound, so \(W\) is definite.

The normalized \(Q\)-patch has tangent space \(W\).
Differentiating the orthogonalities gives \(dN(v)=Sv\in W\), with
\(S\) self-adjoint for \(B\) by commuting derivatives of \(Q\)
paired with \(N\). Write \(K_0P=\lambda P+a(P)Q+c(P)N\) on \(W\).
Differentiating the restriction identity while \(P\) stays in the
moving \(W\) gives
\[
 -2a(P)(P,v)-2c(P)(P,Sv)=d\lambda(v)(P,P).
\]
For an eigenvector \(v\) of eigenvalue \(\mu\) take first nonzero
\(P\perp_B v\), then general \(P\). This gives \(d\lambda(v)=0\)
and \(a+\mu c=0\). The real eigenbasis makes \(\lambda\) constant.
If \(c\) is generically nonzero, \(S=\mu I\), and \(dN=\mu\,dQ\)
makes \(\mu\) constant by commutation in at least two directions.
Pairing with the fixed nonzero \(N-\mu Q\) gives a constant linear
functional on the patch. If \(c=0\) identically, \(a=0\) too and
\(W\) lies in a fixed proper eigenspace of \(K_0\), giving such a
functional by annihilation.

Let \(h\) be the resulting real nonzero form. Its constant value is
nonzero by nonlinearity. Homogenizing and using irreducibility gives
up to scale
\begin{equation}\label{eq:ch07-exception}
 A=B-\eta h^2,\qquad D=\lambda B+h j,\qquad \eta\ne0
\end{equation}
with \(j\) real linear. For the second equality,
\(W=\ker h\cap Q^{\perp_B}\) sweeps a dense subset of \(\ker h\).
Fixed \(W\) would confine \(Q\) to a vector space of dimension at
most two. The active \(A\) is nonsingular. Otherwise
\(hB^{-1}h^t=1/\eta\) and its nonsingular quotient identifies with
\(B|_{\ker h}\), definite by \eqref{eq:ch07-exception}, contrary to
the smooth real locus.

\subsection{Exceptional quadrics}
If \(j=c_0h\), then \(c_0\ne0\) and
\(K_0=\lambda I+c_0B^{-1}h^t h\).
Substituting in \eqref{eq:ch07-advance} gives \(h(Y)=-h(X)\).
The chord determinant of \(A\) is
\(-l^2+2\eta l h(X)h(P)\), unchanged since \((P,Y)=-l\).
This gives preservation.

Suppose \(h,j\) are independent. Their common kernel is the
\(\lambda\)-eigenspace of \(K_0\) and is definite. There \(D=\lambda B\)
and a real zero of \(D\) is killed by \(K_0\), while \(\lambda\ne0\).
Its \(B\)-orthogonal complement is a stable two-space. We obtain a
three-space by adjoining a real line in the eigenspace. The omitted
directions split orthogonally for both quadrics with the same definite
sign as the retained line. Both restrictions are therefore nonsingular
and indefinite. The induced contravariant metric has rank two or three,
and \eqref{eq:ch07-advance} preserves this three-dimensional section.

On the two-space a repeated semisimple eigenvalue would make \(K_0\)
scalar there, different from \(\lambda\). Then \(B\) would be
proportional there to the indefinite product \(h j\), incompatible
with semidefinite \(D\) of corank at most one. Nonzero eigenvalues
are real and semisimple. Their generalized spaces lie in the range
of \(G\), where \(GB\) is a symmetric block in coordinates with
\(G\) diagonal of ones and zeros. The only possible repetition is
a length-two zero Jordan block. This gives a Euclidean parabola
since the affine quadratic block has rank one. Otherwise the pencil
is transverse. The restricted \(A\) is outside the confocal family.
Its inverse differs from the inverse of the restricted \(B\) by a
nonzero rank-one form, whereas \(G-\nu B^{-1}\) has rank at least two
on the section for every \(\nu\) by the eigenspace dimensions.

Consider an ordered curve of chords tangent to the restricted \(A\).
Its chords are tangent to the full \(A\) with generically distinct \(B\)
roots. The curve of bidegree \((2,2)\) or \((1,1)\) is nonvertical.
In the transverse case \eqref{eq:ch07-degrees} gives unbounded degrees
in both directions and no constant entries. In the parabolic case
normalize \(B=x^2-yt,\ G=\operatorname{diag}(1,1,0)\) on the section.
Then \(D-B=t(y+t/4)\), and the unique nonzero eigenvalue there is
\(\lambda=1\). Thus \(h\) is proportional to \(t\) or \(4y+t\).
For parameters \((p,p^2,1),(q,q^2,1)\) the determinant of \(A\)
gives either constant \((p-q)^2\) or
\[
 (1+4p^2)(1+4q^2)=c_*(p-q)^2 .
\]
Subtracting \(4(p-q)^2\) gives \((1+4pq)^2\) on the left.
The components are therefore \((1,1)\), with repeated factors and
rulings excluded by the simple generic cover and smooth distinct
dual conic. The parabolic calculation again gives unbounded degrees
and nonconstant entries.

Each finite string of advances and inverses is a local isomorphism
at the generic point of this curve even in the ambient product, since
the contacts avoid the finite set \(D=0\) on the section. Passive lifts
are arbitrary. Thus a prime over \(\mathcal T_A\) containing this curve
has a generically invertible two-sided orbit. Odd order and invariance
by \(T^{2k}\) force a return power of the prime. Every multiple takes
the curve back into the tangency equation by regularity at its generic
point. The reverse iterates are birational inverses on the image curves,
whose two degrees would be bounded by the fixed \((2,2)\) equation.
This contradicts degree growth.

In every surviving case tangency is preserved at both marks. The
ordinary transverse projections on each viewing component give the
conormal condition of Proposition~\ref{prop:ch03-optical-interchange},
since the distinct tangent primes have no common component and the
marked reflection is locally invertible. The common-plane alternative
was settled by the conic parameter calculation. This proves
Theorem~\ref{thm:ch07-quadric-power-norm}.

For a sum of distinct mirror signs, first transport the labels outside
the common active plane. Each transported sign has zero power norm
class, since the bijection of choices identifies discriminants and the
norm of a base element is a square. The sign of \(B\) itself vanishes
on the ordered cover at both ends. After subtracting these terms the
remaining signs come from the active plane by projection of the
intersection problem. Thus the rank-three qualification suffices for
the entire sum.
\section{First dependence}\label{sec:dependence}

In the induction on reduced words, the first possible dependence
between nonalgebraic end marks occurs while each end is still free
over the intervening path. We shall show that under the hypotheses
below the first mark \(A\) interchanges with its neighbor \(M\).
This will let us test the dependence on a shorter word.
\subsection{Two choices}
Consider a path \(A\,M\,U\,B\) with nonalgebraic ends. The step at \(M\)
is one nonlinear reflection or a nonzero power on a quadric. The word
\(U\) may be empty. Write \(L\) for the line just after \(M\), \(L_B\)
for the line before \(B\), and put
\[
 K=\Kline{L},\qquad G_0=\Eword{U},\qquad H=\Hmark{M},\qquad E=G_0H .
\]
Thus \(H\) records the choice at \(M\) read backwards from \(L\).
Assume \(A,B\) separately free over \(E\), with
\begin{equation}\label{eq:ch08-ends}
 E\Jjet{A}=E\Jjet{B}.
\end{equation}
Assume also that \(B\) is free over \(G_0\). For nonalgebraic \(M\)
require its mark to be free over \(G_0\Jjet{B}\). For algebraic \(M\)
require a distinct choice conjugate over \(G_0\).

The idea is to vary the mark at \(M\) while keeping the path from
\(L\) onwards fixed. We use the comparison
of~\cite[\S\S14--17]{PWsmooth}, with the descent
of~\cite[\S\S10, 15]{PWhigher}.

Choose a second incidence \(H'\) on \(L\) without changing the far end.
For an algebraic step the conjugacy extends fixing \(\Jjet{B}\), by
regularity over \(G_0\). For a free step we adjoin another copy freely
over the whole field \(E\Jjet{B}\).
Substitution in \eqref{eq:ch08-ends} over \(G_0\Jjet{B}\) gives
\(A'\) of the same label. In the diagram
\[
 \begin{array}{ccccc}
 A  & L_- &\xrightarrow{\ M\ } & L &\xrightarrow{\ U\ } L_B\quad B\\
 A' & L_+ &\xrightarrow{\ M'\ }& L &\xrightarrow{\ U\ } L_B\quad B
 \end{array}
\]
the comparison \(\Phi\) goes from \(L_-\) to \(L_+\) through \(L\).
Substitution preserves the phase derivatives in \(L\) by separability
in the finite case and by the graph differentiation rules in the free
case. With \(D=HH'\) and \(\widetilde E=G_0D\) we obtain
\begin{equation}\label{eq:ch08-choices}
 \widetilde E\Jjet{A}=\widetilde E\Jjet{A'}=\widetilde E\Jjet{B}.
\end{equation}
Each adjunction is free. For finite choices this follows by regularity
under algebraic extension. For free choices the product
\[
  (G_0\Jjet{B})\otimes_K H\otimes_K H'
\]
injects by construction. Localizing in either order, the last copy
is free over the other copy with \(G_0\Jjet{B}\) adjoined. Using
\eqref{eq:ch08-ends} or its conjugate in that field and tensoring
the corresponding free incidence gives freeness of \(A,A'\)
separately over \(\widetilde E\).

The change from \(L_-\) to \(L_+\) uses only the two marked choices.
In particular \(D\) contains both rays and the Jacobians in both
directions. Equation~\eqref{eq:ch08-choices} gives the transport
hypotheses over \(\widetilde E\), so Lemma~\ref{lem:ch02-two-copy}
with subfield \(D\) gives
\begin{equation}\label{eq:ch08-descended}
 D\Jjet{A}=D\Jjet{A'} .
\end{equation}
Here the two copies are of \(\widetilde E/D\). They share \(H,H'\)
and one free input \(A\). Their relative bases are independent, and
the expressions for \(A'\) on \(L_+\) agree by
Lemma~\ref{lem:ch02-common-ray}. Thus both adjunctions in
\eqref{eq:ch08-descended} are free over \(D\) and the equality no
longer involves \(G_0\) or \(\Jjet B\). This use of the lemma imposes
no condition on the constants of the new composita.

For algebraic \(M\) of degree \(e\), \(D/K\) has degree \(e(e-1)\)
by double transitivity over the bare line. For a quadric this is the
two-sheet cover itself. The field is finite separable over either outer
line, since one can follow the marked step from that side and then adjoin
the second choice. For nonalgebraic \(M\) the two incidences in \(D\)
are free over their common line. In particular we shall need no
specialization of \(G_0\) on an algebraic tangent divisor.

\subsection{Unipotent advance}
The two choices are easiest to compare where they coalesce. At a
generic ordinary tangent at \(P\) of \(M\) with nonisotropic normal
and direction, we work with recentered formal series and extend
coefficients algebraically to take roots of units. Let \(T\) denote
reflection at the chosen hit followed by selection of the other
near hit on the reflected ray.

\begin{proposition}\label{prop:ch08-unipotent}
There are coordinates \((x,z)\) on rays and \((x,w)\) on the marked
cover in which
\begin{equation}\label{eq:ch08-advance}
 z=w^2,\qquad T(x,w)=(x+w c(x)+O(w^2),\,w+O(w^2)),\qquad c(x)\ne0 .
\end{equation}
The vector \(c\) spans the characteristic direction on \(z=0\).
The comparison \(\Phi\) is induced by \(T^{2k}\), with \(k=1\) for a
single step and \(k\) the signed advance for a power. A formal ideal
or regular tangent or cotangent subbundle on the cover preserved by a
nonzero power of \(T\) is preserved by \(T\).
\end{proposition}

\begin{proof}
Ordinary contact lets us solve for the critical point of the
intersection equation by setting its derivative in the line parameter
equal to zero. Centered there, the equation is the critical value
plus a square times a unit. Normal
translation changes the critical value to first order. This gives the
coordinates and makes signed normal incidence a unit times \(w\).
Reflection reverses this sign. Exchanging the two near roots reverses
the linear term once more. The first variation of the ray is a nonzero
turn towards the normal about \(P\), since the motion of the contact
along the line contributes zero to evaluation modulo the line. Pairing
with \(\wsec\) gives a multiple of the evaluation conormal at \(P\).
This proves \eqref{eq:ch08-advance} and the characteristic assertion.
Off \(w=0\) the map on rays is symplectic. Indeed the incoming and
outgoing primitives agree at the moving point since
\((u_{\rm out}-u_{\rm in})\cdot dP=0\).

The choices on \(L\) give inverse advances, so that following one and
undoing the other gives \(2k\) advances. They realize \(D\) at this
place. For algebraic \(M\) the chord of the two nearby points gives the
generic ordered pair by varying the first point and the displacement
direction and size. For free \(M\) the independent Taylor shifts in
\eqref{eq:ch02-near} give the product of the two individual fields.
The chord recovers the ray. On finite lists of transcendence degrees
\(h_1,h_2\) the joint transcendence degree is \(h_1+h_2\), precisely
that of two free incidences over \(K\), counted over \(\CC\).

At \(w=0\), \eqref{eq:ch08-advance} gives a fixed point with
unipotent differential. The finite-jet argument of
Lemma~\ref{lem:ch07-good-diag} applies in the complete local ring,
and for a subbundle it applies to the ideal of the total space at the
zero vector. The tangent and cotangent lifts there have unipotent linear part,
with fiber blocks \(dT\) and \((dT)^{-t}\), respectively.
\end{proof}

\subsection{Intrinsic subspaces}
Write \(Q,Q'\) for the positions at \(A,A'\). For ambient covectors
\(W_Q\) and a ray of direction \(u\) through \(Q\), put
\begin{equation}\label{eq:ch08-space}
 \mathcal W(Q,L_-)=
 \{\,\dot L\longmapsto \xi\cdot\dot L(Q):
           \xi\in W_Q,\ \xi\cdot u=0\,\}.
\end{equation}
Evaluation is taken modulo \(u\). Every nonzero member marks \(Q\)
uniquely.

\begin{lemma}\label{lem:ch08-intrinsic-subspace}
Suppose \(M\) is algebraic or \(\trdeg_{\CC}\Jjet{A}\) is infinite.
There is a real rational rule on the individual jet giving \(W_Q\) of
dimension at least two and containing the normal of \(A\), such that
\[
 (d\Phi)^{-t}\mathcal W(Q,L_-)=\mathcal W(Q',L_+).
\]
The same rule is used on both sides.
\end{lemma}

\begin{proof}
For algebraic \(M\) consider one-parameter formal motions of the
position and all jets at \(Q\) satisfying the graph chain rules,
with every entry algebraic over the rational parameter field over
enlarged coefficients. Let \(D_Q\) be the span of their initial
position velocities. It lies in the tangent hyperplane. We may work
in a sufficiently large algebraically closed field, since a motion
requires only countably many coefficients.
Automorphisms over \(\Jjet{A}\) fix the span, so its normalized
Pl\"ucker coordinates lie in \(\Jjet{A}\). Conjugation gives reality.

If \(\dim D_Q=m\), choose \(m\) such motions with independent velocities
over common coefficients \(C\). The first motion gives a Taylor
homomorphism on \(\Jjet{A}\) by uniqueness in the chain rules, with
nonzero constant term on each nonzero element. It extends to \(C\)
by fixing a relative transcendence basis and lifting each algebraic
element at its own simple residue. All images are algebraic over
\(C(t_1)\). Substitution in the coefficients of the second motion
in \(t_2\) preserves its algebraic equations, and composition of
Taylor shifts keeps the motion on the recentered graph.

Repeating gives \(m+1\) position entries algebraic over
\(C(t_1,\ldots,t_m)\) with invertible graph-coordinate minor at zero.
Their polynomial dependence over \(C\) then gives a relation on the
recentered graph by formal inversion, contrary to
Theorem~\ref{thm:ch01-taylor-indep}. Thus \(W_Q=D_Q^\perp\) has the
required dimension. The annihilator of \eqref{eq:ch08-space} consists
of the span of these motions with arbitrary algebraic motions of the
direction through the moving point. In fact projection modulo \(u\)
is injective on the transverse tangent hyperplane. Since \(D\) is finite
over either ray, these motions lift algebraically on the chosen simple
branches in both directions. Equation~\eqref{eq:ch08-descended} supplies
the other position and all jets, with nonzero denominators at the
generic center. The chain rules hold on the lift, proving the assertion
on annihilators.

For infinite transcendence degree the following construction works for
any \(M\). Set \(F=D\Jjet{A}=D\Jjet{A'}\). On the relative differentials
\(\Omega_{F/D}\) use Lie differentiation along phase derivatives,
\(\mathcal L_\partial df=d(\partial f)\), with Leibniz on coefficients.
These operators commute in phase coordinates and change by the ray
Jacobian over \(D\), since relative differentials kill its entries.
For the individual field put
\[
 U_A=\ker\bigl(\Omega_{\Jjet{A}/\CC}\longrightarrow\Jjet{A}^m\bigr),
 \qquad df\longmapsto(\partial_{X_i}f)_i .
\]
The forms \(\theta_I=df_I-\sum_i f_{I+e_i}dX_i\) span \(U_A\).
Graph differentiation sends them to their successors.

Freeness gives \(F\otimes_{\Jjet{A}}U_A\simeq\Omega_{F/D}\).
Indeed fixing \(X=b+a f_0\) on the ray imposes precisely the rows
\(dX_i-a_i df_0\) by the tensor presentation and localization. Their
projections form \(I-a(\nabla f)^t\) of determinant
\(1-a\cdot\nabla f\ne0\). On the contact forms phase differentiation
is pulled back from graph differentiation. The extra term in
\(\mathcal L_{h\partial}\theta_I\) vanishes since
\(\theta_I(\partial)=0\) for graph derivatives.

Filter \(U_A\) by the spans of \(\theta_I\) for \(|I|\le j\).
The associated graded is cyclic over the symmetric algebra of graph
tangent vectors, the commuting symbols of the graph derivatives acting
by raising order. Let \(Z_A\) be the zero set of its annihilator over
an algebraic closure in the graph cotangent space. If supported only
at zero, powers of all coordinate symbols annihilate the module by the
Nullstellensatz. The graded module, then \(U_A\), would have finite
dimension. Differentiating a transcendence basis rules this out.

The induced filtration on \(\Omega_{F/D}\) is generated by phase
derivatives of \(\theta_0\) since \(d_{\rm ph}X\) is onto. The induced
surjection of symmetric algebras gives symbol zero set
\((d_{\rm ph}X)^t Z_A\). Compare the two filtrations on this same
module in common phase coordinates. Each generator is expressed by
finitely many derivatives of the other, so the filtrations lie within
a fixed shift \(s\) of one another in both directions.

An operator of order \(p\) whose symbol annihilates the first graded
module carries level \(j\) into level \(j+p-1\). Its \(l\)-th power
therefore carries level \(j\) of the second filtration into level at most
\(j+lp-l+2s\). For \(l>2s\) its symbol power annihilates the second
graded module. Reversal gives equality of the radicals. This comparison
uses finitely many symbol variables and needs no completion.

We can therefore define \(W_Q\) intrinsically as the inverse image of
the linear span of \(Z_A\) under restriction to the graph tangent.
Invariance and conjugation
give a real rule over the individual field. The span is nonzero, and
each graph covector extends uniquely to kill \(u\) by adding a multiple
of the normal. Taking spans of the phase zero sets now gives the
assertion for \eqref{eq:ch08-space}.
\end{proof}

\subsection{Transverse residue}
At the tangent of \(M\) choose \(Q_0\) at an independent distance on the
line and take independent jet parameters of \(A\) over this position.
For nonalgebraic \(M\) the tangent line is generic in line space,
so a free incidence of \(A\) there is transverse.
For algebraic \(M\) the point \(Q_0\) still ranges dominantly in
ambient space, by varying the displacement in the tangent hyperplane
and varying that hyperplane with nonzero second form.

In the algebraic case fix the generic \(Q_0\) and the jet over it.
If all tangent directions from \(Q_0\) to \(M\) lay
in one hyperplane, each component of the direction hypersurface would
be that hyperplane. Its evaluation conormal would give the same visible
tangent hyperplane of \(M\) at every generic contact. But the general
section of the dual by \(Q_0^\perp\) cannot consist of one point.
For a curve the section is
reduced and the degree is at least two by biduality. In higher dimension
the section has positive dimension. Exceptional contacts have smaller
total incidence dimension. Thus a transverse component can be chosen.

Continue \(Q_0\) transversely on \(L_-\). Its distance parameter and
the jet basis over position remain independent over the Laurent series
of the middle tangent data by lowest order, also after adjoining both
near hits. This realizes the free incidence in
\eqref{eq:ch08-descended} by the dimension test on finite lists of
Section~\ref{sec:common}. Along \(x\) in \eqref{eq:ch08-advance}
translate the graph by its chain rules, solving for the distance by
transversality. These prescriptions agree on the positions and extend
by separability. The resulting derivatives commute by implicit
substitution. Thus identities hold throughout the formal neighborhood
on the cover.

\begin{lemma}\label{lem:ch08-transverse}
In the cases of Lemma~\ref{lem:ch08-intrinsic-subspace}, \(Q'\) is
the transverse continuation on \(L_+\) of the same recentered graph.
A single reflection at \(M\) carries every nonzero member of
\eqref{eq:ch08-space} to a rank-one covector at generic independent
jets. At grazing, with \(Q_0=P+\ell u_0\), \(\ell\ne0\), one has
\begin{equation}\label{eq:ch08-orthogonal}
 \xi\cdot n_P=0\qquad(\xi\in W_{Q_0},\ \xi\cdot u_0=0).
\end{equation}
\end{lemma}

\begin{proof}
We first show that the projective residue of \(Q'\) is a finite
transverse mark distinct from \(P\). Since \(L_+\) at zero parametrizes
the same tangent family, the rank test in the proof of
Proposition~\ref{prop:ch02-transport} applies. Rank \(m-1\) would
mark its conormal at a point of that rank, whereas the unique mark
\(P\) has rank \(m\). At rank \(m\) the Taylor formula
\eqref{eq:ch02-graph} excludes infinity. Tangency would give
\(Q'_0=P\). Any equality at \(P\) would recover the germ of \(M\)
by full rank, leaving only its two near roots.

Both roots use middle coefficients alone. An element of those series
algebraic over \(D\) with the independent input basis adjoined must be
algebraic over \(D\), by clearing a polynomial relation and comparing
coefficients in that basis. The height of \(A'\) is transcendental over
\(D\) by freeness and algebraic after adjoining the basis by
\eqref{eq:ch08-descended}. Thus neither root can occur, and \(Q'_0\)
is finite, transverse and distinct from \(P\).

The distinction between the marks controls the pole in the differential
of the comparison. Consider the symplectic dual of a generic input
covector in \eqref{eq:ch08-space} with constant coefficients in a
basis regular in the ray coordinates. At fixed \(x\) this vector varies
by \(O(w^2)\), since \(z=w^2\) and the input is transverse. On rays
the comparison has derivative
\[
 d\Phi=I+O(w)+\frac{V(x,w)\otimes dz}{2w},
 \qquad V(x,0)=2k(c(x),0).
\]
A nonzero limiting \(dz\) component would send the vector projectively
to the characteristic, hence its dual to the conormal marked by \(P\).
This contradicts \(Q'_0\ne P\) by symplecticity off grazing and
Lemma~\ref{lem:ch08-intrinsic-subspace}. The component is therefore
\(O(w^2)\), so the pole contributes zero in the limit. The limiting
covectors coincide and \(Q'_0=Q_0\).

The common point has rank \(m\), since rank loss would again mark \(P\).
Taylor reconstruction identifies the germs. Pullback of their single
cotangent subbundle to the cover loses no direction, since a multiple
of \(dz\) would mark \(P\). Its invariance under \(T^{2k}\) gives
invariance under \(T\) by Proposition~\ref{prop:ch08-unipotent}.
The generic incidence embeds in this expansion, giving the single
reflection assertion. Finally the input covector kills the
characteristic. Evaluation of the normal turn about \(P\) at \(Q_0\)
gives a nonzero multiple of \(\ell\,\xi\cdot n_P\).
Linearity gives \eqref{eq:ch08-orthogonal} for the entire subspace.
\end{proof}
\section{Two ordinary folds}\label{sec:folds}

The preceding argument followed one transverse mark as two choices
on \(M\) came together. We now have to recognize the germ on the
other sheet when the mark on \(A\) can itself approach tangency.
This requires keeping track of both folds.
\subsection{Finite individual field}
Suppose \(M\) is nonalgebraic and \(h_A=\trdeg_{\CC}\Jjet{A}<\infty\).
Write \(h_X=\trdeg_{\CC}\Jjet{X}\) and \(\Delta_X=h_X-m\) for the
relative transcendence degree of a free incidence.
Equation~\eqref{eq:ch08-ends} gives \(\Delta_A=\Delta_B\).
We return temporarily to this equality on the original path. It
determines which germ occurs after the change of mark.

At grazing of \(M\) on the common ray \(L\), we abbreviate the tangent
data \(T_X^{\rm fld}\) of a label \(X\) to \(T_X^0\). The tangent
ray is generic by Section~\ref{sec:common}. We form
\[
 E^0=T_M^0G_0,\qquad F^0=E^0\Jjet{B}
\]
using independent relative bases over \(K\) in the first compositum,
with compatible algebraic sheets, and a free mark on \(L_B\) in the
second. The marked position and the free slopes of \(L\) remain fixed
as we vary the scalar transverse parameter
\[
 \nu=1-\nabla f_M\cdot a_L .
\]
Taylor translate \(G_0,\Jjet{B}\) with \(L\). Freeness of \(M\) over
\(G_0\Jjet{B}\) and Lemma~\ref{lem:ch02-coefficients} embed
\(E\Jjet{B}\) in \(F^0((\nu))\).
The coefficients of \(E\) alone belong to \(E^0\).

\begin{lemma}\label{lem:ch09-residue}
The residue \(Q_0\) of the mark of \(A\) on \(L_-\) is finite and
transverse, different from \(P\). In suitable affine graph coordinates
the jets have regular limits, generating with the position a field
\(J_A^0\) such that
\begin{equation}\label{eq:ch09-recovery}
 E^0 J_A^0=F^0,\qquad \trdeg_{E^0}F^0=\Delta_A .
\end{equation}
The residual incidence is free over \(E^0\).
\end{lemma}

\begin{proof}
The expression for \(Q\) in \(E\Jjet{B}\) lets us follow it to
\(\nu=0\), where the line \(L_-\) describes the tangent family of \(M\)
with rank \(2m-1\). A projective residue of rank \(m-1\) would mark its
conormal, whose
mark \(P\) has rank \(m\). At full rank the Taylor reconstruction
\eqref{eq:ch02-graph} excludes infinity. Tangency would give \(P\),
and coincidence with \(P\) would recover the graph of \(M\). Its two
near solutions on \(L_-\) have coefficients in the middle data alone.

The translated basis of the \(B\) incidence remains independent over
\(E^0((\nu))\) by taking lowest order. A height in the middle series
algebraic over \(E\) with this basis adjoined would thus be algebraic
over \(E\), by coefficient comparison. This contradicts freeness of
\(A\). Transverse implicit solution on the recovered graph now puts
every coefficient of the position and jets of \(A\) in \(E^0J_A^0\).

For the reverse inclusion we express each generator at \(B\) as a
quotient over \(E,\Jjet{A}\). The order of the denominator is finite
by the embedding, but it may be positive. Dividing numerator and
denominator by the corresponding power of \(\nu\) before taking the
constant term recovers each residue at \(B\), proving \eqref{eq:ch09-recovery}.

To check freeness we work with the incidence algebra of the position
and graph jets over the ray field before inverting individual jet
denominators. Its base change to \(E^0\) is a domain by regularity.
Polynomial identities specialize
since the ray is generic. A nonzero kernel would already give a nonzero
prime in a finite type subalgebra containing a nonzero kernel element
and lifts of a transcendence basis of the image, using numerators and
denominators if necessary. Its dimension is at most \(\Delta_A\), and
a nonzero prime lowers it strictly. This contradicts
\eqref{eq:ch09-recovery}. Here we use finiteness of \(h_A\).
Localization now gives the free incidence.
\end{proof}

\subsection{Switched germ}
The mark \(Q'\) can be computed either from the far end or from
\eqref{eq:ch08-descended}. We identify the two expansions before
bringing \(A\) to tangency.

\begin{lemma}\label{lem:ch09-switch}
At the generic tangent of \(M\) with a free transverse \(A\) mark,
the Laurent expansion of the descended expression for \(Q'\) is the
transverse continuation of the recentered \(A\) graph on \(L_+\).
\end{lemma}

\begin{proof}
Taylor translation of the marked point to the other root exchanges
the two near \(M\) hits on \(L\). This sends \(\nu\) to
\(-\nu+O(\nu^2)\), induces the identity on residues and fixes
\(L,G_0,\Jjet{B}\). Applied to the original expression for \(Q\) it
gives the expression with \(H'\) in place of \(H\). In tangential
variables the graph chain rules translate the recovered jet. In \(\nu\)
we have a transverse solution on this graph by
Lemma~\ref{lem:ch09-residue}. The switch thus translates its center by
an increment of zero constant term. Composition of Taylor translations
gives the asserted continuation.

The translated basis of \(G_0\Jjet{B}/K\) stays independent over both
near hits by lowest order. Those hits realize the free two-incidence
product by Lemma~\ref{lem:ch02-coefficients}.
Regularity and the tensor injections, in either order, therefore realize
\eqref{eq:ch08-choices} itself in this expansion. In particular its
switched expression and the expression in \(D\Jjet{A}\) represent
the same Laurent element. The latter coefficients use only \(T_M^0\)
and the transverse residue of \(A\). This incidence is free even over
\(E^0\), so the coefficient identities hold over \(T_M^0\) with the
generic transverse mark alone.
\end{proof}

\subsection{Joint chart and coefficient fields}
Continuation at the first fold gives a root in a completion. A
square there may still have odd valuation at a second prime in the
original local ring, as the
example below illustrates. We therefore distinguish the fields of
the generic marks from the local rings in which we compare the folds.

For tangent data of \(M,A\) over a common generic ray we take
independent relative bases and any compatible algebraic embeddings.
If their conormals are independent, as we now suppose, the smooth
tangency equations \(D_M,D_A\) of the recentered graphs are part of
a coordinate system on rays.
On \(L_-\) write \(D_M=w^2\), \(D_A=a^2\), using \(a\) here for a
scalar root. Marked reflection at the same contact identifies the
marked input and middle charts even at grazing. On the latter chart
let \(\theta\) denote the \(m\) graph and \(m-1\) free slope increments.
The angle \(\nu\) differs from \(w\) by a unit. Over enlarged
algebraically closed coefficients \(C\) put
\begin{equation}\label{eq:ch09-rings}
 \begin{gathered}
 D_\pm=D_A(L_\pm),\qquad S_0=C[[\theta,\nu]],\\
 R=S_0[a]/(a^2-D_-),\qquad k_1=\operatorname{Frac}(R/(\nu)).
 \end{gathered}
\end{equation}

The two blocks of Table~\ref{tab:ch09-tower} distinguish the generic
field changes from the local covers in \eqref{eq:ch09-rings}.
The two rows over \(E^0\) describe the same extension. The final
two rows record conclusions of the square descent below.
A relative transcendence basis is denoted by
\(\mathcal B_{Y/X}\). The last column gives extension degree unless
prefixed by \(\mathrm t\), which denotes relative transcendence degree.
For algebraic lifts the degree is that of the selected minimal polynomial
at each adjunction. When the transcendence degree is infinite, we count
on sufficiently large finite lists containing the entries in use.

\begin{table}[htbp]
\centering\small
\caption{Changes of field at the two folds}\label{tab:ch09-tower}
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.17}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.105\linewidth}
 >{\raggedright\arraybackslash}p{.20\linewidth}
 >{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.19\linewidth}
 >{\raggedright\arraybackslash}p{.23\linewidth}@{}}
\toprule
Base & Residue field or extension & Generators or bases &
 Nonvanishing denominator or test & Extension degree\\
\midrule
\(K\) & \(D\), algebraic \(M\) & two distinct roots &
 root derivatives & \(e(e-1)\)\\
\(K\) & \(D\), free \(M\) & two marks & chord minor & \(\mathrm t\,2\Delta_M\)\\
\(D\) & two copies of \(\widetilde E\) &
 two bases over \(D\) & simple lifts &
 \(\mathrm t\,2\trdeg_D\widetilde E\)\\
\(D\Jjet{A}\) & \(D\Jjet{A'}\) & none &
 \eqref{eq:ch08-descended} & \(1\)\\
\(T_M^0\) & transverse \(A\) & height, jets over position &
 \(N_Q\cdot u\) & \(\mathrm t\,\Delta_A\)\\
\(K\) & \(E^0=T_M^0G_0\) & \(\mathcal B_{G_0/K}\) over \(T_M^0\) &
 slope minor & \(\mathrm t\,(\Delta_M-1+\trdeg_K G_0)\)\\
\(E^0\) & \(F^0=E^0\Jjet{B}\) & far mark & transverse minor &
 \(\mathrm t\,\Delta_B\)\\
\(E^0\) & \(E^0J_A^0=F^0\) & recovered mark & leading coefficient &
 \(\mathrm t\,\Delta_A\)\\
\bottomrule
\end{tabularx}
\par\smallskip
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.105\linewidth}
 >{\raggedright\arraybackslash}p{.20\linewidth}
 >{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{.19\linewidth}
 >{\raggedright\arraybackslash}p{.23\linewidth}@{}}
\toprule
Base & Residue field or extension & Generators or bases &
 Nonvanishing denominator or test & Extension degree\\
\midrule
\(K\) & \(T_M^0 T_A^0\) & bases over \(K\) & ordinary contact &
 \(\mathrm t\,(\Delta_M+\Delta_A-2)\)\\
\(S_0\) & \(R\) & adjoin \(a\) & \(\partial_{\theta_j}D_-\) &
 \(2\)\\
\(\operatorname{Frac} C[[\theta]]\) & \(k_1\) & adjoin \(\bar a\) &
 \(2\bar a\) in \(k_1\) & \(2\)\\
\(T_M^0\) & generic \(\nu=0\) & transverse \(A\) & angle of \(A\) &
 \(\mathrm t\,\Delta_A\)\\
\(D\) & \(D\Jjet{A}\) in \(k_1((\nu))\) & lifted basis & \(q\ne0\) &
 \(\mathrm t\,\Delta_A\)\\
\(\operatorname{Frac}R\) & switched root & none & preparing unit & \(1\)\\
\(S_0\) & \(D_+/D_-=h_1^2\) & none & \(h_1\) a unit & \(1\)\\
\bottomrule
\end{tabularx}
\end{table}

\begin{lemma}\label{lem:ch09-embedding}
There are injections
\[
 R\lhook\joinrel\longrightarrow k_1[[\nu]],\qquad
 D\Jjet{A}\lhook\joinrel\longrightarrow k_1((\nu))
\]
agreeing on the regular chart entries. Under the induced map on
fractions each coordinate of the switched point is the image of an
element of \(\operatorname{Frac}R\), with the expansion of
Lemma~\ref{lem:ch09-switch}.
\end{lemma}

\begin{proof}
Some \(\theta\) partial of \(D_-(\theta,0)\) is a unit by independence
of the two conormals. It follows by formal coordinate change that \(R\)
is regular and \(R/(\nu)\) a domain. In
\(\operatorname{Frac}C[[\theta]]\) this smooth parameter has valuation
one at its own prime. Thus \(1,\bar a\) are independent over that
field in \(k_1\). Lift the chosen root \(\bar a\) by Hensel's lemma in
\(k_1[[\nu]]\), where \(2\bar a\ne0\), fixing \(\theta\). For an
element \(p_0+a p_1\), \(p_i\in S_0\), take the lesser of the two
\(\nu\)-orders. The coefficient there cannot cancel by the independence
just proved. This gives the first injection.

At the closed center the transcendence degree of the joint data on
finite lists over \(\CC\) is
\[
 (h_M+m-1)+(h_A+m-1)-2m=h_M+h_A-2.
\]
On \(\nu=0\), lift an independent list at that center by the translated
entries. The rational incidence angle of \(A\) has linear term a unit
times \(a\). It adds one independent entry, since after dividing a
relation by its lowest angle power the constant coefficient would give
a relation at the center. The resulting count \(h_M+h_A-1\) is exactly
that of the \(M\) tangent data and a transverse \(A\) incidence.
Restoring both angles would give \(h_M+h_A\).

The free incidence is regular over the ray, so the product with the
tangent data is integral. The count excludes any kernel on finite
lists. Thus in \(k_1\) the relative basis of \(A\) is independent over
the translated \(M\) tangent field. The coefficient field \(C\) already
contains the center values and cannot be used as the base for this count.
Both near \(M\) solutions have coefficients in the translated tangent
field and realize \(D\). In a cleared relation over \(D\) among the
lifted basis elements, divide by the least \(\nu\)-order of its
coefficients. Reduction would give a nonzero relation over the
translated tangent field. Thus the lifted basis is independent over
\(D\). The transverse root over \(k_1\) is simple, so its lift is
the one used in Lemma~\ref{lem:ch09-switch}.

For the second injection, take the incidence algebra over \(D\) on
finite lists containing these basis elements and all entries in a
putative kernel element. After clearing their denominators it is a
domain by regularity. Its relative transcendence degree is at most
\(\Delta_A\), attained by the independent basis in the image. A
nonzero kernel is impossible. Localizing gives the asserted map
of fields.

To compare the injections, use the algebra generated by the line
coordinates and the finite lists of regular marked coordinates and
jets occurring in the expression to be compared. On the two \(M\)
marks both maps use the same Taylor shifts. On the \(A\) mark they
agree modulo \(\nu\) and hence to every order by the simple-root
recursion over \(k_1\), with the jets given by the same graph.
Write each coordinate of \(Q'\) as \(p/q\) in finitely many entries of
\(H,H',\Jjet{A}\), clearing chart denominators. The two near hits and
the selected \(A\) contact give regular entries in \(R\). Under the
first injection their expansions agree with those in the second by
uniqueness of the simple lift and Taylor translation. The second
injection gives a nonzero image of \(q\), hence \(q\ne0\) already in
\(R\). Localization proves the claim even if \(q\) vanishes at the
closed center.
\end{proof}

\subsection{Descent of the square}
A root in a completion alone would give no control at a second prime.
For example \(\sqrt{a^2+w}=a+w/(2a)+\cdots\) belongs to
\(\CC((a))[[w]]\), although \(a^2+w\) has valuation one at its own
prime in \(\CC[[a,w]]\).

\begin{lemma}[Two ordinary folds]\label{lem:ch09-two-folds}
For each independent pair of tangent flags as above, the ideal of
\(D_-\) on the single \(M\) cover is invariant under \(T\).
The two conormals are symplectically orthogonal. At a generic \(A\)
tangent with a free transverse \(M\) mark, one reflection in \(M\)
carries the tangent conormal to a rank-one covector.
\end{lemma}

\begin{proof}
On \(L_+\) prepare the incidence equation of the original recentered
\(A\) graph in an affine contact coordinate \(s\) centered at its
tangency. Ordinary contact gives a unit times
\[
 p_+(s)=s^2+b_+s+c_+,\qquad b_+^2-4c_+=u_+D_+,\quad u_+\in S_0^\times .
\]
The discriminant assertion follows also by taking the symmetric
functions of the two near roots, whose difference is a unit times the
fold parameter.

By Lemma~\ref{lem:ch09-embedding} the switched coordinate \(s'\)
belongs to \(\operatorname{Frac}R\). We verify \(p_+(s')=0\) in
\(k_1((\nu))\). First substitute the selected residue root into the
Taylor identities for preparation in \(R/(\nu)\). All displacements
have zero constant term there and the preparing unit remains a unit.
Over \(k_1\) the root is simple, since \(D_+\equiv a^2\bmod\nu\).
At each order in \(\nu\) only finitely many of the evaluated derivatives
enter. The original equation and the prepared quadratic therefore
have the same unique lift, which is the continuation of
Lemma~\ref{lem:ch09-switch}.

Only the polynomial identity is pulled back by injectivity to
\(\operatorname{Frac}R\). This avoids substituting a possible pole
into an infinite series. The unit \(u_+\) has a square root in \(S_0\).
Thus \(h=(2s'+b_+)/\sqrt{u_+}\) satisfies \(h^2=D_+\). It is integral
over \(R\), hence belongs to \(R\) by normality of this regular local
ring. Write \(h=h_0+a h_1\) over \(S_0\). In the domain \(R/(\nu)\)
we have \(h\equiv\pm a\), so \(h_1\equiv\pm1\bmod\nu\) and \(h_1\)
is a unit. The ray \(L_+\) uses only the two \(M\) steps. In particular
\(D_+\in S_0\), and the coefficient \(2h_0h_1\) of \(a\) vanishes.
We obtain
\begin{equation}\label{eq:ch09-square}
 D_+=D_-h_1^2\quad\text{in }S_0 .
\end{equation}

Equation~\eqref{eq:ch09-square} gives stability of the principal ideal
under \(T^2\) on the single cover. Proposition~\ref{prop:ch08-unipotent}
gives stability under \(T\).
Differentiating at \(w=0\) in the \(M\) fold parameter gives annihilation
of the \(M\) characteristic by the \(A\) conormal. At distinct points
the pairing is a nonzero displacement factor times the scalar product
of the normals.

On \(a=0\) vary \(w\) instead. Its simple angle restores the missing
dimension over the \(A\) tangent data by the preceding independent
residue count with the roles reversed. Regularity of the \(M\) incidence
gives the full product. Off \(w=0\) the cover is locally invertible and
the invariant ideal transports the conormal to that of the same tangent
family, which has rank one. The product injection gives the assertion at
the generic transverse mark.
\end{proof}

\subsection{Coincident flags}
Suppose no independent pair can be chosen. A nonzero rank-one conormal
determines both its projective point and its hyperplane. Independent
relative bases for the two tangent fields then give the same flag, so
its coordinates are algebraic over the ray field by the intersection
argument of Section~\ref{sec:dependence}. All conjugate choices agree,
hence separability makes the flag rational. Write it as
\((q(L),\mathcal P(L))\).

The incidence of the first jet and a tangent direction is birational
to line space and has dimension \(2m\). Removing the \(m-1\) free
slopes leaves \(m+1=d\) for the first jet, which is thus algebraic
over position. Differentiating its separable equations with the
prescribed derivatives of position recovers all higher jets. The
labels agree, both individual fields have transcendence degree \(d\),
and the entire tangent jet is rational in the ray.

\begin{lemma}\label{lem:ch09-coincident}
The flag defines an integrable hyperplane distribution \(\mathcal D\)
on rays preserved by one reflection at \(M\). In the specialization
of \eqref{eq:ch08-descended} at \(A\) tangency with the two \(M\)
marks generic, the output jet is regular and its tangent flag is
\((q(L_+),\mathcal P(L_+))\).
\end{lemma}

\begin{proof}
The actual formal tangent families are integral hypersurfaces through
algebraically generic rays. The rational bracket obstruction therefore
vanishes. In a chart spanning \(\mathcal D\) by
\(\partial_{x_i}+b_i\partial_y\), the brackets are vertical and hence
zero. The commuting formal flows give coordinates with
\(\mathcal D=\ker dz\). At \(M\) grazing the tangent hypersurface is
the leaf \(z=0\), so after absorbing a unit one has \(z=w^2\).

At the input \(A\) tangency, Proposition~\ref{prop:ch02-transport}
applied to \eqref{eq:ch08-descended} gives a rank-one image conormal.
Indeed the full tangent jet is rational in \(L_-\), so both \(M\)
choices can be kept generic. To determine the rank of the marked
point we use the near-hit realization of these choices. With \(\pi\) the
projection to rays, the image leaves are parametrized at fixed \(w\) by
\[
 x\longmapsto\pi T^2(x,w).
\]
At zero this is still the original immersion of the tangent family.
The conormals and their unique points are regular projectively there.
The point at zero is \(q\), of rank \(m\) on the leaf. Its nonzero
minor persists generically, excluding the rank \(m-1\) alternative.

Thus the output jet specializes regularly with a tangent contact.
After clearing the denominators of the flag rule on rays we can
eliminate one slope using a nonzero normal entry in a regular graph
chart. The resulting polynomial identities on the individual jets specialize
without inverting a limiting first-jet discriminant. Since \(L_+\)
is generic, its flag is the stated one. This proves preservation by
the two-step comparison. The lifted distribution off the divisor
extends as \(\ker dw\) on the cover, so
Proposition~\ref{prop:ch08-unipotent} gives preservation by \(T\).
\end{proof}
\section{One reflection}\label{sec:reflection}

The alternatives of Sections~\ref{sec:dependence}
and~\ref{sec:folds} lead to the same optical equation, with different
choices of covector. We can thus return to a single reflection and
ask what the shape operator permits.

\subsection{Optical eigenvalues}
At \(P\) on \(M\) let \(n\) be a unit normal,
\(S=dn\), \(r_G=\rank S\ge1\), and \(F_P=P+\ker S\), taking the
kernel on the tangent space. At \(Q\) on \(A\) write \(N\) for a
normal.

\begin{proposition}\label{prop:ch10-one-reflection}
Under the hypotheses of Section~\ref{sec:dependence}, either the
rotation criterion \eqref{eq:ch03-rotation} holds in one order
or both mirrors come from nonalgebraic curves in the same active plane
or sphere. In the latter case they have the unique common rational
tangent flag of Lemma~\ref{lem:ch09-coincident}.
\end{proposition}

With \(n\) as the last axis at \(P\), write the chord direction as
\(u=(v,1)\) and let \(\xi=(\alpha,b)\) mark \(Q\ne P\) on that
chord. By \eqref{eq:ch03-optical-eq}, rank one of its image under
reflection at \(P\) gives
\begin{equation}\label{eq:ch10-optical}
 S(\alpha-bv)=\lambda\alpha,\qquad b=-\alpha\cdot v .
\end{equation}
The calculation uses only the differential of reflection and allows
the image point at infinity.

\begin{lemma}\label{lem:ch10-eigenvalues}
For \(v\) generic over the \(M\) data and \(b\lambda\ne0\), there
are finitely many \([\xi]\) over these data and \(v\). Each choice
has transcendence degree \(r_G\) over the \(M\) data alone. The
hyperplanes through \(P\) so obtained fill the projective tangent
space \(\mathbb T_x\) to the actual Gauss image at the tangent
hyperplane \(x\) of \(M\).
\end{lemma}

\begin{proof}
Over the real closure of the generic real field the symmetric operator
\(S\) admits an orthogonal decomposition into eigenspaces. We extend
scalars after making this decomposition. Projection to any nonzero
eigenspace excludes its eigenvalue as \(\lambda\), since \(v\) has
nonzero projection there. With \(S^{-1}\) acting only on
\(\operatorname{im} S\), we get
\begin{equation}\label{eq:ch10-inverse}
 \begin{aligned}
  1&=v^t(\lambda I-S)^{-1}Sv,&
  \zeta=\alpha/b&=-(\lambda I-S)^{-1}Sv,\\
  \lambda\zeta^t S^{-1}\zeta&=1+\zeta^2,&
  v_{\rm im}&=\zeta-\lambda S^{-1}\zeta .
 \end{aligned}
\end{equation}
Clearing each distinct nonzero eigenvalue denominator once gives a
monic polynomial whose roots at \(v=0\) are precisely these eigenvalues,
each simple.
Thus generic roots off the poles are simple, also at an umbilic.
The derivative of the rational function on the right of the first
equation is \(-\zeta^t S^{-1}\zeta\) at a solution. Hence \(\zeta\)
recovers \(\lambda\) and \(v_{\rm im}\), which has \(r_G\) independent
coordinates. This proves both assertions on the choices and gives
density in the projectivization of
\(\operatorname{im}S+\langle n\rangle\). The corresponding hyperplanes
annihilate the homogeneous flat \(F_P\), giving \(\mathbb T_x\) by
the Gauss equations \eqref{eq:ch03-flat}.
\end{proof}

\subsection{Subspace at a transverse point}
In Lemma~\ref{lem:ch08-transverse} the individual jets at \(P,Q\)
are independent. Choose a general \(\xi\in W_Q\cap u^\perp\).
This linear family is irreducible. The direction is generic over
the \(M\) data because \(Q\) is a generic ambient point, and over
the \(A\) data because projection of \(M\) from such a point is
dominant, even when \(M\) is algebraic.

If \(\lambda=0\), equation~\eqref{eq:ch10-optical} gives
\[
 W_Q\cap(Q-P)^\perp\subset V=\ker S+\langle Q-P\rangle .
\]
As \(P\) moves on its flat, \(V\) stays fixed and the vectors \(Q-P\)
span it. Restriction of \(W_Q\) to \(V\) has rank at least two.
Otherwise a nonzero member annihilates \(V\) and by the inclusion
belongs to \(V\), impossible by nondegeneracy over the real generic
field. Thus the hyperplanes on the left span \(W_Q\), giving
\(N\in V\), the rotation criterion.

If \(b=0\), then \(n\in W_Q^\perp+\langle Q-P\rangle\). All
infinitesimal rotations about \(Q+W_Q^\perp\) are tangent along \(M\).
We need the corresponding assertion for the Gauss flat \(F_Q\) of
\(A\). The Lie algebra \(\mathfrak g\) of affine infinitesimal
isometries tangent along \(M\) is defined by constant linear equations,
by expanding tangency in independent \(M\) entries. Brackets preserve
tangency. In an orthogonal frame of \(W_Q\) over an algebraic extension,
the coordinate rotation generators about \(Q\) and their derivatives
in \(Q\) thus belong to the scalar extension of \(\mathfrak g\).

For any moving connected rotation \(R\) of this family,
\((dR)R^{-1}\) belongs to that algebra. For a single exponential
the expansion uses the derivative of the generator and its iterated
brackets with the generator. Rational half-angle coordinates extend
the assertion to generic angles. The product rule and conjugation by
the flows give it for products, and the condition is algebraic on
the rotation group and its tangent bundle.

Let \(\mathcal R_Q\) be tangent reflection at \(Q\). At a fixed test
point \(p\), compose \(\mathcal R_Q\) on the right with a reflection
through \(Q\) whose normal in \(W_Q\) is perpendicular to \(p-Q\).
Such a nonisotropic normal exists locally by reality and
\(\dim W_Q\ge2\). This reflection fixes \(p\) and the product is a
connected rotation. Differentiate at fixed \(p\) before substituting
\(p=\mathcal R_Q^{-1}P\). The velocity at \(P\) is tangent to \(M\)
by the Lie algebra assertion. This substitution is regular at the
generic chord since its projection on \(W_Q\) is nonzero.

As \(Q\) varies along \(A\), the fields
\((d\mathcal R_Q)\mathcal R_Q^{-1}\) are, up to a nonzero scalar,
rotations about \(Q\) in the planes of \(N\) and the vectors of the
shape image at \(Q\). Their brackets generate all rotations fixing
\(F_Q\) pointwise. This gives the rotation criterion in reverse.

Suppose \(b\lambda\ne0\). Finiteness in
Lemma~\ref{lem:ch10-eigenvalues} forces \(\dim W_Q=2\). Represent this
plane by a decomposable skew matrix \(\omega_Q\), so that
\(\xi\sim\omega_Q u\). The plane is algebraic over \(Q\) alone.
To see this take two independent generic \(M\) jets with the \(A\)
data fixed. Their projective covectors are algebraic over \(Q\) and
the two jets by \eqref{eq:ch10-inverse}. The directions are independently
generic, so the covectors span \(W_Q\). The two auxiliary bases remain
independent over the \(A\) jet and hence cannot lower the transcendence
degree of the plane over \(Q\).

Fix the \(M\) jet and put \(Q=P+t u\) with \(u,t\) generic. The
projective vector is algebraic over the \(M\) data and \(u\) alone
and thus constant in \(t\) on a chosen branch. After normalization
of the Pl\"ucker entries by one of least order at \(t=0\), their
residues are algebraic over \(P\). For generic ambient \(P\) this follows by
algebraic specialization. For algebraic \(M\) the valuation on
\(\CC(Q)\) is its divisorial valuation by transverse approach, and
residue extensions in a finite extension are algebraic. The limiting
skew matrix \(\omega_0\ne0\) therefore has \(\omega_0u\ne0\) for
free \(u\). Thus \([\xi]=[\omega_0u]\) lies on a fixed projective
line over the algebraic closure of the \(M\) data. It follows that
\(r_G=1\).

At the grazing of Lemma~\ref{lem:ch08-transverse} use an unscaled
direction regular and nonzero there. The inclusion
\[
 W_Q\cap u^\perp\subset\operatorname{im}S+\langle n\rangle
\]
specializes by solving for the coefficient of \(N\) on the left,
since \(N\) remains transverse. No division by \(n\cdot u\) is needed.
Now \(u_0^t S u_0\ne0\), so the only line on the right perpendicular
to \(u_0\) is \(\langle n_P\rangle\). This contradicts
\eqref{eq:ch08-orthogonal}, also when \(m=1\).

\subsection{Conormal at tangency}
Both labels are now nonalgebraic. By Lemmas~\ref{lem:ch09-two-folds}
and~\ref{lem:ch09-coincident}, at a generic tangent of \(A\) with a
free transverse mark of \(M\) we have \eqref{eq:ch10-optical} with
\(\xi=N\). Write \(y\) for the tangent hyperplane at \(Q\) and \(Y\)
for the Zariski closure of these hyperplanes. On the two individual
jet varieties the constraint is just \(y(P)=0\). Starting with the
\(A\) jet, we obtain \(P\) general in \(y\) by choosing a tangent
direction and a distance, and then adjoin the \(M\) data over \(P\).
In the opposite order dominance of the tangent family of \(A\) makes \(v\)
generic
over the \(M\) jet.

Every generic component of \(Y\cap P^\perp\) is tested. In the
incidence of \(y\in Y\) and \(P\in y\), a proper exceptional set of
hyperplanes has smaller total dimension by the dimensions of the
fibers. A fixed proper exceptional position set cannot contain the
generic hyperplanes. We can lift \(y,P\) independently by the respective
individual data, with compatible algebraic choices. The free \(M\)
incidence is regular over the ray, so the product with the tangent
data of \(A\) is integral. These dimension tests on finite lists
suffice for every identity under consideration.

For \(\lambda=0\) the vector \(N-bu\in\ker S\) pairs with \(N\)
to \(N^2\ne0\). Hence \(y(P)=0\) solves for one free flat coordinate,
leaving the Gauss germ of \(M\) and the \(A\) jet independent.
The span \(\ker S+\langle Q-P\rangle\) is unchanged on this flat,
giving the rotation criterion at independent jets. For \(b=0\)
the homogeneous vector \((n,0)\) annihilates the whole section of
\(Y\) by \(P^\perp\). The section spans the cut of the span of \(Y\)
by Section~\ref{sec:interchange}. Thus \((n,0)\) lies in the sum of
the line of \(P\) and the annihilator of \(Y\). The latter is contained
in the homogeneous flat \(F_Q\) by differentiation. This gives the
reverse criterion.

For \(b\lambda\ne0\) Lemma~\ref{lem:ch10-eigenvalues} gives
\(Y\cap P^\perp=\mathbb T_x\) on the generic section. The section
has dimension \(r_G\) and spans the cut of the span, so \(Y\) equals
its linear span \(\Pi\) of projective dimension \(r_G+1\).
The hyperplanes \(x\) also belong to \(\Pi\). Both graphs are pulled
back from the real projective quotient by its annihilator. The flat
\(F_P\) is the fiber at \(P\), since its annihilator is
\(\Pi\cap P^\perp\).

Suppose \(r_G\ge2\). For fixed \(y\) and generic \(P\in y\) with its
\(M\) jet, \eqref{eq:ch10-inverse} determines a projected line through
the projection of \(P\) containing the projection of \(Q\). The kernel
component disappears in the quotient. Two such choices can be made
independently over \(y\) of one another and of the \(A\) data. Their
projected points are generic in a hyperplane of dimension \(r_G\ge2\),
hence are
noncollinear with the specified projected \(Q\). The lines recover
that point by intersection. Independence of the auxiliary bases makes
the projected \(Q\) algebraic over \(y\).

The projected position has actual differential rank \(r_G\).
Separability bounds this by the Gauss rank of \(A\), itself at most
\(r_G\) on the quotient. Thus the dual germ of \(A\) is a hypersurface
in \(\Pi\) with nonsingular second form by the Gauss equations.
On the section of this germ by \(P^\perp\) we hold the \(M\) jet
fixed. The differential of
\[
 \frac{\alpha^2+b^2}{\alpha^t S^{-1}\alpha}
\]
is proportional to
\((\alpha-\lambda S^{-1}\alpha)\cdot\delta\alpha+b\,\delta b\).
By \eqref{eq:ch10-inverse} this is proportional to \(\delta y(Q-P)\),
zero by the cut and the Gauss incidence.

The calculation holds on the entire recentered section. The projected
points differ, so the cut is transverse and we can solve \(y(P)=0\)
for one graph coordinate. The resulting tangent combinations of the
graph derivatives keep \(P\) and its jets fixed. Once we invert the
corresponding nonzero partial of \(y(P)\), these derivations annihilate
\(y(P)\) and descend to the incidence ring. Its generic identities
therefore persist under Taylor substitution, and the quotient is
constant on the section.
Its differential on the ambient cut is nonzero by the same nonzero
projected displacement. Thus the sections are quadric germs. They
are generic among hyperplanes through \(y\) since \(P\) was free in
\(y\) even over the \(A\) jet.

In a centered dual graph \(Z=f(X)\) with horizontal tangent, cut by
the plane spanned by \((v,0),(w,1)\). For generic \(v,w\) the section
\(z=f(tv+zw)\) is a conic, since the flags of planes inside the
preceding hyperplanes dominate the space of planes through the center.
Write \(z_j=[t^j]z\). From \(z=z_2t^2+c t z+b_0 z^2\) we get
\[
 z_3=c z_2,\qquad z_4=c z_3+b_0 z_2^2,\qquad
 z_5=c z_4+2b_0 z_2z_3 .
\]
Eliminating the coefficients and clearing denominators gives
\[
 z_5 z_2^2-3z_3z_4z_2+2z_3^3=0 .
\]
Since the \(z_j\) depend polynomially on \(v,w\), set \(w=0\) and
then \(f''(v,v)=0\). This forces \(f'''(v,v,v)=0\). The quadratic
is square-free in rank at least two. The quadratic graph criterion
of Lemma~\ref{lem:ch03-graph} at the generic jet makes the dual a
quadric, whose envelope is algebraic. Its pullback contradicts the
nonalgebraicity of \(A\) by Theorem~\ref{thm:ch01-taylor-indep}.

For \(r_G=1\) the plane \(\Pi\) gives the active Euclidean plane or
sphere of Section~\ref{sec:arcs}. On a common generic tangent both
normals are parallel. In the plane they are perpendicular to the active
direction. In the spherical model they are perpendicular in the active
three-space to the two-plane representing the active line. Projection
is an isomorphism on the generic line. Distinct flags would therefore
have distinct points and independent conormals with nonzero symplectic
pairing, since the normals are nonisotropic. This contradicts
Lemma~\ref{lem:ch09-two-folds}. Only the common flag of
Lemma~\ref{lem:ch09-coincident} remains. This proves
Proposition~\ref{prop:ch10-one-reflection}.
\section{A unique active flag}\label{sec:flag}

It remains to exclude the possibility that the two mirrors have
a unique common tangent flag in the active space. Uniqueness turns
the point of contact into a rational function of the line. We can
therefore follow the pencil through that point under reflection.
\subsection{Propagation}
In the second alternative of Proposition~\ref{prop:ch10-one-reflection}
an ambient generic line projects isomorphically to its active line.
The position on a passive fiber is free over the active jet by the
flat parametrization of Section~\ref{sec:interchange}. Thus every
possible active tangent flag lifts uniquely on that ambient line.
Uniqueness and separability give a rational active center \(Y(L)\).
The evaluation formula identifies the ambient distribution with the
pullback of the direction of the pencil through \(Y(L)\).
Active reflection is independent of the passive variables. Hence its
differential preserves this pencil direction by
Lemma~\ref{lem:ch09-coincident}.

\begin{proposition}\label{prop:ch11-unique-flag}
The unique active flag alternative is impossible under the hypotheses
of Section~\ref{sec:dependence}. In particular \(A\) and \(M\) there
interchange by the rotation criterion.
\end{proposition}

Write \(\kappa=0\) for the plane and \(\kappa=1\) for the local unit
sphere cover. The center map between projective planes is dominant
since the active position is nonalgebraic. At generic \(P\) there are
finitely many unramified inverse tangent directions. Each corresponds
to a jet of the label because the tangent ray recovers the whole jet.
All are nonisotropic with nonzero geodesic curvature by the generic
real sheet and conjugacy.

Let \(t\) be a local unit tangent of angle \(\beta\), and \(n\) its
positive quarter turn. In an orthonormal frame parallel at the point
for angular derivatives, write \(\nabla_t t=k n,\ \nabla_n t=w n\).
Torsion freeness and \(R(t,n)t=-\kappa n\) give
\begin{equation}\label{eq:ch11-bracket}
 [t,n]=-k t-w n,\qquad n k-t w=k^2+w^2+\kappa .
\end{equation}
Motion along \(t\) is actual graph motion by the chain rules.

For a unit direction \(u\) of angle \(\alpha\) set
\(s=\sin(\alpha-\beta)\), \(c=\cos(\alpha-\beta)\). Express the center
as \([F_P(\alpha)P+u]\), using homogeneous vectors in the plane and
the unit position and tangent vectors on the sphere. The rational
function \(F_P\) on the unit conic is inverse signed distance to the
center or cotangent of signed arc distance, respectively. Reversal
negates it.

For a contact displacement \(t\,d\ell\), projection perpendicular to
\(u\) in the tangent plane gives \(d\alpha=s F_P(\alpha)\,d\ell\)
for the infinitesimal pencil through the center. Reflection changes
\(s\) to \(-s\) and \(d\alpha\) to \(2k\,d\ell-d\alpha\). Keeping
the line fixed and moving the base along it decreases the signed
distance at speed one. We obtain, on every tangent sheet,
\begin{equation}\label{eq:ch11-propagation}
 F_P(\alpha)-F_P(2\beta-\alpha)=\frac{2k}{s},
 \qquad \nabla_u F=F^2+\kappa ,
\end{equation}
where \(u\) is parallel transported in the second equation.

For the inverse directions with chosen orientations \(\beta_j\) and
curvatures \(k_j\), one has
\begin{equation}\label{eq:ch11-poles}
 F=\sum_j\frac{k_j}{\sin(\alpha-\beta_j)}+\rho\cdot u .
\end{equation}
Indeed, cancel common polynomial factors of the center map. Its finite
indeterminacy set misses a generic pencil. Away from the isotropic
ends a pole means \(Y=P\). If \(l\) is the signed short distance to
this center, differentiation of the tangent angle there gives
\(d\alpha/dl=k_j\) at \(l=0\), proving simplicity and the residue.
Reversal gives the opposite residue.

At an isotropic end \(u\) has a simple pole. A higher pole of \(F\)
would assign the varying \(P\) as center of its fixed generic isotropic
line. Thus subtraction of the indicated fractions leaves only Laurent
modes \(-1,0,1\) in the exponential angle coordinate. Reversal removes
the constant. This proves \eqref{eq:ch11-poles}.

By \eqref{eq:ch11-propagation} reflection about each angle permutes
the other directions modulo \(\pi\). Translate one to zero on the
complex angle cylinder. Products of reflections give translations by
twice the angles, generating a finite cyclic group since the set they
preserve is finite and nonempty. The set contains this group and is a
union of cosets in its inverse image under doubling. There are at most
two such cosets, giving equally spaced directions with constant
differences even for complex sheets.

With \(b\ge3\) directions the residues at the neighbors
\(\beta\pm\pi/b\) in \eqref{eq:ch11-propagation} have opposite
curvatures in these orientations. Their sum, however, is
\(2\cos(\pi/b)k\ne0\), by evaluating the common angle derivative
one-form on the two tangents. The proper fractions remaining in the
reflection equation have no finite poles and vanish at both ends.
Thus \(\rho\cdot u\) is invariant under each reflection. It is zero
with two directions and \(h c\) with one.

\subsection{Adapted frames}
Under parallel transport
\(\nabla_u c=s(ck+sw)\), \(\nabla_u s=-c(ck+sw)\).

\emph{Two frames}. With two perpendicular directions
\eqref{eq:ch11-poles} gives
\(F=k/s-w/c\). Multiplying the propagation equation by \(s^2c^2\)
gives
\[
 (t k+3kw)c^3s-(n w-3kw)s^3c+
 (n k-t w-k^2-w^2-\kappa)s^2c^2=0.
\]
Thus \(t k=-3kw,\ n w=3kw\). With \(z=t w\), applying
\eqref{eq:ch11-bracket} to \(k\) gives
\(t z=-2w(2\kappa+2k^2+2w^2+3z)\).

With primes denoting arc derivatives along \(t\), the position lift satisfies
\(P''=-\kappa P+k n,\ n'=-kP'\). For \(X=k^{-1/3}P\) we get
\[
 \begin{gathered}
 X'''+pX'+qX=0,\qquad p=\kappa+k^2-3w^2-3z,\\
 q=3w(2\kappa+k^2+2w^2+2z),\qquad p'=2q .
 \end{gathered}
\]
Indeed \((k^{-1/3})'=w k^{-1/3}\), and substitution for \(t z\)
in \(p'\) gives the last equality. Products of any two solutions
of \(y''+(p/4)y=0\) satisfy the third-order equation by three
differentiations. The two squares and the mixed product from initial
data \((1,0),(0,1)\) have independent jets through order two. They
therefore form a basis by formal recursion. Since \(P,P',P''\) are
independent for \(k\ne0\), the projective lift is an invertible linear
image of the quadratic Veronese parametrization. Such a conic
contradicts nonalgebraicity.

\emph{One frame}. With \(F=k/s+h c\) the difference
\(\nabla_u F-F^2-\kappa\) is
\[
 \frac{c}{s}(t k+kw-2kh)+n k-k^2-\kappa
       +c^2(t h-h^2)+sc(n h+hk)+h s^2 w .
\]
Compare the pole and the quadratic coefficients, using
\(s^2+c^2=1\) and \eqref{eq:ch11-bracket}, to obtain
\begin{equation}\label{eq:ch11-one}
 \begin{aligned}
 t k&=k(2h-w), & n k&=k^2+\kappa-hw,\\
 t h&=h(h+w), & n h&=-hk,\qquad t w=-w(h+w).
 \end{aligned}
\end{equation}
The bracket on \(h\) gives \(h(kw-n w)=0\). For \(h\ne0\), substitute
\(n w=kw\) into the bracket on \(k\). The resulting equation and its
\(n\) derivative give
\[
 C=-2\big((h-w)(\kappa-hw)-3hk^2\big)=0,\qquad
 n C-k C=16kh(\kappa-hw).
\]
Thus \(hw=\kappa\), forcing \(hk^2=0\), a contradiction.

For \(h=0\) the bracket on \(k\) gives \(n w=kw-2\kappa w/k\).
Substituting on \(w\) gives
\((tn-nt+kt+wn)w=-6\kappa w^2/k=0\).
On the sphere \(w=0\) and \(k\) is constant along the curve.
The fixed vector \(kP+n\) gives a circle. In the plane
\(a=w/k\) is constant along both \(t,n\) and so is
\begin{equation}\label{eq:ch11-center}
 O=P-\frac{a t-n}{(1+a^2)k}.
\end{equation}
Indeed the derivatives of the subtracted term in those directions are
\(t,n\) by \eqref{eq:ch11-one}. The constants are real on the generic
real sheet and unchanged by frame reversal. For \(a=0\) the curve is
again a circle. Otherwise the radial vector makes a fixed angle with
\(t\), giving a logarithmic spiral. This possibility survives the
propagation equations.

\subsection{Closed differential at a switch}
Switching between two marks imposes a further condition on the
spiral. We compare the values at the two marks of a closed form that
annihilates graph motion. Closedness forces the coefficient in this
comparison to be constant, whereas the reflection formula makes it
vary with the angle. We work with absolute K\"ahler differentials
over \(\CC\).
For an active Euclidean line through \(P\) with unit direction \(u\), let
\[
 p=(Ju)\cdot(P-O),\qquad
 \eta=\frac{dp}{p}-a\,d\alpha,\qquad
 d\alpha=u_1\,du_2-u_2\,du_1 ,
\]
where \(J\) is the positive quarter turn. The closed form \(\eta\) is
rational on unoriented lines since reversal fixes both terms. Its
pullback along the active tangent line of the label is a form \(\mu\)
on the individual jet. Dominance makes \(\mu\ne0\). It kills graph
motions. In fact \(p=-1/((1+a^2)k)\) there and its logarithmic
derivative along \(t\) is \(ak\), while the angle derivative is \(k\).
Passive motions contribute zero.

In the original path put \(F_0=G_0\Jjet{B}\), \(F=F_0H\). This is a
regular extension of relative transcendence degree one, by freeness
of \(M\) and \(h_M=d\). The form \(\mu_M\) spans
\(\Omega_{F/F_0}\). Indeed the individual field is finite separable
over position by the first-jet calculation of Section~\ref{sec:folds}.
The kernel of \(\mu_M\) is the \(m\)-dimensional graph tangent space.
With \(F_0\) fixed the position moves along \(L\), transverse to this
kernel. Consequently for some \(c_0\in F\),
\[
 \mu_A-c_0\mu_M\in F\otimes_{F_0}\Omega_{F_0/\CC}.
\]
The phase derivatives at \(L\) preserve \(F_0\). By Cartan's identity
their Lie derivatives kill both forms, since the forms are closed and
annihilate phase motions. Reduction modulo base differentials gives
\(\partial c_0=0\) for every phase derivative. In this original path
field the constants are \(\CC\).

The combination is now closed. In its expansion in differentials of
a transcendence basis of \(F_0\), completed to one of \(F\), the mixed
components of the exterior derivative show that every coefficient has
zero relative differential. Each is algebraic over \(F_0\), hence
in \(F_0\) by regularity. We can therefore switch the \(M\) choice
over \(F_0\), obtaining
\begin{equation}\label{eq:ch11-switch}
 \mu_A-c_0\mu_M=\mu_{A'}-c_0\mu_{M'} .
\end{equation}
All four marks belong to \(D\Jjet{A}\) by \eqref{eq:ch08-descended}.
Injection of differentials under field extension in characteristic
zero gives \eqref{eq:ch11-switch} already in this smaller field.

On specialization at \(A\) tangency the two-step assertion of
Lemma~\ref{lem:ch09-coincident} makes \(A'\) tangent with the same
rational rule. Positions and tangent jets are regular and the generic
offsets are nonzero. Arbitrary residue derivations extend to the
coefficient field and act termwise in the Puiseux chart with the
transverse parameter fixed. Taking constant terms gives
\[
 \eta(L_-)-c_0\mu_M=\eta(L_+)-c_0\mu_{M'} .
\]
The two \(M\) marks remain generic because the tangent jet of \(A\)
is rational over \(L_-\).

Now vary only the first \(M\) contact on the fixed line \(L\), keeping
the second fixed. Independence and separability give this derivation,
on which the right side vanishes. In the passage from \(L\) to \(L_-\)
we have \(v=\alpha_L-\beta\) and \(\alpha_{L_-}=\beta-v\).
By \eqref{eq:ch11-center} the offsets are proportional to
\((\cos v\pm a\sin v)/k\), respectively. Their logarithmic
differentials give
\[
 \begin{aligned}
 \eta(L)&=\mu_M+f(v)\,dv,& f(v)&=-\frac{(1+a^2)\tan v}{1+a\tan v},\\
 \eta(L_-)&=\mu_M+g(v)\,dv,& g(v)&=-\frac{(1+a^2)\tan v}{1-a\tan v}.
 \end{aligned}
\]
Here \(\eta(L)=0\) on the variation, and \(dv\ne0\) because the
derivative of \(\beta\) per unit active displacement along \(L\)
is \(k(\cos v+a\sin v)\ne0\). It follows that
\[
 c_0=\frac{f-g}{f}=\frac{-2a\tan v}{1-a\tan v}.
\]
The derivative in \(\tan v\) is \(-2a/(1-a\tan v)^2\ne0\), contrary
to constancy. This excludes the spiral and proves
Proposition~\ref{prop:ch11-unique-flag}.
\section{Descent before base change}\label{sec:descent}

A class on one marked sheet may agree with a class from the rest of
a path only after the two fields have been composed. We need to
descend this agreement to the line at which they meet. For algebraic
marks the order in which the intermediate fields are introduced will
matter.

\subsection{Regular factors}
We write square classes additively in \(\SqCl{F}=F^\times/F^{\times2}\).
All fields contain \(\CC\).

\begin{lemma}\label{lem:ch12-regular-factor}
Let \(H/K\) be regular and let \(H,E\) be joined by the fraction field
of \(H\otimes_K E\). If \(a\in H^\times,\ b\in E^\times\) have the
same class there, their classes come from a common class over \(K\).
\end{lemma}

\begin{proof}
In the free product with \(\overline E\), \(a\) is a square. It is
already square over \(H\overline K\). Otherwise adjoining its square
root there would give a field geometrically integral over the
algebraically closed base \(\overline K\). Extension of that base to
\(\overline E\) and localization would keep the quadratic integral.

The Galois action on a chosen root in \(H\overline K\) gives a sign
character. Choose \(c\in K^\times\) giving that character, with
\(c=1\) for the trivial character. Division by \(\sqrt c\) gives
an element of \(H\) by regularity, so \([a]=[c]\) there. Regularity of the free
product over \(E\) then gives \([b]=[c]\) in \(E\).
\end{proof}

\subsection{One marked root and counterexample}
Peng and Wu's correction in~\cite[\S17, especially \S17.1]{PWhigher} requires
refining the tower in~\cite[Lemma~5.2]{PWsmooth} before base change.
The 24-element counterexample in~\cite[\S17.1]{PWhigher}, reproduced
in Remark~\ref{rem:ch12-signed-sums}, shows why a refinement obtained
only after base change does not suffice.

\begin{lemma}[One marked root]\label{lem:ch12-marked-root}
Let \(N/K\) split a polynomial with natural group \(\mathfrak S_s\),
\(s\ge3\), and let \(P\) be one root. Suppose \(E,N\) are linearly
disjoint over \(K\). Fix a tower to \(E\) independent of the choice
of \(P\), with finitely many steps, allowing infinite transcendence
degree. Require a refinement
\[
 K=E^{\rm tw}_0\subseteq E^{\rm tw}_1\subseteq\cdots
      \subseteq E^{\rm tw}_l=E
\]
defined before adjoining \(N\), with each step of one of these types.
\begin{enumerate}
\item A regular extension that stays regular after adjoining \(N\).
\item A single root of a polynomial of degree \(j\ge3\) with full
      symmetric group, retaining \(\mathfrak S_j\) over
      \(NE^{\rm tw}_{i-1}\) at step \(i\).
\item An extension of degree at most two over \(E^{\rm tw}_{i-1}\).
\end{enumerate}
A multiquadratic step may thus be refined one generator at a time
using radicands in its original base.
If \(a\in K(P)^\times,\ b\in E^\times\) have equal classes in \(E(P)\),
they are restrictions of one class over \(K\).
\end{lemma}

\begin{proof}
Disjointness makes \(\mathfrak S_s\) act on \(NE\) fixing \(E\)
pointwise. The subspaces
\[
 U_i=\ker\bigl(\SqCl{N}\longrightarrow\SqCl{NE^{\rm tw}_i}\bigr)
\]
are stable because each intermediate field was defined over the
original tower. Restriction embeds \(U_i/U_{i-1}\) into the kernel for
\(NE^{\rm tw}_i/NE^{\rm tw}_{i-1}\). A regular step adds no algebraic
constants. A full symmetric single sheet of degree \(j\ge3\) contains
no quadratic subfield over its base, since the point stabilizer
contains an odd permutation. A quadratic extension kills only the
span of its defining class. Thus the filtration has increments of
dimension at most one. In fact, given disjointness, any such stable
filtration of the final kernel starting at zero suffices in place of
the step hypotheses.

Let \(w_1\in E(P)\) satisfy \(w_1^2=ab\). The stabilizer of \(P=P_1\)
fixes this root, so conjugation gives equivariant \(w_i^2=a_i b\).
The span of the classes \([a_i/a_j]\) in \(\SqCl{N}\) lies in \(U_l\)
by the ratios \(w_i/w_j\). If nonzero, it has a nonzero trivial
quotient by its last nonzero filtration jump, since a one-dimensional
representation over \(\mathbb F_2\) is trivial. All generators are
conjugate and the sum around a triangle of distinct indices vanishes.
Three times their common image is zero, so this quotient is zero.
It follows that all \(w_i/w_j\) lie in \(N\).

For distinct scalar root coordinates \(P_i\), invertibility of the
Vandermonde matrix gives \(0\le h<s\) with \(v=\sum_i P_i^h w_i\ne0\).
Then \(v\in E\) by invariance and \(w_1/v\in N\) by the ratios.
The first stabilizer fixes \(w_1/v\), so it belongs to \(K(P)\).
Consequently
\[
 \frac{v^2}{b}=\frac{a}{(w_1/v)^2}\in E\cap K(P)=K
\]
represents the common class.
\end{proof}

\begin{remark}\label{rem:ch12-signed-sums}
A block that becomes multiquadratic over \(N\) need not admit the
required refinement. Take \(Y=\CC(y_1,y_2)\) with independent
variables, \(y_3=(y_1y_2)^{-1}\), \(x_i=y_i^2\). For the elementary
symmetric functions \(e_j=e_j(x)\) put
\[
 K=\CC(e_1,e_2),\qquad N=\CC(x_1,x_2),\qquad
 t=y_1+y_2+y_3,\quad E=K(t).
\]
The \(x_i\) split \(X^3-e_1X^2+e_2X-1\), and permutations give six
automorphisms, so \([N:K]=6\). The coordinate valuations give
\([Y:N]=4\). Permutations and even sign changes are therefore all
\(24\) automorphisms of \(Y/K\).

The four signed sums \(t,2y_1-t,2y_2-t,2y_3-t\) are distinct Laurent
polynomials. They recover the three \(y_i\) by linear combinations.
Thus the action on them is faithful, with group \(\mathfrak S_4\).
The stabilizer of \(t\) is the permutation subgroup. Its intersection
with the even sign subgroup is the identity. Thus \([E:K]=4,\ NE=Y\),
and \([NE:K]=[N:K][E:K]\) gives linear disjointness. The original
quartic sheet becomes biquadratic over \(N\).

For the marked cubic root \(P=x_1\) we have
\[
 \sum_{i<j}y_i y_j=(t^2-e_1)/2,\qquad
 y_1=\frac{tP+1}{P+(t^2-e_1)/2}\in E(P),
\]
with nonzero Laurent polynomial denominator. Thus \([P]=[1]\) there.
In \(N\), exchange of \(x_1,x_2\) changes \([P]\) by \([x_1/x_2]\),
of odd order at \(x_1=0\). No class from \(K\) can restrict to
\([P]\). The three nonzero elements of the two-dimensional kernel
over \(N\) are \([x_i]\), permuted transitively. There is no invariant
line. Equivalently the original quartic has no intermediate quadratic
field, since its point stabilizer is maximal, and after base change it
no longer has the required symmetric group.
\end{remark}

\subsection{Ordered pairs}
Let \(M\) be a nonlinear algebraic mirror and \(K=\Kline{L}\).
On the incidence of one mark the tangent section is simply ramified
over \(\mathcal T_M\) and fixed by marked reflection. Thus a function
from either incident line has even order on that section.

\begin{lemma}[Ordered distinct pair]\label{lem:ch12-ordered-pair}
Let \(e=\deg M\ge4\). Suppose functions \(a,b\) on the single sheet
satisfy \([a(P)]=[b(Q)]\) in \(K(P,Q)\) for distinct roots \(P,Q\).
Assume at least one function has even order on the tangent section.
Either the two classes descend to a common class over \(K\), or
\(e=4\) and
\begin{equation}\label{eq:ch12-quartic-exc}
 \begin{aligned}
 {[a(P)]}&=\delta_M(L)+[b(P)] &&\text{in }\SqCl{K(P)},\\
 0&=\delta_M(L)+[b(P)]+[b(Q)] &&\text{in }\SqCl{K(P,Q)} .
 \end{aligned}
\end{equation}
The second identity holds equally for \(a\) in the exceptional case.
It is unchanged by adding a class from \(K\).
\end{lemma}

\begin{proof}
Conjugating a root in the field of the ordered pair gives equivariant
\(w_{ij}^2=a_i b_j\) for \(i\ne j\) in the splitting field.
For \(r_{ij}=w_{ij}/w_{ji}\) the triangle products
\(r_{ij}r_{jk}r_{ki}\) square to one and have a common sign by
transitivity. Multiplying each off-diagonal \(r_{ij}\) by that sign
makes the products one. We set \(r_{ii}=1\).
Reciprocity gives \(r_{ij}=r_{ik}r_{kj}\). For some \(h\) the sums
\(c_i=\sum_j r_{ij} P_j^h\) are nonzero, by Vandermonde for one row
and \(c_i=r_{ik}c_k\) for all rows. These are equivariant single-sheet
elements. Squaring the ratios gives \(a_i/b_i=H c_i^2\) for an
invariant \(H\in K^\times\).

The roots \(v_{ij}=w_{ij}/c_i\) square to \(H b_i b_j\). Hence
\[
 \left(\frac{v_{ij}v_{jk}v_{ki}}{H b_i b_j b_k}\right)^2=H .
\]
By the unique index-two subgroup of \(\mathfrak S_e\), the class of
\(H\) is zero or \(\delta_M(L)\). In the discriminant case a
transposition outside the triple would fix this root and negate it.
Such a transposition exists for \(e\ge5\). At four the single-sheet
identity and \(v_{ij}^2=H b_i b_j\) give
\eqref{eq:ch12-quartic-exc}.

If \(H\) is square, divide by a root in \(K\) to obtain equivariant
\(u_{ij}^2=b_i b_j\). The single-sheet identity gives even tangent
order for \(b\) under either parity hypothesis. In dimension two use
the valuation of the diagonal of the two smooth positions. In higher
dimensions use the exceptional divisor of its blowup. Write the second
graph-coordinate increment as \(s v\) with one component of \(v\)
normalized to one. The chord slope differs from the tangent slope by
\(s f''(v,v)/2+O(s^2)\), of order one by ordinary contact. Thus both
single-sheet orders pull back unchanged.

It follows that \(u_{ij}\) has even order. Exchange sends \(s\) to
\(-s\) and fixes the residue, so the sign \(u_{ji}/u_{ij}\) is positive.
Now \(u_{ij}/b_j\) has reciprocal reversal and square \(b_i/b_j\).
The same triangle normalization and row sums give \(b_i=H' c_i'^2\)
for a common \(H'\in K^\times\). This proves descent of both classes.
\end{proof}

A base class cannot satisfy the second identity of
\eqref{eq:ch12-quartic-exc}, since an odd transposition fixes the
ordered pair. The particular class
\(\delta_M(\mathcal R_P L)\), even plus a base class, fails that
identity by Proposition~\ref{prop:ch06-cubic-quartic-signs}.

\subsection{Retained groups}
We give two conditional arguments for the induction of
Theorem~\ref{thm:ch13-reduced-words}. A label is available in a
word if an occurrence can be brought first by the interchanges of
Section~\ref{sec:interchange}. Write \(V(U)\) for the span of the
signs of available quadrics, evaluated at the indicated cut.
Let \(K_j=\Kline{L_j}\) and use successive cuts and marks
\[
 L_0\xrightarrow{\ M(P)\ }L_1\xrightarrow{\ M(Q)\ }L_2
\]
when an available repetition has been moved next to \(M(P)\).

\begin{lemma}\label{lem:ch12-retention}
On an interval \(M U\) with algebraic first letter assume the end
and opposite splitting field assertions of
Theorem~\ref{thm:ch13-reduced-words} on this interval and its
subintervals in all permitted orders. If \(M\) is unavailable in \(U\),
retain its full splitting group over \(K_1\). Otherwise write \(U=M R\)
as above and retain the group on the remaining roots over \(K_1(Q)\).
In either case the retained field is linearly disjoint from
\(\Eword{U}\) over the indicated base. The successive marks forming
\(\Eword{U}\) retain their groups or regularity on adjoining this
field, also after any initial segment has been included in the base.
\end{lemma}

\begin{proof}
We follow the retained group as the suffix grows from the common cut.
In the first case no prefix can end in a repetition interchangeable
past all its predecessors. In the second we begin after marking \(Q\),
so this intervening equal letter prevents the equal-end exception at
every further step.

Let \(D_0\) be the current prefix field, \(N_0\) its compositum with
the retained splitting field, and \(N_1\) the splitting field of a new
algebraic letter over \(D_0\), using its residual polynomial if required.
Opposite-end disjointness over all intervening marks gives
\[
 [N_0N_1:D_0]=[N_0:D_0][N_1:D_0].
\]
Both groups and the degree of the chosen single root are preserved in
either order. At a free mark the regular tensor product stays regular
over the retained extension. Induction through the prefix proves the
assertions. Each power and each residual quadratic was a single step
before base change. Pairwise disjointness over the bare cut alone
would be insufficient. Over \(\CC(u,v)\) the quadratic fields of
\(\sqrt u,\sqrt v,\sqrt{uv}\) are pairwise disjoint but their
compositum has degree four.
\end{proof}

Thus the groups used for \(P\) in Lemma~\ref{lem:ch12-marked-root}
are \(\mathfrak S_e\) over \(K_1\) without a repetition and
\(\mathfrak S_{e-1}\) over \(K_1(Q)\) for a repetition of degree
\(e\ge4\). For a repeated cubic the residual group is
\(\mathfrak S_2\). We use only norm and trace on this residual pair.

\subsection{Two cubic bases}
The placement of the far factor in the next statement is needed when
the marked root changes from \(P\) to \(Q\).

\begin{lemma}\label{lem:ch12-cubic}
Let \(M(P)M(Q)R\) be a reduced interval beginning with two occurrences
of a cubic. Assume the end and opposite splitting field assertions
through this length and the two kernel assertions on shorter intervals,
including all permitted orders. If
\[
 w^2=a(P)b\quad\text{in }\Eword{R}(Q,P),\qquad
 a(P)\in K_1(P)^\times,\quad b\in\Eword{R}^\times ,
\]
then \([a(P)]\) comes from \(K_1\).
\end{lemma}

\begin{proof}
Let \(a_1,a_2,a_3\) be the values over \(K_1\).
Over \(\Eword{R}(Q)\) the two remaining choices of \(P\) are conjugate.
Write \(w'\) for the conjugate of \(w\). On the single \(Q\) sheet put
\[
 u(Q)=\frac{N_{K_1(P)/K_1}(a)}{a(Q)} .
\]
The residual norm gives \(u(Q)=(ww'/b)^2\) in \(\Eword{R}(Q)\).
Its full norm to \(K_1\) is \((a_1a_2a_3)^2\). We must show that
\([u]=0\) already in \(K_1(Q)=K_2(Q)\).

If \(M\) is available in \(R\), the shorter marked kernel at \(Q\)
gives \([u]=\beta(L_2)+\epsilon\delta_M(L_2)\), with
\(\beta\in V(R)\) and \(\epsilon\in\mathbb F_2\).
Each quadric \(C\) in this sum interchanges with \(M\), since both
are available in \(R\). Its sign transports to \(L_1\) and survives
the degree-three norm. The norm of the reflected cubic sign is nonzero
by Proposition~\ref{prop:ch06-cubic-quartic-signs}. It has even order
along every such \(\mathcal T_C\).

Indeed above a general \(\mathcal T_C\) the cubic contacts are simple
and smooth by Section~\ref{sec:interchange}. Each divisor above it
dominates the cubic position. At a fixed point the direction condition
for \(C\) is a proper quadratic except at the vertex, of ambient
codimension at least three. Even all directions at that vertex cannot
supply a divisor. Thus the marked normal is generically nonisotropic.
Reflection is invertible there and preserves the position. Directions
of lines contained in the cubic at a general position have dimension
at most \(d-3\) by the tangent and quadratic conditions. All other
lines have finite choices of mark. Hence the reflected divisor still
projects onto a divisor.

Transported \(\delta_C\) has odd order there, so the image must be
\(\mathcal T_C\). The reflected cubic sign has even order above this
prime, and so does its norm by the residue-degree formula. Valuations
of the full norm of \(u\) at these primes now give \(\beta=0\).
Nonvanishing of the cubic norm gives \(\epsilon=0\).

Suppose instead that \(M\) is unavailable in \(R\). The shorter
marked kernel gives \([u]=\beta(L_2)\) on the single sheet, with
\(\beta\in V(R)\). Suppose for contradiction that \(\beta\ne0\). Write \(F_2=K_2\) and
let \(N\) split the cubic there. Before descending the residual trace
we need a field containing a square root of a representative of
\(\beta\). We obtain it by moving all \(j\) available quadrics of \(R\)
to the front. With \(d_C\) representing \(\delta_C(L_2)\), inverse
transport of their marks identifies the prefix field with
\(K'=F_2(\sqrt{d_C}:C\text{ an available quadric in }R)\).
The tangent valuations give \([K':F_2]=2^j\). The inclusions are
\begin{equation}\label{eq:ch12-bases}
 \begin{array}{ccccc}
 F_2(Q)&\subseteq&K'(Q)&\subseteq&\Eword{R}(Q)\\
 \big\uparrow&&\big\uparrow&&\big\uparrow\\
 F_2&\subseteq&K'&\subseteq&\Eword{R}.
 \end{array}
\end{equation}
Lemma~\ref{lem:ch12-retention} for \(M(Q)R\) retains the full
\(\mathfrak S_3\) through the bottom row of \eqref{eq:ch12-bases}.

For a representative \(b_\beta\in F_2^\times\), the equality on
\(F_2(Q)\) gives \(u=h^2 b_\beta\) with \(h\in F_2(Q)\). Thus the
specific root \(ww'/b=\pm h\sqrt{b_\beta}\) belongs to \(K'(Q)\).
The residual values \(a_i,a_j\) differ. Equality would make all three
equal by double transitivity over \(K_1\), forcing \([u]=0\), impossible
by injectivity from \(F_2\) to the cubic sheet. Therefore \(w+w'\ne0\)
and the residual trace gives
\[
 (w+w')^2=bT_0,\qquad T_0=a_i+a_j+2ww'/b\in K'(Q)^\times .
\]
Here \(w+w'\in\Eword{R}(Q)\) and \(a_i+a_j\in F_2(Q)\).

The first descent is over \(K'\). Lemma~\ref{lem:ch12-marked-root}
applies to \(NK'/K'\) against the remaining tower \(\Eword{R}/K'\)
by retention after the prefix, so \([T_0]=[c]\) on \(K'(Q)\) for
\(c\in K'^\times\). To return to \(F_2\) we pair the trace expression
with its conjugate. Independence gives a sign change \(\sigma\) of
\(K'/F_2\) negating \(\sqrt{b_\beta}\), which extends fixing \(Q\)
by disjointness. Then
\[
 T_0\sigma(T_0)=(a_i-a_j)^2\in F_2(Q)^\times .
\]
Its class there is \(\delta_M(L_1)\), since the residual transposition
over \(K_1(Q)\) negates the nonzero difference. Over \(K'(Q)\) this
class thus agrees with \([c\,\sigma(c)]\) from \(K'\).

The second descent compares \(N/F_2\) with \(K'/F_2\) alone.
Each quadratic generator was specified at \(L_2\) before adjoining
\(N\). Lemma~\ref{lem:ch12-marked-root} now puts \(\delta_M(L_1)\)
over \(F_2\) on the single sheet. This contradicts
Theorem~\ref{thm:ch04-nonquadric-transfer} at the tangent prime of
\(M\). Thus \([u]=0\) in both cases. Relabeling \(Q\) as \(P\) in
the definition of \(u\) gives \([a(P)]=[N_{K_1(P)/K_1}(a)]\).
\end{proof}
\section{Reduced words}\label{sec:words}

We can now determine which square roots of rational line functions
become available along a path. The argument is inductive, but the
first and last letters must sometimes be compared in a different
order. We first describe the interchanges that preserve the marked path field
and the cancellations and mergers used to reduce the word.

\subsection{Normal operations and four assertions}
Conjugation moves hyperplane reflections to the final motion.
For the remaining nonlinear labels we allow the two interchanges of
Section~\ref{sec:interchange}, always between distinct labels.
Consecutive equal marks cancel. Equality here is equality of position
functions, since full position rank and the graph chain rules then
give identical jets. Equality of the reference positions alone would
not suffice.

On a quadric the next reflection either reverses at the same contact
or advances to the other root. After cancellations a run is a nonzero
power \(T^k\) with an initial ordering of the roots. Its field contains
all the contacts and is quadratic over either bounding line. A letter
crosses a power one constituent at a time. Transport preserves
reversal since undoing a marked reflection gives the inverse bijection
of choices. It therefore preserves the other continuation as well.
Interchanges preserve the field over the outer lines, and transport
algebraic splitting fields with their permutation actions, hence their
signs. The transported generic contacts remain real, with invertible
changes of ray coordinates by the reversible formal rules.

Count each nonzero power as one letter. A word is reduced if no order
obtained by interchanges permits cancellation of equal consecutive marks
or merger of powers on the same quadric, including merger to zero.
Whenever a reduction is possible, perform a finite sequence of
interchanges enabling it and then reduce. The number of letters drops.
Every consecutive interval of every permitted ordering of a reduced
word is reduced. We use no uniqueness of the resulting word.

An occurrence is available at the front exactly when it interchanges
with all its predecessors. The relative order of a forbidden pair
is fixed, and an occurrence passing every predecessor can be brought
first. Available labels are distinct and pairwise interchangeable.
Any subset can be placed first in any order. For a line \(L\) put
\[
 V(W)(L)=\langle\,\delta_C(L): C\text{ an available quadric of }W\,\rangle
       \subset\SqCl{\Kline{L}} .
\]
All letters participate in determining availability. Write \(K_j\)
for \(\Kline{L_j}\) at successive cuts and \(\Eword{W}\) for the
field of the marked path. Kernels below are on square classes.

\begin{theorem}[Reduced words]\label{thm:ch13-reduced-words}
The following assertions hold at either end of every reduced word,
in every permitted order. No closing condition is imposed.
\begin{enumerate}
\item In \(W=M U\) a nonalgebraic first mark is free over \(\Eword{U}\).
      For an algebraic first letter of degree \(e\) the splitting
      group over \(\Eword{U}\) is \(\mathfrak S_e\), unless \(M\)
      is available in \(U\). In that case \(M\) is a nonquadric and the
      group on the remaining roots is \(\mathfrak S_{e-1}\).
      The path adjoins one root. For a power read its contact from
      the shared cut.
\item In \(A I C\) with algebraic ends the two end splitting fields
      over \(\Eword{I}\) are linearly disjoint unless \(A=C\) and
      every intervening letter interchanges with \(A\).

\item For an algebraic nonquadric \(M\) in \(W=M U\) let \(P\)
      be its mark, \(H=K_0(P)=K_1(P)\). The kernel from \(H\) to
      \(\Eword{W}\) contains \(V(U)(L_1)\), with equality if \(M\)
      is unavailable in \(U\). Otherwise write \(U=M R\) with the
      second mark \(Q\ne P\) on \(L_1\), followed by the cut \(L_2\).
      For \(e=3\) the kernel equals
      \(V(U)(L_1)+\langle\delta_M(L_1)\rangle\).
      For \(e\ge4\) each class outside \(V(U)(L_1)\) in the kernel
      necessarily has the form
      \begin{equation}\label{eq:ch13-marked-kernel-exc}
       \delta_M(L_1)+\beta(L_0),\qquad
       0\ne\beta\in V(R),\qquad M\text{ unavailable in }R .
      \end{equation}
      This is only an upper bound on the exceptional classes.
\item The kernel of \(\SqCl{K_0}\to\SqCl{\Eword{W}}\) equals
      \(V(W)(L_0)\).
\end{enumerate}
\end{theorem}

The empty path has its line field alone and zero kernel. For one
letter use the free incidence of Section~\ref{sec:rays} or the
individual symmetric group of Section~\ref{sec:interchange}.
A full single sheet of degree at least three kills no class and
a quadric power kills exactly its sign. The marked kernel for a
single algebraic nonquadric is zero. Splitting fields are taken over
the indicated marks before adjoining the end in question. Removing
a known root deletes only squared differences in the discriminant,
so a residual group's sign is still the original sign restricted to
the marked cut.

We induct simultaneously at both ends in every permitted order, using
the shorter assertions on all consecutive intervals. Assertion~(1)
occupies two stages of Table~\ref{tab:ch13-induction}, free ends and algebraic end
splitting. Between them we prove disjointness using length \(n-1\) for
each end over the middle and at most \(n-2\) for transfers, retention,
descent and kernels inside the middle. Only then do we prove splitting
at length \(n\), followed by the marked kernel and the line kernel.

\begin{table}[htbp]
\centering\small
\caption{Dependencies in the length induction}\label{tab:ch13-induction}
\renewcommand{\arraystretch}{1.16}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.24\linewidth}
 >{\raggedright\arraybackslash}p{.21\linewidth}
 >{\raggedright\arraybackslash}X@{}}
\toprule
Assertion at length \(n\) & Input at length \(n\) &
 Shorter intervals and independent results\\
\midrule
Free end & None &
 End assertions after deleting one or both ends, and the comparison
 of Sections~\ref{sec:dependence}--\ref{sec:flag}\\
\addlinespace
Disjointness at algebraic ends & None &
 Each end over the middle at \(n-1\). Transfers, retained groups,
 descent and kernels within the middle at most \(n-2\)\\
\addlinespace
Algebraic end splitting & Opposite-end disjointness &
 Splitting at \(n-1\), or regularity of \(\Eword{IC}/\Eword{I}\)
 at \(n-1\) for a nonalgebraic far end \(C\)\\
\addlinespace
Marked kernel of an algebraic nonquadric & Disjointness and splitting &
 Suffix marked and line kernels at \(n-1\), and the cubic and
 quartic tests\\
\addlinespace
Line kernel & Preceding assertions &
 Line kernel at \(n-1\), including reordered suffixes\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Free ends}
Suppose a nonalgebraic last mark \(B\) fails to be free over the
preceding path. Its height is algebraic there by
Proposition~\ref{prop:ch01-free}. If the first letter were algebraic,
deleting it would preserve algebraicity by finiteness, contradicting
the shorter free end assertion. Thus both ends \(A,B\) are
nonalgebraic. Over the middle field \(E\) each is separately free
by the end assertions at length \(n-1\).

The compositum is finite over both adjunctions. Otherwise a free step
in the opposite order would give tensor injection in both orders by
associativity and localization. Lemma~\ref{lem:ch02-common-ray} gives
\begin{equation}\label{eq:ch13-dependent}
 E\Jjet{A}=E\Jjet{B}.
\end{equation}
An empty middle would make the marks coincide on their common line,
contrary to reduction.

Write the middle \(M U\). If \(M\) is nonalgebraic it is free over
\(\Eword{UB}\) by the shorter end assertion. For algebraic \(M\)
the single-sheet assertion on \(M U\) gives at least two conjugate
choices over \(\Eword{U}\). There are \(e\) or \(e-1\) for a
nonquadric, and two for a power by reduction. They persist on
adjoining \(B\), since \(B\) is free over \(\Eword{U}\) by the
assertion on \(U B\). These are precisely the hypotheses of
Section~\ref{sec:dependence}.

Proposition~\ref{prop:ch11-unique-flag} allows us to interchange the
first two letters, giving \(\widehat M\,\widehat A\,U B\), where the
hats denote transported marks. Let \(F_0=\Eword{UB}\). The new
\(\widehat A\) on the original line between \(M,U\) belongs to
\(F_0\Hmark{M}\) by \eqref{eq:ch13-dependent} and rational transport.
For algebraic \(M\) this is finite over \(F_0\), contradicting
freeness on the shorter \(\widehat A\,U B\). Otherwise the old \(M\)
and the new \(\widehat A\) are separately free over \(F_0\) on the
same line but jointly dependent. The two-order argument and
Lemma~\ref{lem:ch02-common-ray} make them coincide, impossible for
distinct labels. Reversing the word proves freeness at the other end.

\subsection{Opposite splitting fields}
Consider \(A I C\) with algebraic ends. By the end assertion at
length \(n-1\) both splitting groups over \(\Eword{I}\) are full
or residual symmetric groups. Failure of disjointness gives a
nontrivial common Galois quotient. Every nontrivial quotient of
\(\mathfrak S_j\), \(j\ge2\), has a sign quotient by the normal
subgroups of symmetric groups, including
\(\mathfrak S_4/V_4\simeq\mathfrak S_3\). The unique quadratic
characters would therefore agree, giving
\begin{equation}\label{eq:ch13-opposite}
 \delta_A(L_{\rm in})=\delta_C(L_{\rm out})
                  \quad\text{in }\SqCl{\Eword{I}},
\end{equation}
where the cuts bound \(I\).

To compare the two ends in \eqref{eq:ch13-opposite} we carry a sum
\(f\) of signs of distinct pairwise interchangeable labels through
the middle. Initially \(f=\delta_A\). At each stage \(f\) contains
this sign and agrees in the remaining middle field with the fixed
far class \(\delta_C(L_{\rm out})\).
All uses of Lemmas~\ref{lem:ch12-retention} and~\ref{lem:ch12-cubic}
in this comparison are internal to \(I\), of length at most \(n-2\).
Write the remaining middle as \(M U\), with cuts \(L_0,L_1\) at \(M\).

For nonalgebraic \(M\), Lemma~\ref{lem:ch12-regular-factor} applied
to the free incidence against \(\Eword{U}\) over \(K_1\) identifies
\(f(L_0)\) on that incidence with a class from \(K_1\). For an
algebraic nonquadric unavailable in \(U\), the same conclusion follows
from Lemma~\ref{lem:ch12-marked-root} over \(K_1\) against \(\Eword{U}\),
since Lemma~\ref{lem:ch12-retention} retains the full \(\mathfrak S_e\).
In each case the other factor represents the far class.

An available repetition allows us to order the middle as \(M(P)M(Q)R\).
If \(e=3\),
Lemma~\ref{lem:ch12-cubic} gives the required descent, since the
far factor lies in \(\Eword{R}\), even for \(R\) empty.

For a repetition of degree \(e\ge4\), the residual
\(\mathfrak S_{e-1}\) is retained over \(K_1(Q)\) against
\(\Eword{U}=\Eword{R}(Q)\). Lemma~\ref{lem:ch12-marked-root}
gives a class \([b(Q)]\) agreeing with \(f(L_0)\) on the ordered
pair and with the far class over \(\Eword{U}\). Since \(f(L_0)\)
has even tangent order, Lemma~\ref{lem:ch12-ordered-pair} applies.
Ordinary descent would suffice. The only other case has \(e=4\)
and by \eqref{eq:ch12-quartic-exc}, relabeling the single sheet,
\[
 [b(Q)]=\delta_M(L_1)+f(L_2).
\]

At \(Q\) we can descend once more. If \(M\) is unavailable in \(R\),
we retain \(\mathfrak S_4\) over \(K_2\) against \(\Eword{R}\).
Otherwise a further mark \(Q'\) can be brought first in \(R\), and we
retain \(\mathfrak S_3\) over \(K_2(Q')\) against \(\Eword{R}\).
The marks \(Q,Q'\) on \(L_2\) are distinct by reduction. In both
cases Lemma~\ref{lem:ch12-retention} applies on \(M(Q)R\).
Ordinary descent to \(K_2\) would put \(\delta_M(L_1)\) on the
reflected line after subtracting \(f(L_2)\), contrary to
Theorem~\ref{thm:ch04-nonquadric-transfer}.

For a second ordered pair put
\(h(Q)=\delta_M(\mathcal R_Q L_2)+f(L_2)\).
Both terms come from incident lines and hence give even order.
A second exception would require
\[
 \begin{aligned}
 0&=\delta_M(L_2)+h(Q)+h(Q')\\
  &=\delta_M(L_2)+\delta_M(\mathcal R_Q L_2)
                  +\delta_M(\mathcal R_{Q'} L_2),
 \end{aligned}
\]
contrary to \eqref{eq:ch06-sign-exclusion}. Thus in every nonquadric
case \(f(L_0)\) on the incidence comes from \(L_1\).

The sum \(f\) is real. Every odd prime has rank-one conormal, and
each label contributes its own uncanceled tangent prime by
Section~\ref{sec:interchange}. Theorem~\ref{thm:ch04-nonquadric-transfer}
therefore identifies the outgoing class with \(f(L_1)\) and permits
each label to cross \(M\). In particular a nonquadric cannot pass
its own sign.

If the first letter is a power of a quadric \(B\), the shorter end
assertion gives a full quadratic choice over \(\Eword{U}\) by
reduction. Under the norm to \(\Eword{U}\) the far class becomes
zero, so the power norm of \(f\), read from
\(L_1\), belongs to the line kernel of \(U\). This is a span of
quadric signs by the shorter line assertion. Hence the norm class
is zero by Theorem~\ref{thm:ch07-quadric-power-norm}.

The same theorem permits the labels of \(f\) other than \(B\)
to cross \(B\). In homogeneous rank three, the signs of the labels
outside the active plane each have zero norm class by transport.
Subtracting them leaves a sum from the plane, as required by the
rank-three hypothesis. The sign of \(B\) itself is
zero on both sides in the field of the ordered roots. Thus we may
again use the unchanged \(f\) at the outgoing cut.

After a transfer both sides are classes from \(\Eword{U}\) that
agree after adjoining the removed mark. A regular step or a single
full symmetric sheet of degree at least three kills no class.
A quadratic step can add only \(\delta_M(L_1)\), for a quadric or
a residual cubic. We can thus continue with \(f\) or \(f+\delta_M\),
canceling duplicates. The new sign interchanges with every other sign retained.

The initial sign of \(A\) cannot disappear. A nonquadric cannot pass
itself. For a quadric, the first encounter with itself after letters
interchangeable with it would allow merger in the original word.
Each reordering of the remaining middle is permitted there following
the processed prefix. At the empty middle independence of signs on
the final line forces \(A=C\), with every intervening letter
interchangeable with \(A\). This also handles an initially empty
middle and proves the asserted disjointness outside the exception.

\subsection{Single sheets}
For an algebraic first letter \(M\) write the word \(M I C\). Its
splitting group over \(\Eword{I}\) is given by the shorter end
assertion. Adjoining a nonalgebraic \(C\) preserves it by regularity
of \(\Eword{IC}/\Eword{I}\) at length \(n-1\). For algebraic \(C\)
use the disjointness just proved, unless the equal-end exception
holds. Outside this exception the availability of \(M\) in \(I C\)
is exactly its availability in \(I\).

In the exception move \(C\) next to \(M\), transporting all root
choices. There is no intervening equal letter, so the group over
\(\Eword{I}\) was full. Marking the transported root fixes one root
and leaves \(\mathfrak S_{e-1}\) on the remainder. A repeated
quadric would merge and coincident marks would cancel. Thus the
first mark is a distinct root, including for adjacent equal
nonquadrics. Only the chosen sheet is adjoined to the path field.

\subsection{Marked kernel}
Let \(M\) be an algebraic nonquadric in \(M U\), and let
\([a(P)]\in\SqCl{K_1(P)}\) vanish in \(\Eword{U}(P)\).
The end and opposite-end assertions just proved allow
Lemma~\ref{lem:ch12-retention} on the whole word. The shorter line
kernel on \(U\) gives the inclusion of \(V(U)(L_1)\) in the marked
kernel. If \(M\) is unavailable in \(U\), use
Lemma~\ref{lem:ch12-marked-root} over \(K_1\) with group
\(\mathfrak S_e\) against \(\Eword{U}\) and \(b=1\).
The descended class vanishes in \(\Eword{U}\), giving equality.

Otherwise put \(U=M(Q)R\). For a cubic use
Lemma~\ref{lem:ch12-cubic} with \(b=1\) on the full interval, using
only shorter kernels. The resulting class from \(K_1\) can acquire
only the extra sign \(\delta_M(L_1)\) over the shorter line kernel,
since the step over \(\Eword{U}\) is residual quadratic. Two distinct
marked roots split a cubic, so the extra sign is indeed killed.

For \(e\ge4\) retain \(\mathfrak S_{e-1}\) over \(K_1(Q)\).
Lemma~\ref{lem:ch12-marked-root} against \(\Eword{U}\), with far
factor one, gives a class \([b(Q)]\) killed in \(\Eword{U}\) and
agreeing with \([a(P)]\) on the ordered pair. If \([b(Q)]=0\)
then \([a(P)]=0\), since the remaining single sheet over \(K_1(P)\)
has full symmetric splitting group of degree at least three.
Otherwise the shorter marked assertion at \(Q\) gives either
\[
 \beta(L_2),\quad \beta\in V(R),\qquad\text{or}\qquad
 \delta_M(L_2)+\gamma(L_1)
\]
with the latter possible only on further repetition. The even order
in Lemma~\ref{lem:ch12-ordered-pair} is supplied by \(b(Q)\) in
both cases. We have made no parity assumption on \(a(P)\).

The second class cannot come from \(K_1\) by exclusion of transfer
of the mirror's own sign. It cannot satisfy
\eqref{eq:ch12-quartic-exc} by \eqref{eq:ch06-sign-exclusion} at
four and the outside transposition in higher degree.
For the first class ordinary descent transports \(\beta\) across
\(M\) by Theorem~\ref{thm:ch04-nonquadric-transfer}. Its quadrics
are then available in \(U\), giving \([a(P)]=\beta(L_1)\).
In the exceptional case relabeling \(Q\) as \(P\) in
\eqref{eq:ch12-quartic-exc} gives \eqref{eq:ch13-marked-kernel-exc}.
Here \(\beta\ne0\) and \(M\) must be unavailable in \(R\), since
otherwise all available quadrics of \(R\) already interchange with
\(M\), making \(b(Q)\) a base class. Only the quartic alternative
could yield this upper bound.

\subsection{Line kernel}
Suppose \([a]\in\SqCl{K_0}\) vanishes in \(\Eword{W}\) for
\(W=M U\). At a free mark Lemma~\ref{lem:ch12-regular-factor}
applies over \(K_1\) against \(\Eword{U}\) with far factor one. The
outgoing class is killed in \(\Eword{U}\), hence belongs to \(V(U)(L_1)\).
At an algebraic nonquadric the marked kernel gives the same conclusion.
Indeed, in \eqref{eq:ch13-marked-kernel-exc} subtraction of
\(\beta(L_0)\) from the incoming class would transfer \(\delta_M(L_1)\)
across \(M\), which is impossible. In the repeated cubic case every
term of \(V(U)\) interchanges with the available \(M\), so subtracting
their transported sum excludes the extra cubic sign in the same way.

Thus for a nonquadric the incoming class on the incidence agrees with
a known real sum in \(V(U)(L_1)\). Injectivity from \(K_0\) and
conjugation make the incoming class real as well. Applied from the
outgoing side, Theorem~\ref{thm:ch04-nonquadric-transfer} leaves
the sum unchanged and shows that each contributing quadric
interchanges with \(M\), hence is available in \(W\).

For \(W=B^k U\) with \(B\) a quadric, let \(H\) be the field of the
ordered pair, quadratic over \(K_0,K_1\), and let \(\tau\) be its
involution over \(K_1\). An available \(B\) in \(U\) would merge,
so the end assertion gives disjointness of \(H,\Eword{U}\) over
\(K_1\). For a root \(w^2=a\) in \(H\Eword{U}\), the norm class of
\(a\) to \(K_1\) vanishes in \(\Eword{U}\), hence is zero by the
shorter line kernel and Theorem~\ref{thm:ch07-quadric-power-norm}.
Thus \(\tau a/a\) is square in \(H\), so \(\tau w/w\in H\) on
extending \(\tau\) to fix \(\Eword{U}\).

To descend the class we need a nonzero trace. Either \(v=1\) or a
nonzero anti-invariant in \(H\) gives \(s=vw+\tau(vw)\ne0\), since
otherwise \(w+\tau w=w-\tau w=0\). In either case
\[
 s\in\Eword{U},\qquad s/w\in H,\qquad
 s^2\in H\cap\Eword{U}=K_1 .
\]
Hence \([a]\) in \(H\) agrees with \([s^2]=\beta(L_1)\) for
\(\beta\in V(U)\). To bring this sum back to the entering line we
take the norm in the opposite direction. Since \(a\in K_0\), the
inverse power norm of \(\beta\) is zero. Its terms are quadrics,
none equal to \(B\), so Theorem~\ref{thm:ch07-quadric-power-norm}
permits all to cross even in rank three. After transport to \(K_0\)
the only class that can be added is \(\delta_B(L_0)\), the kernel
of the quadratic cover.

Thus the line kernel is contained in \(V(W)\). Each available quadric
can be moved to the front, where its sign becomes a square. This gives
the reverse inclusion and completes the induction.
\section{Closing the path}\label{sec:closure}

For a reduced word the kernel calculation requires no closing
condition: the classes lost on adjoining its marks are generated by
the available quadric signs. In particular the square root needed to
normalize the initial direction is still missing. We now use closure
to relate this fact to the value of the action.
\subsection{Orientation and action}
In dimension two the Gauss flat of a nonlinear mirror is a point.
The rotation condition \eqref{eq:ch03-rotation} would put an
independently varying nonlinear mirror on a fixed normal line of the
other. Thus the only interchanges used in the plane are those of
distinct confocal conics. Every nonlinear irreducible conic has
homogeneous rank three and the whole line field comes from the active
plane. Hence the rank-three qualification of
Theorem~\ref{thm:ch07-quadric-power-norm} holds for both directions
of the norm in Section~\ref{sec:words}.

\begin{proof}[Proof of Theorem~\ref{main:action}]
For a nonempty list the action of the fixed final motion \(g(x)=Ox+t\)
is \(-(Ou_q)\cdot t\). By \eqref{eq:ch01-action}, on an oriented
identity,
\[
 d\Act=\bigl(P_1-g(P_q)\bigr)\cdot du_0=0 .
\]
The displacement is parallel to \(u_0\), and the calculation allows
zero or signed intermediate travel. Thus the formal series is constant.
A fixed isometry alone fixing generic lines fixes their intersections
and is the identity.

We may move flat reflections to the end and reduce to a word \(W\).
Indeed, the action adds under composition of the tangent isometries,
so conjugation by fixed motions, cancellation and merger preserve it.
The rotation interchange leaves their product unchanged and the
confocal interchange preserves action by Section~\ref{sec:interchange}.
Both preserve the oriented transformation. A nonzero constant action
would therefore give a square root of \(\Ddir=1+\sum_{j=1}^m a_j^2\)
in \(\Eword{W}\), by propagating \(w=(a,1)\) in place of \(u_0\)
and dividing the rescaled action by the constant.

For \(m\ge2\) the homogenized direction form has rank \(m+1\ge3\)
and the affine polynomial is irreducible. For \(m=1\) we have
\[
 \Ddir=(1+ia_1)(1-ia_1),\qquad
 \operatorname{ord}_{1+ia_1}\Ddir
 =\operatorname{ord}_{1-ia_1}\Ddir=1 .
\]
These are two distinct simple primes. Each quadric sign has odd
support only on its tangent divisor, with nonzero direction norm at
an ordinary real tangent. Thus \(\iota=[\Ddir]\) lies outside the
quadric span by Lemma~\ref{lem:ch03-direction}, including the zero
span. But Theorem~\ref{thm:ch13-reduced-words} identifies the line
kernel with \(V(W)\), zero for the empty word. This excludes the
square root and proves \(\Act\equiv0\) for all \(d\ge2\).
\end{proof}

In particular a regular algebraic word giving an oriented identity
without a final motion has zero signed length. The freely varying
initial line supplies the generic line of the field argument. The
mirrors need no convexity or mutual position hypothesis.

\subsection{Unoriented identities}
The end assertions also determine the reduced word without a choice
of orientation. For complex formal planar mirrors see the rigidity
theorem in~\cite[Theorem~A]{PWcomplex}.

\begin{corollary}\label{cor:ch14-unoriented}
A regular formal path followed by a fixed Euclidean isometry acts
identically on unoriented lines if and only if it reduces to the
empty word and the identity isometry. In this case every reduction
to a reduced word gives that pair, and the path acts identically on
oriented lines with zero action.
\end{corollary}

\begin{proof}
In any reduced representative of an unoriented identity the suffix
already determines both lines bounding the first letter, if one
remains. Indeed, the outgoing line starts the suffix and the incoming
line is the image of its last line under the final motion.

For a single nonquadric reflection the bounding lines are generically
distinct. At a fixed mark only the normal among transverse directions
could give coincidence. Their intersection recovers the mark over the
suffix, contradicting freeness or the single-sheet degree \(e\) or
\(e-1\ge2\) in Theorem~\ref{thm:ch13-reduced-words}.

For a quadric power read from the shared cut, both orders of the pair
are conjugate over the suffix by that theorem and reduction. Let
\(\sigma\) exchange the roots and \(\pi\) give the underlying line.
The other bounding line is fixed by conjugation. On the generic
ordered pair, using \(\sigma T\sigma=T^{-1}\), this gives
\[
 \pi T^k=\pi T^k\sigma=\pi T^{-k},\qquad k\ne0 .
\]
Thus \(\pi T^{2k}=\pi\). The quadratic cover has deck group of order
two, so \(T^{4k}=\id\). At a good diagonal point the differential
in \eqref{eq:ch07-unipotent} sends
\((x,p)\) to \((p,2p-x)\). It is \(I+U\) with \(U^2=0\ne U\),
so its \(4k\)-th power is \(I+4kU\ne I\), a contradiction.

The word is empty. The remaining motion fixes a generic point as
the intersection of two generic lines through it, so is the identity.
Conversely reduction to that pair preserves the oriented transformation
and action, giving the asserted identity and zero action.
\end{proof}
\part{Measured words}\label{part:measured}
\section{Separation}\label{sec:separation}

Part I rules out a formal identity of positive action in all the
independent line coordinates. For smooth mirrors a return of infinite
order with positive flights would give precisely such an identity.
At a density point of a set of returns of a fixed iterate, however,
a \(C^2\) wall gives us only first-order agreement with the identity.
We shall construct a formal model by using the relations among the
successive contacts that hold throughout the set of returns.
\subsection{Measured fields and greedy choices}

Fix \(q\ge2\) transverse reflections in \(C^2\) graph patches in
\(\RR^{m+1}\), \(m=d-1\ge1\), with a separate branch of intersection
at each occurrence. By a \emph{measured return} we mean a set of
positive Lebesgue measure in the \(2m\) coordinates \(s\) of the
initial oriented line on which the last oriented line equals the first.
We require
\[
 P_{i+1}-P_i=\ell_i u_i,\qquad \ell_i\ne0,\qquad
 P_{q+1}=P_1,\quad u_q=u_0 .
\]
Here \(u_{i-1},u_i\) are the incident and reflected unit directions.
The nonvanishing condition includes the closing flight. Each flight
may have either sign.

For planar walls of continuous curvature, the construction
in~\cite[\S\S\,3--4, 8]{WPuniform} gives measurable separation and
real Taylor models. The individual lifts, alternation of the contact
coefficients and passage to real mirrors appear
in~\cite[\S\S\,4--7]{WPmatched}. For \(C^2\) walls in higher dimensions
we use~\cite[Theorem~1]{PWcontact} and~\cite[\S\S\,2--8]{PWhigher}.

With the sign of one direction component fixed, slopes and intercepts
give coordinates at each cut. The unit direction and the foot nearest
the origin are algebraic in these coordinates. Signed permutations
give local graph frames in which
\[
 \begin{gathered}
 P_i=(X_i,z_i),\quad z_i=f_i(X_i),\quad g_i=\nabla f_i(X_i),\quad
 n_i=(-g_i,1)/\sqrt{1+|g_i|^2},\\
 \gamma_i=n_i\cdot u_{i-1}>0,\qquad u_{i-1}-u_i=2\gamma_i n_i .
 \end{gathered}
\]
Pairings in ambient space include the changes of frame. The implicit hit
and reflection of lines are \(C^1\). Undoing the reflection at the same hit
gives a local \(C^1\) inverse. Position on the patch and incident direction
are coordinates, so \(\rank DX_i=m\), where \(D\) denotes phase
differentiation.

On restricting to one of countably many such charts we fix the signs and
all ranks
\(r_{ij}=\rank D(X_i,X_j)\). We may also fix the equality pattern of the
marks and, on the set where the total length is nonzero, its sign.
Differentiable functions agreeing on the piece have equal derivatives at
its density points, by approach in every open cone. This applies to the
closing equality. A cut or reversal therefore preserves the pair ranks
almost everywhere. Adjacent positions give the two points and the oriented
chord of direction
\(\operatorname{sgn}(\ell_i)(P_{i+1}-P_i)/|P_{i+1}-P_i|\).
Composing with the inverse cut map gives a left inverse, also in
differential at density points across the closing seam.

Starting at any cut, select a site precisely when its pair rank with each
earlier selection is \(2m\). The first two sites are selected. Every two
selections give joint coordinates locally. An omitted site \(b\) has
\(r_{ib}<2m\) for some earlier selection \(i\). Coincident positions have
equal ambient differentials almost everywhere on their equality set and
cannot both be selected.

An arbitrary ultrafilter on the measure algebra of a bounded positive
piece of this localization allows us to work with germs. Real measurable
functions modulo equality on a filter member form an ordered field
\(\mathcal M\). A nonzero germ has a strict sign on a member, where
it admits a reciprocal.

\emph{Fields in Part~\ref{part:measured}.}
Write \(\mathcal C\) for the subfield of countably piecewise \(C^1\)
phase germs. At a selected site \(i\), the fields \(\Jmeas{i}\) and
\(\Emeas{i}\) consist of germs in \(X_i\) alone, with countably
piecewise \(C^1\) and measurable representatives, respectively.
Clearly \(\Jmeas{i}\subset\Emeas{i}\). In both definitions we
partition \emph{phase space} into countably many measurable cells. On
each cell the representative in the indicated variables is defined on
an open neighborhood, allowing different representatives on cells
whose \(X_i\)-projections overlap.

Fix a prefix. At a selected site \(i\) the natural target of
differentiation is \(\Emeas i\), since the derivative of a \(C^1\)
representative of an element of \(\Jmeas i\) need only be continuous.
We therefore adjoin the fields in two stages. In \(\mathcal M\) let
\(\Hmeas_0\) be the relative algebraic closure of the field generated
over \(\RR\) by the phase coordinates \(s\) and all selected \(\Jmeas i\).
Adjoining the corresponding \(\Emeas i\) gives \(\Hmeas\).

Marginal null sets pull back to null sets by the submersion theorem.
Density on common refinements and the full row rank of \(DX_i\) give
well-defined actual partial derivatives
\(\mathcal C\to\mathcal M\) and \(\Jmeas{i}\to\Emeas{i}\).
We shall use finite intersections in the filter. For countable covers
modulo null sets we use a different argument. If each positive restriction
contains a positive piece of a given kind, take countable unions with
measures tending to the supremum. Their union leaves a null remainder.
For finitely many linear forms on a space of derivations, a basis of
their joint image tests all linear relations among the forms. Only
finitely many scalar equalities are then at issue. Passing to real
jets of all orders requires a separate argument in
Section~\ref{sec:integration}.

\subsection{Compact comparison}

For finitely many selected projections we shall compare two kinds of
individual increments \(T_i(x,x')\). For \(p=0\) the increment is the
difference of values of a column \(f\) continuous on a compact
restriction. For \(p=1\) it is the projected remainder
\[
 T_i(x,x')=b(x)\{f(x')-f(x)-f'(x)(x'-x)\},
\]
where \(f,b,bf'\) have \(C^1\) representatives on that restriction.
Here \(f,b\) denote individual functions, unrelated to the graph names
and site indices. The representative for \(bf'\) need only agree with
the product on the restriction.

\begin{lemma}\label{lem:ch15-comparison}
On a positive phase piece let \(C_i\) be measurable matrices. Suppose at
almost every base \(x=X_i\) no unit vector belongs to the kernel of
\(C_i(x,y)\) on a positive part of the fiber, in local coordinates
\((x,y)\). For \(s,t\) on the piece put \(T_i=T_i(X_i(s),X_i(t))\).
If
\begin{equation}\label{eq:ch15-compare}
 \left|\sum_i C_i(s)T_i\right|
 \le C|s-t|^{p+1}+\eta(|s-t|)\sum_i|T_i|,\qquad \eta(r)\longrightarrow0 ,
\end{equation}
then on the projections of some positive restriction
\(|T_i(x,x')|\le C'|x-x'|^{p+1}\) for every \(i\).
\end{lemma}

\begin{proof}
We first seek a uniform lower bound on the Gram matrices along
the fibers. By inner regularity and Lusin's theorem all entries are
continuous on a compact piece of positive measure. We work in bounded
coordinate boxes with a margin. For \(j\ne i\) write \(X_j=Z(x,y)\).
The matrix \(Z_y\) is invertible.
On small convex boxes closeness to its central value gives injectivity
in \(y\) and uniform Jacobian and inverse Jacobian bounds.

At a good base the fiber volumes where \(|C_i(x,y)u|<\delta\) tend
uniformly to zero over unit \(u\) as \(\delta\downarrow0\). Otherwise a
convergent subsequence of the vectors would give a kernel on positive
mass. Strict inequalities permit a countable dense set in taking the
supremum. Egorov's theorem in each marginal, with small loss,
makes the convergence uniform on a further positive compact set.

We now delete sections of volume less than \(c\) cyclically in the
different charts, measuring each section with \(dy\). Upper
semicontinuity of compact section volume preserves compactness.
Since each removed base is charged only once for each label, the
total loss is bounded by \(C c\) times the sum of the base volumes.
For \(c>0\) sufficiently small, continuity from above thus gives
a positive compact intersection \(K\) with every nonempty section
of volume at least \(c\). Only now do we fix \(\delta>0\), small enough
that the uniform sublevel bound is below \(c/4\). For each unit vector
the integrand in its direction is then at least \(\delta^2\) on a set
of volume at least \(c/4\) in any part \(Y\) of a retained section
with \(|Y|\ge c/2\). Thus
\[
 \int_Y C_i^t C_i\,dy\ \ge\ (c\delta^2/4)I .
\]

On compact marginal sets \(T_i^*\subset X_i(K)\) with arbitrarily small
loss, \(x\mapsto1_{K_x}\) is continuous into \(L^1(dy)\) by Lusin's
theorem. For \(x\in T_i^*\) retain in \(K_x\) the set \(Y_i(x)\) on
which all other projections belong to their respective compact sets.
The inverse Jacobian bounds make each loss uniformly small. We can
ensure \(|Y_i(x)|\ge3c/4\) and positive total measure. The new indicators
are still continuous into \(L^1\), by approximating the other marginal
indicators by continuous functions with the same change of variables.

Let \(\omega(t)\) be the largest norm of any increment on the compact
marginals at distances at most \(t\). If the assertion fails, maximize
\[
 \frac{|T_i(x,x')|}{t^p\max(t,\varepsilon)},\qquad t=|x-x'|,
\]
with value zero on the diagonal. Continuity there follows from the
uniform \(o(t^p)\) estimate. As \(\varepsilon\downarrow0\) the maxima
diverge. At maximizing distances \(r\to0\) monotonicity of the denominator
gives numerator \(\omega(r)\) and
\begin{equation}\label{eq:ch15-modulus}
 r^{p+1}=o(\omega(r)),\qquad
 \omega(t)\le\omega(r)(t/r)^p\max(1,t/r).
\end{equation}
On bounded boxes in \((z,h)\) we claim weak star convergence in
\(L^\infty\),
\begin{equation}\label{eq:ch15-weak}
 1_{T_i^*}(z)1_{T_i^*}(z+rh)\,T_i(z,z+rh)/\omega(r)
 \ \rightharpoonup^*\ 0 .
\end{equation}

Fix \(h\ne0\). On slices parallel to \(h\) with unit coordinate \(u\),
we extend the values for \(p=0\) affinely over gaps and constantly on
exterior rays. For \(p=1\) let \(G\) be a primitive of the representative
of \(bf'\) in the slice direction, with primes denoting that direction.
The corresponding function on the compact slice is
\[
 L=bf-G-\int^u b'(v)f(v)\,dv .
\]
Its derivative vanishes there. Subtracting the initial value of \(f\)
in the integral and expanding \(G\) gives
\(\Delta L=b\Delta f-(bf')\Delta u+O(|\Delta u|^2)\).
The cubic extension of \(L\) over the gaps with zero end derivatives,
continued constantly on exterior rays, is \(C^1\) since differences
on the slice are uniformly \(o(|\Delta u|)\).

On a bounded gap of length \(l\) either extension has oscillation at
most \(C(\omega(l)+l^{p+1})\). Its derivatives of orders \(1\) through
\(p+1\) there satisfy this bound times \(C l^{-j}\) in order \(j\).
For steps \(r|h|\) the extended increments, with the linear term
subtracted when \(p=1\), are \(O_h(\omega(r))\). On gaps \(l\ge r\)
use the top derivative bound and \eqref{eq:ch15-modulus}. On shorter
gaps use oscillation and, for \(p=1\), \(r\omega(l)/l\le\omega(r)\).
If a step meets the slice, split at its first and last points there.
The intervening difference obeys \eqref{eq:ch15-modulus}. In the cubic
case the initial derivative within \(r|h|\) of an endpoint is
\(O_h(\omega(r)/r)\), by the zero end value of the derivative and the
gap bounds. This controls the linear term over the remaining step.

Integration of the extended increment against a smooth compactly supported
line test costs \(O_h(r^{p+1})\) by translation of the test and, for
\(p=1\), integration by parts. After division by \(\omega(r)\) the
quotient tends to zero in the interior of each fixed gap. Starting points
on the
slice whose translates leave it have measure \(o(1)\) by translation
continuity. The quadratic discrepancy for \(p=1\) disappears by
\eqref{eq:ch15-modulus}. Dominated convergence applied to the original
measurable slice integrals across lines and over \(h\), followed by
approximation of \(L^1\) tests, proves \eqref{eq:ch15-weak}. This also
covers \(m=1\), where there is just one line.

Along a subsequence we may fix the maximizing label \(i\) and suppose
\(x\to x_*\) and \((x'-x)/r\to w\). We integrate \eqref{eq:ch15-compare}
at \((x,y),(x',y+rv)\) over \(y\in Y_i(x)\) and against a
smooth compactly supported probability density in \(v\). The second
point is admissible except on mass \(o(1)\) by continuity of the section
profiles and uniform translation continuity on a compact set in \(L^1\).
After multiplication of the sum by \(C_i^t/\omega(r)\), the error tends to
zero by
\eqref{eq:ch15-modulus}, while the \(i\)-term is, up to \(o(1)\), a
uniformly positive Gram matrix applied to a unit vector.

In each other term restore the integral with just the two indicators
in \eqref{eq:ch15-weak}, at cost \(o(1)\), and set
\[
 z=Z(x,y),\qquad h=\{Z(x',y+rv)-Z(x,y)\}/r .
\]
The pushed densities converge strongly in \(L^1\). The first map
converges in \(C^1\) in \(y\), the second uniformly with its \(v\)
derivative to \(Z_x(x_*,y)w+Z_y(x_*,y)v\) and its derivative.
Successive inversion in \(y\) and \(v\) on slightly larger boxes gives
Jacobian factors \(|\det Z_y(x,y)|\) and
\(|\det Z_y(x',y+rv)|\). For continuous weights bounded convergence
applies off the null boundaries of the limiting images. Indeed the
first map is a local diffeomorphism on the larger box, and for each
fixed \(y\) the limiting second map is invertible affine in \(v\).
The image of the box boundary is therefore null by Fubini, without
differentiating \(Z_y\) in \(y\). The original
weights converge in \(L^1\) by section continuity and continuous
extension of the compact data, so approximation gives the assertion.
Equation \eqref{eq:ch15-weak} now makes every other term tend to zero,
contradicting the Gram bound.
\end{proof}

\subsection{Products}
The case \(p=0\) lets us separate functions of different contacts.
A relation among their products would force enough regularity on an
individual relation to contradict independence at that contact.
\begin{lemma}[Product separation]\label{lem:ch15-product-sep}
For each selection \(i\) take a finite list in \(\Emeas{i}\) independent
over \(\Jmeas{i}\). The products of one entry from each list are linearly
independent over \(\mathcal C\).
\end{lemma}

\begin{proof}
We detail a measurable choice used twice below. Suppose on a positive
set of bases a matrix of rows on the fiber has a common nonzero kernel
vector on some positive part. On each such fiber take the least dimension
of a proper row subspace covering positive mass of whole row blocks.
Samples from the covered part span this space with positive product
measure in finitely many draws. Until they span it, the current proper
subspace covers zero mass there. Rank zero uses the empty sample.
Rank and positive coverage of a sampled span are measurable tests by
minors and integration. The bad bases can thus be detected by positivity
of a sample integral. Fubini gives a fixed sample tuple working on
positive base measure. A fixed pivot minor there gives a measurable
nonzero kernel vector, after restriction to the covered fiber parts.

A relation gives a multilinear form with \(C^1\) phase coefficients,
pointwise nonzero on a piece, vanishing on the tuple of individual
columns. Fix any positive restriction with single representatives.
We can enlarge the individual spans to measurable individual subspaces
on whose product the form still vanishes. Among all such choices,
allowing further positive restriction, we maximize the sum of their
constant dimensions. A zero column already gives an individual row
relation. Otherwise some subspace is proper, and we can represent
all the spaces by graph matrices with identity pivot blocks.

Evaluation on tuples of basis columns gives polynomial equations in
these matrices. In their derivative with respect to one graph matrix,
different columns have separate equation blocks with identical
contraction rows from the other bases.
A kernel on a positive fiber part would give a nonzero complementary
column annihilated against every such tuple. The measurable choice above
would enlarge the space on a positive restriction. Thus the derivatives
satisfy the fiber hypothesis of Lemma~\ref{lem:ch15-comparison}.
On compact Lusin pieces polynomial subtraction gives
\eqref{eq:ch15-compare} for \(p=0\). The phase coefficients cost
\(O(|s-t|)\) and the higher terms cost a vanishing modulus times the
sum of the matrix increments.

The graph matrices consequently have Lipschitz restrictions. After
componentwise extension, Rademacher's theorem followed by Lusin and
Egorov gives compact pieces with continuous derivatives and uniform
differentiability. Whitney extension \cite{Whitney} gives \(C^1\)
representatives there. A proper space supplies a nonzero individual
row relation. On a countable cover by such pieces modulo null sets,
only the label and a normalized nonzero pivot require finite choice
in the filter. Pasting the rows on disjoint phase cells then contradicts
independence over \(\Jmeas{i}\).
\end{proof}

\subsection{Projected quadratic gaps}
The case \(p=1\) detects the failure of mixed derivatives to commute.
The information we need is the projection of the commutator onto
the rows that occur in a relation.
\begin{lemma}\label{lem:ch15-projected-gap}
Let \(f_i\) be columns over \(\Jmeas{i}\) and put
\(R_i(x,x')=f_i(x')-f_i(x)-f'_i(x)(x'-x)\).
Suppose \(b_i,b_i f'_i\) are over \(\Jmeas{i}\), and the columns of
\(C_i\) are independent over \(\Emeas{i}\) as vectors of phase germs.
On countably many pieces covering a filter member suppose
\begin{equation}\label{eq:ch15-proj-gap}
 \sum_i C_i(s)b_i(X_i(s))R_i(X_i(s),X_i(t))=O(|s-t|^2).
\end{equation}
For any derivations \(D_{ia}\) of \(\Emeas{i}\) extending actual
individual partials on \(\Jmeas{i}\),
\[
 b_i[D_{ia},D_{ic}]f_i=0 .
\]
\end{lemma}

\begin{proof}
Within any positive restriction we can first make the essential fiber
row ranks constant and then minimize their sum over further positive
restrictions. These ranks are dimensions of the spans of the rows modulo
fiber null
sets, measurable for instance by integrating bounded normalized Gram
matrices. They can only decrease on restriction. A drop on positive
fiber parts over positive bases would decrease the sum by the sample
argument in Lemma~\ref{lem:ch15-product-sep}, applied in a frame of
the essential span. A deficient rank gives an individual measurable
kernel vector on the piece. On a countable cover modulo null sets,
pasting these vectors for a fixed label and pivot gives unions that
independence excludes from the filter. Finite choice leaves a member
covered by pieces of full ranks satisfying the fiber hypothesis.

Lemma~\ref{lem:ch15-comparison} with \(p=1\) on each positive
restriction of these pieces gives a countable cover as above.
We can detect the antisymmetric part of the derivative by summing
around a small square. Omitting \(i\), let the base be a density point
of a compact marginal where \(bR=O(|x-x'|^2)\). On a coordinate
square of side \(r\) in distinct directions \(a,c\) we subdivide
each edge into \(N\) steps. For fixed \(N\) the nodes can be moved
into the compact set by \(o_N(r)\), since a missing ball of radius
comparable to \(r\) would contradict density.

The sum of \(b\Delta f-(bf')\Delta x\) around the resulting polygon,
with coefficients evaluated at the left endpoints, is
\(O(r^2/N)+o_N(r^2)\). The constant parts of \(b,bf'\) telescope
separately. Expanding each factor in the remaining products to first
order and dividing by \(r^2\), we let \(r\to0\) first and then
\(N\to\infty\). The integrals over the unit square give
\[
 \partial_a(b f'_c)-\partial_c(b f'_a)
   =(\partial_a b)f'_c-(\partial_c b)f'_a .
\]
Both products on the left and \(b\) admit actual individual derivatives.
Leibniz gives the asserted projection. For equal directions the bracket
vanishes identically. For distinct directions the conclusion concerns
the indicated projection only. The extensions themselves need not
commute.
\end{proof}
\section{First data and derivations}\label{sec:lifts}

The selected contacts have individual fields on which differentiation
can be extended separately. To recover the other contacts we use the
pencil of rays through a preceding selection. It is important that the
recovery use only data already available at that stage of the path.
\subsection{Reconstruction}

For each prefix recall that \(\Hmeas_0\) is the relative algebraic closure in
\(\mathcal M\) of \(\RR(s,\Jmeas{i}:i\text{ selected in the prefix})\)
and that \(\Hmeas=\Hmeas_0(\Emeas{i}:i\text{ selected in the prefix})\).
These fields increase with the prefix. A minimal equation has nonzero
separant. Clearing denominators and restricting to simple local branches
gives smooth explicit formulas for an algebraic element in finitely many
generators on countably many pieces of a filter member. In particular
\(\Hmeas_0\subset\mathcal C\).

Lemma~\ref{lem:ch15-product-sep} embeds the successive tensor product
\begin{equation}\label{eq:ch16-tensor}
 \Hmeas_0\otimes_{\Jmeas{i_1}}\Emeas{i_1}
 \otimes_{\Jmeas{i_2}}\Emeas{i_2}\otimes\cdots
 \otimes_{\Jmeas{i_k}}\Emeas{i_k}\ \longrightarrow\ \Hmeas
\end{equation}
by multiplication, with fraction field \(\Hmeas\). Expansion of finite
expressions in products of individual bases over the \(\Jmeas{i}\)
and clearing fractions in the other factors give linear disjointness of
\(\Emeas{i}\) and \(\Hmeas_0(\Emeas{j}:j\ne i)\) over \(\Jmeas{i}\).
If \(h\in\mathcal C\) is algebraic over \(\Hmeas\), expand a cleared
equation in the same products. At least one coefficient polynomial over
\(\Hmeas_0\) is nonzero before substitution. Independence over
\(\mathcal C\) forces every coefficient polynomial to vanish at \(h\).
Thus \(h\in\Hmeas_0\).

\begin{proposition}\label{prop:ch16-first-data-deriv}
At every prefix the positions, slopes, normals and cut lines belong to
\(\Hmeas_0\), and actual phase partials carry \(\Hmeas_0\) into
\(\Hmeas\). The first data of an omission already belong to the
preceding \(\Hmeas_0\).
\end{proposition}

\begin{proof}
The initial line is algebraic, which starts the induction on the
prefix. At a selection \(i\), \(X_i,z_i,g_i\in\Jmeas{i}\). The incoming line
variation determines \(DP_i\) by \(n_i\cdot DP_i=0\) and transversality.
This uses the measured slope, without its derivatives. Each individual
\(C^1\) entry differentiates by its measurable individual derivative
times \(DX_i\). Differentiating minimal equations proves the assertion
on the algebraic closure. Normalization and reflection recover the
outgoing line.

For the omission step use displacement and direction coordinates
\((q',p')\) perpendicular to a line of unit direction \(v\) at a foot
\(P\). The form
\[
 \wsec=-d(v\cdot dP),\qquad
 \wsec((q',p'),(q'',p''))=q'\cdot p''-q''\cdot p'
\]
is independent of the foot, since sliding it adds an exact differential
to the primitive. At a reflection the primitives agree along the wall by
specularity. On tangent variations their two-forms agree directly,
since \(n_i\cdot dP_i=0\) and \(dn_i\) paired with \(dP_i\) is symmetric
by the graph Hessian formula. Thus the horizontal differential between
cuts is symplectic. The kernel of \(DX_i\) is the Lagrangian pencil
through \(P_i\) in either incident or reflected line coordinates.

Let \(i\) be a deficient earlier selection for an omitted site \(b\).
Transport the outgoing pencil at \(i\) to the incoming line at \(b\).
At an algebraically chosen reference foot write the transported columns
as \(\binom{Q}{P}\) in an orthonormal transverse frame. Here \(P\) is
a matrix. All entries lie in the preceding \(\Hmeas\), by the induction
on derivatives of cut coordinates, using projection and Gram--Schmidt
for the frames. The stack has full column rank and \(Q^tP=P^tQ\).
At signed distance \(t\) along the line the displacement is \(Q+tP\),
since the variation of \(t\) itself is longitudinal. Write
\(\lambda_{\rm foot}\) for the signed distance to the actual mark.
There the common kernel gives
\[
 \det(Q+\lambda_{\rm foot}P)=0,\qquad
 (Q+\mathrm iP)^*(Q+\mathrm iP)=Q^tQ+P^tP>0 .
\]
The polynomial is therefore nonzero. The distance has a \(C^1\) phase
representative, hence descends to the preceding \(\Hmeas_0\). Its
minimal polynomial suffices even at a multiple root of the determinant.

This recovers \(P_b\), so the derivatives of both \(z_b\) and \(X_b\)
are already available by the preceding induction. Solving
\(Dz_b=g_b^tDX_b\) on a full minor gives the slope in the preceding
\(\Hmeas\). It is \(C^1\) in phase since the wall is \(C^2\).
It descends in turn. Normalization and reflection finish the induction.
\end{proof}

At each site define \(S_j\) by \(Dn_j=S_j DP_j\), \(S_j n_j=0\).
A tangent minor gives its entries in \(\Hmeas\). It is symmetric by
the graph Hessian formula.

\subsection{Horizontal extension}

In the fields of the whole word, the actual partial on \(\Jmeas{i}\)
in coordinate \(a\) extends to a derivation
\(D_{ia}:\Emeas{i}\to\Emeas{i}\). Arbitrary values in \(\Emeas{i}\)
on a transcendence basis determine it on the rational field by
Leibniz. For an algebraic element \(h\) with minimal equation \(p\)
the extension is given by
\[
 D_{ia}h=-\frac{(D_{ia}^{\rm coeff}p)(h)}{p'(h)} .
\]
The rule is compatible on finite subextensions by separability. It
allows the derivatives of the base coefficients to lie in the larger
field.

For each actual phase partial on \(\Hmeas_0\) prescribe on every
individual factor the rule
\begin{equation}\label{eq:ch16-horizontal}
 Df=\sum_a(DX_{ia})D_{ia}f,\qquad f\in\Emeas{i}.
\end{equation}
The two prescriptions agree on each balancing field \(\Jmeas{i}\).
Leibniz on \eqref{eq:ch16-tensor} therefore defines a derivation into
\(\Hmeas\), and the quotient rule gives an endoderivation of \(\Hmeas\).
The extended phase partials span the \emph{horizontal} space
\(\mathfrak h\) over \(\Hmeas\), of dimension \(2m\) by evaluation on
\(s\). Their restrictions to \(\Hmeas_0\) are actual derivatives.

\subsection{The scalar case}

The planar nullity result for \(C^2\) walls
in~\cite[Theorem~1.1 and Corollary~11.2]{WPuniform} assumes five
formal-optics hypotheses. The cancellation of the two \(D_i^2 f\) terms
and the induction along the ray already appear
in~\cite[\S4, pp.~13--14, (4.3) and following]{WPuniform}.
Here the prefix pencil and product separation recover each omitted
contact's first data in the preceding relative algebraic closure
(Proposition~\ref{prop:ch16-first-data-deriv}). Using one derivation
on each \(\Emeas{i}\) avoids the auxiliary derivative tower.
Two extensions could differ outside \(\Jmeas{i}\).

\begin{lemma}[Scalar commutation]\label{lem:ch16-scalar-commute}
Let \(m=1\). Choose one endoderivation \(D_i\) extending individual
differentiation on each \(\Emeas{i}\), using it for both phase partials.
The resulting \(\partial_1,\partial_2\) commute on \(\Hmeas\).
Their Taylor map gives a formal return in two independent variables
with univariate graph germs at every occurrence.
\end{lemma}

\begin{proof}
On the fixed-rank two-dimensional piece each \(dX_j\ne0\).
The signed chord inverse gives the first pair of coordinates, and every
later selection forms a coordinate pair with each earlier selection.
At an omitted site \(j\), abbreviate \(\lambda_{\rm foot}\) by \(b\)
in the scalar equation \(Q+bP=0\). The transported column is nonzero,
so \(P\ne0\) and \(b=-Q/P\). The descent in
Proposition~\ref{prop:ch16-first-data-deriv} recovers the height before
the slope. In particular the quotient
\((\partial_a z_j)/(\partial_a X_j)\) on a nonzero minor uses only
derivatives of previously recovered entries.

For the commutator \(W=[\partial_1,\partial_2]\), the inclusion
\(D_i f\in\Emeas{i}\)
and \eqref{eq:ch16-horizontal} give for every \(f\in\Emeas{i}\)
\[
 \begin{aligned}
 Wf&=(WX_i)D_i f+
 \big((\partial_2X_i)(\partial_1X_i)
       -(\partial_1X_i)(\partial_2X_i)\big)D_i^2 f\\
   &=(WX_i)D_i f .
 \end{aligned}
\]
This uses no classical mixed derivative of a phase function.
The derivation \(W\) kills \(s\), hence fixes the initial line. When the
incoming line is fixed, incidence makes the variation of its mark
parallel to that line. At a selection \(Wz_i=g_i WX_i\), so this variation
is tangent and transversality forces \(W P_i=0\). The displayed identity
then kills the entire individual field, fixing the slope and reflected
line. At an omission \(W\) kills the preceding generators and their
relative algebraic closure by separability. This fixes the first data
also at repeated visits. Induction kills \(\Hmeas_0\) and every
\(\Emeas{i}\), hence \(\Hmeas\).

The homomorphism
\[
 f\longmapsto\sum_{\alpha\in\mathbb N^2}
      (\partial^\alpha f)t^\alpha/\alpha!
\]
intertwines these derivations with formal differentiation and sends
\(s\) to \(s+t\). At every hit the two actual contact equations give
\(dz_j=g_j\,dX_j\) on the series. Complete the centered \(X_j\) to
formal coordinates by one phase variable using a nonzero minor. The
other partial of the height vanishes, so in characteristic zero the
height is univariate with derivative \(g_j\). Incidence, reflection
and oriented closure persist. Transversality identifies each hit with
the unique implicit intersection.
\end{proof}

For \(m=1\) we may now pass to Lemma~\ref{lem:ch20-real-taylor}
for a real center, or to \S\ref{subsec:ch19-subpieces}
and \S\ref{subsec:ch20-actual-two-jets} to keep the original two-jets almost
everywhere.

\subsection{Separate lifts}

From here through the proof of Proposition~\ref{prop:ch17-prefix-bits}
in \S\ref{subsec:ch19-flips} assume \(m\ge2\). Write
\[
 \mathcal R_i=\operatorname{Der}_{\Jmeas{i}}(\Emeas{i},\Emeas{i})
\]
and let \(\mathcal D_i\) be the \(\Emeas{i}\)-linear Lie space generated
by the \(D_{ia}\) and all of \(\mathcal R_i\). An individual derivation
is vertical if it kills \(X_i\). The \emph{extra part} of a derivation
\(W\) of \(\Hmeas\) at \(i\) is
\(W|_{\Emeas{i}}-\sum_a(WX_{ia})D_{ia}\).

\begin{lemma}\label{lem:ch16-lifts}
Each vertical \(P\in\mathcal D_i\) has a unique lift \(P^\uparrow\)
fixing \(s\), with extra part \(P\) at \(i\) and zero at all other
selections. For \(C_{iac}=[D_{ia},D_{ic}]\) one has
\begin{equation}\label{eq:ch16-separate}
 n_j\cdot C_{iac}^\uparrow P_j=0\qquad\text{at every site }j .
\end{equation}
The span \(\mathfrak l\) of all lifts and horizontals over \(\Hmeas\)
is closed under brackets.
\end{lemma}

\begin{proof}
Uniqueness follows by tracing a derivation fixing \(s\) with zero
extras along the path. At a selection, incidence and contact fix the
position from the incoming line, and \eqref{eq:ch16-horizontal} then
fixes the individual field. At omissions the same conclusion follows
from Proposition~\ref{prop:ch16-first-data-deriv}.
For \(R\in\mathcal R_i\), \eqref{eq:ch16-tensor} gives a lift killing
\(\Hmeas_0\) and all other individual fields. It fixes all first data.

The commutator \(C_{iac}\) kills \(X_i,z_i\) by symmetry of the measured
Hessian. Its proposed lift is determined successively by transverse
contact for the selected position changes, by the extra rule on the
individual entries and by differentiation of the preceding explicit
formulas at omissions. What remains is to check that it respects all
relations and satisfies contact at omitted sites.

Fix one scalar polynomial relation in \(s\) and finitely many selected
\(\Jmeas{j}\) entries. Its differential row at the first point applied
to differences between two phases is \(O(|s-t|^2)\) by Taylor expansion.
An omitted contact row \(n_j\cdot dP_j\) has the same property by the
\(C^2\) wall and the smooth formulas in preceding entries. After
localizing branches and bounds on countably many pieces, we write
\(f_j\) for the finite column of individual entries needed at selection
\(j\), including coordinates and height. The substitutions are
\[
 \begin{aligned}
 \delta f_j&=f'_j\delta X_j+R_j,\\
 \delta X_j&=B_{j0}\delta s+
       \sum_{k<j} B_{jk}\delta f_k+O(|s-t|^2).
 \end{aligned}
\]
Only selections occur in the sum. The second expansion follows by
transverse intersection with a \(C^2\) graph in the incoming line.
Its coefficients use the slope and earlier smooth formulas, hence
belong to \(\Hmeas_0\).

The final coefficient of \(\delta s\) vanishes by actual differentiation.
In the row multiplying \(R_i\), each substitution path has strictly
increasing indices. Its coefficient \(A_i\) therefore lies over
\(\Hmeas_0(\Emeas{j}:j>i)\). Expansion of the entries in a basis of
their span over \(\Jmeas{i}\) gives \(A_i=C_i b_i\), with the columns
of \(C_i\) independent over \(\Emeas{i}\) by disjointness. To see
which derivatives survive this projection, we expand \(f'_i\) in an
individual basis beginning with \(1\). For each nonconstant basis
element with matrix coefficient \(Q\), its coefficient in the zero
horizontal row is \(A_i Q\,DX_i\). The earlier factors in
\(DX_i\) contain no individual derivatives from \(i\), and each path
visits \(i\) at most once. Disjointness therefore gives \(A_i Q\,DX_i=0\).
A right inverse and basis independence imply \(b_iQ=0\). Thus
\(b_i f'_i\) is over \(\Jmeas{i}\).

The substituted row is precisely \eqref{eq:ch15-proj-gap}. Its value
on the proposed lift is \(A_i C_{iac}f_i=0\) by
Lemma~\ref{lem:ch15-projected-gap}. All polynomial relations are
respected and \eqref{eq:ch16-separate} holds. Separability extends
the derivation to \(\Hmeas_0\), and the balanced product rule with
the prescribed extras extends it to \(\Hmeas\).

If \(W,D\) have zero extras at \(l\), the extra of their bracket there is
\begin{equation}\label{eq:ch16-bracket}
 \sum_{a,c}(WX_{la})(DX_{lc})C_{lac}.
\end{equation}
This follows by Leibniz. The individual vertical space is spanned by
\(\mathcal R_i\) and brackets of length at least two of the generators.
All these kill the coordinates, which detect the remaining first-order
coefficients. By Jacobi the outer factor may be taken to be a generator.

We prove by induction on bracket length that any prescribed bracket
can be realized at \(i\) without leaving extras at any other site.
A horizontal with constant \(X_i\) change realizes a coordinate
generator. For an inner vertical bracket or generator, a horizontal
correction of its lift killing \(X_i\) ensures that the restriction is
the fixed individual derivation. Bracketing this lift with the horizontal
for a constant coordinate direction or with \(R^\uparrow\) produces the
desired extra at \(i\). Elsewhere only \eqref{eq:ch16-bracket} occurs.
The separate commutator lifts remove these terms, and a final horizontal
correction fixes \(s\). This completes the induction.

For two general elements of the span, the part of their bracket left
after removing the horizontal action on each individual field consists,
by Leibniz, of vertical brackets, brackets with coordinate generators,
\eqref{eq:ch16-bracket} and derivatives of coefficients times vertical
elements. Once their lifts and the horizontal prescribed by the action
on \(s\) are subtracted, uniqueness kills the remainder.
\end{proof}

Write \(\mathfrak l^{(i)}\) for the span of the horizontals and the
lifts at \(i\), called changes of type \(i\). Closure under brackets
has been asserted for the whole \(\mathfrak l\). Independence of fixed
individual derivations persists under scalar extension by evaluation
on finite lists. A fixed lift \(P^\uparrow\) leaves earlier entries
unchanged. If \(Pz_i=0\) it fixes \(X_i\) and restricts to \(P\).
A horizontal \(D\) killing \(X_i\) kills \(\Emeas{i}\), so the bracket
with this lift vanishes there. For general \(P\), first correct its lift
horizontally to kill \(X_i\). Undoing that correction adds a bracket
of horizontals whose extra at \(i\) vanishes by \eqref{eq:ch16-bracket}.
\section{Transport of contacts}\label{sec:contacts}

Unlike the planar construction, separate lifts need not give commuting
phase derivatives. We will instead control the contact equations as
we move the cut along the word.
For \(m\ge2\) and every greedy cut we express the accumulated contact
form of each prefix as a sum of distinct selected forms. At an omission
we first show that the omitted form on each type is determined by the
selected form of that type (\S\ref{sec:selection}). We then compute
the multiplier, which changes exactly the participating coefficients
from \(0\) to \(1\) or from \(1\) to \(0\) (\S\ref{sec:coefficients}).

\subsection{Primitives and full pairs}
On \(\mathfrak l\) put
\[
 \alpha_j=n_j\cdot dP_j,\qquad \tau_j=2\gamma_j\alpha_j .
\]
These forms vanish on horizontals and on separate commutator lifts by
\eqref{eq:ch16-separate}. At a selection \(i\), \(\alpha_i\) vanishes
on every other type. For a change \(W\) satisfying contact at \(j\),
that is, \(\alpha_j(W)=0\), write
\(A_j(W)=Wn_j-S_j W P_j\). Symmetry of \(S_j\) gives
\[
 d\alpha_j(W,D)=A_j(W)\cdot DP_j\qquad(D\in\mathfrak h).
\]
Exterior differentiation here uses the derivation and bracket rules on
\(\mathfrak l\).

Write \(\xi_K\) for the line tuple at a cut \(K\), and identify the
tangent space there with \(\mathfrak h\) by the horizontal differential
of \(\xi_K\). Denote the common symplectic form on \(\mathfrak h\) by
\(\omega\), and the pullback of \(\wsec\) to \(\mathfrak l\) at \(K\)
by \(\omega_K\). The pencils \(\Lambda_j=\ker DX_j\) are Lagrangian.
At reflection the outgoing primitive \(-u_j\cdot dP_j\) minus the incoming
one equals \(\tau_j\). A change of foot adds an exact differential.
Thus on \(\mathfrak l\)
\begin{equation}\label{eq:ch17-primitive}
 \omega_K-\omega_{\rm start}=\sum_{j<K}d\tau_j,\qquad
 \sum_{j=1}^q\tau_j=0 .
\end{equation}
For the second identity differentiate
\(\sum_j u_j\cdot(P_{j+1}-P_j)\). Unit speed and incidence give the
sum of the \(\tau_j\). Horizontals, separate commutator lifts and the
\(R^\uparrow\) for \(R\in\mathcal R_i\) all kill this length. They
generate \(\mathfrak l\) by combinations and brackets, by the proof of
Lemma~\ref{lem:ch16-lifts}. This argument requires no inference of
constancy from a derivative on a measurable set.

Fix an omission \(b\), and put \(K_{i,b}=\Lambda_i\cap\Lambda_b\).
Call \(i\) \emph{determined} at \(b\) if
\(\alpha_b=\lambda\alpha_i\) on \(\mathfrak l^{(i)}\) for some
\(\lambda\in\Hmeas\), allowing zero. Later selections have zero
contribution by reconstruction. So do full pairs \(K_{i,b}=0\).
For a full pair we can realize each coordinate derivative at \(i\)
by a horizontal prescribing the corresponding \(X_i\) change while
killing \(X_b\), hence also \(z_b\). The lift \(R^\uparrow\) serves
the same purpose for \(R\in\mathcal R_i\). Taking brackets preserves
both fixed entries at \(b\). At each bracket the extras
\eqref{eq:ch16-bracket} at the
other selections can be removed by separate lifts corrected horizontally
to kill \(X_i,X_b\) simultaneously. These corrections kill \(z_b\) by
\eqref{eq:ch16-separate} and \(\Emeas{i}\) by \eqref{eq:ch16-horizontal}.
This realizes every individual vertical bracket with contact at \(b\).
Its difference from the lift fixing \(s\) is horizontal.

For two cuts abutting \(i,b\) write \(\mathcal P\) for the horizontal
transport differential from the first to the second. In transverse frames
at reference feet depending only on the lines, a nonzero
\(\Delta\in K_{i,b}\) satisfies
\begin{equation}\label{eq:ch17-pencil}
 \mathcal P(-t_i p,p)=(-t_b p',p'),\qquad p,p'\ne0 ,
\end{equation}
where \(t_j=\lambda_{\rm foot}(j)\) is the signed distance to the mark
at \(j=i,b\). A pencil is purely angular at its mark. Both angular
components are nonzero by invertibility of the cuts.

There is a further determination independent of any preceding coefficients.
If \(b\) is the last omission, take an earlier type \(i\), a change
\(W\) of this type fixing \(s\), and cuts \(G=i-\), \(H'=b+\).
The first line is fixed by reconstruction. The second is fixed by oriented
closure and backward transversality through the subsequent selections,
where the extras vanish. For horizontal \(D\), the bracket \([W,D]\)
has only separate commutator extras away from \(i\). They vanish before
\(i\) and after \(b\) because \(WX_j=0\) there. Every lift fixing \(s\)
supported at a selection between the cuts fixes both lines by these
forward and backward arguments. Hence the bracket transports between
the cuts by its horizontal part. Differentiating
\(D\xi_{H'}=\mathcal P D\xi_G\) gives \((W\mathcal P)D\xi_G=0\).

For a deficient pair take the symplectic pairing of the derivative of
\eqref{eq:ch17-pencil} with the original vector, derivative first.
The terms in \(Wp,Wp'\) cancel by skew symmetry, and
\(W\mathcal P=0\) in this case. This gives
\[
 (Wt_b)|p'|^2=(Wt_i)|p|^2,\qquad
 Wt_i=\alpha_i(W)/\gamma_i,\quad Wt_b=-\alpha_b(W)/\gamma_b .
\]
This proves determination, since adding horizontals leaves the forms
unchanged. For an intermediate omission the reversed arc need not consist
of selections. Even a shear \((x,p)\mapsto(x+tp,p)\) fixes the origin
while its derivative in \(t\) paired with the image of \((0,p)\) gives
\(|p|^2\).

\subsection{Prefix coefficients}
The shear example suggests keeping track of the accumulated contact
form all the way up to each intermediate omission. We shall see that
each selected form occurs in this sum with coefficient zero or one.
\begin{proposition}\label{prop:ch17-prefix-bits}
For \(m\ge2\) and every greedy cut of a fixed-rank measured return,
there are coefficients \(a_K(i)\in\{0,1\}\) such that on \(\mathfrak l\)
\begin{equation}\label{eq:ch17-prefix-id}
 \sum_{j<K}\tau_j=\sum_{i\ {\rm selected}}a_K(i)\tau_i .
\end{equation}
The coefficients start at zero and become one at their own selections.
At an omission precisely the types with nonzero contribution change
coefficient. In particular
\(\mathfrak l^{(i)}\cap\ker\tau_i\subseteq\ker\tau_b\) at every omission.
\end{proposition}

The induction is on the prefix. A selection adds its own form. At an omission
\(b\) assume \eqref{eq:ch17-prefix-id} through \(H'=b-\), with no
changes to the coefficients of as yet unselected sites. For a fixed
individual vertical \(P\) at \(i\) define \(Z_i(P)\in\mathfrak h\) by
\[
 \omega(Z_i(P),D)=d\tau_i(P^\uparrow,D),\qquad D\in\mathfrak h .
\]
This rule extends linearly to type \(i\) changes by assigning zero
to horizontals. Write \(F_i,U_i,V_i\) for the spans of these vectors on
all type \(i\)
changes, on those with contact at \(i\), and on the separate commutator
lifts at \(i\), respectively. Then
\begin{equation}\label{eq:ch17-variations}
 V_i\subseteq U_i\subseteq\Lambda_i,\qquad
 \omega(Z_i(W),D)=2\gamma_i A_i(W)\cdot DP_i
 \quad(\alpha_i(W)=0).
\end{equation}
The inclusion follows by testing against \(\Lambda_i\).
Contact at \(i\) tests the extra height \(Pz_i\), up to the nonzero
normalizing factor. Its kernel on vertical changes is spanned by fixed
individual elements of zero height, by elimination over \(\Emeas{i}\).

If \(\alpha_i\) is nonzero on its type then \(U_i\ne0\).
Otherwise every individual contact change obeys the horizontal normal
rule, since \(DP_i\) spans the tangent space. Equivalently, on individual
derivations satisfying \(dz_i=g_i\cdot dX_i\) the slope change is the
Hessian times the base change. Symmetry makes the exterior derivative
of this contact form vanish on its kernel. The kernel would then be
closed under brackets and contain all the generators of \(\mathcal D_i\).
Conversely if all vertical elements kill \(z_i\), their brackets with
the \(D_{ia}\) also kill \(z_i\), so they kill every \(g_{ia}\) and
\(U_i=0\).

For a type \(i\) change fixing \(s\), its line variation in horizontal
coordinates at any established cut \(K\) equals \(a_K(i)Z_i\).
Pair with a horizontal in \eqref{eq:ch17-primitive} and differentiate
\eqref{eq:ch17-prefix-id}. All other selected forms have zero exterior
derivative on that pair by the horizontal normal rule. Nondegeneracy
gives the assertion. A general type change adds its initial horizontal
part at each cut.

In what follows use only selections before \(b\), and put
\[
 e_i=a_{b-}(i),\qquad \rho_i^j=e_i-a_{j-}(i)\quad(i\ne j).
\]
Call two selections crossing if \(\rho_i^j\rho_j^i\ne0\). Then
\begin{equation}\label{eq:ch17-crossing}
 \omega(F_i,F_j)=0 .
\end{equation}
To see this take \(i<j\) and lifts \(P^\uparrow,Q^\uparrow\) of
the respective types. At \(H'\) the left side of the first identity
in \eqref{eq:ch17-primitive} gives
\(e_i e_j\omega(Z_i(P),Z_j(Q))\). On the right, the later lift fixes
the earlier position, normal and incident line. The earlier lift acts
at \(j\) on these data as \(a_{j-}(i)Z_i(P)\) by transversality and
zero extra. All other selected terms vanish by symmetry. The right side
therefore gives \(e_j a_{j-}(i)\omega(Z_i(P),Z_j(Q))\). Subtraction
leaves the factor \(e_j(e_i-a_{j-}(i))\), nonzero since \(a_{i-}(j)=0\).

\subsection{Paired error}

For \(K_{i,b}\ne0\) let \(G_i=i-\) if \(e_i=0\) and \(G_i=i+\) if
\(e_i=1\). The relevant pencil in \eqref{eq:ch17-pencil} runs from \(G_i\)
to \(H'=b-\).
For horizontal \(X,Y\) set
\[
 T_l(X,Y)=\sum_{a,c}(X X_{la})(Y X_{lc})Z_l(C_{lac}).
\]
Here \(X X_{la}\) denotes the action of \(X\) on the coordinate.
Let \(W\) be a change of type \(j\) with \(j=i\) or \(\rho_j^i=0\),
corrected by a horizontal so that \(W\) fixes \(H'\). It then fixes
\(G_i\) as well. With \(z=Z_j(W)\) one has \(WX_l=-\rho_j^l zX_l\)
at every other selection \(l\ne j\)
in the prefix. For \(0\ne\Delta\in K_{i,b}\) we obtain
\begin{equation}\label{eq:ch17-paired-error}
 \begin{aligned}
 &-\sum_{l\notin\{i,j\}}\rho_l^i\rho_j^l\,
       \omega(T_l(z,\Delta),\Delta)\\
 &\hspace{2em}=(1-2e_i)\frac{\alpha_i(W)}{\gamma_i}|p|^2
                    -\frac{\alpha_b(W)}{\gamma_b}|p'|^2 .
 \end{aligned}
\end{equation}

At the fixed cuts \(Wt_i=(1-2e_i)\alpha_i(W)/\gamma_i\) and
\(Wt_b=\alpha_b(W)/\gamma_b\). Pairing the derivative of
\eqref{eq:ch17-pencil} with the pencil, derivative first, gives
\(-(Wt_i)|p|^2\) at entry and \(-(Wt_b)|p'|^2\) at exit.
Their exit minus entry difference is the pairing of
\((W\mathcal P)\Delta\xi_{G_i}\) with \(\Delta\xi_{H'}\).
In fixed line frames
\[
 (W\mathcal P)\Delta\xi_{G_i}
   =[W,\Delta]\xi_{H'}-\mathcal P[W,\Delta]\xi_{G_i}.
\]
Horizontal parts cancel. Extras at \(i,j\) have equal coefficients at
the cuts. For the others \eqref{eq:ch16-bracket} gives the position
factor \(-\rho_j^l\), and transport gives the difference \(\rho_l^i\).
Later selections affect neither cut. This proves
\eqref{eq:ch17-paired-error} also for changes with field coefficients.

The two occurrences of \(\Delta\) in the pairing have a variational
interpretation. With the ends of the segment from \(i\) to \(b\) fixed,
the Hessian of the sum of signed distances in the interior graph
coordinates is block tridiagonal. The mixed derivative on
an edge of direction \(u\) and signed length \(\ell\) is
\[
 -\ell^{-1}\langle\pi_{u^\perp}\delta P,
                         \pi_{u^\perp}\delta Q\rangle ,
\]
where \(P,Q\) are its endpoints and \(\pi_{u^\perp}\) denotes orthogonal
projection. Both tangent projections are isomorphisms by transversality.
Differentiating interior stationarity puts the endpoint-fixing horizontal
variations in the Hessian kernel. Conversely the first two displacements
determine a horizontal variation by joint rank, and the invertible mixed
blocks continue it uniquely by the linearized stationarity equations.

Thus the displacement space at an interior \(l\) is \(DX_l(K_{i,b})\).
On a shortest deficient interval the projection there is injective,
since a zero displacement would fix a shorter pair. In
\eqref{eq:ch17-paired-error} one slot of \(T_l\) uses this displacement
and the pairing uses it again because \(T_l\) takes values in
\(\Lambda_l\). The test remains valid on longer intervals without
injectivity.

For \(j=i\) only crossings enter. A nonzero \(\Delta\in K_{i,b}\)
annihilating every crossing \(V_l\) therefore implies determination,
as does \(K_{i,b}\cap U_i\ne0\) by \eqref{eq:ch17-crossing}.
On contact changes at \(i\) the equation expresses \(\alpha_b\) as a
functional of \(z\in U_i\) vanishing on \(V_i\) by
\eqref{eq:ch16-separate}. At any undetermined site,
\begin{equation}\label{eq:ch17-undetermined}
 K_{i,b}\ne0,\qquad K_{i,b}\cap U_i=0,\qquad V_i\subsetneq U_i .
\end{equation}
On a determined type with nonzero contribution, differentiation of
\(\alpha_b=\lambda\alpha_i\) on a contact change \(W\) of that type
and a horizontal \(D\) gives
\begin{equation}\label{eq:ch17-normal}
 A_b(W)\cdot DP_b=\lambda A_i(W)\cdot DP_i .
\end{equation}
The bracket belongs to the type modulo separate commutator lifts, which
satisfy both contacts. Testing against \(\Lambda_b\) shows
\(U_i\subseteq K_{i,b}\).

\subsection{Reciprocity and terminal tensor}

For a fixed individual vertical \(P\) with
\(\alpha_b(P^\uparrow)=0\), define \(D_i^b(P)\) by
\[
 \omega(D_i^b(P),D)=d\tau_b(P^\uparrow,D)
 \qquad(D\in\mathfrak h).
\]
It belongs to \(\Lambda_b\) by contact. For \(D\in\Lambda_i\) the right
side is \(-\tau_b([P^\uparrow,D])=0\). At \(i\) the bracket has zero
extra by the fixed individual restriction in Section~\ref{sec:lifts}.
Elsewhere use \eqref{eq:ch16-bracket} and \eqref{eq:ch16-separate}.
Thus \(D_i^b(P)\in K_{i,b}\). For two such fixed elements at distinct
selections one has
\begin{equation}\label{eq:ch17-reciprocity}
 \rho_j^i\omega(D_i^b(P),Z_j(Q))
    =\rho_i^j\omega(D_j^b(Q),Z_i(P)).
\end{equation}

By contact and transport of the position at \(b\),
\(d\tau_b(P^\uparrow,Q^\uparrow)\) equals
\[
 e_j\omega(D_i^b(P),Z_j(Q))-e_i\omega(D_j^b(Q),Z_i(P)).
\]
It also equals \(-\tau_b([P^\uparrow,Q^\uparrow])\).
Modulo horizontals and separate commutator lifts the bracket is
\[
 [P^\uparrow,a_{i-}(j)Z_j(Q)]+[a_{j-}(i)Z_i(P),Q^\uparrow].
\]
At \(i\), \(Q^\uparrow-a_{i-}(j)Z_j(Q)\) kills \(\Emeas{i}\).
Bracketing this difference with the fixed individual extra of
\(P^\uparrow\) contributes nothing there. The remaining action is
horizontal there modulo \eqref{eq:ch16-bracket}. At \(j\) interchange
the roles, and elsewhere use \eqref{eq:ch16-bracket}. Evaluating the
last display thus replaces \(e_j,e_i\) by \(a_{i-}(j),a_{j-}(i)\).
Subtraction proves \eqref{eq:ch17-reciprocity}. We extend this identity
linearly only after computing on fixed individual elements.

Set
\[
 \mathcal B_i(X,Y)=\sum_{a,c}(X X_{ia})(Y X_{ic})D_i^b(C_{iac}),
 \qquad U_i^{\rm term}=\operatorname{span}\operatorname{im}\mathcal B_i
       \subseteq K_{i,b}.
\]
Then
\[
 \sum_{\rm cyclic}\omega(\mathcal B_i(X,Y),Z)=0 .
\]
Since all slots factor through \(DX_i\), it suffices to test three
constant coordinate directions at \(i\), realized by horizontals
\(D_a,D_c,D_k\). The summands are
\(-\tau_b([C_{iac}^\uparrow,D_k])\) and cyclic permutations.
At \(i\) their bracket sum has zero extra by Jacobi on the individual
field, since the commutator lifts fix \(X_i\). At other selections only
\eqref{eq:ch16-bracket} occurs, proving the identity. Pairing against
arbitrary \(Z\) gives in particular
\[
 \omega(U_i^{\rm term},X)=\omega(U_i^{\rm term},Y)=0
 \quad\Longrightarrow\quad \mathcal B_i(X,Y)=0 .
\]
\section{Last active selection}\label{sec:selection}

The paired error is the obstruction to determining the contribution
of an omitted contact. If determination fails, a last active selection
will give a pencil on which the error cancels. The difficulty is that
the terms from later selections carry different weights, so control of
the full terminal shape variation is needed.
\subsection{Existence and neighbors}

We retain the incoming cut \(b-\) and the induction hypothesis of
Proposition~\ref{prop:ch17-prefix-bits}. Unless otherwise specified,
all indices below are selections before \(b\).

\begin{lemma}\label{lem:ch18-last-active}
Every selection is determined at \(b\).
\end{lemma}

Call an undetermined selection \(i\) \emph{active} if
\(U_i^{\rm term}\ne0\), and join two active selections when they cross.
For the full image of the terminal shape variation we use the refinement
in~\cite[\S\,6.3]{PWhigher} of the projected argument
in~\cite[Theorem~1]{PWcontact}.

Suppose some \(i\) is undetermined. There is a shortest nested bracket
of individual generators at \(i\) whose lift has nonzero \(\tau_b\).
Indeed the vertical elements are spanned by brackets and
\(\mathcal R_i\), and the latter lifts have all contacts. An outer
factor \(R\in\mathcal R_i\) is impossible. Indeed, the inner element
has its prescribed individual restriction on a horizontal or on a lift
corrected horizontally to kill \(X_i\). This realization satisfies
contact at \(b\) by minimality. Bracketing with \(R^\uparrow\) preserves
that contact,
since \(R^\uparrow\) fixes \(P_b,n_b\). Removing other extras by
\eqref{eq:ch16-bracket} and \eqref{eq:ch16-separate} preserves it too.
By antisymmetry this excludes length two with either factor in
\(\mathcal R_i\). The other brackets of length two have contact by
\eqref{eq:ch16-separate}.

The outer factor is therefore a coordinate generator and the inner
bracket \(P\) is vertical. Its lift has contact at \(b\). We correct
the lift to kill \(X_i\) before bracketing it with a horizontal
realizing the outer coordinate direction. This leaves the pairing of
\(d\tau_b(P^\uparrow,\cdot)\) with horizontals unchanged. Both factors
have contact, so this pairing detects minus the bracket contact, which
is nonzero after removal of the other separate commutators. Thus
\(\Delta=D_i^b(P)\ne0\) lies in \(K_{i,b}\).
By \eqref{eq:ch17-paired-error} some crossing \(l\) satisfies
\(\omega(V_l,\Delta)\ne0\). Reciprocity
\eqref{eq:ch17-reciprocity} with a separate commutator at \(l\) gives
\(U_l^{\rm term}\ne0\). At a determined site of zero contribution,
differentiating on a separate commutator and a horizontal gives zero
terminal image, since the other bracket extras have contact. At a
determined site of nonzero contribution \eqref{eq:ch17-normal} puts
\(V_l\) in \(\Lambda_b\), precluding this pairing. Thus \(l\) is active.

For active \(i\) and \(\Delta\in U_i^{\rm term}\) we have
\begin{equation}\label{eq:ch18-neighbor}
 \rho_l^i\omega(V_l,\Delta)\ne0
 \quad\Longrightarrow\quad l\text{ is an active neighbor of }i .
\end{equation}
In fact linear extension of \eqref{eq:ch17-reciprocity} on the fixed
commutators gives \(\rho_i^l\ne0\) and a nonzero terminal image at \(l\).
The two determination tests just given apply. Every active \(i\) has
a neighbor, since otherwise any nonzero \(\Delta\in U_i^{\rm term}\)
would give determination by \eqref{eq:ch17-paired-error}.

\subsection{Orthogonality}

Let \(M\) be the determined selections with nonzero contribution at
\(b\), and set \(U=\sum_{l\in M}U_l\subseteq\Lambda_b\).
For \(l\in M\), \eqref{eq:ch17-normal} gives on fixed contact elements
\(D_l^b(P)=\mu_l Z_l(P)\), where
\(\mu_l=\gamma_b\lambda_l/\gamma_l\ne0\) if
\(\alpha_b=\lambda_l\alpha_l\) on that type. For every undetermined
\(i\) we claim
\begin{equation}\label{eq:ch18-orthogonal}
 \rho_i^l\ne0\quad(l\in M),\qquad \omega(U,V_i)=0 .
\end{equation}

For \(l\in M\), \eqref{eq:ch17-variations} and the nonvanishing
criterion there give a fixed vertical contact element with
\(\delta=Z_l(P)\ne0\). Its lift has contact at \(b\). In
\eqref{eq:ch17-reciprocity} with a separate commutator at any \(h\ne l\),
the terminal vector at \(h\) and \(\delta\) both lie in \(\Lambda_b\),
so
\[
 \rho_h^l\omega(\delta,V_h)=0 .
\]
If \(\rho_i^l=0\), use \eqref{eq:ch17-paired-error} at \(l\) with
\(\Delta=\delta\) and a change of type \(i\) having nonzero
\(\alpha_b\), corrected to fix \(b-\). Every error term vanishes by
the displayed pairing. The input contact at \(l\) vanishes as well,
contrary to \(|p'|^2>0\). Thus \(\rho_i^l\ne0\). Taking all fixed
contact elements at \(l\) in the same pairing proves
\eqref{eq:ch18-orthogonal}.

\subsection{Shape variation}

For any derivation \(R:\Hmeas\to\Hmeas\) killing \(\Hmeas_0\) define
\(A_R^j:\mathfrak h\to\mathfrak h\) by
\[
 \omega(A_R^j X,Y)=2\gamma_j\big((RS_j)XP_j\big)\cdot YP_j .
\]
Here \(S_j\) is the symmetric ambient matrix, extended by zero on
\(n_j\). We prove
\begin{equation}\label{eq:ch18-shape-image}
 \operatorname{im} A_R^b\subseteq U .
\end{equation}

First let \(R=R_i^\uparrow\), \(R_i\in\mathcal R_i\). For a horizontal
\(X\), the bracket \([R,X]\) is of type \(i\) with extra
\(\sum_a(X X_{ia})[R_i,D_{ia}]\). It satisfies every contact, since
\(R\) fixes positions and normals. Applying \(R\) to the horizontal rule
for the normal gives
\begin{equation}\label{eq:ch18-normal}
 [R,X]n_j-S_j[R,X]P_j=(RS_j)XP_j .
\end{equation}
When a horizontal realizes a constant coordinate direction at \(i\),
the separate lift of the corresponding fixed element \([R_i,D_{ia}]\)
differs from this bracket by a horizontal and so satisfies all contacts.
By linear extension from these elements, \(A_R^i X,A_R^b X\) are
respectively the \(Z_i,D_i^b\) values of the extra displayed above.
A selection later than \(b\) gives zero at \(b\). For a determined
selection the terminal value is zero or a multiple of \(A_R^i X\)
in \(U_i\), proving \eqref{eq:ch18-shape-image} in these cases.

For undetermined \(i\), suppose \(A_R^i X=0\). Then \(A_R^b X\)
belongs to \(K_{i,b}\) and pairs to zero with every crossing \(V_h\)
by \eqref{eq:ch17-reciprocity}. If nonzero it would give determination
by \eqref{eq:ch17-paired-error}. We have proved
\(\ker A_R^i\subseteq\ker A_R^b\). The form
\((X,Y)\mapsto\omega(A_R^j X,Y)\) is symmetric. Hence the image is
the symplectic orthogonal of the kernel, by inclusion and dimension.
It follows that
\[
 \operatorname{im} A_R^b\subseteq\operatorname{im} A_R^i\subseteq U_i,
 \qquad \operatorname{im} A_R^b\subseteq K_{i,b}.
\]
Their intersection is zero by \eqref{eq:ch17-undetermined}.

For general \(R\) write the entries of \(S_b\) as rational expressions
over \(\Hmeas_0\) in finitely many individual entries. At each selection
only finitely many elements of a transcendence basis of
\(\Emeas{i}/\Jmeas{i}\) are needed to make the listed entries algebraic.
Match the derivatives on those basis elements by an \(\Hmeas\)-linear
combination of the separate lifts of basis derivations, extended by
separability. The other lifts kill that field. This matches \(RS_b\)
and proves \eqref{eq:ch18-shape-image} without a finiteness assumption
on the extension.

\subsection{Angular differentiation}

We claim
\begin{equation}\label{eq:ch18-angular}
 \sum_h\mathcal B_h(\Delta,X)\in U
 \qquad(\Delta\in\Lambda_b,\ X\in\mathfrak h).
\end{equation}
Later selections may be included with zero tensors. A horizontal
\(\Delta\) fixing \(X_b\) need not kill \(S_b\) under our extensions.

Let \(s_b\) list the entries of \(S_b\). For each polynomial relation
\(\sum_\nu f_\nu s_b^\nu=0\) over \(\Hmeas_0\), one has
\begin{equation}\label{eq:ch18-fiber}
 \sum_\nu(\Delta f_\nu)s_b^\nu=0 .
\end{equation}
Indeed, in \(C^1\) phase coordinates \((X_b,\theta)\) with \(\theta\)
an incident angular chart, the actual matrix depends only on \(X_b\).
On pieces where the finitely many coefficients have \(C^1\)
representatives, the relation holds for almost every fixed \(X_b\)
almost everywhere on the corresponding angular section. At its density
points we can differentiate the coefficients in \(\theta\) while
holding the matrix constant. Fubini
gives the angular identities almost everywhere on the piece. The
horizontal derivatives on the coefficients are actual, and
\(\Delta X_b=0\), proving \eqref{eq:ch18-fiber} for this relation.

Apply \(\Delta\) as a field derivation to the original polynomial
relation and subtract \eqref{eq:ch18-fiber}. It follows that the
assignment \(s_b\mapsto\Delta s_b\), with zero action on \(\Hmeas_0\),
respects every polynomial relation as a derivation. After passage to
fractions it extends from \(\Hmeas_0(s_b)\) to \(\Hmeas\) by a
transcendence basis and separability. This gives an \(R\) as in
\eqref{eq:ch18-shape-image} with \(RS_b=\Delta S_b\).
Only the coefficients were differentiated on the angular fibers.
The continuous curvature itself required no measured derivative.

By \eqref{eq:ch16-bracket}, \([\Delta,X]\) is a horizontal plus the
separate commutator combinations at the selections. It has contact at
\(b\). Since \(\Delta P_b=\Delta n_b=0\), differentiating the normal
rule as in \eqref{eq:ch18-normal} gives
\[
 [\Delta,X]n_b-S_b[\Delta,X]P_b=(\Delta S_b)XP_b .
\]
Pairing with \(2\gamma_b YP_b\) gives on the left the pairing of
\(\sum_h\mathcal B_h(\Delta,X)\) with \(Y\), and on the right that of
\(A_R^b X\) with \(Y\). Nondegeneracy and \eqref{eq:ch18-shape-image}
prove \eqref{eq:ch18-angular}.

\subsection{Cancellation}

If determination fails, let \(i\) be the last active selection. Its
active neighbor from \eqref{eq:ch18-neighbor} is earlier, so \(e_i=1\).
In particular \(\rho_i^h=1\) for every earlier \(h\). Activity gives
a separate commutator \(P\) at \(i\) with
\[
 0\ne\Delta=D_i^b(P)\in U_i^{\rm term},\qquad v=Z_i(P)\in V_i .
\]
In \eqref{eq:ch17-paired-error} take \(j=i\) and let \(W\) be
any change of type \(i\) corrected to fix \(H'\). Set
\(z=Z_i(W)\). Reciprocity \eqref{eq:ch17-reciprocity} interchanges
the two slots and skew symmetry changes the sign. The whole error is
\begin{equation}\label{eq:ch18-cancel}
 \begin{aligned}
 -\sum_{h\ne i}\rho_h^i\rho_i^h\,\omega(T_h(z,\Delta),\Delta)
 &=\sum_{h\ne i}(\rho_i^h)^2\omega(\mathcal B_h(z,\Delta),v)\\
 &=\omega\left(\sum_h\mathcal B_h(z,\Delta),v\right)=0 .
 \end{aligned}
\end{equation}
The term \(h=i\) pairs inside \(\Lambda_i\). For later \(h\) an
undetermined site has zero tensor by the choice of \(i\). A determined
site of zero contribution has zero tensor by differentiation, while
at every other determined site \eqref{eq:ch17-normal} puts the entire
image in \(U_h\subseteq U\). All these terms pair to zero by
\eqref{eq:ch18-orthogonal}, regardless of their weights.
The final equality follows by alternation from
\eqref{eq:ch18-angular} and \eqref{eq:ch18-orthogonal}.
Substitution of \eqref{eq:ch18-cancel} in \eqref{eq:ch17-paired-error}
shows that on the chosen pencil the weighted sum in the paired error
vanishes, although individual transport derivatives may be nonzero.
Hence \(i\)
is determined, a contradiction. This proves Lemma~\ref{lem:ch18-last-active}.
\section{Determined coefficients}\label{sec:coefficients}

Determination tells us that on each contributing type the new contact
form is proportional to a selected one. The size and sign of the
multiplier still matter. We need to know whether several contributions
at the same visit can be accounted for by reversing the corresponding
coefficients simultaneously.
\subsection{Multiplier and simultaneous flips}\label{subsec:ch19-flips}
For each contributing type \(i\) we construct a horizontal derivation
\(\Delta\in K_{i,b}\) with \(\Delta\lambda=0\); its angular components
determine the multiplier.
\begin{proof}[Completion of the proof of
Proposition~\ref{prop:ch17-prefix-bits}]
By Lemma~\ref{lem:ch18-last-active} every type is determined. Let
\(M\) be the set of types with nonzero contribution at \(b\). Fix
\(i\in M\) and write on this type
\[
 \alpha_b=\lambda\alpha_i,\qquad \sigma=1-2e_i .
\]
There is a fixed vertical contact element at \(i\) whose lift has
nonzero extra normal \(a\), by \eqref{eq:ch17-variations}. A horizontal
correction to the lift gives \(W\) fixing \(G_i\) and \(H'=b-\)
as in \eqref{eq:ch17-paired-error}. Contact and transversality fix
\(P_i,P_b\). The original lift already fixed \(P_i\), so the correction
kills \(X_i\) and all of \(\Emeas{i}\). In particular \(W\) acts there
by the fixed individual derivation. Set
\[
 a=Wn_i,\qquad a'=Wn_b,\qquad a_0=a'/\lambda .
\]
Equation \eqref{eq:ch17-normal} gives \(a_0\cdot DP_b=a\cdot DP_i\).

For \(\Delta=-Z_i(W)/(2\gamma_i)\in K_{i,b}\), let \(v,w\) denote
the directions at \(G_i,H'\). The angular components in
\eqref{eq:ch17-pencil} are
\[
 p=a-\frac{a\cdot v}{n_i\cdot v}n_i,\qquad
 p'=a_0-\frac{a_0\cdot w}{n_b\cdot w}n_b .
\]
In fact these perpendicular vectors give the required pencil pairings
\(-a\cdot DP_i=-a_0\cdot DP_b\) with all horizontals. For this
\(\Delta\) and \(j=i\) every crossing error in
\eqref{eq:ch17-paired-error} is zero by \eqref{eq:ch17-crossing}.
Evaluating on a change of type \(i\) on which \(\alpha_i\ne0\) now gives
\begin{equation}\label{eq:ch19-multiplier}
 \lambda=\sigma\frac{\gamma_b}{\gamma_i}\frac{|p|^2}{|p'|^2}.
\end{equation}

The horizontal \(\Delta\) fixes both positions and normals.
We differentiate \(\alpha_b=\lambda\alpha_i\) on the pair consisting of
\(\Delta\) and the change just used. Both exterior derivatives vanish
on this pair, since \(\Delta P=\Delta n=0\) at each endpoint. The
bracket belongs to the type modulo separate commutators with both
contacts. Thus \((\Delta\lambda)\alpha_i\) vanishes on that change,
giving \(\Delta\lambda=0\). Also \(\Delta a=0\) since the entries of
\(a\) lie in \(\Emeas{i}\).

At every other selection \(j\) before \(b\),
\(WX_j=-\rho_i^j Z_i(W)X_j\) is proportional to \(\Delta X_j\).
The extras of \([\Delta,W]\) there vanish by alternation in
\eqref{eq:ch16-bracket}. At \(i\) the bracket kills \(\Emeas{i}\)
since \(W\) preserves that field. The remaining lifts, at later
selections, fix the first data of \(b\). The horizontal part of the
bracket therefore kills \(P_b\), since both factors do, and hence
kills \(n_b\). We obtain
\(\Delta a'=[\Delta,W]n_b=0\), so \(\Delta a_0=0\).

Let \(x,y\) be the projections of \(v,w\) onto the tangent spaces at
\(i,b\). Then \(\Delta x=a,\ \Delta y=a_0\), which suggests considering
the two quantities
\[
 \begin{aligned}
 h&=|a|^2\gamma_i^2+(a\cdot x)^2=\gamma_i^2|p|^2,\\
 h'&=|a_0|^2\gamma_b^2+(a_0\cdot y)^2=\gamma_b^2|p'|^2 .
 \end{aligned}
\]
Both are positive. Differentiating \(\gamma_i^2=1-|x|^2\) gives
\(\Delta h=-2|a|^2(x\cdot a)+2(a\cdot x)|a|^2=0\), and the second
sphere equation gives \(\Delta h'=0\). With \(t=\gamma_b/\gamma_i>0\),
\eqref{eq:ch19-multiplier} reads \(\lambda=\sigma t^3h/h'\).
Hence \(\Delta t=0\). Differentiating
\(\gamma_b^2=t^2\gamma_i^2\) once and twice gives
\[
 a_0\cdot y=t^2 a\cdot x,\qquad |a_0|^2=t^2|a|^2 .
\]
Consequently \(h'=t^4h\) and \(\lambda=\sigma/t\).

Thus \(\tau_b=(1-2e_i)\tau_i\) on each type \(i\in M\).
On types indexed outside \(M\) the contribution vanishes. Since the
types span \(\mathfrak l\) and selected forms vanish on the other types,
the simultaneous update for arbitrary \(M\) is
\begin{equation}\label{eq:ch19-flips}
 \tau_b=\sum_{i\in M}(1-2e_i)\tau_i,\qquad
 a_{b+}(i)=
 \begin{cases}
  1-e_i,&i\in M,\\
  e_i,&i\notin M .
 \end{cases}
\end{equation}
This advances \eqref{eq:ch17-prefix-id}. The nonzero coefficients of
each selected form in successive contacts alternate, beginning with
\(+1\) at the selection.
\end{proof}

\subsection{Positive subpieces}\label{subsec:ch19-subpieces}

To keep the original centers in Proposition~\ref{prop:ch20-actual-two-jets}
we need derivations on functions modulo null sets. For
Theorem~\ref{thm:ch20-formal-integration} alone we may pass directly to
\S\ref{sec:integration}.

A bar over a ring of Section~\ref{sec:separation} will denote the
corresponding functions on the entire localized phase piece, with
the same countable phase partitions. These rings contain every measurable
indicator and every supported reciprocal, set equal to zero on the zero
set. Derivations kill idempotents by differentiating their squares.
They therefore respect restriction and descend to each ultrafilter germ.
Equality in all germs is equality almost everywhere.

\begin{proposition}\label{prop:ch19-simultaneous}
For \(m\ge1\) the horizontal extensions can be made on the rings
modulo null sets. For \(m=1\) they commute. For \(m\ge2\) the separate
lifts together with the horizontals give a Lie module on these rings.
In this latter case, for each greedy cut a finite
measurable partition modulo null sets suffices for
\eqref{eq:ch17-prefix-id} and \eqref{eq:ch19-flips} to hold on each
cell for every change in this module, with equality modulo null sets
for each change.
\end{proposition}

\begin{proof}
The difficulty in extending an actual individual partial from
\(\overline{\mathcal J}_i\) to \(\overline{\mathcal E}_i\) is that
the least degree of an algebraic relation can drop on restriction.
We therefore work on pieces on which no further drop is possible.
Unions of chains give a maximal extension into
\(\overline{\mathcal E}_i\) on a subring containing
\(\overline{\mathcal J}_i\) and closed under supported reciprocals.
For \(u\in\overline{\mathcal E}_i\) the essential union argument of
Section~\ref{sec:separation} first exhausts, up to a null set, the
region admitting a monic relation of degree one over this subring
by countably many disjoint pieces. We proceed in increasing degree
on the remainder. On each piece the chosen relation now has least
degree on every positive subpiece. In characteristic zero its
polynomial derivative at \(u\) is therefore invertible there.

Implicit differentiation prescribes the derivative of \(u\) on these
pieces. Giving it value zero on the residual set completes a countable
pasting in the target ring. Division by the chosen monic polynomial shows
compatibility with every relation on the piece. A nonzero remainder
could be made monic on a positive restriction using the supported inverse
of its leading coefficient. The same restriction excludes any nontrivial
relation on the residual set. Leibniz now extends the derivation to
polynomials in \(u\), and the quotient rule on supports extends it to
reciprocals. Maximality gives the full ring. We retain one such
extension per coordinate and in higher rank include all global
individual derivations killing \(\overline{\mathcal J}_i\).

At each prefix we define \(\overline{\mathcal H}_0,\overline{\mathcal H}\)
by membership in the corresponding fields at every ultrafilter.
The germ images exhaust these fields for different reasons. In the
first ring a germ satisfies, on a filter member, a polynomial equation
over the generators with nonzero separant after denominators are
cleared. Extension by zero off this member gives the desired lift.
In the second ring supported reciprocals lift the entries of a finite
rational expression. Conversely each member admits a finite cover
modulo null sets by such descriptions. Otherwise the complements of
their validity sets have the finite intersection property and extend
to an ultrafilter contradicting membership. Thus the actual derivatives
on \(\overline{\mathcal H}_0\) exist piecewise and take values in
\(\overline{\mathcal H}\) by Proposition~\ref{prop:ch16-first-data-deriv}.

On these finite expressions \eqref{eq:ch16-horizontal} defines the
horizontal action. Consistency and Leibniz hold in every germ, hence
modulo null sets. In the plane Lemma~\ref{lem:ch16-scalar-commute}
also gives commutation in every germ.

For \(m\ge2\) the successive transverse equations and the extra rule
determine a separate commutator lift at the selections. At an omission
we differentiate the simple local equations over preceding generators.
Thus differentiation on the first ring is implicit, while on the
second it is rational. In every germ these are precisely the lifts of
Lemma~\ref{lem:ch16-lifts}. A global derivation killing
\(\overline{\mathcal J}_i\) has its lift fixing
\(\overline{\mathcal H}_0\). The bracket construction gives the remaining
lifts, using horizontal corrections on the finite partition by invertible
position minors. This produces a Lie module whose germ images lie in
the spaces used above. Surjectivity onto all germ derivations is
unnecessary.

There are only finitely many histories of coefficients and sets of
flips. The obstruction to any one history is the essential union of
the sets on which one of its identities fails for some module element.
These identities include the individual type restrictions of
\eqref{eq:ch19-flips}.
Each union is realized modulo null sets by a countable subfamily.
If the intersection over all histories had positive measure, a positive
restriction would admit a fixed witness of failure for each history.
An ultrafilter containing that restriction contradicts
Proposition~\ref{prop:ch17-prefix-bits} and its update. We can therefore
partition by the surviving histories. Taking the difference across
\(b\) and restricting to type \(i\) gives the kernel inclusion on each positive
cell. Null exceptional sets may depend on the change tested. The
partitions for all greedy cuts have a common finite refinement.
\end{proof}
\section{Formal integration}\label{sec:integration}

We now have differential relations for all the contacts, including
those omitted in making the selections. We must integrate them in such
a way that each height depends only on its own position coordinates,
while the initial line is still free to vary in every direction.
\begin{theorem}[Formal integration]\label{thm:ch20-formal-integration}
A measured return of Section~\ref{sec:separation} in dimension \(d\ge2\)
gives a real formal identity in all \(2m\) independent initial line
parameters. The graph germs are transverse and realize the successive
reflections, incidence and oriented closure with the prescribed nonzero
flight signs. A strict sign of the signed total on the measured piece
can be retained. Visits to the same wall at coincident positions on
the piece can use one graph germ in common axes.
\end{theorem}

For \(m=1\), Lemma~\ref{lem:ch16-scalar-commute} already gives the
series over \(\Hmeas\). For \(m\ge2\) a common contact section gives
the series over the same field. Both cases use the real specialization
in \S\ref{subsec:ch20-real-taylor}.

\subsection{Parameters and ranks}

Until the real specialization we assume \(m\ge2\). Any finite
list \(W_1,\ldots,W_{n_{\rm par}}\) in \(\mathfrak l\) gives the
homomorphism
\[
 \Phi=\exp(t_1 W_1)\cdots\exp(t_{n_{\rm par}}W_{n_{\rm par}})
       :\Hmeas\longrightarrow\Hmeas[[t]] .
\]
The derivations fix the indeterminates and each exponential preserves
products by Leibniz. Every linear differential relation on
\(\mathfrak l\) pulls back under \(\Phi\). Indeed, differentiation in
\(t_j\) inserts \(W_j\), which we move to the right through the
subsequent factors. Moving \(A\) through the next exponential replaces it by
\(e^{-tW}Ae^{tW}\), whose \(k\)-th Taylor derivative at zero is
\((-1)^k\operatorname{ad}_W^k A\). Thus
\(\partial_{t_j}\Phi f=\Phi(\widetilde W_j f)\) with
\(\widetilde W_j\) a series of derivations in \(\mathfrak l\), and the
relation holds coefficientwise before application of \(\Phi\).

At selection \(i\) let \(d_i\) be the rank of
\(P\mapsto(Pz_i,Pg_i)\) on individual vertical derivations in
\(\mathcal D_i\). If the height row vanishes then \(d_i=0\), since
bracketing with \(D_{ia}\) gives the slope rows. Otherwise choose
\(d_i\) independent rows \(y_i=(z_i,g_{i,A})\) with height first.
Here \(|A|=\dim U_i\), since on the kernel of the height row the
normal and slope changes correspond by an invertible differential,
and \eqref{eq:ch17-variations} detects every normal change. In rank
zero \(y_i\) is empty.

To separate motion of the initial line from extra variations at the
selected sites, we supplement a horizontal basis with lifts of vertical
elements realizing the chosen rank at each \(i\). These lifts fix
\(s\). For \(n_{\rm par}=2m+\sum_i d_i\) we consider the following
\(n_{\rm par}\) entries
\begin{equation}\label{eq:ch20-corrected}
 \Phi s,\qquad \Phi y_i-L_i^0\Phi X_i,\qquad
 L_i^0=(D_{ia}y_i)_a .
\end{equation}
The columns of \(L_i^0\) are held constant outside \(\Phi\). At the
center the corrected rows test just the extra parts. The central
Jacobian is invertible by the chosen diagonal blocks and the horizontal
block detected by \(s\).

The tuple \((\Phi X_i,\Phi z_i,\Phi g_i)\) has rank \(m+d_i\) at the
center. Its rank over the fraction field of the series ring is no
larger, since before pullback the differentials of the remaining
entries on \(\mathfrak l\) are combinations of \(dX_i,dy_i\).
In formal coordinates completing the centered \(\Phi X_i,\Phi y_i\),
every complementary partial of the other entries vanishes. Thus these
entries are series in the indicated \(m+d_i\) variables alone and
define an individual formal submanifold of the first jet space.
Write \(X,z,g\) for its coordinates in the ambient space.

\subsection{Contact sections}

Following the contact construction of~\cite[\S\,8]{PWhigher}, we
restrict \(\eta=dz-g\cdot dX\) to the individual submanifold.
In rank zero the form vanishes by pullback and the unit position minor.
Otherwise the coordinates are \(X,z,g_A\), and we write \(u=|A|\).
On \(\ker\eta\), of dimension \(m+u\), the two-form \(d\eta\) has
rank \(2u\). For the lower bound the \(u\) vertical \(g_A\) changes
pair invertibly with changes of \(X_A\) at fixed \(X_{A^c}\) and
\(dz=g\cdot dX\). For the upper bound the horizontal rules
\[
 dz=g\cdot dX,\qquad dg=\Phi(D_Xg_i)\,dX
\]
give an isotropic \(m\)-plane over the full parameter fraction field.
Here \(D_Xg_i\) denotes the symmetric matrix of individual slope
derivatives, equal to \(\operatorname{Hess} f_i(X_i)\) on a \(C^2\)
graph. The horizontal directions are tangent because the pulled
relations for the dependent differentials have exactly the coefficients
of their formal derivatives
in the independent coordinates, by full row rank. The original
horizontal rules satisfy those relations. In dimension \(m+u\) and
rank \(2r\) an isotropic subspace has dimension at most \(m+u-r\),
so \(r\le u\). The unit coordinate minor makes pullback injective,
hence the larger minors vanish on the individual submanifold itself.

The radical of \(d\eta|_{\ker\eta}\) has rank \(m-u\) and projects
isomorphically to the \(X_{A^c}\) directions. A vector in the radical
with zero such projection has \(dX_A=0\) by the vertical pairings,
then \(dz=0\), then \(dg=0\) by pairing with position lifts. This
central test gives a unit minor. The central radical lies in the
horizontal plane by maximal isotropy.

For a field \(Y\) in the radical, Cartan's formula gives
\(\mathcal L_Y\eta\in(\eta)\). Two such fields bracket to a field
annihilated by \(\eta\) and preserving its span, hence in the radical.
A basis normalized by its projections to the coordinate directions
of \(X_{A^c}\) has vanishing brackets, since their projections vanish.

It remains to prescribe the section on a slice transverse to these
fields. On the slice with \(X_{A^c}\) fixed at the center we take a
quadratic height in \(X_A\) with the prescribed value and slope and
with Hessian given by the \(AA\) block of this matrix at the center.
With \(g_A\) equal to its gradient, the resulting contact section of
the slice has the prescribed horizontal tangent along the free
coordinate directions at the center.

The formal exponentials of the commuting radical fields extend this
section off the slice. The Lie derivative identity preserves contact,
and projection to \(X\) has invertible central differential. We obtain
\(y_i=Y_i(X_i)\)
tangent to the horizontal plane. For \(u=0\) the initial slice is a
point, and for \(u=m\) no flow is needed.

The simultaneous equations \(\Phi y_i=Y_i(\Phi X_i)\) at all
selections have as their central differentials the corrected rows of
\eqref{eq:ch20-corrected}. Formal inversion therefore gives a section
over the independent initial line parameters with central tangent
\(\mathfrak h\). All selected contact forms vanish on the section.
Differencing \eqref{eq:ch17-prefix-id} gives all omitted contacts.
The central position ranks remain \(m\). At each omission the centered
position coordinates \(X_j\) thus extend to formal coordinates.
From \(dz_j=g_j\cdot dX_j\) the height is independent of the
complementary variables and the slope is its gradient. Unit speed,
incidence, specularity and return persist as algebraic identities.
Transversality gives the unique implicit intersection at each step.

\subsection{Real Taylor lemma}\label{subsec:ch20-real-taylor}

For the passage from measured data to real Taylor models
see~\cite[\S\S\,3--4, 8]{WPuniform} and~\cite[\S\S\,4--7]{WPmatched}.
The specialization below, also used in Appendix~\ref{app:order},
combines the differential ranking in~\cite[Lemma~A.2]{PWsmooth}
with the field specialization in~\cite[\S\,8.3]{PWhigher}.

\begin{lemma}[Real Taylor specialization]\label{lem:ch20-real-taylor}
Let \(F\) be an ordered field with finitely many commuting derivations
\(\partial_1,\ldots,\partial_l\). Let \(k\subset\RR\) be a countable
ordered subfield identified in \(F\) with a field of constants, for
instance \(k=\mathbb Q\). For a finite tuple \(f\) in \(F\) put
\[
 E=k(\partial^\alpha f_i:i,\ \alpha\in\mathbb N^l).
\]
Given finitely many strict signs in \(E\), there is a \(k\)-embedding
\(\varphi:E\to\RR\) preserving those signs. The map
\begin{equation}\label{eq:ch20-real-map}
 h\longmapsto\sum_{\alpha\in\mathbb N^l}
        \varphi(\partial^\alpha h)\frac{t^\alpha}{\alpha!}
 \qquad(h\in E)
\end{equation}
is a differential homomorphism into real formal series. It preserves
all autonomous differential equations over \(k\) and the prescribed
strict tests at the new center. No compatibility between the order
and the derivations is assumed.
\end{lemma}

\begin{proof}
Only finitely many algebraic choices will be needed to specialize
the entire array of derivatives. To see this, we order the entries
\(f_{i,\alpha}=\partial^\alpha f_i\) lexicographically by
\((|\alpha|,\alpha,i)\). Each has finitely many predecessors and a
common derivative shift preserves strict order. An entry algebraic
over the preceding field satisfies, after clearing denominators,
an equation over the preceding ring with nonzero separant \(S\).
For every \(\beta\ne0\), differentiation by \(\partial^\beta\)
expresses \(S f_{i,\alpha+\beta}\) as a polynomial in predecessors
of \(f_{i,\alpha+\beta}\). Only a
derivative landing entirely on one copy of the leading entry can
reach that rank.

For each \(i\) the dependent multi-indices are thus upward closed
and have finitely many minimal elements by Dickson's lemma. In fact
an infinite sequence in \(\mathbb N^l\) admits an infinite nondecreasing
subsequence by successive extraction in each coordinate. Thus a finite
initial segment suffices to contain all entries needed for the minimal
equations, their separants and the sign tests. Let \(E_0\) be the
field it generates over \(k\). Beyond this segment every dependent
entry is rational in its predecessors. The remaining entries are
algebraically independent over \(E_0\), as one sees by considering
the last entry of any proposed finite dependence.

The finitely generated field \(E_0\) is a finite separable extension
of a rational function field over \(k\). After clearing denominators
in an equation for a primitive element, we have a finite system
consisting of this equation, the nonvanishing of its separant and
of the denominators, and the desired strict signs. It has a solution
in a real closure of \(F\), hence by real closed field transfer in
\(\RR\) with the given constants in \(k\). Near this solution the
simple root persists and the strict tests continue to hold.
We can therefore choose the transcendence coordinates algebraically
independent over \(k\) in this neighborhood, since only countably
many proper polynomial zero sets are to be avoided. If there are no
such coordinates the root itself suffices. The rational field
isomorphism preserves irreducibility of the primitive equation,
giving the required embedding of \(E_0\).

At each subsequent independent entry the image constructed so far
is countable, so we can choose a real number transcendental over it.
This embeds \(E\). Commutation and the multivariate Leibniz rule give
the differential homomorphism \eqref{eq:ch20-real-map}.
\end{proof}

For polynomial tests alone, localize \(R=k[f_{i,\alpha}]\) and its
subring generated by the finite initial segment at the product of
the minimal separants (empty product \(1\)). Differentiation and the
last-entry argument make the localized ring polynomial in the
independent tail over the localized subring. The Hilbert basis theorem
gives a finite presentation of this subring. Once the presentation
and strict tests have been transferred to \(\RR\), we may set the
free tail to zero. Restriction to \(R\) gives a possibly noninjective map
sufficient for
\eqref{eq:ch20-real-map} on \(R\).

\begin{proof}[Conclusion of the proof of
Theorem~\ref{thm:ch20-formal-integration}]
For \(m=1\) the series come from Lemma~\ref{lem:ch16-scalar-commute},
and for \(m\ge2\) from the common section above. We order the series
fraction field over \(\Hmeas\) by the sign of the leading coefficient
in graded lexicographic order. The ordinary formal partials commute,
so Lemma~\ref{lem:ch20-real-taylor} applies to the finite tuple of
initial and cut line coordinates, marks, slopes, normals, directions
and signed lengths. The signed permutation frames require only rational
constants. We prescribe the signs of the direction charts, incidences,
flight lengths, nonzero position and initial line minors and, when
specified, the total length. These tests hold by their constant terms.

The initial coordinates translate to their new centers plus independent
variables, since their first derivative matrix is the identity and
higher derivatives vanish. The embedding preserves the specified
signs and need not preserve the full ordering.
The contact equations again give real graph germs by coordinate
completion. Equal positions in common axes on a fixed equality piece
remain equal throughout. The common centered
\(X_i\) has a formal right inverse by full rank, so equality of the
heights on it identifies the graph germs. For oriented closure cyclic
reindexing gives at the new center
\begin{equation}\label{eq:ch20-length}
 \Act(0)=\sum_i(u_{i-1}-u_i)\cdot P_i
        =\sum_i u_i\cdot(P_{i+1}-P_i)=\sum_i\ell_i .
\end{equation}
All entries on the right are evaluated at that center.
\end{proof}

\subsection{Actual two-jets}\label{subsec:ch20-actual-two-jets}

The action identity \eqref{eq:ch20-length} holds at the new center
obtained by real specialization in \S\ref{subsec:ch20-real-taylor}.
For a fixed-rank measured return, Proposition~\ref{prop:ch20-actual-two-jets}
retains the original center and the actual two-jets at almost every
phase.

\begin{proposition}\label{prop:ch20-actual-two-jets}
At almost every phase of a fixed-rank measured return the formal
identity of Theorem~\ref{thm:ch20-formal-integration} can be taken
with its original central data and the actual two-jets of every
graph, including omitted and repeated visits.
\end{proposition}

\begin{proof}
The point of passing to the rings of
Proposition~\ref{prop:ch19-simultaneous} is that we can evaluate
countably many coefficients at the same phase. For \(m=1\) the two
endoderivations commute modulo null sets on each entry, so their
Taylor series are defined there. The finitely many optical,
differential, contact and closure identities involve only countably
many coefficients. After choosing representatives we may therefore
discard the union of the null sets of failure, retaining the actual
central values, first derivatives and nonzero minors. At each remaining
phase the series are real and the univariate graph construction
applies. The slope derivative divided by a nonzero position derivative
is the actual second derivative at every occurrence.

For \(m\ge2\) we work on a cell with simultaneous prefix identities.
For each selection, among the minors of the vertical columns
\((Pz_i,Pg_i)\) of the individual module, we choose one of largest
size that is nonzero on a positive subset and restrict to that subset.
All larger minors on each fixed list vanish there modulo null sets. Iteration
on positive remainders and refinement for the finitely many selections
give a countable cover modulo null sets. Where the rank is positive the
height row can be included. On any positive subset where all vertical
elements kill the height, locality and bracketing with the \(D_{ia}\)
force them to kill the slopes too. Thus a nonzero height entry may
be chosen on further positive pieces and its row completed by
elimination. Each chosen minor is a unit on its piece.

On the finite list of horizontals and lifts in \eqref{eq:ch20-corrected}
we solve for each dependent differential. The resulting relation
holds on the whole module, since the larger minors test one further
column at a time. For the ordered exponentials with coefficients in
\(\overline{\mathcal H}\), Leibniz and conjugation apply coefficient
by coefficient.

We now need only the coefficients for this fixed list. They comprise
the pulled contact and rank relations, their evaluations on the
horizontal and pivot columns, the horizontal rules including the
Hessians, and the optical identities. Each coefficient involves
only finitely many brackets and products. Removing the countable
union of exceptional null sets therefore suffices, with the prescribed
central values, derivatives on the chosen columns, minors and strict
signs all retained.

Over the reals at each remaining phase the rank argument and contact
sections now apply. The common section has the original horizontal
tangent, so the central derivatives of the slopes are the actual ones.
Since the position differential is onto at every occurrence, these
derivatives determine the actual graph Hessians there. Equality on
a piece of repeated positions persists by locality and identifies
the germs by the formal right inverse. This construction evaluates
only countably many identities modulo null sets.
\end{proof}
\part{Dynamics}\label{part:dynamics}
\section{The collision section and periodic trajectories}\label{sec:trajectories}

A formal reflection word makes no distinction between a first hit
and a later intersection of the same line with the wall. For billiard
trajectories we must make this distinction at every step. The flux
formula lets us pass from first hits to lines, and suspension along
the intervening flights then carries null sets back to the interior.
\subsection{Flux and first hits}

Let \(\Omega\subset\RR^d\) be bounded and Lipschitz. At differentiability
points \(p\) of \(\Gamma\) let \(\nu(p)\) be the outward unit normal.
The outgoing section consists of pairs \((p,v)\) with \(|v|=1\) and
\(\nu(p)\cdot v<0\). Its finite flux measure is
\[
 d\mu=|\nu(p)\cdot v|\,dS_p\,dS_v .
\]
Orthogonal projection of the velocity hemisphere onto the tangent
unit ball gives \(d\eta=|\nu(p)\cdot v|\,dS_v\). Identifying tangential
vectors and covectors by the induced metric gives the canonical section
volume, the Liouville measure on the open unit coball bundle in
smooth charts. The corresponding measure on oriented lines
\(y+\RR v\), \(y\in v^\perp\), is \(dy\,dS_v\).

\begin{lemma}[Phase volume and flux]\label{lem:ch21-phase-flux}
Up to null sets, first flight and reflection give an invertible
measure-preserving map \(B\) of the outgoing section. Almost every
section and interior state has a trajectory defined in both time
directions, with only finitely many collisions on bounded time intervals.
All hits are transverse at differentiability points and may be required
to avoid any prescribed surface-null set. With \(\ell(p,v)\) the first
flight length, the map
\[
 (p,v,t)\longmapsto(p+tv,v),\qquad 0<t<\ell(p,v),
\]
identifies \(d\mu\,dt\) with \(dx\,dS_v\) in the unit interior phase
space modulo null sets. Regular interior periodic states are obtained
by suspending periodic section states.
\end{lemma}

\begin{proof}[Proof of the first-hit and flux assertions]
For fixed \(v\) the position projection
\(\pi_v p=p-(p\cdot v)v\) has tangential Jacobian
\(|\nu(p)\cdot v|\) almost everywhere on the Lipschitz graphs. The
area formula gives, for nonnegative measurable \(f\),
\[
 \int_\Gamma f(p)|\nu(p)\cdot v|\,dS_p
   =\int_{v^\perp}\sum_{p\in\Gamma\cap(y+\RR v)} f(p)\,dy .
\]
The projection of the exceptional surface set, including the
nondifferentiability points, is null. The same holds for the points
where the Jacobian vanishes. The multiplicity is integrable by finite
surface area, so almost every line has finitely many boundary points,
all transverse. Fubini gives this conclusion in line space. In the
\(C^2\) case the tangent lines also have a countable parametrization
by \(2m-1\) variables, a point and a tangent unit vector, with two
choices of orientation when \(m=1\).

At a transverse differentiability point the graph expansion puts the
two sides of a short line segment on opposite sides of the boundary.
The intersection of a good line with \(\Omega\) is a finite union of
bounded open intervals. Pair their left and right endpoints in the
direction \(v\), keeping each interval separately. This is precisely
the first-hit correspondence. The length is measurable, since inclusion
of an open segment in \(\Omega\) is tested by positive clearance on
countably many compact subsegments with rational endpoints. The area
formula with multiplicities shows that the pairing carries outgoing
flux to incoming flux and has the reverse pairing as inverse.
Reflection preserves flux fiberwise by orthogonality and reversal of
the normal component. This proves the assertion for \(B\) and its
inverse. Removing all finite pullbacks of the bad sets in both
directions excludes every first grazing or exceptional hit.

In \(C^2\) charts the section is locally identified with oriented line
space by transversality. The flux formula also follows from
\(d|Q-P|=\eta_Q\,dQ-\eta_P\,dP\) on successive hits, since the tangential
covector at \(Q\) is unchanged by reflection. Taking the exterior
derivative gives preservation of the canonical form.
\end{proof}

\subsection{Suspension and recurrence}
Positivity of the flight lengths alone does not exclude infinitely
many hits in finite time. Recurrence supplies the needed divergence
of their sum.
\begin{proof}[Completion of the proof of Lemma~\ref{lem:ch21-phase-flux}]
On the invariant section just obtained the roof \(\ell\) is positive.
For every positive integer \(j\), recurrence in finite measure for
\(B\) and \(B^{-1}\) gives infinitely many returns in both directions
for almost every point of \(\{\ell\ge1/j\}\). These sets cover the
section. Thus almost everywhere
\[
 \sum_{k\ge0}\ell(B^k(p,v))=\infty,\qquad
 \sum_{k\ge1}\ell(B^{-k}(p,v))=\infty .
\]
This excludes finite-time accumulation in either direction.

In each component interval the coordinate along the line is distance
from its left endpoint. Integrating first on the interval and then
using the projection formula gives \(dx\,dS_v=d\mu\,dt\) under the
stated map. Exceptional lines contribute zero by Fubini. The previous
hit and elapsed time recover the inverse in the open flight. A positive
time return to an interior state recovers this same pair by reversal.
There must have been at least one hit, and a regular period contains
only finitely many. Thus the section state returns under a positive
iterate of \(B\). Conversely a periodic section orbit suspends with
period the sum of its successive flight lengths. This handles all
possible return times with a countable union over iterates.
\end{proof}

For nonzero speeds the same null sets may be integrated in the radial
variable. Zero velocity itself has zero volume in the full phase
space. We make no dimension assertion for continuations through
grazing or collision accumulation.

\subsection{Smooth order and sharp dimension}
For the smooth result, including multiples of the least period,
see~\cite[Theorem~A]{PWsmooth}.

\begin{proposition}\label{prop:ch21-smooth-dim}
On a bounded \(C^\infty\) table every regular fixed point of \(B^q\)
has finite order of contact with the identity. The regular periodic
sets on the section and in the unit interior phase space lie in
countable unions of smooth hypersurfaces and have Hausdorff dimensions
at most \(2d-3\) and \(2d-2\), respectively. The ball attains both
bounds.
\end{proposition}

\begin{proof}[Proof of the smooth assertions of Theorem~\ref{main:smooth}]
At a regular fixed point the finite itinerary persists nearby.
Transversality controls the two ends of each flight by implicit
solution, and its compact middle has positive clearance. In the chart
of the incident line just before a chosen reflection, the collision
return is conjugate to the composition of the prescribed reflections
on lines. Taylor expansion of the implicit intersections gives precisely
the formal branches of Section~\ref{sec:rays}. If \(B^q-\id\) vanished
to all orders, Theorem~\ref{main:action} would give zero action. At the
center it is \(\sum_i\ell_i>0\), also for repetitions of a shorter
orbit.

In an interior flight chart a fixed time return to an interior endpoint
has a locally constant number of intervening hits. Its projection to
the previous section state is \(B^q\) applied to that projection at the
start. Restricting to fixed initial elapsed time also rules out a time
return flat to all orders.

In each return chart take a displacement component \(g\) and a first
nonzero derivative \(\partial_i\partial^\beta g\) at a zero of \(g\)
coming from a fixed point. The points with that choice lie on the
smooth hypersurface
\[
 \{\partial^\beta g=0,\quad\partial_i\partial^\beta g\ne0\}.
\]
Count charts, components, multi-indices and iterates. The flight map
in Lemma~\ref{lem:ch21-phase-flux} is locally a smooth coordinate map
by transversality, so the suspended hypersurfaces give a countable
smooth cover in the interior as well. Their dimensions are \(2d-3\)
and \(2d-2\).

In the unit ball take an orthonormal pair \(x,t\) and velocity
\(v=-\sin\phi\,x+\cos\phi\,t\), \(0<\phi<\pi/2\), at \(x\).
The next point is \(x+2\sin\phi\,v\). Reflection there keeps \(\phi\)
fixed and sends the frame to
\[
 (\cos(2\phi)x+\sin(2\phi)t,\ -\sin(2\phi)x+\cos(2\phi)t).
\]
At \(\phi=\pi/q\), \(q\ge3\), this rotation has exact order \(q\).
The derivative of the position after \(q\) steps in \(\phi\) at fixed
initial frame is \(2qt\) (in particular \(6t\) for the triangle).
The frame manifold has dimension
\((d-1)+(d-2)=2d-3\), including the two choices of \(t\) above each
point for \(d=2\). Its open-flight suspension has dimension \(2d-2\).
\end{proof}

The least positive uniform bound \(\Nstar(d,q)\), its computability
and the assertion for \(C^{\Nstar(d,q)+1}\) walls are proved in
Theorem~\ref{thm:appA-uniform-order} of Appendix~\ref{app:order}.
Here \(q\) is fixed. Callis~\cite[Theorem~1]{Callis} obtains
agreement with the identity through arbitrarily prescribed finite
orders with the iterate allowed to vary.

\subsection{Exterior rays}
A ray may return to its original oriented line without closing up in
space. In this case the closing flight can have the opposite sign,
so we need a separate check of positivity.
\begin{proposition}\label{prop:ch21-exterior-rays}
For an assigned finite sequence of \(C^\infty\) reflecting pieces,
the rays undergoing at least one transverse reflection with positive
flights between successive hits and returning to their original
oriented line lie in a countable union of smooth hypersurfaces in
oriented line space. In particular they are null there. This holds
also for the union over finite words on a countable atlas of pieces.
\end{proposition}

This is the line condition in Plakhov's invisibility question as
formulated by Glutsyuk
\cite[\S\,5.4, Definition~5.23 in the arXiv text]{GlutsyukFour}.
Escape after the last reflection is unnecessary here. The measure
uses all incident directions. This conclusion gives no estimate for
one prescribed direction. For the related condition that the outgoing
direction be independent of the impact parameter, see the afocal
rigidity result in~\cite[Theorem~1]{WPafocal}.

If grazing contacts are included, delete each one. Specular reflection
there leaves the oriented line unchanged. Combine adjacent positive
flights and discard any initial or final unchanged segment. The remaining
nonempty subsequence consists of transverse contacts with positive
intervening flights and the same exterior line condition. It suffices
to take the finite union over these subsequences.

\begin{proof}
One transverse reflection changes direction. For \(q\ge2\) let
\(u=u_0=u_q\). The final point lies on the initial oriented line, so
the closure signed length is \(u\cdot(P_1-P_q)\), possibly zero, and
at the center
\[
 \sum_{i<q}\ell_i-u\cdot(P_q-P_1)
      =\sum_{i<q}\ell_i(1-u\cdot u_i)>0 .
\]
All terms are nonnegative and the first is positive. Thus
Theorem~\ref{main:action} excludes an identity of Taylor series at
each return. The derivative level sets in the proof of
Proposition~\ref{prop:ch21-smooth-dim} give the asserted cover on
each local branch. Transverse incidence gives a countable choice of
branch neighborhoods in the space of lines and marks.
\end{proof}

\subsection{Signed words and comparison patches}
The argument for a smooth table tested the order of contact at a
single return. For \(C^2\) mirrors we can instead test the signed
length on a set of returns of positive measure. Vanishing flights
require a preliminary cancellation.
\begin{theorem}\label{thm:ch21-contact-nullity}
For \(d\ge2\), on the set of oriented returns of any finite word of
transverse \(C^2\) reflections, the sum of the signed flights, including
closure, vanishes almost everywhere in line space. Individual flights
may vanish. In particular regular periodic states on a
bounded \(C^2\) table are null on the section and in the interior.
\end{theorem}

\begin{proof}
First suppose all flights are nonzero. If the assertion fails,
a positive part has fixed ranks, branches and strict signs
of all flights and their sum, by Section~\ref{sec:separation}.
For \(m\ge2\) Proposition~\ref{prop:ch17-prefix-bits} supplies the
contact identities at every cut. For \(m=1\)
Lemma~\ref{lem:ch16-scalar-commute} gives both independent line parameters.
Either way Theorem~\ref{thm:ch20-formal-integration} yields a real formal
return with nonzero action~\eqref{eq:ch20-length}, contrary to
Theorem~\ref{main:action}.

If a flight vanishes on a positive set, cut just before its first mark,
cyclically if needed. Changes of cut are local diffeomorphisms of line
space. At density points of coincidence the two mark maps have the
same differential, of rank \(m\). Their tangent planes thus agree.
The two reflections cancel there, including their contributions to
\(\sum_i(u_{i-1}-u_i)\cdot P_i\), which equals the signed sum by
cyclic reindexing. Deleting the pair preserves the return and this
sum pointwise. Induction on the word length applies on countably many
branch charts, since an empty word has zero action and a single
transverse reflection cannot return.

In a physical period all flights are positive. A positive-measure
set of returns of any fixed period would therefore contradict the
line-space assertion in some transverse chart. For each fixed period
the regular periodic states form a null set on the section; taking the
countable union over periods preserves nullity, and
Lemma~\ref{lem:ch21-phase-flux} gives nullity in the interior by
suspension.
\end{proof}

In particular the exterior line returns of
Proposition~\ref{prop:ch21-exterior-rays} are null already for \(C^2\)
pieces. The same strict action inequality applies even when the closing
flight has length zero.

\begin{proposition}\label{prop:ch21-comparison-patches}
Let \(\Omega\) be bounded and Lipschitz. Suppose countably many
measurable subsets of \(\Gamma\) lying on \(C^2\) graphs cover
\(\Gamma\) up to a surface-null set. Then regular periodic states are
null on the section and in the interior. In particular the hypothesis
holds when relatively open \(C^{1,1}\) patches cover almost all of
\(\Gamma\).
\end{proposition}

\begin{proof}
At density points where the wall is differentiable along the Lipschitz
parametrization, a comparison defining function vanishes on the agreement
set, so its derivative vanishes and the tangent planes agree. Either unit
normal gives the same reflection; Lemma~\ref{lem:ch21-phase-flux} removes
exceptional hits and their finite pullbacks.

If a fixed iterate has a positive return set, restrict to a positive
subset with fixed comparison graphs and countably many transverse-branch
neighborhoods of lines and marks. By Lemma~\ref{lem:ch21-phase-flux}, the
initial lines have positive measure. The comparison word preserves
positions, velocities and positive flights, including closure. This
contradicts Theorem~\ref{thm:ch21-contact-nullity}, which requires no
first-hit property of nearby comparison rays. Countable union and
suspension yield both nullity statements.

On a relatively open \(C^{1,1}\) graph \(f\), equality of weak mixed
derivatives gives almost everywhere a symmetric derivative \(H(x)\) of
\(\nabla f\); integrating along segments yields
\[
 \begin{aligned}
 \nabla f(x+h)&=\nabla f(x)+H(x)h+o(|h|),\\
 f(x+h)&=f(x)+\nabla f(x)\cdot h+\tfrac12 h^tH(x)h+o(|h|^2).
 \end{aligned}
\]
By Lusin and Egorov on smaller charts, using dense increments over
shrinking radii, the remainders are uniform and \(H\) is continuous on
compact sets of small loss;~\cite{Whitney} extends these jets to
\(C^2\), and exhaustion with the area formula passes to surface measure.
\end{proof}

\subsection{Two consecutive exceptional visits}
The advantage of two consecutive visits is that their positions
determine the line between them. By holding one end of this chord
fixed we can recover regularity of the normal at the other end.
\begin{proposition}\label{prop:adjacent}
Let \(G\) be as in Theorem~\ref{main:null}. On a bounded Lipschitz
table the regular returns with all visits except possibly two consecutive
ones in \(G\) form a null set on the section and in the interior.
In the plane it suffices that on each piece of \(G\) the graph height
and slope admit \(C^1\) representatives, separately.
\end{proposition}

\begin{proof}[Completion of the proof of Theorem~\ref{main:null}]
Suppose there is a positive family at a fixed period \(q\). One
flight cannot close and two require normal incidence, a null set in
each velocity fiber. For \(q\ge3\) number the visits so that only
\(1,2\) may be exceptional, allowing either or both to be in \(G\).
On a positive piece we may fix the comparison graphs at \(3,\ldots,q\)
and the transverse branches as above. In the planar variant reflection
uses the slope representative on the graph of the height representative,
as in~\cite[Corollary~11.2]{WPuniform}. The derivative of the latter
agrees with the former at almost every point of the piece by density.
The forward and reverse intersection maps are locally \(C^1\) inverses
since both lines are transverse there.

\emph{Recovering the two normals.}
Write \(x=X_1,\ y=X_2\) for graph coordinates at the two ends of
the chord. They parametrize a set of positive \(2m\)-dimensional
measure. Indeed, the map from the pair of positions to their oriented
line is locally Lipschitz away from the diagonal, and the lines of
this flight have positive measure by Lemma~\ref{lem:ch21-phase-flux}.
We may work on compact subsets of the return family, with the marks
continuous there by Lusin's theorem, so the sets of pairs are measurable.
Rademacher's theorem, Lusin's theorem and Whitney extension allow us
to restrict the two Lipschitz heights to pieces with \(C^1\)
representatives matching their first derivatives. Here we use uniform
first-order remainders on compact sets of arbitrarily small loss.

Let \(v=(P_2-P_1)/|P_2-P_1|\). The two applications of Fubini below
must leave a positive set of \emph{pairs}. We first discard the
\(x\)'s with null \(y\)-sections and fix \(y=y_0\) with a positive
\(x\)-section. Reflection of \(v(x,y_0)\) at the fixed second normal
followed by the prescribed branches \(3,\ldots,q\) gives a direction
\(u_0\) locally \(C^1\) in \(x\). On this section \(u_0-v\) is the
first normal up to scale. Division by its nonzero graph component
gives a \(C^1\) representative of the first slope. Since that slope
depends only on \(x\), we can retain \emph{all} paired \(y\)'s over
the resulting positive set of \(x\)'s.

Within this restriction we discard the \(y\)'s with null \(x\)-sections
and fix \(x=x_0\) with a positive \(y\)-section. Tracing backwards
from the first reflection through \(q,\ldots,3\) gives \(u_2\), hence
the second normal from \(v-u_2\). This time the slope depends only on
\(y\). Retaining all paired \(x\)'s over these \(y\)'s leaves a positive
set of pairs on which both representatives agree with the slopes.
All local choices use countable charts.

\emph{Symmetry on the measured set.}
With the two \(C^1\) height graphs for intersection and the two \(C^1\)
slope fields \(g_i\) for reflection, the chord and line coordinates
are locally equivalent by transversality. At density
points the derivative of the full return is the identity. For a
reflection at \(P_i\) the difference of the outgoing and incoming
line two-forms is
\[
 \sum_{k=1}^d d(u_{i-1}-u_i)_k\wedge dP_{i,k}
   =-\frac{2\gamma_i}{\sqrt{1+|g_i|^2}}
                  \sum_{a=1}^m dg_{ia}\wedge dX_{ia}.
\]
Indeed one may evaluate both line forms at the mark, and the
differential of the scalar multiplying \((-g_i,1)\) drops out by
contact. This calculation uses only first derivatives. The differences
sum to zero by return. Each term after the second vanishes by symmetry
on a \(C^2\) graph (automatically in one variable). The two remaining
forms involve only \(dx\) and only \(dy\), respectively. Evaluating on
each coordinate factor separately shows that \(Dg_1,Dg_2\) are
symmetric on the piece, almost everywhere.

\emph{Where quadratic remainders are needed.}
A cut just before visit \(1\) ensures that both exceptional sites
are selected, since \((X_1,X_2)\) are joint coordinates. The separation
argument and
Proposition~\ref{prop:ch16-first-data-deriv} apply with \(Dg_i\)
in place of the Hessian at these sites. In particular each pencil
is Lagrangian. In the plane Lemma~\ref{lem:ch16-scalar-commute}
now applies directly, also at the later sites with separate height
and slope representatives. Its proof uses only \(C^1\) first data
and the contact equations on the piece.

For \(m\ge2\) we verify the lift in Lemma~\ref{lem:ch16-lifts}
without assuming a quadratic remainder for either exceptional height.
We change to phase coordinates \(r=(X_1,X_2)\) only for the relation
test on the full word. The prefix fields and horizontals remain defined
using \(s\). The initial line \(s\) is recovered algebraically
and smoothly from the two positions and the first slope by reflecting
the chord back at \(1\). Thus we can substitute this expression for
\(s\) in every relation and every subsequent intersection formula.
Including \(P_1,g_1,P_2\) in the individual columns of that proof,
we have \(s=S(f_1,f_2)\) and
\[
 \delta s=S_1\delta f_1+S_2\delta f_2+O(|\delta r|^2).
\]
We expand \(S\) in its independent inputs, retaining the full
increments of both columns. This changes only the first two columns
in the later substitutions. The first two equations for
\(\delta X_j\) are just the projections of \(\delta r\). For
\(j\ge3\) the second expansion there holds with \(\delta r\) replacing
\(\delta s\), since the incoming line is a smooth function of earlier
entries and the intersection graph is \(C^2\). All omitted contact
rows still have quadratic remainders. No expansion of either initial
height beyond its individual remainder \(R_j\) is used.

The substituted rows still have strictly increasing selection indices.
In particular \(D_r X_i\) uses only earlier individual derivatives,
and has a right inverse. Thus the coefficient separation giving
\(b_i f'_i\) over \(\Jmeas i\) and the projected gap lemma apply
unchanged. They give a lift of \(C_{iac}\) fixing \(r\) and satisfying
every contact. Indeed \(C_{iac}X_i=C_{iac}z_i=0\) by commutation on
coordinates and symmetry of \(Dg_i\). Both initial positions are
fixed, and differentiating \(S\) keeps the incident line the inverse
image of their chord under the first reflection. Subtracting the
horizontal with the same action on \(s\) fixes \(s\) without changing
extras or contacts, as required in Lemma~\ref{lem:ch16-lifts}.

The remaining bracket construction, the prefix identities for this
cut and the contact sections in \S\ref{sec:integration} use only the
first data, their symmetric slope derivatives and these lifts.
At an omission the angular argument still has a \(C^2\) graph.
Neither a change of the greedy cut nor the variational interpretation
following \eqref{eq:ch17-paired-error} is needed. With the finitely
many graph frame constants included in the countable field \(k\) of
Lemma~\ref{lem:ch20-real-taylor}, real specialization in all dimensions
therefore gives a formal identity with positive central action,
contradicting Theorem~\ref{main:action}. The periods and cuts form a
countable family, and Lemma~\ref{lem:ch21-phase-flux} gives the suspension.
\end{proof}

\subsection{Separated visits and focusing}

When reflections intervene, the two endpoints may cease to be joint
coordinates. We designate visits \(1,b\), \(1<b\le q\), with comparison
pieces as in Proposition~\ref{prop:adjacent} at all other visits.
The pair rank in~\cite[Theorem~11.3]{WPuniform} is tested on
\(C^2\) mirrors. Here the two designated visits need no comparison
mirrors.
For \(1\le i<b\), consider the map obtained by fixing \(P_i\),
varying the outgoing unit direction there, following the prescribed
reflections at \(i+1,\ldots,b-1\) and intersecting the final ray
with the tangent plane at \(P_b\). The arc is \emph{nonfocal} if the
derivative of this intersection point has rank \(m\). Only the tangent
plane is needed at the terminal hit. In the planar variant the
prescribed height and slope representatives determine the intervening
reflections. The countable lists of pieces and representatives are
fixed in advance.

\begin{corollary}\label{cor:nonfocal}
On a bounded Lipschitz table the regular returns for which all the
arcs from \(i\) to \(b\), \(1\le i<b\), are nonfocal form a null
set on the section and in the interior. In the plane it suffices that
the arc from \(1\) to \(b\) be nonfocal.
\end{corollary}

For instance, with just one intervening reflection only the whole
arc needs testing in any dimension. The last flight alone is always
nonfocal.

\begin{proof}
If a positive family exists, we may localize as in
Proposition~\ref{prop:adjacent}. Lemma~\ref{lem:ch21-phase-flux}
allows us to fix \(C^1\) height pieces at both endpoints on a
positive set in the outgoing section at \(1\). No differentiability
of their slopes has yet been used. With these first derivatives, intersecting
the terminal height graph gives the same first variation as intersecting
its tangent plane. Thus \((X_1,X_b)\) are local \(C^1\) coordinates
in place of the starting position and outgoing direction, by the
nonfocal hypothesis for \(i=1\). On any one local inverse branch all
the directions on this arc are now \(C^1\) functions of \((X_1,X_b)\).

With \(X_b\) fixed, reflection at its fixed normal followed by the
complementary arc recovers the first slope. Conversely, with \(X_1\)
fixed, the complementary arc traced backwards recovers the slope at
\(b\). The same two Fubini restrictions and the separation of the two
line-form differences again show that both slope matrices are
symmetric. This suffices in the plane by scalar
commutation, irrespective of omissions.

For \(m\ge2\) we cut before \(1\). All intermediate changes of cut
are now locally invertible with \(C^1\) first data. The rank of
\((X_i,X_b)\) is \(2m\) for each \(i<b\), by using position and
outgoing direction at \(i\) as coordinates. Hence both exceptions
are selected. We give a version of the relation test in
Lemma~\ref{lem:ch16-lifts} that allows a selected exception later
in the word. We retain the original coordinates \(s\) and include
the height in each column, with row selector \(e_z\). At an exceptional
selection the second expansion in that test becomes
\[
 \delta X_i=B_{i0}\delta s+\sum_{j<i}B_{ij}\delta f_j+
      c_i e_zR_i+O(|\delta s|^2),\qquad
 c_i=\frac{v'}{v_d-g_i\cdot v'} ,
\]
where \(v=(v',v_d)\) is the incoming direction in graph coordinates.
Indeed, expanding the mark as a foot plus a multiple of \(v\) allows
us to eliminate the change of that multiple by
\(\delta z_i-g_i\cdot\delta X_i=e_zR_i\).
The denominators are nonzero by transversality. At ordinary selections
\(c_i=0\), and omitted rows still use \(C^2\) graphs.

In the reverse elimination for a test row \(L_0\delta s+\sum_i L_i\delta f_i\)
the correction has zero first derivative, so the
horizontal row is unchanged. The coefficients of \(\delta f_i\)
at elimination and of \(R_i\) in the final row are respectively
\[
 A_i=L_i+\sum_{j>i} A_j f'_j B_{ji},\qquad
 \widetilde A_i=A_i+(A_i f'_i)c_i e_z .
\]
Thus \(A_i\) lies over \(F_i=\Hmeas_0(\Emeas{j}:j>i)\).
As in the original test, a nonconstant basis coefficient \(Q\) of
\(f'_i\) gives \(A_i Q\,DX_i=0\) in the horizontal row, hence
\(A_i Q=0\) and \(A_i f'_i\) lies over \(F_i\).
Both \(\widetilde A_i\) and \(\widetilde A_i f'_i\) lie over \(F_i\),
since \(c_i\) lies over \(\Hmeas_0\) and \(e_z f'_i=g_i^t\).
Expanding \(\widetilde A_i\) over \(\Jmeas i\) as in the original test,
we obtain the same projected derivative condition by linear disjointness.
Indeed,
in a basis of \(\Emeas{i}\) over \(\Jmeas i\) starting with \(1\),
all nonconstant coefficients of \(\widetilde A_i f'_i\) vanish.
Lemma~\ref{lem:ch15-projected-gap} therefore gives
\(\widetilde A_i C_{iac}f_i=0\). This is exactly
\(A_i C_{iac}f_i=0\) because \(C_{iac}z_i=0\).
No inverse of \(I+f'_ic_i e_z\) is needed.
This establishes the separate lifts. The rest of the proof of
Proposition~\ref{prop:adjacent} from the bracket construction onwards
applies with the same cut.
\end{proof}

\begin{proposition}\label{prop:single-focus}
In the plane the arc across one intervening reflection is nonfocal
for almost every regular state with the comparison data of
Corollary~\ref{cor:nonfocal} at the middle visit. Consequently the
two exceptional visits may be separated by one reflection without
a rank hypothesis. This covers every placement of two exceptions
through period five.
\end{proposition}

\begin{proof}
Suppose that a positive set of regular arcs with consecutive marks
\(A,P,B\) is focal. We shall show that at almost every retained middle
point the curvature identity permits at most two incident directions.

After the same \(C^1\) height restrictions at the endpoints as before,
we parametrize the middle height graph by arc length \(s\), writing
\(P=P(s)\). Its slope representative gives a \(C^1\) orthonormal frame
\(T,N\) with \(N\) inward and \(T=P'\) on the retained set.
Writing \(T'=kN\) defines a continuous \(k\). All derivatives below
are at fixed \(A\), whose graph coordinate and \(s\) are joint
coordinates by transversality of the chord. The reflected ray
intersects the last height graph in a \(C^1\) mark \(B\).

Write \(r=|P-A|,\ t=|B-P|\). Let \(a\) be the common tangential
component of the two directions at \(P\) and \(h=\sqrt{1-a^2}>0\).
The direction of \(P-A\) has angular speed \(h/r>0\), so focality
gives \(B'=0\). We may omit \(a=0\), a null angular set.
Differentiating the identities
\((P-A)/r=aT-hN\) and \((B-P)/t=aT+hN\) gives
\[
 r'=a,\quad t'=-a,\qquad
 a'=h^2/r-kh=kh-h^2/t .
\]
Here reflection in the representative frame is used throughout
the local chart. In terms of \(U=h/r,\ V=h/t,\ L=(U-V)/2\) we obtain
\[
 k=(U+V)/2>0,\qquad a'=hL,\qquad h'=-aL .
\]

The curvature \(k\) is only continuous. To differentiate its identity
twice on the measured set, we exploit the fact that \(k\) depends
on \(s\) alone. After discarding the \(s\)'s with null \(A\)-sections,
we fix one \(A\) with a positive \(s\)-section. On this section
\((U+V)/2\) supplies a \(C^1\) representative \(K\) of \(k\).
Retaining all pairs over these \(s\)'s leaves a set of positive measure.
We now vary \(A\) again. For almost every fixed \(A\) the two sides
have equal derivatives at density points of its retained section.
Substitution of the preceding identities gives, with \(k'=K'\),
\[
 k'=-3akL/h,\qquad L'=-a(k^2+2L^2)/h .
\]
With \(K\) in place of \(k\) the first right hand side is again
\(C^1\). Removing null fibers and repeating the same restriction
therefore gives a \(C^1\) representative \(J\) of \(K'\). At density
points of the new sections for almost every fixed \(A\), a second
differentiation, with \(k''=J'\), gives
\[
 k''=\frac{3k}{h^2}\big((5a^2-1)L^2+a^2k^2\big)
     =\frac{(5a^2-1)(k')^2}{3a^2 k}
       +\frac{3a^2 k^3}{1-a^2}.
\]
At fixed \(s\) the last expression is strictly increasing in
\(a^2\in(0,1)\). Hence almost every retained \(s\) admits at most
two incident directions up to a null set. This contradicts positive
flux at the middle visit. The corollary and the cyclic distance
bound \(\lfloor q/2\rfloor\le2\) for \(q\le5\) give the conclusions.
\end{proof}

The two exceptions concern periodic nullity. Local propagation
in \S\ref{sec:packet} uses an open regular patch around each hit.
\clearpage
\part{The spectral count}\label{part:spectrum}
\section{Operators and windows}\label{sec:windows}

There are two contributions to control at the scale of the boundary
term. At distances of order \(R^{-1}\) from the wall, reflection in
the tangent plane
accounts for the difference between the two boundary conditions. In
the interior, removing a frequency average can itself cost a term of
this size. We use periodic nullity to make this interior error smaller
than the boundary scale.

For a domain \(\Omega\subset\RR^d\) write \(\Gamma=\partial\Omega\),
\(m=d-1\) and \(c_j=|\mathbb B^j|/(2\pi)^j\).
For \(X=D,N\) let \(A_X=-\Delta_X\)
be the operator of the gradient form on \(H^1_0(\Omega)\) and
\(H^1(\Omega)\), respectively. The frequency operator is \(P_X=\sqrt{A_X}\).
Its eigenvalues \(k_{j,X}=\sqrt{\lambda_{j,X}}\) are counted with
multiplicity. Thus \(N_X(R)\) counts frequencies at most \(R\).
A regular period consists of finitely many positive flights with
open segments in \(\Omega\),
transverse first hits at differentiability points of \(\Gamma\),
specular reflection and return to the same position and unit velocity.

\begin{theorem}[Spectral implication]\label{thm:ch22-spectral-implication}
Let \(\Omega\subset\RR^d\) be a bounded Lipschitz domain, \(d\ge2\),
whose relatively open \(C^{1,1}\) patches cover \(\Gamma\) up to a
set of surface measure zero. Suppose the union of the regular periodic
states in \(\Omega\times S^{d-1}\) over all periods has measure zero
for \(dx\,dS(v)\). Then, as \(R\to\infty\),
\begin{equation}\label{eq:ch22-counting-goal}
 N_X(R)=c_d|\Omega|R^d+\epsilon_X\frac{c_m}{4}|\Gamma|R^m+o(R^m),
 \qquad \epsilon_D=-1,\quad \epsilon_N=+1 .
\end{equation}
The formula holds for both \(\lambda_{j,X}\le R^2\) and
\(\lambda_{j,X}<R^2\).
\end{theorem}

We reach the sharp cutoff in \eqref{eq:ch22-counting-goal} by
estimating the mass in translated frequency windows. For positive-order
Riesz means see~\cite[Theorem~1.1]{FL}, and for conditional sharp laws
without the open patches see~\cite[Theorem~3]{WPmatched}
and~\cite[Theorem~3]{WPaverage}.

The collar estimate is that of~\cite[Theorem~1]{WPrough}. We use the
open patches to follow one packet through each transverse reflection,
as in~\cite[\S\S~19--25]{PWhigher} for \(d\ge3\).

\subsection{Forms and heat bound}
Until the transport argument we need only that \(\Omega\) is bounded
and Lipschitz. Fix \(X\) and suppress it in \(A,P,k_j,u_j\).
Compactness of the form embedding in \(L^2\) gives an orthonormal
eigenbasis \((u_j)\). We take inner products linear in the first
argument, \(D_x=-i\nabla_x\) and
\(\widehat f(\xi)=\int e^{-ix\cdot\xi}f(x)\,dx\), with factor
\((2\pi)^{-d}\) in Fourier inversion in dimension \(d\). In the interior,
\begin{equation}\label{eq:ch22-heat-bound}
 e_R(x):=\sum_{k_j\le R}|u_j(x)|^2\le C R^d,\qquad R\ge1 .
\end{equation}
Reflection across each Lipschitz graph in a finite atlas, with cutoffs,
gives one extension bounded in \(L^1\) and in \(H^1\). Splitting the
Fourier integral of its squared norm at radius \(s\) gives
\[
 \|u\|_2^2\le C\big(s^d\|u\|_1^2+s^{-2}\|u\|_{H^1}^2\big),\qquad
 \|u\|_2^{2+4/d}\le C\|u\|_{H^1}^2\|u\|_1^{4/d}
\]
after optimization. In particular, for \(d=2\) the Nash inequality is
\(\|u\|_2^4\le C\|u\|_{H^1}^2\|u\|_1^2\).

Testing the resolvent equation for \((1+tA)^{-1}\) with the negative
part and the excess above one shows that it preserves \([0,1]\).
Positivity, duality and the exponential formula give \(L^1\)
contractivity of \(e^{-tA}\). For \(v=e^{-t(A+1)}u\), \(Y=\|v\|_2^2\),
\[
 Y'=-2\|v\|_{H^1}^2\le -cY^{1+2/d}\|u\|_1^{-4/d}.
\]
Integration gives the bound \(Ct^{-d/4}\) from \(L^1\) to \(L^2\),
hence also from \(L^2\) to \(L^\infty\) by duality. At \(t=R^{-2}\)
the inverse heat factor on \(P\le R\) has norm at most \(e^2\).
Interior smoothness gives the bound at each point. Squaring the norm
of evaluation proves \eqref{eq:ch22-heat-bound}.

To separate the two regions, let
\(\rho_\partial(x)=\operatorname{dist}(x,\Omega^c)\)
on \(\RR^d\).
For a smooth radial probability density \(\varphi\) supported in the
unit ball let
\[
 b_t=\mathbf1_{\{\rho_\partial>2t\}}*\varphi_t,\qquad
 \varphi_t(x)=t^{-d}\varphi(x/t),\qquad \chi_t=1-b_t^2 .
\]
Then \(b_t=0\) at depths below \(t\), \(b_t=1\) above \(3t\), and
\(\|\partial^\alpha b_t\|_\infty\le C_\alpha t^{-|\alpha|}\).

Write \(E_R=e_R-c_dR^d\) and split its integral using
\(1=b_a^2+\chi_a\). The collar estimates of
\S\S\ref{sec:collar}--\ref{sec:wavelength} give
\begin{equation}\label{eq:ch22-collar-goal}
 \begin{gathered}
 N_X(R)=c_d|\Omega|R^d+O(R^m),\\
 \lim_{a\downarrow0}\limsup_{R\to\infty}
 \left|R^{-m}\int_\Omega\chi_a E_R\,dx
       -\epsilon_X\frac{c_m}{4}|\Gamma|\right|=0 .
 \end{gathered}
\end{equation}
The first estimate bounds the mass of unit frequency intervals for
averaging. The second gives the entire signed boundary term from the
wavelength layer. For each fixed small \(a>0\) it remains to prove
\(\int_\Omega b_a^2 E_R\,dx=o(R^m)\). Only here do we use periodic
nullity, when testing the translated interior windows at nonzero
times in \S\ref{sec:frequency}.

\subsection{Scalar comparison}
Choose a nonnegative even Schwartz probability density \(\zeta\) with
\(\widehat\zeta\) supported in \((-1,1)\) and \(\inf_{[-1,1]}\zeta>0\).
One can square and normalize the inverse transform of a real even
nonnegative bump with sufficiently small support about zero.

\begin{lemma}\label{lem:ch22-scalar}
Let \(\sigma,\sigma_0\) be positive measures on \(\RR\) of equal bounded
mass and first absolute moments \(O(R)\). Suppose \(T>0\), \(Q\ge2\),
\(RT\le C Q^C\) and
\(\sup_{|t|\le T}|\widehat\sigma(t)-\widehat\sigma_0(t)|=O_N(Q^{-N})\)
for every \(N\). For \(j>1\),
\[
 |(\sigma-\sigma_0)((-\infty,R])|
 \le C_j\int (1+T|s-R|)^{-j}\,d\sigma_0(s)+O_N(Q^{-N}).
\]
\end{lemma}

\begin{proof}
Smoothing the step by \(T\zeta(T\,\cdot)\) restricts the Fourier
comparison to the available time interval. We invert the derivative
of the smoothed step in the spectral variable \(s\) and integrate
from \(0\) to \(s\). Equal masses cancel the integration constant,
and \(|e^{-its}-1|\le |ts|\) gives \(O(R|t|)\) for the difference of
transforms near zero. Thus the smoothed difference is
bounded by
\[
 C\int_0^T\min(CRt,C_M Q^{-M})\,\frac{dt}{t}
 \le C_M(RT)^{1/2}Q^{-M/2}.
\]
Increasing \(M\) gives any required power. The pointwise smoothing
error is bounded by \(C_j(1+T|s-R|)^{-j}\), including at \(s=R\).

For the \(\sigma\) integral of this weight we cover the line by intervals
of length \(1/T\) centered at \(R+n/T\), \(n\in\mathbb Z\).
Their indicators are bounded by \(C\zeta(T(s-R)-n)\). The Fourier
\(L^1\) norms are independent of \(n,T\), so each integral transfers
to \(\sigma_0\) with error \(O_N(Q^{-N})\). The errors are summable
with weights \((1+|n|)^{-j}\). The weighted sum of the majorants is
bounded by \(C_j(1+T|s-R|)^{-j}\) by rapid decay.
\end{proof}

We shall also use a consequence of a unit interval bound. If a positive
measure \(\lambda\) satisfies \(\sup_s\lambda([s,s+1])\le C\), then
for every Schwartz function \(g\) and integer \(j\ge0\)
\begin{equation}\label{eq:ch22-moments}
 \int |s|^{2j}|g(s)|^2\,d\lambda(s)\le C_{g,j} .
\end{equation}
This follows by summing the suprema of the integrand over integer
intervals. If \(\lambda\) is the spectral measure of a vector \(W\) for
\(P-R\), the left side is
\(\|(P-R)^j g(P-R)W\|_2^2\).
\section{The intermediate collar}\label{sec:collar}

At depth \(t\) a free wave can be compared with the domain wave for
time of order \(t\) in every direction. The resulting error of order
\(R^m\) per layer would accumulate. Ivrii already takes the larger
of the capped forward and backward times and integrates the reciprocal
residence time in~\cite[\S7.5.2, (7.5.20)--(7.5.31)]{IvriiBook}.
There the ray stays in a prescribed inner zone. As explained
in~\cite[\S1]{WPrough}, an open chord alone gives no clearance for
a packet of positive width. Following the collar argument
in~\cite[Theorem~1, \S3]{WPrough}, we measure the chord through a
center translated toward the exterior. The parallel segment from the
original center then has room for the whole packet in one direction.

\subsection{Short packet}
Fix \(w=\eta t\) with \(\eta>0\) small and \(Q=Rt\) large.
For a center \(x\) at depth comparable to \(t\), \(v\in S^{d-1}\)
and \(k=\lambda v\), set
\[
 \psi_k(y)=w^{-d/2}a_0((y-x)/w)e^{ik\cdot(y-x)} .
\]
The profiles \(a_0\) range over a bounded family in
\(C_c^\infty(\mathbb B^d)\). Write \(\sigma_k\) for the spectral
measure of \(\psi_k\) for \(P\), and \(\sigma_{0,k}\) for that of
its zero extension for \(P_0=|D_y|\) on \(\RR^d\).
Assume that for one choice of sign
\[
 \mathbb B(x\pm s v,4w)\subset\Omega\quad(0\le s\le T),
 \qquad 0<T\le t\sqrt Q .
\]
With \(x,v,a_0,T\) independent of \(\lambda\), we claim
\begin{equation}\label{eq:ch23-radial}
 \int_0^\infty |(\sigma_k-\sigma_{0,k})([0,R])|\,\lambda^m\,d\lambda
 \le C R^m/T+C_N R^dQ^{-N} .
\end{equation}

In the range \(R/2\le\lambda\le2R\) the masses agree, and the form
bound \(\|P\psi_k\|=\|\nabla\psi_k\|\le C R\) gives both first
moment bounds. The Taylor polynomial of degree \(M-1\) for \(\sqrt u\) at one
has error at most \(C_M|u-1|^M\) for \(u\ge0\), by Taylor's formula
near one and polynomial growth elsewhere. For \(A/\lambda^2\)
and \(-\Delta/\lambda^2\) all polynomial terms on these data agree
after zero extension. Removing the modulation in \(A-\lambda^2\)
leaves \(2k\cdot D_Y/w-\Delta_Y/w^2\) on the profile, \(Y=(y-x)/w\).
Thus
\[
 \|(A/\lambda^2-1)^M\psi_k\|_2\le C_M Q^{-M},\qquad
 \|P\psi_k-P_0\psi_k\|_2\le C_M RQ^{-M}.
\]
In the second norm the domain output is extended by zero.

In the frame moving with \(x+sv\), after removing the carrier, the
free half-wave \(e^{-isP_0}\psi_k\) has multiplier
\[
 \exp\{-is(|k+p/w|-\lambda-v\cdot p/w)\}
\]
on \(\widehat a_0(p)\). For \(|p|<\lambda w/2\), \(|s|\le T\), the
phase is \(O(Q^{-1/2}|p|^2)\), since \(RT\le Q^{3/2}\). Replacing
the norm by its Taylor polynomial of degree \(j\ge2\) costs at most
\(C_j Q^{1/2-j}|p|^{j+1}\) in the phase. The polynomial phase obeys
the same quadratic bound with a constant depending on \(j\).
Expanding its exponential through degree \(j\) costs at most
\(C_j Q^{-(j+1)/2}|p|^{2j+2}\).

These polynomial multipliers, extended to all \(p\), preserve the
spatial support of the profile. On \(|p|\ge\lambda w/2\) both the
original and the polynomial multipliers applied to \(\widehat a_0\)
give \(O_N(Q^{-N})\) in \(L^2\) by rapid decay. A fixed number of
space or time derivatives divided by \(R\)
per derivative introduces factors of \((k+p/w)/R\) or
\(|k+p/w|/R\), to which the same expansion applies. Plancherel,
with \(j\) increased as needed, gives \(O_N(Q^{-N})\) for these
scaled norms outside the moving ball of radius \(2w\).

On the time interval of clearance multiply the free solution by a
smooth moving cutoff equal to one on that ball and zero outside radius
\(3w\). Each cutoff derivative costs \(O(w^{-1})\). The product
satisfies both boundary conditions, has the prescribed initial value,
and has velocity error \(O_N(RQ^{-N})\) at zero and wave equation
residual \(O_N(R^2Q^{-N})\). Measure time in the chosen direction.
For the wave error \(e\) satisfying \(e''+Ae=F\), Duhamel's formula gives
\[
 \sup_{0\le s\le T}\|e(s)\|_2
 \le \|e(0)\|_2+T\|e'(0)\|_2
       +\tfrac12 T^2\sup_{0\le s\le T}\|F(s)\|_2 .
\]
Indeed \(\|\sin(sP)/P\|\le |s|\), with value \(s\) for the multiplier
at zero. The error is at most \(C_N(RT+(RT)^2)Q^{-N}\) in norm.
Thus the waves agree to every order in \(Q^{-1}\) on this interval. Since
\(\widehat\sigma_k(s)=\langle e^{-isP}\psi_k,\psi_k\rangle\),
conjugation extends the comparison of diagonal correlations to
the opposite sign of time.

Lemma~\ref{lem:ch22-scalar} now applies. The free measure is the image
of \((2\pi)^{-d}|\widehat a_0(p)|^2\,dp\) under
\(p\mapsto|\lambda v+p/w|\). For \(|p|/w<R/4\),
\[
 \partial_\lambda|\lambda v+p/w|
 \ge\frac{\lambda-R/4}{\lambda+R/4}\ge\frac13 .
\]
The integral of the comparison weight in \(\lambda\) is at most \(C/T\)
there. Elsewhere the Fourier tail gives \(O_N(R^d Q^{-N})\) after
radial integration. This proves \eqref{eq:ch23-radial} on the annulus.

Below \(R/2\) use equality of masses to compare the two upper tails.
Above \(2R\) use the lower tails. The gaps in squared frequency are at
least \(3R^2/4\) and \(3\lambda^2/4\), respectively. For either operator,
\(\|(A-\lambda^2)^M\psi_k\|\le C_M(\lambda/w+w^{-2})^M\).
The spectral theorem bounds the tails by \(C_N Q^{-N}\) below the
annulus and \(C_N(w\lambda)^{-N}\) above it. Taking \(N>d\) in the
last integral proves \eqref{eq:ch23-radial} on the full ray.

\subsection{Translated centers}
For \(x\in\Omega\) and \(v\in S^{d-1}\) let \(L(x,v)\) be the longer
of the distances from \(x\) to the ends of the component of
\((x+\RR v)\cap\Omega\) containing \(x\). The exit distances are
measurable by testing the minimum depth on compact segments.

\begin{lemma}\label{lem:ch23-lipschitz-collar}
On a bounded Lipschitz domain,
\[
 \int_{\Omega\times S^{d-1}}\frac{dx\,dS(v)}{L(x,v)}<\infty .
\]
For centers with \(c t\le\rho_\partial(x)\le C t\), \(t\) small, a
measurable partition into finitely many chart pieces admits translations
\(x\mapsto x_*\) on each piece, preserving comparable depth, for which
the clearance hypothesis preceding \eqref{eq:ch23-radial} holds with
\[
 T=\min\{T_0,L(x_*,v)/2,t\sqrt Q\}.
\]
Here \(T_0>0\) and \(\eta\) can be fixed independently of \(t,R,x,v\).
\end{lemma}

\begin{proof}
The reciprocal of the longer exit distance has a uniform integral
along each flight. Indeed, writing \(\Sigma\) for the outgoing unit
section, the two exit distances in the flight coordinates of
Lemma~\ref{lem:ch21-phase-flux} are \(s\) and \(\ell(p,v)-s\).
Tonelli's theorem gives
\[
 \begin{aligned}
 \int_{\Omega\times S^{d-1}}\frac{dx\,dS(v)}{L(x,v)}
 &=\int_\Sigma\left(\int_0^{\ell(p,v)}
       \frac{ds}{\max(s,\ell(p,v)-s)}\right)d\mu\\
 &=2\log 2\,\mu(\Sigma)\\
 &=2\log 2\,|\mathbb B^{d-1}|\,|\Gamma|.
 \end{aligned}
\]
Each oriented component occurs once. Splitting at the midpoint gives
\(2\log 2\) on each flight, and orthogonal projection of the outgoing
hemisphere onto the tangent unit ball absorbs the cosine in \(d\mu\).

Choose a finite cover of a neighborhood of \(\Gamma\) by smaller
graph charts with closures in larger ones. Each center belongs to a
first smaller chart in this cover. With its inward vertical \(e\) and
the common slope bound \(K\), put
\[
 x_*=x-5(1+K)w e .
\]
Since depth is 1-Lipschitz, the choice \(5(1+K)\eta<c/2\) keeps
\(x_*\) at comparable positive depth. We then take \(T_0\) and the
upper bound on \(t\) small enough that both segments and all the balls
stay in the larger chart. On the longer side from \(x_*\), the
parallel segment from \(x\) has vertical height at least \(5(1+K)w\)
above the graph. A displacement of length \(4w\) reduces this height
by at most \(4(1+K)w\).
\end{proof}

\subsection{Layer summation and remainder}
For \(a>0\) write
\[
 I(a)=\int_{\{x\in\Omega:\rho_\partial(x)<a\}\times S^{d-1}}
                  \frac{dx\,dS(v)}{L(x,v)} .
\]
By Lemma~\ref{lem:ch23-lipschitz-collar}, \(I(a)\to0\) as
\(a\downarrow0\).

\begin{proposition}\label{prop:ch23-collar-layer}
For \(M\) large and \(M/R\le a\) with \(a\) small,
\begin{equation}\label{eq:ch23-dyadic-error}
 R^{-m}\left|\int_\Omega(\chi_a-\chi_{M/R})E_R\,dx\right|
 \le C\big(a+M^{-1/2}+I(Ca)\big).
\end{equation}
The first line of \eqref{eq:ch22-collar-goal} holds, and
\(\#\{j:\sigma\le k_j\le\sigma+1\}\le C(1+\sigma)^m\) for \(\sigma\ge0\).
\end{proposition}

\begin{proof}
We first estimate a single layer by averaging the packet bound over
its centers and frequencies. Let \(b\) be real, supported at depths
comparable to \(t\), with
\(\|\partial^\alpha b\|_\infty\le C_\alpha t^{-|\alpha|}\).
The appropriate packet profile is \(a_0(Y)=a_1(Y)b(x+wY)\), where
\(a_1\in C_c^\infty(\mathbb B^d)\) has unit \(L^2\) norm.
The centers involved still have comparable depth and occupy volume
\(O(t)\) by the graph bounds. Plancherel in \(k\), followed by
integration of \(w^{-d}|a_1((y-x)/w)|^2\) in \(x\), gives
\[
 (2\pi)^{-d}\iint \sigma_k([0,R])\,dk\,dx
   =\int_\Omega b^2 e_R\,dx .
\]
For the free projector the same Plancherel identity in \(k\) applies
at each frequency \(|\xi|\le R\). Integration in \(\xi\) leaves the factor
\((2\pi)^{-d}|\{\xi:|\xi|\le R\}|=c_dR^d\) in place of \(e_R\).

If \(D_{t,i}^*\) are the translated pieces of the center layer, then
Lemma~\ref{lem:ch23-lipschitz-collar} supplies a time for which
\eqref{eq:ch23-radial} gives
\[
 R^{-m}\left|\int_\Omega b^2 E_R\,dx\right|
 \le C\left(t+Q^{-1/2}
   +\sum_i\int_{D_{t,i}^*\times S^{d-1}}\frac{dx\,dS(v)}{L(x,v)}\right).
\]
Indeed \(1/T\le T_0^{-1}+2/L(x_*,v)+(t\sqrt Q)^{-1}\), translation on
each piece preserves volume, and the rapid error contributes
\(O_N(Q^{1-N})\). The same estimate holds for \(\int b E_R\) on a
slightly larger layer by the identity \(4b=(p+b)^2-(p-b)^2\).
Here a smooth \(p=1\) on the support is obtained by subtracting
two \(b_t\)'s at fixed multiples of the depth scale.

We telescope \(\chi_a-\chi_{M/R}\) over scales starting at \(M/R\)
and doubling, with last ratio at most two. Each difference has the
required support and derivative bounds. The translated layers have bounded
overlap, since their depths remain comparable to their scales and the
atlas is finite. Summing \(t\) and \((Rt)^{-1/2}\) geometrically gives
\eqref{eq:ch23-dyadic-error}.

At fixed \(M\), the remaining layer has volume \(O(M/R)\), hence
costs \(O(M)\) after normalization by \eqref{eq:ch22-heat-bound}.
For \(b_a^2\) at fixed \(a\), interior clearance allows fixed small
\(w,T\) in \eqref{eq:ch23-radial}, with error \(O_a(R^m)\). Adding
the three contributions proves the remainder estimate. The unit
interval bound follows by subtracting the counts at \(\sigma+1\)
and \(\sigma-1\) for \(\sigma\ge1\) and by discreteness for bounded
\(\sigma\).
\end{proof}

\emph{The smooth collar bound}.
For a compact \(C^2\) boundary, inward normal coordinates \(x=p+r n_p^{\rm in}\)
give a uniform collar with \(r=\rho_\partial(x)\) and Jacobian \(1+O(r)\)
relative to \(dS(p)\,dr\). A nearest point gives existence. The inverse
function theorem gives local uniqueness, and two feet at depths tending
to zero would converge along a subsequence to the same foot, contradicting
local uniqueness. The tangential derivative differs from the identity
by \(O(r)\). A uniform quadratic bound in tangent graph charts gives
interior tangent balls of a common radius \(\rho>0\), decreased so the
balls stay in those charts.

For \(r\asymp t\) choose the sign of \(v\) with nonnegative inward
component. After travel by \(s\) the squared distance to the ball center
is at most \((\rho-r)^2+s^2\). For \(0\le s\le c_0\sqrt t\) this is
less than \((\rho-4w)^2\) if \(c_0,\eta\) are sufficiently small.
Thus \eqref{eq:ch23-radial} applies with
\(T=\min\{c_0\sqrt t,t\sqrt Q\}\). Multiplication by the center volume
\(O(t)\) gives normalized error \(O(\sqrt t+Q^{-1/2})\) on each layer,
also for signed weights by the same difference of squares. Summation
bounds the left side of \eqref{eq:ch23-dyadic-error} by
\(C(\sqrt a+M^{-1/2})\).
\section{The wavelength layer}\label{sec:wavelength}

It remains to integrate \(E_R\) at depths \(O(M/R)\), first with
\(M\) fixed. Write \(h=R^{-1}\). At a differentiability point \(p\)
of a boundary graph write \(n_p^{\rm in}=-\nu(p)\) and
\(H_p=\{z:n_p^{\rm in}\cdot z>0\}\). We write \(\Bim(s)\) for the
reflected kernel at scaled depth \(s\). The unsubscripted \(B\)
denotes the collision map.

\begin{proposition}\label{prop:ch24-halfspace}
For each such \(p\), each fixed \(z\in H_p\) and \(s=n_p^{\rm in}\cdot z\),
\begin{equation}\label{eq:ch24-halfspace-limit}
 h^d e_{1/h}(p+hz)\longrightarrow c_d+\epsilon_X\Bim(s),
 \qquad
 \Bim(s)=(2\pi)^{-d}\int_{|\xi|\le1}\cos(2s\xi_d)\,d\xi .
\end{equation}
\end{proposition}

\subsection{Half-space limit}
The graphs of \(\Omega_h=h^{-1}(\Omega-p)\) converge on compact
sets to the tangent plane, uniformly in the graph variables, by
differentiability at \(p\). Thus compact subsets of \(H_p\) eventually
lie inside \(\Omega_h\), and those outside \(\overline H_p\) lie
outside. The functions \(h^{-1}\rho_\partial(p+h\,\cdot)\) converge
locally uniformly to \((n_p^{\rm in}\cdot z)_+\). Indeed for points
in a fixed ball the search for nearest boundary points stays in a
bounded ball since the origin belongs to every rescaled boundary.

Let \(A_h\) denote the realization on \(\Omega_h\) with the original
boundary condition. On \(L^2(\RR^d)\) form \(K_h\) by restriction,
application of \((1+A_h)^{-1}\) and zero extension. Define \(K_+\)
in the same way on \(H_p\). For fixed \(f\in L^2(\RR^d)\) the
resolvent solution \(u_h\) minimizes
\[
 \int_{\Omega_h}(|\nabla u|^2+|u|^2)\,dz
      -2\operatorname{Re}\int_{\Omega_h} f\overline u\,dz
\]
on its form domain. Embed the pair
\((\mathbf1_{\Omega_h}u_h,\mathbf1_{\Omega_h}\nabla u_h)\)
by extending the two entries separately by zero.

The pairs are bounded in \(L^2\). Each weak limit vanishes outside
\(\overline H_p\), and interior tests identify its second entry with
the gradient of the first on \(H_p\). In the Dirichlet case the first
entries are bounded in \(H^1(\RR^d)\) and the limit has zero trace on
the plane. For recovery in this case approximate in \(H^1_0(H_p)\)
by smooth compactly supported interior functions. For Neumann data
extend evenly and approximate in \(H^1(\RR^d)\) by smooth compactly
supported functions. Restricting each such approximant to \(\Omega_h\)
gives convergence of the pairs to the corresponding half-space pair
by dominated convergence.

Weak lower semicontinuity and comparison with these approximants
give convergence of the minima. Uniqueness identifies every weak
limit, and convergence of the linear terms gives convergence of the
squared pair norms. The pairs therefore converge strongly. In
particular \(K_h\to K_+\) strongly on the common \(L^2\) space.

The frequency projector up to one on the dilate, extended as above,
is \(\Pi_h=\mathbf1_{[1/2,1]}(K_h)\). The extra zero subspace lies
below this interval. Odd or even reflection and Fourier transformation
on \(\RR^d\) show that \(K_+\) has no atom at \(1/2\), since the unit
sphere has volume zero. For each continuous \(F\) on \([0,1]\),
polynomial approximation gives \(F(K_h)\to F(K_+)\) strongly.
Squeezing the indicator by continuous functions at \(1/2\)
gives convergence of diagonal pairings to those of \(\Pi_+\), the
corresponding half-space projector. Polarization and
\(\|\Pi_h f\|^2=\langle\Pi_h f,f\rangle\) give strong convergence.

On a ball about \(z\) compactly contained in \(H_p\), the norms of
\(\Pi_h:L^2\to C^1\) are bounded uniformly for small \(h\).
In fact \(\|A_h^j\Pi_h\|\le1\) and the form bound controls the first
derivatives of all these outputs. On nested interior cutoffs use
\[
 \|v\|_{H^{j+2}(\RR^d)}
 \le C_j\big(\|\Delta v\|_{H^j(\RR^d)}+\|v\|_2\big).
\]
The commutator with a cutoff costs one derivative, so induction gives
any fixed interior Sobolev order. An order greater than \(1+d/2\)
allows us to approximate evaluation at \(z\) on the range by a ball
average of radius \(\delta\) with unit-integral kernel \(q_\delta\).
The functional norm error is \(O(\delta)\), uniformly also for \(\Pi_+\).
The squared norm of the average is \(\langle\Pi_h q_\delta,q_\delta\rangle\),
so we can pass to the limit at fixed \(\delta\) and then let
\(\delta\downarrow0\). By unitary dilation the original squared
evaluation norm is \(h^d e_{1/h}(p+hz)\).
On \(H_p\), reflection gives the free projector kernel plus
\(\epsilon_X\) times its value at the reflected argument. On the
diagonal the image separation is \(2s\). Rotating \(n_p^{\rm in}\)
to the last axis gives \eqref{eq:ch24-halfspace-limit} and proves
Proposition~\ref{prop:ch24-halfspace}.

\subsection{Reflected integral}
To integrate the half-space limit we need the decay of the image
term at large scaled depths. In dimension two the cross section of
the frequency ball has square-root endpoints, so a second ordinary
integration by parts would be unjustified.

\begin{lemma}\label{lem:ch24-reflected-integral}
For \(m=d-1\ge1\), the image term belongs to \(L^1(0,\infty)\) and
\[
 \int_0^\infty \Bim(s)\,ds=\frac{c_m}{4}.
\]
For all \(s>0\),
\[
 \Bim(s)=\frac{\pi^{d/2}}{(2\pi)^d}s^{-d/2}J_{d/2}(2s)
       =O_d\big((1+s)^{-(d+1)/2}\big).
\]
For \(m=1\),
\(\Bim(s)=J_1(2s)/(4\pi s)=O((1+s)^{-3/2})\), and the integral is
\(c_1/4=1/(4\pi)\).
\end{lemma}

\begin{proof}
The cross sections of the ball perpendicular to the last axis have
volume \(f(z)=|\mathbb B^m|(1-z^2)_+^{m/2}\). Consequently
\(\Bim(s)=(2\pi)^{-d}\widehat f(2s)\).
For \(m=2l\) the distributional derivative of order \(l+1\) is a
finite measure, since the interior polynomial vanishes to order \(l\)
at both endpoints. For \(m=2l+1\) put \(F=f^{(l+1)}\).
All lower derivatives vanish at the endpoints, and inside the interval
\[
 |F(z)|\le C(1-|z|)^{-1/2},\qquad |F'(z)|\le C(1-|z|)^{-3/2}.
\]
In particular for \(m=1\) the second derivative
\(-2(1-z^2)^{-3/2}\) in the interior is not integrable.
For \(t\ge2\) write
\((it)^{l+1}\widehat f(t)=\int_{-1}^1 e^{-itz}F(z)\,dz\).
The two end strips of length \(1/t\) cost \(O(t^{-1/2})\) in this
integral. On the remaining interval the endpoint values of \(F\)
and the integral of \(|F'|\) are \(O(\sqrt t)\). One further integration
by parts there costs \(O(t^{-1/2})\) as well. This gives exactly the
stated decay in both parities.

In every dimension the even moments are
\[
 |\mathbb B^m|\,\mathrm B(j+1/2,1+m/2)
 =\frac{\pi^{d/2}(2j)!}{4^j j!\,\Gamma(j+1+d/2)} .
\]
Substitution in the exponential series gives the Bessel formula.
For the planar section this reads as follows.
Integrating the exponential series termwise on the compact interval,
we obtain
\[
 \begin{aligned}
 \int_{-1}^1 z^{2j} f(z)\,dz
 &=\frac{\pi(2j)!}{4^j j!(j+1)!},\\
 \Bim(s)&=\frac1{4\pi}\sum_{j\ge0}
 \frac{(-1)^j s^{2j}}{j!(j+1)!}=\frac{J_1(2s)}{4\pi s}.
 \end{aligned}
\]
The exponential series converges uniformly in \(z\) for each \(s\).
At zero the kernel has value \(1/(4\pi)\).

In all dimensions \(\widehat f\) is now absolutely integrable.
Evenness, the factor two in the separation and inversion at zero give
\[
 \int_0^\infty\Bim(s)\,ds
 =\frac{(2\pi)^{-d}}4\int_{\RR}\widehat f(t)\,dt
 =\frac{f(0)}{4(2\pi)^m}=\frac{c_m}{4}.\qedhere
\]
\end{proof}

To integrate \eqref{eq:ch24-halfspace-limit}, take a partition of unity
near \(\Gamma\) subordinate to the graph charts. In a chart with inward
vertical \(e\), put \(x=p+hu e\) for \(p\) on the graph and \(u>0\).
Then \(dx=h a_p\,dS(p)\,du\), where \(a_p=n_p^{\rm in}\cdot e\) is
bounded below by a positive constant. For fixed \(M\), on the support
of the chart cutoff and \(\chi_{Mh}\) we have \(u\le C M\) by the
Lipschitz bound. At almost every \(p\) the limiting depth is \(s=a_p u\).
The local uniform convergence of depths gives
\[
 \chi_{Mh}(p+hu e)\longrightarrow
 \chi_*(s/M),\qquad
 \chi_*(q)=1-\left(\int_{z_d<q-2}\varphi(z)\,dz\right)^2 .
\]
Indeed the threshold plane in the convolution has zero volume and
\(\varphi\) is radial. The profile equals one below 1 and zero above 3.

At fixed \(M\), \eqref{eq:ch22-heat-bound} supplies domination.
Changing \(a_p\,du\) to \(ds\) and summing the chart cutoffs gives
\[
 \lim_{R\to\infty}R^{-m}\int_\Omega\chi_{M/R}E_R\,dx
 =\epsilon_X|\Gamma|\int_0^\infty\chi_*(s/M)\Bim(s)\,ds .
\]
By Lemma~\ref{lem:ch24-reflected-integral} the right side tends to
\(\epsilon_X|\Gamma|c_m/4\) as \(M\to\infty\). In
\eqref{eq:ch23-dyadic-error} take the upper limit in \(R\) first,
then let \(M\to\infty\) and \(a\downarrow0\), in that order. This
proves the second line of \eqref{eq:ch22-collar-goal}.
\section{A transverse packet}\label{sec:packet}

With the collar contribution determined, it remains to show that
the interior error is \(o(R^{d-1})\). A short-time comparison with
free motion alone leaves an error of order \(R^{d-1}\). To use longer
times we must follow the mass of a frequency-localized packet through
a finite sequence of transverse reflections.

Write \(\Phi_t\) for straight motion at unit speed with specular
reflection along regular trajectories. We need transport only along
finite portions with interior endpoints. As \(h\downarrow0\) we
consider \(V_h\in L^2(\Omega)\) satisfying
\begin{equation}\label{eq:ch25-packet-bounds}
 \|(P-h^{-1})^j V_h\|_2\le C_j,\qquad 0\le j\le4 .
\end{equation}
For the local transport calculation it is convenient to use the evolution
\[
 U_h(t)=\exp\left(-it\,\frac{h^2 A-1}{2h}\right)V_h .
\]
Since
\[
 \frac{h^2 A-1}{2h}=(P-h^{-1})+\frac h2(P-h^{-1})^2 ,
\]
the spectral theorem gives
\(\|U_h(t)-e^{-it(P-h^{-1})}V_h\|\le C h|t|\).
In particular \eqref{eq:ch25-packet-bounds} gives
\(\|\partial_t U_h\|\le C_1+hC_2/2\) and
\(\|h\nabla U_h\|=h\|P U_h\|\le C_0+hC_1\). The term \(j=0\)
controls the total mass.

\begin{theorem}[Local transport]\label{thm:ch25-packet-transport}
For either realization on a bounded Lipschitz domain, let \(\mu_t\)
be any subsequential family of interior phase measures of \(U_h(t)\)
under \eqref{eq:ch25-packet-bounds}, as defined below. Suppose an
interior unit state has a trajectory up to time \(t\) with finitely
many hits, each transverse in a relatively open \(C^{1,1}\) patch,
and an endpoint in the interior. On a sufficiently small open neighborhood
\(G\) of that state in the unit shell,
\[
 \mu_t|_{\Phi_t(G)}=(\Phi_t)_*(\mu_0|_G).
\]
\end{theorem}

\subsection{Doubled chart}
Let \(\gamma(y)\) parametrize a patch by a \(C^{1,1}\) graph and
let \(n(y)\) be its inward unit normal. With an even smooth compactly
supported probability mollifier \(\phi\) in \(\RR^m\), put
\[
 F(y,s)=(\gamma*\phi_{|s|})(y)+s(n*\phi_{|s|})(y),\qquad
 F(y,0)=\gamma(y),
\]
where \(\phi_\sigma(y)=\sigma^{-m}\phi(y/\sigma)\) for \(\sigma>0\).
On a smaller parameter domain the convolutions use only the given
patch. For each derivative of order \(j\le2\) in \(y,s\) the
differentiated kernel has \(L^1\) norm \(O(|s|^{-j})\).
Since the even kernel reproduces affine functions, we can subtract
the affine Taylor polynomial of \(\gamma\) at \(y\) and the constant
\(n(y)\) before estimating the remainders. On the support of the
kernel these are \(O(s^2)\) and \(O(|s|)\), respectively. With the factor
\(s\) on the second convolution, also when one derivative hits that
factor, this gives
\[
 F_y=\gamma'(y)+O(|s|),\qquad F_s=n(y)+O(|s|),\qquad
 |\nabla^2 F|\le C\quad(s\ne0).
\]
Thus \(F\) is \(C^{1,1}\) across zero and smooth on the two open
sides. The first derivatives at zero are independent, so it gives
local coordinates with \(s>0\) inside.

(On a \(C^2\) patch one can also prescribe the Whitney data
\(\widetilde F=\gamma,\ \widetilde F_s=n,\ \widetilde F_{ss}=0\)
on \(s=0\), together with the corresponding tangential and mixed
derivatives, for a \(C^2\) extension~\cite{Whitney}. Compatibility
follows from the second-order Taylor estimate for \(\gamma\) and the
first-order estimate for \(n\). We use the convolution chart \(F\)
for both regularities.)

The doubled chart consists of \(F(y,s)\) for \(s\ge0\) and a second
copy \(F(y,-s)\) for \(s<0\). In the first copy write
\[
 a=|\det F'|,\qquad (g^{jk})=((F')^\top F')^{-1},\qquad C^{jk}=a g^{jk}.
\]
In the double, \(a\) and both diagonal blocks of the inverse metric
extend evenly, and the mixed entries extend oddly. Since
\(g^{s\alpha}=0\) for tangential indices \(\alpha\) and \(g^{ss}=1\)
on \(s=0\), the coefficients are Lipschitz across this seam.

In these coordinates let \(u\) be the odd extension of \(U_h(t)\)
for Dirichlet data and its even extension for Neumann data.
Then \(u\) is locally \(H^1\) and satisfies, with \(x=(y,s)\),
\(D_j=-i\partial_{x_j}\),
\begin{equation}\label{eq:ch25-equation}
 L_h u=ih\,a\,\partial_t u,\qquad
 L_h=\tfrac12\Big(\sum_{j,k}hD_j C^{jk}hD_k-a\Big).
\end{equation}
Indeed folding a test onto \(s>0\) gives the difference of its two
restrictions for Dirichlet data, of zero trace, and their sum for
Neumann data. These are admissible form tests. In Euclidean interior
coordinates we use \eqref{eq:ch25-equation} with \(a=1\), \(g^{jk}=\delta_{jk}\).

On compact subsets we have uniform bounds on \(u,h\nabla u,h^2\nabla^2u\)
in \(L^2\). For the last bound a smooth cutoff gives a localization
\(v\) of \(u\) supported a positive distance from the edge of the chart.
Then \(f=-\operatorname{div}(C\nabla v)\) is \(O(h^{-2})\) in \(L^2\)
by \eqref{eq:ch25-equation} and the first derivative bound. For a small
coordinate difference quotient \(\delta\) we test by \(\delta^*\delta v\).
Moving one quotient onto the flux gives a translated elliptic matrix
on \(\nabla\delta v\) and an error bounded by
\(C\|\nabla v\|\|\nabla\delta v\|\) from the coefficient differences.
Since \(\|\delta^*\delta v\|\le\|\nabla\delta v\|\), ellipticity gives
\[
 \|\nabla\delta v\|\le C\big(\|f\|+\|\nabla v\|\big).
\]
Weak limits as the step tends to zero prove the bound.

\subsection{Local phase measures}
For \(b\in C_c^\infty\) in the phase variables set \(B_h=\Op_h(b)\),
where
\[
 B_h u(x)=\int\check b(x,z)u(x-hz)\,dz,\qquad
 \check b(x,z)=(2\pi)^{-d}\int e^{iz\cdot\xi}b(x,\xi)\,d\xi .
\]
In a chart use an input cutoff equal to one on a neighborhood of the
spatial support. Changing it farther away costs \(O_N(h^N)\) for
every \(N\), also with fixed scaled derivatives, by kernel decay.
The integral \(\int\sup_x|\check b(x,z)|\,dz\) bounds the operator
norm on \(L^2\). Products and adjoints have the product and conjugate
symbols up to \(O(h)\) in this norm. In the composed or transposed
kernel one moves shifted spatial arguments back to \(x\), at cost
bounded by \(h\) times first moments of rapidly decreasing bounds.
In particular \(\|[c,B_h]\|\le C_b h\operatorname{Lip}(c)\) for a
Lipschitz multiplier \(c\). For \(c\) of class \(C^1\) on the chart,
uniform Taylor remainder on compact sets gives
\begin{equation}\label{eq:ch25-commutator}
 \frac ih[c,B_h]=\Op_h(-\nabla c\cdot b_\xi)+o(1),\qquad
 \frac ih[hD_j,B_h]=\Op_h(\partial_j b)+o(1)
\end{equation}
in operator norm. The first sign follows from
\(i z_j\check b=-(\partial_{\xi_j}b)^\vee\).

On a common subsequence in a countable atlas there are positive local
phase measures \(\mu_t\), weakly continuous on compact tests, with
\begin{equation}\label{eq:ch25-phase}
 \langle a B_h u,u\rangle\longrightarrow\int b\,d\mu_t
\end{equation}
uniformly on compact time intervals for each test. To see positivity
we localize \(u\) spatially. For a smooth compactly supported unit
\(L^2\) function \(g_0\) consider the packets
\[
 g_{q,\eta}(x)=h^{-d/4}g_0((x-q)/\sqrt h)e^{i\eta\cdot(x-q)/h}.
\]
By Plancherel the measure
\((2\pi h)^{-d}|\langle a^{1/2}u,g_{q,\eta}\rangle|^2\,dq\,d\eta\)
has mass \(\|a^{1/2}u\|^2\). Pairing it with \(b\) replaces
\(\check b(x,z)\) in the kernel by
\[
 \int g_0(v)\overline{g_0(v-\sqrt h z)}
              \check b(x-\sqrt h v,z)\,dv .
\]
This tends to \(\check b(x,z)\) in the integrated supremum norm by
dominated convergence. The two factors of \(a^{1/2}\) can be brought
together with error \(O(h)\) by the Lipschitz bound. Thus the limits
are positive. The bound on \(\partial_t u\) gives equicontinuity of
the pairings. Diagonal extraction for a countable dense set of tests
and exhaustion of the time axis give \eqref{eq:ch25-phase}. For the
physical interior measure, exhaustion by spatial cutoffs of modulus
at most one gives total mass at most \(\limsup_h\|V_h\|^2\).

Replacing either entry \(u\) in \eqref{eq:ch25-phase} by \(hD_j u\)
inserts the factor \(\xi_j\), also when both entries are differentiated
once. For compact frequency support move derivatives onto the kernels,
first with smooth spatial weights and then by uniform approximation
with fixed continuous weights. To remove a frequency cutoff on compactly
localized entries, the norm above \(|hD|>L\) is \(O(1/L)\), even on a
scaled first derivative, by the second derivative bound. This proves
convergence of moments through order two against fixed continuous
spatial weights. Equivalently one first tests with smooth frequency
cutoffs increasing to one, using the same tail estimate for the limiting
squared norms. The spatial weights remain fixed as \(h\to0\).

Pairing \(B_h u\) with \eqref{eq:ch25-equation} in the second slot,
integrating once by parts and using \(h\|\partial_t u\|=O(h)\) gives
\(\int (2p_g-1)b\,d\mu_t=0\) for all tests, where
\begin{equation}\label{eq:ch25-energy}
 p_g(x,\xi)=\tfrac12\sum_{j,k}g^{jk}(x)\xi_j\xi_k,\qquad
 \operatorname{supp}\mu_t\subset\{p_g=1/2\}.
\end{equation}

On either open side the measures agree with the interior measure
under the cotangent change of coordinates. Indeed for a position
change \(x=F(q)\) the scaled input difference in the kernel becomes
\[
 h^{-1}\big(F(q)-F(q-hz)\big)=F'(q)z+O(h|z|^2)
\]
on bounded sets. The input Jacobian tends uniformly there to
\(|\det F'(q)|\), canceled in Fourier inversion by changing
\(\xi\) to \(F'(q)^\top\xi\). Local bi-Lipschitz bounds give a common
rapid majorant in \(z\), so the kernel error tends to zero in norm.
The position density is already in \eqref{eq:ch25-phase}, and the sign
of the extension disappears in the pairing.

\subsection{Normal momentum}
To cross the seam we must control terms involving derivatives of the
Lipschitz coefficients. Fix \(t\) and put
\(f=\chi(y)s\vartheta(s/\delta)\), where \(\chi\ge0\) and \(\vartheta\)
are real smooth compactly supported functions, \(\vartheta=1\) near
zero. For \(M_h=f hD_s\) use unweighted pairings. By
\eqref{eq:ch25-equation},
\[
 \left|\left\langle \frac ih[L_h,M_h]u,u\right\rangle\right|
 \le C(\|M_hu\|+\|M_h^*u\|)\le C(\delta+h).
\]
The local \(H^2\) bound justifies the two form pairings by approximation.
Terms differentiating a coefficient \(c=C^{jk}\) or \(a\) cost
\(O(\delta)\), since \((i/h)[c,M_h]=-f\partial_s c\).
The remaining two terms use
\((i/h)[hD_j,M_h]=(\partial_j f)hD_s\).
Moving the outer derivative to the other entry in each pairing, and
using symmetry of \(C\), gives their sum as
\[
 \operatorname{Re}\sum_{j,k}\int
    (\partial_j f) C^{jk} hD_su\,\overline{hD_ku}\,dx+O_\delta(h).
\]
The error comes from \(h\partial_s\partial_j f\). We pass to
\eqref{eq:ch25-phase} at fixed \(\delta\) before letting \(\delta\)
decrease to zero.
The bounded derivatives \(\partial_j f\) tend pointwise to zero off
the seam and to \(\chi(y)\delta_{js}\) on it. Since
\(g^{ss}=1\) and \(g^{s\alpha}=0\) there, bounded convergence on
\eqref{eq:ch25-energy} gives
\begin{equation}\label{eq:ch25-normal}
 \int_{\{s=0\}}\chi(y)\xi_s^2\,d\mu_t=0 .
\end{equation}
At each time this excludes mass on the seam at nonzero normal momentum and leaves
open the possibility of mass at tangency.

\subsection{Seam transport}
For a smooth compact phase test \(b\) whose support near the seam
lies in \(|\xi_s|>\kappa\) for some \(\kappa>0\), we claim
\begin{equation}\label{eq:ch25-doubled-seam}
 \frac{d}{dt}\int b\,d\mu_t
 =\int \big(\partial_\xi p_g\cdot\partial_x b
           -\partial_x p_g\cdot\partial_\xi b\big)\,d\mu_t
\end{equation}
in distributions in time. The right side uses the two open sides.
By \eqref{eq:ch25-normal} it needs no value on the seam.

In differentiating the pairing in \eqref{eq:ch25-phase}, commuting
\(a\) past \(B_h\) costs \(O(h)\|\partial_t u\|\|u\|\), leaving
\(\langle(i/h)[L_h,B_h]u,u\rangle\) by \eqref{eq:ch25-equation}.
Away from the seam, \eqref{eq:ch25-commutator} and the derivative
pairings give the Hamiltonian derivative of \(b\) for
\(a(p_g-1/2)\) integrated against \(a^{-1}\mu_t\). The term with
\(\nabla a\) contains \(p_g-1/2\), zero by \eqref{eq:ch25-energy}.
This yields the indicated integrand.

After the commutator product rule and integration by parts, terms
where a scaled derivative hits the test operator pass to the limit
with continuous coefficients. The remaining terms pair
\((i/h)[c,B_h]\), \(c=C^{jk}\) or \(a\), between entries \(u\) or
scaled first derivatives. These operators are uniformly bounded.
For the moment consider \(b=f(x)b_0(\xi)\) with \(|\xi_s|>\kappa\)
on the frequency support. We separate a thin strip on the output
side with a smooth cutoff \(\theta_\delta\) equal to one on
\(|s|\le\delta\) and zero on \(|s|\ge2\delta\), with
\(0\le\theta_\delta\le1\). On its complement
\eqref{eq:ch25-commutator} applies for fixed \(\delta\), since kernels
crossing the seam there have rapidly decreasing tails.

Write \(b_0=b_1 b_2\) with both factors smooth, compactly supported
in \(|\xi_s|>\kappa/2\), and put \(T_j=b_j(hD)\). In the strip use
\[
 [c,T_1 T_2]=[c,T_1]T_2+T_1[c,T_2].
\]
In the first term move \(\theta_\delta\) through the scaled commutator
to \(T_2\). The cost is \(O_\delta(h)\) by the first moment of its
scaled kernel bound \(C|z|\,|\check b_1(z)|\). In the second term
apply \(T_1^*\) to the entry carrying the cutoff. Commuting fixed
smooth cutoffs past these multipliers also costs \(O_\delta(h)\).
In either case the other operator is bounded independently of \(\delta\).
For example, if the tested entry is \(hD_j u\), the squared norm
of \(\theta_\delta T_2 hD_j u\) tends, with chart localizations, to
\[
 \int \theta_\delta^2|b_2|^2\xi_j^2\,a^{-1}\,d\mu_t .
\]
After \(h\to0\) this integral tends to zero as \(\delta\downarrow0\)
by \eqref{eq:ch25-normal}. The adjoint gives the
same estimate with \(|b_1|^2\), and for \(u\) one omits \(\xi_j^2\).
Cauchy--Schwarz and bounded convergence in time make the strip
contribution tend to zero. On the complementary region the coefficient
derivatives are bounded, so \eqref{eq:ch25-normal} allows passage to
the two open sides without assigning a weak derivative on the seam.

Finite sums of separated tests suffice because a partition on compact
product boxes permits Fourier expansion on slightly larger boxes,
followed by cutoffs retaining a positive momentum margin. Smooth
convergence controls all the kernel moments used here. This proves
\eqref{eq:ch25-doubled-seam}, including the free equation in interior
coordinates.

\subsection{Travel coordinates}
Near \(s=0\), \(\xi_s\ne0\), convenient coordinates in the full phase
space are the seam data \((y_0,\xi_0)\), including the normal component
of the covector, and signed travel time \(\tau\) from the seam. For
\(\sigma=\pm1\) put \(F_\sigma(y,s)=F(y,\sigma s)\) on \(\sigma s>0\).
On the side selected by \(\sigma=\operatorname{sgn}(\tau\xi_{0,s})\),
define \((x,\xi)\) by
\[
 w_\sigma=F_\sigma'(y_0,0)^{-\top}\xi_0,\qquad
 F_\sigma(x)=\gamma(y_0)+\tau w_\sigma,\qquad
 \xi=F_\sigma'(x)^\top w_\sigma .
\]
This parametrizes Hamiltonian motion for \(p_g\) on that side. At
zero the two chart states agree and the normal speed in the double
is \(\xi_{0,s}\). The physical velocities have the same tangential
part and opposite normal components.

The map is locally bi-Lipschitz. On either side the direct formula
uses \(C^{1,1}\) position charts. For the inverse recover the straight
line from the position and covector and solve for the time of its
intersection with the boundary graph. The derivative of the hitting
equation in time stays bounded away from zero by transversality.
The implicit function theorem and the Lipschitz normal give a Lipschitz
inverse up to the seam. Both maps agree with their opposite-side
extensions at zero, giving the two-sided bounds after shrinking the box.

In a smaller box whose closure stays away from \(\xi_s=0\), a smooth
compact test \(\beta(y_0,\xi_0,\tau)\) pulls back to a Lipschitz
function \(b(x,\xi)\). On the open sides write
\(V=(\partial_\xi p_g,-\partial_x p_g)\). At points of differentiability
of \(b\) the straight flights give \(V\cdot\nabla b\) equal to the
continuous pullback of \(\partial_\tau\beta\). Rademacher's theorem
gives this identity for the weak gradient almost everywhere in volume.
Since the measure may be singular, we first smooth \(b\) by phase
convolution with a mollifier \(\rho_\varepsilon\). On compact subsets
off the seam,
\[
 |V\cdot\nabla(b*\rho_\varepsilon)
       -(V\cdot\nabla b)*\rho_\varepsilon|
 \le \omega_V(\varepsilon)\|\nabla b\|_\infty ,
\]
where \(\omega_V\) is the local modulus of continuity. The convolved
derivative therefore tends uniformly there to the continuous pullback.
It stays bounded throughout the box since \(V\) is bounded on the sides.
Retaining a smaller momentum margin, we can pass in
\eqref{eq:ch25-doubled-seam} by \eqref{eq:ch25-normal} and bounded
convergence, also in time.

In travel coordinates the image measure \(\nu_t\) thus satisfies
\(\partial_t\nu_t+\partial_\tau\nu_t=0\). Its pairing with a test
translated in \(\tau\) with speed one is constant in distributions
while the translated support stays in the box, hence constant at
every time by weak continuity. This proves local uniqueness by translation.

\begin{proof}[Proof of Theorem~\ref{thm:ch25-packet-transport}]
Compactness of the path gives a finite cover by flight and crossing
boxes, with subdivision times in their interior overlaps away from
the hits. With the interior limit fixed, a further subsequence suffices
for the finitely many doubled charts. Transversality at each hit and
positive clearance on the compact intervening subsegments allow us to
choose \(G\) so that the same boxes and times work for its trajectories.
We can therefore compose the translation identities and restrict to
unit energy by \eqref{eq:ch25-energy}.
At a crossing we follow one copy to the opposite one. Each open side
carries the physical measure, so no factor two occurs. Reversal gives
injectivity on these trajectories. The local equalities therefore
combine on countable unions by disjoint restriction.
\end{proof}
\section{Directional frequency tests}\label{sec:frequency}

Fourier inversion expresses a frequency test in terms of the inner
product of a packet with its own evolution. Localization in direction
as well as position detects a change of velocity even when the ray
returns to its starting point. We first filter the packet in frequency
so that the transport theorem applies. We can then remove the filter
locally about each nonzero time.

Fix a real \(b\in C_c^\infty(\Omega)\), extended by zero. For
\(z=(x,v)\in\RR^d\times S^{d-1}\) write \(dz=dx\,dS(v)\).
Let \(a_0\in C_c^\infty(\mathbb B^d)\) be real and radial with unit
\(L^2\) norm and nonzero integral. With \(R=h^{-1}\) and packet width
\(r=w_h=\sqrt h\), put
\[
 \begin{aligned}
 \psi_z(y)&=b(y)r^{-d/2}a_0((y-x)/r)e^{iv\cdot(y-x)/h},\\
 \lambda_{h,z}&=r^{-1}\sum_j|\langle\psi_z,u_j\rangle|^2\delta_{k_j-R}.
 \end{aligned}
\]
In coordinates parallel and perpendicular to \(v\) set
\(C_0=\int_{\RR^m}|\widehat a_0(0,\eta)|^2\,d\eta\). This is independent
of \(v\) by radiality and positive since \(\widehat a_0(0)\ne0\).

\begin{proposition}\label{prop:ch26-frequency-null}
Under the hypotheses of Theorem~\ref{thm:ch22-spectral-implication},
for almost every \(z\) and every Schwartz function \(g\),
\begin{equation}\label{eq:ch26-direction}
 \lim_{h\downarrow0}\int g(s)\,d\lambda_{h,z}(s)
   =(2\pi)^{-d}C_0 b(x)^2\int_{\RR}g(s)\,ds .
\end{equation}
\end{proposition}

\subsection{Filtered packet}
For small \(h\) all nonzero packets have centers in one compact set
\(K\subset\Omega\) containing the support of \(b\). Thus there is a
\(\tau_0>0\) for which the segments \(x+l v\), \(x\in K\),
\(|l|\le\tau_0\), have fixed positive clearance. On this time interval the
zero extension of
\(e^{-il(P-R)}\psi_z\) agrees in \(L^2\) with the free evolution to
\(O_N(h^N)\) for all \(N\).

After removing the scalar factor \(e^{ilR}\) from both waves, we
see from the Taylor estimate of \S\ref{sec:collar} that the initial
velocities of
\(e^{-ilP}\psi_z\) and \(e^{-ilP_0}\psi_z\) differ in norm by at most
\(C_M R(Rr)^{-M}\), with \(Rr=h^{-1/2}\). In the moving frame the
free multiplier is
\[
 \exp\{-il(|Rv+p/r|-R-v\cdot p/r)\}.
\]
A smooth cutoff to \(|p|<1/(2r)\) retains \(|p|\le1/(4r)\).
The omitted tails of the Fourier profile of \(a_0(Y)b(x+rY)\) are
rapidly small, including after fixed scaled space and time derivatives.
On the retained region write the phase difference as
\[
 r^{-2}(|v+rp|-1-rv\cdot p).
\]
Taylor's formula bounds it by \(C|p|^2\), its gradient by \(C|p|\)
and each derivative of order \(j\ge2\) by \(C_j r^{j-2}\), since
\(|v+rp|\ge1/2\). As \(Rr^2=1\), the quadratic term persists.

The retained moving profiles are uniformly Schwartz
and converge in Schwartz seminorms for bounded \(l\) to the inverse
transform of
\[
 e^{-il|p_\perp|^2/2} b(x)\widehat a_0(p),\qquad
 p_\perp=p-(p\cdot v)v .
\]
This follows by convergence with all derivatives on compact sets and
the uniform rapid tails. For a moving cutoff of fixed small radius
within the clearance, the rescaled distance on the transition region
is at least \(c/r\), so the wave residual is \(O_N(h^N)\) to every
order. Duhamel's formula as in \S\ref{sec:collar} and restoration of
the scalar factor prove the assertion for both signs of \(l\).

In free space \(\lambda_{h,z}\) is replaced by the image of
\[
 \frac{|\widehat{a_0 b(x+r\,\cdot)}(p)|^2}{r(2\pi)^d}\,dp
 \quad\text{under}\quad s=|Rv+p/r|-R .
\]
On the retained region the derivative in \(p_\parallel=v\cdot p\)
is at least \(c/r\). For fixed \(s,p_\perp\) the inverse there is
\[
 p_\parallel=\frac{\sqrt{(1+r^2s)^2-r^2|p_\perp|^2}-1}{r}
       \longrightarrow0,\qquad
 r^{-1}\frac{\partial p_\parallel}{\partial s}\longrightarrow1 .
\]
The other root lies in the discarded tail. Uniform rapid decay in
\(p_\perp\) and domination by \(C_N(1+|p_\perp|)^{-N}|g(s)|\) give
\eqref{eq:ch26-direction} for the free measure. Its unit interval
masses are uniformly bounded, since the inverse Jacobian is at most
\(Cr\) and the discarded total mass is rapidly small.

Fourier inversion and the short-time comparison give
\eqref{eq:ch26-direction} for tests with Fourier support in
\((-\tau_0,\tau_0)\). A positive majorant of a unit interval obtained
by dilating a multiple of \(\zeta\) in \S\ref{sec:windows} can have
this Fourier support. Translation preserves the absolute Fourier
weights, so the comparison error, even after division by \(r\), is
rapidly small uniformly in the interval. Hence
\begin{equation}\label{eq:ch26-unit}
 \sup_{s\in\RR}\lambda_{h,z}([s,s+1])\le C\mathbf1_K(x).
\end{equation}

For \(G(l)=\widehat g(-l)\) smooth and supported in \((-\tau,\tau)\),
\(0<\tau\le\tau_0\), the filtered packet is
\[
 V_h=r^{-1/2}g(P-R)\psi_z
     =\frac{1}{2\pi\sqrt r}\int G(l)e^{-il(P-R)}\psi_z\,dl .
\]
Its squared norms under \((P-R)^j\) are the integrals in
\eqref{eq:ch22-moments}. By \eqref{eq:ch26-unit} this gives
\eqref{eq:ch25-packet-bounds}, including \(j=0\).

In coordinates \(y=x+Sv+Z\), \(Z\perp v\), the zero extension satisfies
\begin{equation}\label{eq:ch26-profile}
 \begin{aligned}
 V_h(y)&=r^{-m/2}e^{iS/h}G(S)H_x(S,Z/r)+o_{L^2}(1),\\
 H_x(S,Y)&=\frac{b(x)}{2\pi}\,e^{iS\Delta_Y/2}
                         \int_{\RR} a_0(u,Y)\,du .
 \end{aligned}
\end{equation}
We may replace the wave by the free wave with the same smooth cutoff
in \(p\), equal to one for \(|p|\le1/(4r)\) and supported in
\(|p|<1/(2r)\). The discarded tail has \(L^2\) norm \(O_N(h^N)\) for
every \(N\), uniformly on the time support, so its integral against
\(G/(2\pi\sqrt r)\) is \(o(1)\). Under the change of variables
\(l=S-ru,\ Z=rY\) in the retained integral, the carrier becomes
\(e^{iS/h}\), the longitudinal profile argument is \(u\) and the
power of \(r\) is \(1-1/2-d/2=-m/2\).
After these factors are removed the integrand is bounded by
\[
 C_N(1+|u|+|Y|)^{-N}\mathbf1_{\{|S|\le\tau_0+r|u|\}} .
\]
Its integral in \(u\) decays rapidly in \((S,Y)\), uniformly for
\(r\le1\). Dominated convergence in \(L^2(dS\,dY)\) gives
\eqref{eq:ch26-profile}.

Transverse Plancherel gives
\(\|H_x(S,\cdot)\|_2^2=C_x=b(x)^2 C_0/(2\pi)^{m+2}\).
On the leading term in \eqref{eq:ch26-profile} the norm after applying
\(hD_y-v\) is \(O(h/r+h)\). Removing the carrier and using the first
kernel moment therefore permits replacement of a smooth compact test
\(b_1(y,\xi)\) by \(b_1(y,v)\) in the limiting pairing. Only the norm
of the remainder is needed. Rescaling the transverse position gives
\begin{equation}\label{eq:ch26-filtered-measure}
 \mu_0=C_x\int |G(l)|^2\,\delta_{(x+lv,v)}\,dl,\qquad
 \mu_0(T^*\Omega)=\lim_{h\downarrow0}\|V_h\|^2 .
\end{equation}

\subsection{Nonzero times}
By Lemma~\ref{lem:ch21-phase-flux} almost every interior unit state
has a complete trajectory, with only finitely many collisions on each
bounded time interval, all transverse in the open patches. Here the
surface-null complement and all its finite pullbacks are discarded.
The nullity hypothesis of Theorem~\ref{thm:ch22-spectral-implication}
allows us to fix such a nonperiodic \(z\), \(x\in K\), before choosing
any observation time.

Given \(t_0>0\), shrink \(\tau>0\) and take an interval \(I\) about
\(t_0\) so that \(\{\Phi_l z:|l|\le\tau\}\) is separated in phase space
from all \(\Phi_{t+l}z\), \(t\in I\), \(|l|\le\tau\). If the position
at \(t_0\) differs from \(x\), continuity of position suffices, even
at a hit. Otherwise \(t_0\) is inside a flight and nonperiodicity gives
a velocity gap. In either case there is a \(p\in C_c^\infty(T^*\Omega)\)
equal to one near the initial segment and zero near the observed states.

Fix \(t\in I\). Along any subsequence giving phase measures, the
initial measure \eqref{eq:ch26-filtered-measure} is transported in full
to the interior at time \(t\). In fact only finitely many \(l\) in
the support of \(G\) end at a hit at time \(t+l\), a null set for
\(dl\). The remaining states admit a countable cover by neighborhoods
from Theorem~\ref{thm:ch25-packet-transport}. On disjoint restrictions,
injectivity gives transported mass equal to \(\lim\|V_h\|^2\).
Unitarity bounds the whole interior mass by the same number. Thus
for \(p\) chosen with a positive separation margin, the final interior
measure is supported away from \(\operatorname{supp}p\).

The product and adjoint rules of \S\ref{sec:packet}, and the norm
comparison there with the half-wave, give
\[
 \|(1-\Op_h(p))V_h\|\longrightarrow0,\qquad
 \|\Op_h(p)^*e^{-it(P-R)}V_h\|\longrightarrow0 .
\]
Every subsequence admits this conclusion on a further subsequence,
so both limits hold without extraction. Cauchy--Schwarz yields
\begin{equation}\label{eq:ch26-nonzero}
 \int e^{-its}|g(s)|^2\,d\lambda_{h,z}(s)
 =\langle e^{-it(P-R)}V_h,V_h\rangle\longrightarrow0
 \qquad(t\in I).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:ch26-frequency-null}
by Fourier uniqueness]
The length of the initial segment used in \eqref{eq:ch26-nonzero} may
depend on \(t_0\). We remove the filter on each such interval \(I\).

By \eqref{eq:ch26-unit} vague subsequential limits \(\lambda_z\)
exist. Summing suprema over unit intervals controls the tails of
every Schwartz test uniformly, so along any such subsequence we
have convergence on these tests as well. The short-time calculation
already identifies the Fourier transform of \(\lambda_z\) on
\((-\tau_0,\tau_0)\) as \((2\pi)^{1-d}C_0 b(x)^2\delta_0\).

On \(I\), \eqref{eq:ch26-nonzero} gives
\(\widehat{|g|^2\lambda_z}=0\) whenever \(\widehat g\) is smooth with
support in \((-\tau,\tau)\). To remove the weight without exceeding
this Fourier support, we let \(g(s)=g_0(s/n)\) with \(g_0(0)=1\)
and \(\widehat g_0\) smooth of compact support. Each sufficiently
large fixed \(n\) is admissible. As \(n\to\infty\), multiplication by
\(|g_0(\cdot/n)|^2\) tends to the identity on Schwartz functions by the
derivative bounds and rapid tails of the test. Hence
\(\widehat{\lambda_z}=0\) on \(I\) in distributions.
This holds about every positive time for the fixed \(z\), and at
negative times by conjugation. Fourier uniqueness determines
\(\lambda_z\) on the whole line. All limits agree, and for \(x\notin K\)
both sides of \eqref{eq:ch26-direction} vanish for small \(h\).
\end{proof}
\section{Sharp counting}\label{sec:counting}

Averaging the directional limit over positions and velocities will
give the mass of each translated interior window. We then compare
the sharp step with a smoothing whose Fourier transform only sees
short times.
For a real \(b\in C_c^\infty(\Omega)\) let
\[
 dN_b(k)=\sum_j\|bu_j\|_2^2\,\delta_{k_j}(dk),\qquad
 N_b(R)=\int_{[0,R]}dN_b(k)=\int_\Omega b^2 e_R\,dx .
\]

\begin{proposition}\label{prop:ch27-sharp-count}
Under the hypotheses of Theorem~\ref{thm:ch22-spectral-implication},
for every Schwartz function \(g\),
\begin{equation}\label{eq:ch27-window}
 \lim_{R\to\infty}R^{-m}\int g(k-R)\,dN_b(k)
     =d c_d\|b\|_2^2\int_{\RR} g(s)\,ds .
\end{equation}
For each fixed such \(b\),
\(N_b(R)=c_d\|b\|_2^2 R^d+o(R^m)\).
\end{proposition}

\subsection{Averaging}
For the packets of \S\ref{sec:frequency} with \(r=w_h=\sqrt h\),
the average over the center can be computed exactly. If \(u\in L^2(\Omega)\)
and \(bu\) is extended by zero, Plancherel in \(x\) gives
\begin{equation}\label{eq:ch27-average}
 \begin{aligned}
 r^{-1}\int|\langle u,\psi_z\rangle|^2\,dz
 &=\frac{R^{-m}}{(2\pi)^d}\int_{\RR^d}
             |\widehat{bu}(\xi)|^2 W_R(\xi)\,d\xi,\\
 W_R(\xi)&=(rR)^m\int_{S^{d-1}}
            |\widehat a_0(r(\xi-Rv))|^2\,dS(v).
 \end{aligned}
\end{equation}
Indeed the modulated bump contributes
\(r^{d/2}\widehat a_0(r(\xi-Rv))\) up to conjugation, and
\(r^{d-1}=R^{-m}(rR)^m\).

The functions \(W_R\) are uniformly bounded and converge to \(C_0\)
uniformly for \(\big||\xi|-R\big|\le L'\) with \(L'\) fixed.
For \(R/2\le|\xi|\le2R\) use \(e=\xi/|\xi|\) and
\[
 |\xi-Rv|^2=(|\xi|-R)^2+R|\xi|\,|v-e|^2 .
\]
On a fixed small cap write
\(v=e\sqrt{1-|\eta|^2/(rR)^2}+\eta/(rR)\), \(\eta\in e^\perp\).
The rescaled surface density is bounded and tends to one. For bounded
radial offset the Fourier argument tends to \(-\eta\) uniformly on
compact \(\eta\)-sets. Radiality removes the dependence on \(e\).
The displayed identity gives an integrable rapid majorant in
\(\RR^m\), including the single angular variable for \(d=2\).
The rest of the sphere, and all directions outside the comparable
annulus in \(\xi\), contribute \(O_N((rR)^{-N})\) for every \(N\).

For \(k_j\ge1\), the interior support of \(b\) gives on \(\RR^d\)
\[
 \|(|D|-k_j)(bu_j)\|_2
 \le k_j^{-1}\|[-\Delta,b]u_j\|_2
 \le C_b k_j^{-1}(1+k_j)\le 2C_b .
\]
Here we divided by \(|D|+k_j\) and used \(\|\nabla u_j\|_2=k_j\).
For \(|k_j-R|\le L\) and \(R>L+1\), the squared Fourier mass of
\(bu_j\) where \(\big||\xi|-R\big|>L'>L\) is therefore at most
\(C_b/(L'-L)^2\). Proposition~\ref{prop:ch23-collar-layer} bounds
the number of these modes by \(O_L(R^m)\).

We sum \eqref{eq:ch27-average} for \(u=u_j\) against \(g(k_j-R)\).
In the window of width \(2L\), replacing \(W_R\) by \(C_0\) costs
\(o_{L,L'}(1)+O_{b,g,L}((L'-L)^{-2})\) after normalization.
Outside the window, with either weight, the unit interval bound of
Proposition~\ref{prop:ch23-collar-layer} gives a tail bounded by
\[
 C_b\sum_{|n|\ge L-1}(1+|n|)^m
                  \sup_{n\le s\le n+1}|g(s)|.
\]
This includes all low modes for large \(R\), without division by their
frequencies. On the left of \eqref{eq:ch27-average} the sum equals
\(\int\!\int g(s)\,d\lambda_{h,z}(s)\,dz\).
By \eqref{eq:ch26-unit} and Proposition~\ref{prop:ch26-frequency-null}
it tends to
\[
 \frac{|S^{d-1}|}{(2\pi)^d}C_0\|b\|_2^2\int_{\RR} g(s)\,ds .
\]
Taking \(R\to\infty\), then \(L'\to\infty\), then \(L\to\infty\)
and canceling \(C_0>0\) gives \eqref{eq:ch27-window}, since
\(|S^{d-1}|/(2\pi)^d=d c_d\).

\subsection{Interior trace}
Dilate the even density \(\zeta\) of \S\ref{sec:windows}, keeping
integral one, so that \(\widehat\zeta\) is supported in
\((-T,T)\) with \(T<\operatorname{dist}(\operatorname{supp} b,\Gamma)\).
For \(F_R=\mathbf1_{[-R,R]}*\zeta\) we have the exact trace identity
\begin{equation}\label{eq:ch27-trace}
 \int F_R(k)\,dN_b(k)
   =d c_d\|b\|_2^2\int_0^\infty F_R(k) k^m\,dk .
\end{equation}
Indeed the free cosine wave with initial displacement \(bu\) and zero
velocity stays in the interior up to time \(T\) in either direction.
For smooth data integrate the wave energy on backward cones. The
lateral flux has the required sign by
\(2|u_t\partial_\nu u|\le |u_t|^2+|\nabla u|^2\). Density gives the
support assertion for \(L^2\) data. By uniqueness for smooth data and
the \(L^2\) cosine bound, these waves give \(\cos(tP)bu\) for either
realization at the indicated times.

Evenness and Fourier inversion therefore identify \(bF_R(P)b\)
with the localized free multiplier. The spectral trace converges by
Proposition~\ref{prop:ch23-collar-layer}. Since \(F_R\ge0\), the free
trace is the squared Hilbert--Schmidt norm of \(F_R(|D|)^{1/2}b\).
Plancherel gives \((2\pi)^{-d}\|b\|_2^2\int_{\RR^d}F_R(|\xi|)\,d\xi\),
which proves \eqref{eq:ch27-trace}.

\subsection{Removing smoothing}
For \(k\ge0\) the lower endpoint of the smoothed interval gives a
rapid error. In fact
\[
 \mathbf1_{[0,R]}(k)-F_R(k)=J(k-R)+\int_{k+R}^\infty\zeta(u)\,du,
 \qquad
 J(s)=\mathbf1_{\{s\le0\}}-\int_s^\infty\zeta(u)\,du .
\]
The last tail in the difference is \(O_N((1+k+R)^{-N})\) for every
\(N\). The function \(J\) is rapidly decreasing at both ends, odd
off its jump at zero, and has integral zero.

\begin{proof}[Proof of Proposition~\ref{prop:ch27-sharp-count}]
It remains to pass from \eqref{eq:ch27-window} to the sharp interior
count. For the test \(J\) the unit interval estimate controls the
tails as in the averaging argument. Near the jump we replace \(J\) on
\([-\delta,\delta]\) by a smooth transition with uniformly bounded
values. The absolute difference is bounded by a smooth nonnegative
majorant supported in \([-2\delta,2\delta]\) of integral \(O(\delta)\).
By \eqref{eq:ch27-window} its contribution after division by \(R^m\)
has upper limit \(O_b(\delta)\), including any atom at \(k=R\).
Letting \(\delta\downarrow0\) proves that the normalized \(J\) integral
tends to zero. For the free density the corresponding integral is
\[
 R^{-m}\int_0^\infty J(k-R)k^m\,dk
 =\int_{-R}^\infty J(s)(1+s/R)^m\,ds\longrightarrow0
\]
by dominated convergence. The lower endpoint error integrates to
\(O_N(R^{-N})\) for any \(N\) on both sides by increasing its decay
order. Hence in \eqref{eq:ch27-trace} we may replace \(F_R\) by the
indicator at cost \(o(R^m)\). Integrating \(d c_d k^m\) from zero to
\(R\) gives the asserted interior count.
\end{proof}

\subsection{Boundary and strict cutoffs}
The cosine identity includes the Neumann zero frequency. Its
multiplicity is finite by compactness, so its contribution is \(O(1)\),
in particular \(o(R)\) in dimension two.

\begin{proof}[Proof of Theorem~\ref{thm:ch22-spectral-implication}]
At fixed small \(a>0\) the choice \(b=b_a\) separates the interior
contribution from the collar. Since \(b_a^2+\chi_a=1\),
Proposition~\ref{prop:ch27-sharp-count} gives
\[
 R^{-m}\big(N_X(R)-c_d|\Omega|R^d\big)
    =R^{-m}\int_\Omega\chi_a E_R\,dx+o_a(1).
\]
After subtraction of \(\epsilon_X c_m|\Gamma|/4\), we take the upper
limit of the absolute value as \(R\to\infty\) and then let
\(a\downarrow0\). The second line of \eqref{eq:ch22-collar-goal}
proves \eqref{eq:ch22-counting-goal} for the weak cutoff.

For fixed \(\delta>0\) and \(R>\delta\),
\[
 N_X(R-\delta)\le\#\{j:\lambda_{j,X}<R^2\}\le N_X(R+\delta).
\]
After subtraction of the two terms at \(R\) and division by \(R^m\),
the outer expressions tend to \(\mp d c_d|\Omega|\delta\),
respectively. Let \(\delta\downarrow0\). In particular, the multiplicity
at \(R^2\) is \(o(R^m)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:count}]
A \(C^2\) boundary satisfies the open patch hypothesis. On the entire
class in the statement, Theorem~\ref{main:null} gives the required
nullity in the interior unit phase space over all regular periods.
Theorem~\ref{thm:ch22-spectral-implication} gives both counts for
either convention at the threshold. In particular, in the plane
\[
 N_X(R)=\frac{|\Omega|}{4\pi}R^2+\epsilon_X\frac{|\Gamma|}{4\pi}R+o(R),
 \qquad \epsilon_D=-1,\quad\epsilon_N=+1 .\qedhere
\]
\end{proof}

\subsection{Spatial weights up to the boundary}

Write \(\rho=\rho_\partial\) on \(\Omega\). A bounded measurable
function \(w\) has interior trace \(w_\Gamma\) here if, for surface
almost every \(p\),
\[
 \lim_{r\downarrow0}r^{-d}
 \int_{\Omega\cap\mathbb B(p,r)}|w(x)-w_\Gamma(p)|\,dx=0 .
\]
The uniform interior volume lower bound on Lipschitz domains identifies
the trace almost everywhere with a limit of ball averages, hence it
is measurable and bounded by \(\|w\|_\infty\). This class includes
bounded functions of bounded variation on Lipschitz
domains by the trace theorem~\cite[Theorem~3.87]{AFP}.

\begin{theorem}[Weighted sharp counts]\label{thm:weighted}
Let \(\Omega\subset\RR^d\) be bounded and Lipschitz, \(d\ge2\).
For a bounded real weight \(w\) with interior trace and
\(0<\alpha<1\), either boundary condition gives
\begin{equation}\label{eq:weighted}
 \begin{aligned}
 \sum_{k_j\le R}\int_\Omega w\rho^{-\alpha}|u_j|^2\,dx
 &=c_d R^d\int_\Omega w\rho^{-\alpha}\,dx\\
 &\quad+\epsilon_X K_{d,\alpha}R^{m+\alpha}
                \int_\Gamma w_\Gamma\,dS+o(R^{m+\alpha}),
 \end{aligned}
\end{equation}
where \(m=d-1\) and
\[
 K_{d,\alpha}=\int_0^\infty s^{-\alpha}\Bim(s)\,ds
 =\frac{2^{\alpha-1}|\mathbb B^m|}{(2\pi)^d}
 \Gamma(1-\alpha)\sin(\pi\alpha/2)
 \mathrm B(\alpha/2,1+m/2)>0 .
\]
At \(\alpha=0\), under the hypotheses of Theorem~\ref{main:count},
\eqref{eq:weighted} holds with \(K_{d,0}=c_m/4\) if
\(w\in BV(\Omega)\cap L^\infty(\Omega)\) or \(w\) is Dini continuous
on \(\overline\Omega\). Both statements allow the strict cutoff.
\end{theorem}

\begin{proof}
The sums are integrals of the diagonal, finite by
\eqref{eq:ch22-heat-bound} and \(|\{x\in\Omega:\rho(x)<t\}|=O(t)\).
We first record the local estimate
\begin{equation}\label{eq:depth-bound}
 |E_R(x)|\le C R^m\min\{R,\rho(x)^{-1}\},\qquad R\ge1 .
\end{equation}
For \(R\rho\le2\) use \eqref{eq:ch22-heat-bound}. Otherwise put
\(t=\rho(x)/2\) and \(\zeta_t(s)=t\zeta(ts)\), using the density
of \S\ref{sec:windows}. The even measures
\[
 \tfrac12\sum_j |u_j(x)|^2(\delta_{k_j}+\delta_{-k_j}),
 \qquad \tfrac12 d c_d |s|^m\,ds
\]
agree after convolution with \(\zeta_t\). Indeed the symmetrized
translate of this test uses only cosine times of modulus less than
\(t\). The interior wave comparison in \eqref{eq:ch27-trace} applies
to smooth unit-integral averages shrinking to \(x\) in both slots.
The heat bound and rapid decay give a summable majorant on unit
frequency intervals by Cauchy--Schwarz. Positivity of \(\zeta\)
on \([-1,1]\) now bounds either mass within \(1/t\) of \(s\) by
\(Ct^{-1}(|s|+t^{-1})^m\). Smoothing the indicator of \([-R,R]\)
costs at most \(C_N(1+t\,||s|-R|)^{-N}\) pointwise. Summing on
intervals of length \(1/t\) from the endpoints with \(N>m+1\) gives
\eqref{eq:depth-bound}.

For \(0<\alpha<1\) put \(h=R^{-1}\) and integrate the defect as
in \S\ref{sec:wavelength}. At fixed positive distance from the
boundary the normalized contribution is \(O(h^\alpha)\). In each
boundary chart write \(x=p+hu e\), so \(\rho(x)\asymp hu\).
After division by \(R^{m+\alpha}\) the absolute integrand relative
to \(dS(p)\,du\) is bounded by
\(C u^{-\alpha}\min(1,u^{-1})\), integrable at both ends.
On every strip \(0<\delta<u<M\) one can replace \(w(p+hu e)\)
by \(w_\Gamma(p)\) in \(L^1(dS\,du)\). Indeed, average the difference
through \(w_\Gamma(p')\) over graph bases within \(h\) of the base
of \(p\). The difference of traces tends to zero by translation
continuity in \(L^1\). Interchanging the integrals bounds the other
term by
\[
 C\int_\Gamma h^{-d}
   \int_{\Omega\cap\mathbb B(p',C_M h)}
         |w(x)-w_\Gamma(p')|\,dx\,dS(p')=o(1)
\]
by the trace property and bounded convergence.
With \(s=a_p u\) as before, \eqref{eq:ch24-halfspace-limit} now
gives the integral for \(K_{d,\alpha}\). To evaluate it we insert
\(e^{-\eta s}\), \(\eta>0\), and slice the unit ball at height \(z\).
The inner integral is
\(\Gamma(1-\alpha)\operatorname{Re}(\eta-2\mathrm i z)^{\alpha-1}\).
The bound \(C|z|^{\alpha-1}\) permits passage to the limit
\(\eta\downarrow0\). Substitution of \(z^2\) in the even integral
then gives the beta factor.

For \(\alpha=0\) the majorant at infinity is no longer integrable.
At fixed \(a>0\), Proposition~\ref{prop:ch27-sharp-count} gives
\(\int b_a^2 w E_R=o(R^m)\) by smooth \(L^1\) approximation,
polarization and \eqref{eq:depth-bound} on the interior support.
The wavelength layer with \(\chi_{M/R}\) admits the same trace
replacement as above for fixed \(M\), with bounded domination at zero.
It remains to insert \(w\) in the intermediate layers of
\eqref{eq:ch23-dyadic-error}.

On each layer \(c t\le\rho\le C t\) of the telescoping sum replace
\(w\) by its convolution at radius \(ct/4\) with a smooth probability
kernel. The product with the layer cutoff has exactly the derivative
bounds used in \S\ref{sec:collar}. The normalized replacement error
is bounded by \(C\) times the \(L^1\) error on the layer divided by
\(t\), by \eqref{eq:depth-bound}. For modulus of continuity
\(\omega\) this costs \(O(\omega(ct/4))\), summable with sum tending
to zero as \(a\downarrow0\) by \(\int_0^1\omega(t)\,dt/t<\infty\).
For a bounded \(BV\) function the cost is at most
\(C|Dw|(\{ct/2<\rho<2Ct\})\). Indeed, the estimate follows by
integrating the gradient along the translation segments for interior
mollifications and passing to the \(L^1\) limit with the segments
inside the enlarged layer. These layers have bounded overlap. In the \(BV\)
case the resulting estimate is
\[
 R^{-m}\left|\int_\Omega w(\chi_a-\chi_{M/R})E_R\,dx\right|
 \le C_w\big(a+M^{-1/2}+I(Ca)\big)+C|Dw|(\{0<\rho<C'a\}).
\]
The variation on the right tends to zero by continuity from above
inside \(\Omega\). This proves the formula by
the same successive limits in \(R,M,a\).

Finally the comparison at \(R\pm\delta\) for the constant weight
\(w=1\) bounds the mass of a jump by \(o(R^{m+\alpha})\), letting
\(\delta\downarrow0\) after \(R\to\infty\). Multiplication by
\(\|w\|_\infty\) gives the strict cutoff for signed weights.
\end{proof}

The constants satisfy
\[
 \lim_{\alpha\downarrow0}K_{d,\alpha}=\frac{c_m}{4},
 \qquad \lim_{\alpha\uparrow1}(1-\alpha)K_{d,\alpha}=c_d .
\]
The first limit follows by integrable decay and the second by
continuity at \(s=0\), where \(\Bim(0)=c_d\).
The upper endpoint is sharp for a statement covering both boundary
conditions. For \(w=1\) and \(\alpha\ge1\) even the Neumann constant
mode has infinite weighted mass, as is seen in a single graph chart.
\appendix
\makeatletter
\def\toclevel@section{0}
\def\toclevel@appendix{0}
\makeatother
\addtocontents{toc}{\protect\addvspace{.4\baselineskip}}
\section{The optimal uniform order}\label{app:order}

At a fixed point the order is the least degree of a nonzero term of
the displacement, or infinity if its Taylor series vanishes. Agreement
through order \(j\) means that the order exceeds \(j\). Smooth local
conjugacy preserves the order. For absolute periodicity of infinite
order in the sense of Safarov and Vassiliev~\cite{SV} we use the collision-map
formulation of \cite[Conjecture~3]{Callis}. The finite test first
allows different mirrors at every visit. To find the least bound we
require a single wall at each distinct vertex.

\begin{theorem}[Uniform finite order]\label{thm:appA-uniform-order}
For \(d\ge2\) and \(q\ge1\) the least positive bound \(\Nstar(d,q)\)
on the orders of \(B^q-\id\) at regular fixed points on all bounded
smooth Euclidean tables exists and is computable. For this iterate
the same bound holds on \(C^{\Nstar(d,q)+1}\) tables, and the regular
fixed set has section measure zero. We give no growth estimate
in \(q\) or bound on the running time of the search.
\end{theorem}

\subsection{Unrestricted finite test}
We use the polygon equations of
\cite[\S2]{GK} in the jet test described
in~\cite[Theorem~A.1, Lemma~A.2 and \S A.4]{PWsmooth}.
With \(m=d-1\) and \(j\ge1\), the unknowns are polynomials of degree
at most \(j\) in \(2m\) variables \(s\) for the positions \(P_i\),
lengths \(\ell_i\) (\(1\le i\le q\)), directions \(u_0,\ldots,u_q\),
and two \(m\)-tuples \(a,b\). With \(P_{q+1}=P_1\), the equations
through degree \(j\) are
\[
\begin{aligned}
 |u_i|^2&=1\quad(0\le i\le q), &u_q&=u_0,\\
 P_{i+1}-P_i&=\ell_i u_i\quad(1\le i\le q),\\
 u_{0,k}&=a_k u_{0,d}, &P_{1,k}&=b_k+a_kP_{1,d}\quad(1\le k\le m).
\end{aligned}
\]
For \(h_i=u_{i-1}-u_i\), we also require \(h_i\cdot dP_i=0\) through
degree \(j-1\). At zero the conditions are
\[
 u_{0,d}\ne0,\qquad \det d(a,b)\ne0,\qquad
 \ell_i>0,\qquad |h_i|^2>0,\qquad \rank dP_i=m.
\]
Call this system \(\mathsf T_j(d,q)\). A positive sum of squares of
the \(m\)-rowed minors suffices for the rank test, since \(h_i\)
annihilates the image. All tests are polynomial over \(\mathbb Q\).

A regular return agreeing through order \(j\) on \(C^{j+1}\) pieces
supplies these jets. At the cut just before the first hit the initial
line gives coordinates. Choose the last axis so that \(u_{0,d}\ne0\).
The reflected lines depend \(C^j\)-smoothly on the input.
Reversibility and transverse incidence give the ranks.
The last line agrees through order \(j\) with the initial line, so
its next intersection agrees to that order with \(P_1\).

There is no simultaneous real formal solution. At each mark complete
\(m\) independent components of \(P_i\) to formal parameters. The
component of \(h_i\) in the remaining coordinate is a unit by
the chosen minor. The contact equation forces all partial derivatives
of that coordinate in the extra parameters to vanish. This gives a
formal graph with normal parallel to \(h_i\). Since
\(u_{i-1}\cdot h_i=|h_i|^2/2\), intersection is transverse and
reflection sends \(u_{i-1}\) to \(u_i\). In the independent coordinates
\((a,b)\) the oriented line returns identically. Its central action is
\(\sum_i\ell_i(0)>0\), contrary to Theorem~\ref{main:action}.

\subsection{Termination and signed variant}
Suppose solutions exist at orders tending to infinity. After padding
their coefficient lists by zeros, we can extract a diagonal subsequence
over the countably many rational polynomials in these slots on which
each polynomial eventually has constant sign in \(\{-1,0,1\}\).
Modulo eventual equality the polynomial expressions form an ordered
domain, since every nonzero element has eventual strict sign.
Over its fraction field the slots give formal series satisfying all
the equations. Each coefficient comparison holds eventually.

The fraction field of the full power series ring over this coefficient
field inherits an order from its embedding in iterated Laurent series
with positive infinitesimal variables. The strict tests hold there by
their constant terms, with nonvanishing expressed by positive squares.
On the differential subfield generated over \(\mathbb Q\) by the
finitely many unknown series under the commuting formal partials,
Lemma~\ref{lem:ch20-real-taylor} gives real Taylor series satisfying
the same autonomous differential equations, with
the finite strict tests at their new center. By the formal graph argument
above, this contradicts Theorem~\ref{main:action}.
Taking limits of real centers could have lost
both transversality and the rank tests.

Quantifier elimination over real closed fields thus finds a first
infeasible \(\mathsf T_j\). Its index \(N(d,q)\) bounds the order
even on separately prescribed pieces. The resulting fixed-set
nullity on \(C^{N(d,q)+1}\) pieces gives the billiard implication
of \cite[Conjecture~5]{GK} at this regularity.

For an oriented return followed by \(g(x)=Ox+t\), we adjoin
\(O^tO=I\) and \(dO=dt=0\). The closing equations become
\[
 Ou_q=u_0,\qquad P_1-(OP_q+t)=\ell_q u_0.
\]
The only length condition is now \(\sum_i\ell_i(0)\ne0\). All rank
and normal tests remain in force. Individual signed lengths may
vanish. Telescoping gives
\[
 \sum_i\ell_i=\sum_i(u_{i-1}-u_i)\cdot P_i-(Ou_q)\cdot t .
\]
The Taylor homomorphism keeps the motion constant in the parameters.
Theorem~\ref{main:action} again excludes a simultaneous solution,
so this search gives a uniform bound for nonzero action as well,
including the line returns of Proposition~\ref{prop:ch21-exterior-rays}.

\subsection{Common finite and infinite jet realization}
The construction below serves both the finite test
in~\cite[\S A.4]{PWsmooth} and the conditional realization
in~\cite[Appendix~A]{PWhigher}.

\begin{lemma}[Realization of the wall jets]\label{lem:appA-realization}
Let \(d\ge2\). Let a closed polygon have positive flights, distinct consecutive
vertices and no vertex on an open edge. At each distinct vertex fix
one orthonormal frame with last axis inward and one graph jet, through
degree \(j+1\) or to all orders, of zero value and gradient there.
Use it at every visit to that vertex. Suppose the two incident
half-edges at each visit point strictly inward and satisfy specular
reflection. A bounded connected \(C^\infty\) table realizes the jets
and the polygon by regular first flights. The resulting line return
agrees with the prescribed composition through degree \(j\), or to
all orders in the infinite case.
\end{lemma}

\begin{proof}
We realize each jet on the cap of a small obstacle, leaving the open
edges of the polygon free. The local height is the polynomial itself
for a finite jet and is supplied by Borel's extension theorem for an
infinite jet. The vertices admit disjoint ball neighborhoods missing
all nonincident edges. In the coordinates \((X,z)\) at one vertex
the outgoing half-edges, including the reversed incoming ones, satisfy
\(z\ge c|(X,z)|\) for some \(c>0\). Inside the neighborhood we place a
smaller closed ball tangent at the vertex from below and replace its
upper cap near zero by the chosen graph, interpolating back to the
sphere with a smooth cutoff.

With the sphere fixed, both heights are \(O(|X|^2)\). Shrinking the cutoff
radius keeps the cap strictly below every incident half-edge away
from zero and strictly above the lower cap. This change is a
diffeomorphism of the ball onto the modified obstacle. Indeed, the
height difference extends vertically with a fixed smooth cutoff equal
to one near the top and supported away from the lower hemisphere.
The vertical derivative of the resulting translation map stays
positive as the height difference tends uniformly to zero.

Each translation can be supported strictly inside the corresponding
vertex neighborhood. These maps are ambient diffeomorphisms, since
on every vertical line they are strictly increasing and equal to the
identity outside a compact interval. Their product fixes the boundary
of a large open ball containing the neighborhoods and the polygon.

Our table is the complement of the closed modified obstacles in this
open ball. For path connectivity we can pull back by the product
diffeomorphism. Given two points outside the round obstacles in the
ball, we may enlarge the obstacles slightly and concentrically,
keeping the enlarged balls disjoint, inside their neighborhoods and
away from the two points. Each portion of the joining segment inside
an enlarged ball can be replaced by a path on its sphere, since the
sphere is path connected for \(d\ge2\). In the plane a circular arc
suffices, strictly outside the deleted
closed disk. Pushing the path forward proves connectivity. The
boundary components are disjoint smooth images of spheres.

In the modified table all open edges lie inside, even with retracings
or crossings away from vertices. Transversality and
clearance on compact middle segments preserve the first-hit branches
for nearby rays. Implicit uniqueness identifies the Taylor jets of
the intersections and reflections with the prescribed composition.
\end{proof}

\begin{theorem}[One infinitely flat return]\label{thm:appA-flat-return}
Suppose the regular fixed set of \(B^q\), \(q\ge2\), has positive
section measure on a bounded \(C^2\) table in dimension \(d\ge2\).
Then a bounded connected smooth table in the same dimension has a
regular \(q\)-return whose Taylor series is the identity. One may
prescribe the pattern of repeated vertices of any positive piece
with constant pattern.
\end{theorem}

\begin{proof}
We return to the construction of Theorem~\ref{thm:ch20-formal-integration}
before excluding positive action. To ensure that repeated visits use
one wall, we fix the equality partition of the vertices on the positive
piece before forming the measured fields and use common axes within
each block. The right inverse of the common position submersion in
Section~\ref{sec:integration} then identifies the entire graphs in
a block, even between a selection and an omission.

There is a second constraint on specialization. An open edge must not
acquire an intervening vertex. In Lemma~\ref{lem:ch20-real-taylor}
we retain the positive lengths, the inward half-edge signs relative to
\(-n_i\), the position and line minors and the positive squared distances
between distinct vertices. For each nonincident vertex \(Q\) and edge
\([A,A+v]\), with \(w=Q-A\), we retain in addition one true strict
test among
\[
 w\cdot v<0,\qquad w\cdot v>|v|^2,\qquad
 |w|^2|v|^2-(w\cdot v)^2>0 .
\]
Since \(v\ne0\), the last test holds off the supporting line, even
for projection onto an endpoint. On the line the first-hit condition
and distinctness put \(Q\) strictly beyond an endpoint, giving one of
the first two tests. These finitely many choices, like the equality
partition, are made on a positive subpiece before the measured fields
are formed. After regraphing in the inward frames we can apply
Lemma~\ref{lem:appA-realization} to the common infinite jets. Local
conjugacy transfers the formal identity to the collision section.
\end{proof}

This implication constructs one orbit without specifying its least
period. Its hypothesis is excluded independently by
Theorem~\ref{main:null}.

\subsection{Physical decision procedure}
The unrestricted test gives an upper bound \(N(d,q)\). To find the
least uniform bound \(\Nstar(d,q)\) over all physical tables we must
decide which visits share a wall jet and which chords are first flights.
\begin{proof}[Proof of Theorem~\ref{thm:appA-uniform-order}]
At order \(j\) there are only finitely many partitions of the visits
by equality of vertices. For each block we introduce real variables
for its point, inward orthonormal frame and one graph polynomial
through degree \(j+1\). We impose all geometric conditions of
Lemma~\ref{lem:appA-realization}, with distinct points for distinct
blocks. Exclusion of an intervening vertex is a real first-order
condition on the segment parameter. The remaining test is agreement
with the identity through degree \(j\) of the indicated composition
of branches in an initial oriented line chart.

There are finitely many choices of a nonzero direction component
and its sign. Normalization uses the unit equation with this sign.
At every hit the constant intersection is prescribed. Each new
homogeneous part of the intersection parameter solves a linear
equation with coefficient the nonzero normal component. Reflection
uses the graph gradient through degree \(j\). Clearing the unit
denominators makes equality of the oriented directions and intercepts
a finite polynomial test.

Every success is realized on a smooth table by
Lemma~\ref{lem:appA-realization}. Necessity uses only \(C^{j+1}\)
regularity. Quantifier elimination therefore finds a first failure
for all partitions by \(j=N(d,q)\). Its index is the least positive
bound, since every smaller success gives a counterexample to that
smaller bound. For \(q=1\) the first test fails vacuously, giving
\(\Nstar(d,1)=1\).

At a zero of order \(k\le\Nstar(d,q)\) some derivative of order
\(k-1\) of a displacement component vanishes with nonzero gradient.
On a \(C^{\Nstar(d,q)+1}\) table the corresponding level set is
locally \(C^1\). Counting charts, derivatives and components gives a
countable \(C^1\) hypersurface cover and hence section nullity.
Suspending in the \(C^1\) open-flight charts gives the corresponding
cover in the interior. This proves the uniform and finite regularity
assertions of Theorem~\ref{main:smooth}.
\end{proof}
\section{Examples and tubes}\label{app:examples}

The order of a return can change when the same orbit is traversed
twice. We first compute the order for short periods, then examine
the fourth iterate on a doubled normal chord. The examples will also
distinguish near returns from neighborhoods of exact returns.
\subsection{Short periods}
For a variation of a unit ray through \(P\) write
\((Y,V)=(\operatorname{pr}_{u^\perp}\delta P,\delta u)\).
A flight of length \(x\) sends this pair to \((Y+xV,V)\).
At a reflection use the outward normal \(n\), \(S=dn\),
\(R=I-2nn^t\), and \(\gamma=n\cdot u_->0\).
Let \(T\) project the tangent plane onto \(u_+^\perp\).
The reflection acts by
\begin{equation}\label{eq:appB-kick}
 (Y,V)\longmapsto(RY,RV+KRY),\qquad K=-2\gamma T^{-t}ST^{-1}.
\end{equation}
Indeed the point variation \(X\) is tangent, so \(TX=RY\), and \(T\)
is invertible by transversality. Differentiating \(u_+=Ru_-\) gives
the correction \(-2\gamma SX-2(u_-\cdot SX)n\) to \(RV\).
It is perpendicular to \(u_+\) and pairs with \(TX'\) as
\(-2\gamma\langle SX,X'\rangle\) for every tangent \(X'\).
Transporting the perpendicular frames by each \(R\) thus leaves
\(Y\) fixed at the hit and adds \(KY\) to \(V\) in the new frame.

\begin{proposition}\label{prop:appB-short-orders}
For every \(d\ge2\), \(\Nstar(d,2)=1\) and \(\Nstar(d,3)=2\).
A planar orbit of least period four can have order three.
\end{proposition}

\begin{proof}
A doubled chord is normal at both ends. The linear reflections agree.
If the return derivative were the identity, starting with \((0,V)\)
for \(V\ne0\) would give both \(xV\) and \(-xV\) at the opposite end
by forward and backward travel along the chord of length \(x\).

A transverse triangle with positive flights is noncollinear.
Let \(x,y,z\) be the successive sides and \(L=x+y+z\). The product
of the three linear reflections fixes the first direction, reverses
its perpendicular in the triangle plane and fixes the orthogonal
complement of that plane. Call the resulting transverse involution
\(H\). If the return derivative is the identity, the unfolded
variation starting at \((0,V)\) ends at \((0,HV)\). Computing the
position at the third vertex from both ends gives, for the middle
reflection,
\[
 (x+y)V+xyKV=-zHV,\qquad K=-\frac{(x+y)I+zH}{xy}.
\]
For the in-plane unit tangent \(e\) let \(\kappa=\langle Se,e\rangle\).
Since \(|Te|=\gamma\), the in-plane eigenvalue is \(-2\kappa/\gamma\).
The cosine law gives \(4xy\gamma^2=(x+y-z)L\). Thus we recover
the relation of Wojtkowski~\cite[\S4]{Wojtkowski} and Merenkov and
Zharnitsky~\cite[Proposition~4.1]{MZ},
\begin{equation}\label{eq:appB-triangle}
 \kappa L=2\gamma^3 .
\end{equation}

Agreement through order two would imply \eqref{eq:appB-triangle}
to first order along every variation. In fact, over
\(\RR[s]/(s^2)\) the three flights close and the return derivative
is the identity, also at every cyclic cut by conjugacy. The first
two edges span a plane with invertible Gram matrix. The reflection
law puts the three normals in that plane. All the preceding
projections and identities therefore apply over this ring.

Fix the middle point and vary the outgoing direction within the
triangle plane. Its incoming reflection stays in the plane, so the
normal curvature is unchanged. The perimeter is stationary since
each velocity difference is normal. But \(\gamma\) has nonzero
angular derivative since incidence is neither normal nor grazing.
This contradicts \eqref{eq:appB-triangle}.

On a unit equilateral triangle prescribe \(K=-1\) on the in-plane
line and \(K=-3\) on the transverse complement, with zero mixed
terms. Equation~\eqref{eq:appB-kick} prescribes symmetric forms,
realized by Lemma~\ref{lem:appA-realization}. The unfolded step
\(\left(\begin{smallmatrix}1&1\\ k&1+k\end{smallmatrix}\right)\)
has cube \(-I\) for \(k=-1\) and \(I\) for \(k=-3\).
Refolding cancels \(H\), giving the identity derivative.

For the square take a quarter turn \(J\), \(e_i=J^i(1,1)\), and
inward-facing arcs \(P_i(t)=(1-t^2/4)e_i+tJe_i\). For consecutive
parameters \(a,b\) set \(v=P_i(b)-P_{i-1}(a)\), \(T=P_i'(b)\).
The equation for the next parameter is
\[
 D(s)=\det\big(P_{i+1}(s)-P_i(b),\,2(v\cdot T)T-|T|^2v\big)=0.
\]
Expansion gives \(D_s(0)=-4\) at \(a=b=0\) and
\(D(-a)=b(a-b)(a+b)(a^2+b^2+8)/4\). Hence
\(s=-a+b(a^2-b^2)/2+O(|(a,b)|^4)\). Four iterations of
\((a,b)\mapsto(b,s)\) give the displacement
\[
 (b,a)(b^2-a^2)+O(|(a,b)|^4).
\]
The cubic is nonzero as a polynomial. The four vertices are
distinct and Lemma~\ref{lem:appA-realization} realizes the jets.
\end{proof}

\subsection{Center elimination}
In four visits to a doubled normal chord there are only two
wall jets. We use the stationary perimeter calculation
in~\cite[\S A.6]{PWsmooth}. For related planar twist coefficients
see Jin and Zhang~\cite{JZ}.

\begin{proposition}\label{prop:appB-double-bounce}
Among two-bounce orbits on smooth tables the largest order of
\(B^4-\id\) is
\[
 M_d=\begin{cases}
 7 & d=2,\\
 5 & d=3,\\
 3 & d\ge4 .
 \end{cases}
 \qquad\text{In particular}\qquad \Nstar(d,4j)\ge M_d\quad(j\ge1).
\]
\end{proposition}

Scale the chord to length one. Write the walls as \((x,f(x))\)
and \((y,1-g(y))\) for \(x,y\in\RR^m\), with \(f,g\) vanishing
through degree one. Subscripts denote homogeneous parts. Set
\[
 V(x,y)=\sqrt{(1-f(x)-g(y))^2+|x-y|^2}.
\]
In the cyclic parametrization \(x_0=X+a,\ y_1=Y+b,\ x_2=X-a,\ y_3=Y-b\),
each lower point is joined to both upper points. The quarter
perimeter
\[
 \Phi(X,Y,a,b)=\tfrac14\sum_{\delta,\eta=\pm1} V(X+\delta a,Y+\eta b)
\]
is even in \(a\) and in \(b\) separately.

Given \(x_0,y_1\), stationarity at \(y_1,x_2\) solves successively
for \(x_2,y_3\), since \(V_{xy}(0,0)=-I\). These are the specular
branches. Applying the same two implicit solves at \(y_3,x_0\)
shows that the last two equations hold through degree \(k\) exactly
when the next two parameters agree with \(x_0,y_1\) through that
degree. Thus agreement is equivalent to stationarity through degree
\(k\) with \(x_0,y_1\) free.

An identity derivative forces the Hessian of \(\Phi\) to have
nullity at least \(2m\). With \(D=I-f''(0)\), \(E=I-g''(0)\), its
blocks in the center and difference variables are
\[
 \begin{pmatrix}D&-I\\-I&E\end{pmatrix},\quad D,\quad E .
\]
The center block has nullity \(\dim\ker(ED-I)\), bounded by
\(\min(\rank D,\rank E)\). Summing nullities forces \(D=E=0\).
Then \(\Phi_X=\Phi_Y=0\) determines unique centers \(X,Y\) of order
at least two. Write \(\Psi(a,b)\) for the value there. The remaining
equations are \(\nabla\Psi=0\), also modulo any prescribed degree.
The corresponding \(x_0,y_1\) have linear parts \(a,b\), so this
change of parameters is invertible. By uniqueness \(\Psi\) is even
in each argument. A first nonconstant term of degree \(2j\) gives
return order \(2j-1\).

\subsection{Three dimension regimes}
Once the pure quartic wall terms are eliminated separately, the first
possible obstruction coupling the two walls is the mixed quartic
term of the reduced perimeter. Whether the two cubic wall terms can
cancel it depends on the number of transverse variables.
\begin{proof}[Proof of Proposition~\ref{prop:appB-double-bounce}]
With \(D=E=0\), the centers \(X,Y\) have weight two when \(a,b\)
have weight one. Writing \(p=f_3,\ r=g_3\) and squaring \(V\) gives
\(V_2=-x\cdot y\), \(V_3=-p(x)-r(y)\), and after averaging the weight-four
part of
\(\Phi\) is
\[
\begin{aligned}
 &-X\cdot Y-\nabla p(a)\cdot X-\nabla r(b)\cdot Y\\
 &\quad+|a|^4/8-f_4(a)+|b|^4/8-g_4(b)
       +|a|^2|b|^2/4-(a\cdot b)^2/2 .
\end{aligned}
\]
The leading centers are \(U=-\nabla r(b),\ W=-\nabla p(a)\).
Thus quartic cancellation in \(\Psi\) occurs if and only if
\(f_4(x)=g_4(x)=|x|^4/8\) and
\begin{equation}\label{eq:appB-cubic-pair}
 \nabla p(a)\cdot\nabla r(b)=(a\cdot b)^2/2-|a|^2|b|^2/4 .
\end{equation}

\emph{At least three transverse variables.}
As a pairing on symmetric matrices \(aa^t,bb^t\) the left side
has rank at most \(m\). Rank-one squares span, and the right side
corresponds under the trace pairing to
\(H\mapsto H/2-(\operatorname{tr}H)I/4\). Its eigenvalues are
\(1/2\) on traceless matrices and \((2-m)/4\) on scalars.
For \(m\ge3\) the rank is \(m(m+1)/2>m\).
The quadratic choice \(f=g=|x|^2/2\) attains order three.

\emph{Two transverse variables.}
For \(m=2\) the rank is two. Both gradients in
\eqref{eq:appB-cubic-pair} must span \(\RR^2\) as their arguments
vary. Averaging in \(b\) on the unit circle gives
\(\operatorname{avg}\nabla r(b)=0\). The choice
\(p(x)=r(x)=(x_1^3-3x_1x_2^2)/6\) satisfies the identity and thus
cancels the quartic with the indicated fourth parts.

The weight-four expression is stationary at \(U,W\), so the
degree-six part of \(\Psi\) is obtained by using just these centers.
For \(L=|x|^2+|y|^2,\ Z=x\cdot y\), squaring gives
\[
\begin{aligned}
 V_4&=|x|^2|y|^2/4-Z^2/2,\\
 V_5&=-f_5(x)-g_5(y)+(L/2-Z)(p(x)+r(y)),\\
 V_6&=-f_6(x)-g_6(y)+L(|x|^4+|y|^4)/16+ZV_4 .
\end{aligned}
\]
At weight six \(V_3,V_4\) contribute only pure terms after
averaging, and \(ZV_4\) is odd in each argument. The linear center
corrections in \(V_5\) and the remaining terms in \(V_6\) give in
bidegree \((4,2)\)
\[
 \frac{|a|^4|b|^2}{16}
 +\nabla_a\big(-f_5(a)+|a|^2p(a)/2\big)\cdot U
 +\frac{|a|^2}{2}\nabla r(b)\cdot W .
\]
Averaging over the \(b\)-circle leaves \(|a|^4/16\), so the
maximum is five.

\emph{One transverse variable.}
Now \(f_i,g_i\) denote scalar coefficients. In terms of \(A=a^2,\ C=b^2\)
and \(t=6f_3,\ u=6g_3\), quartic cancellation gives
\[
 f_4=g_4=1/8,\qquad tu=1,\qquad U=-uC/2,\qquad W=-tA/2 .
\]
Write \(\Phi_{[j]}\) for the degree \(j\) part in \(X,Y,A,C\).
For \(v_{ij}=[x^iy^j]V\), start at \(v_{00}=1\) and use
\[
 2v_{ij}=[x^iy^j]V^2-
 \sum_{\substack{0\le l\le i,\ 0\le k\le j\\0<l+k<i+j}}
      v_{lk}v_{i-l,j-k}\qquad(i+j>0).
\]
Averaging replaces \(x^iy^j\) by
\begin{equation}\label{eq:appB-mean}
 \sum_{2h\le i,\ 2s\le j}\binom{i}{2h}\binom{j}{2s}
 X^{i-2h}Y^{j-2s}A^h C^s .
\end{equation}
Stationarity of \(\Phi_{[2]}\) at \(U,W\) gives the cubic part in
\(A,C\) as \(\Phi_{[3]}(U,W,A,C)\). Its coefficients of \(A^3,A^2C\)
from \eqref{eq:appB-mean} are respectively
\[
 \tfrac1{16}+\tfrac{t^2}{24}-f_6,\qquad
 \frac{120f_5-13t}{48t}.
\]
For the second, \(v_{23},v_{50},v_{42}\) give
\(-1/8,\ 5(f_5-t/12)/(2t),\ 1/16\). The other two coefficients follow
by exchanging \(A,C\), \(f,g\) and \(t,u\). Thus vanishing forces
\[
 f_5=13t/120,\quad f_6=1/16+t^2/24,\quad
 g_5=13u/120,\quad g_6=1/16+u^2/24 .
\]

The degree-two center corrections are
\(X_2=\partial_Y\Phi_{[3]},\ Y_2=\partial_X\Phi_{[3]}\) at \(U,W\).
Equation~\eqref{eq:appB-mean} gives
\[
 X_2=-tA^2/24+uAC/4-uC^2/8,\qquad
 Y_2=-tA^2/8+tAC/4-uC^2/24 .
\]
They contribute \(-X_2Y_2\) in \(\Phi_{[2]}\) and \(2X_2Y_2\) in
\(\Phi_{[3]}\). For \(A^2C^2\) in \(\Phi_{[4]}(U,W,A,C)\) the
needed indices are \(i=2h+2-s,\ j=2s+2-h\), both at most six.
The contributions in rows \(h=0,1,2\) and columns \(s=0,1,2\) are
\[
 \frac1{576}\begin{pmatrix}
 -9&72&-90\\72&-324&222\\-90&222&-185
 \end{pmatrix}.
\]
Their sum is \(-55/288\). The correction from \(X_2Y_2\) gives
\(1/576+1/16+1/64=23/288\). Hence
\([A^2C^2]\Psi=-1/9\). The maximum seven is attained by \(t=u=1\)
with the degree-six polynomials above.

Lemma~\ref{lem:appA-realization} realizes all these pairs. Iterating
a germ tangent to the identity multiplies its first nonzero
displacement term by the iterate, proving the stated lower bounds.
\end{proof}

In particular \(\Nstar(2,4)\ge7\), \(\Nstar(3,4)\ge5\), and
\(\Nstar(d,4)\ge3\) for \(d\ge4\). These lower bounds come from
repeated chords. The calculation gives no upper bound for primitive
four-orbits.
Combining Theorem~\ref{main:smooth} with
Callis~\cite[Theorem~1]{Callis} gives
\(\sup_q\Nstar(2,q)=\infty\). Even at \(q=4\)
the regularity \(\Nstar(2,4)+1\) is at least eight, whereas
\cite[Theorem~2]{GK} gives nullity with four derivatives and
Theorem~\ref{main:null} applies to \(C^2\) tables. This bears on the
uniform regularity question in~\cite[\S A.6]{PWsmooth}.
For section nullity one may therefore take \(k(d)=2\) in every dimension
\(d\ge 2\), uniformly over the iterates. No minimality assertion about
this regularity is made here.

\subsection{Near returns and exact tubes}
Let \(C\) be compact in the regular domain of \(B^q\) on a
\(C^{\Nstar(d,q)+1}\) table. Write \(E=C\cap\operatorname{Fix}(B^q)\).
For any smooth Riemannian distance and section measure \(\mu\), as
\(\varepsilon\downarrow0\) one has
\[
\begin{aligned}
 \mu\{z\in C:\operatorname{dist}(B^qz,z)\le\varepsilon\}
     &=O(\varepsilon^{1/\Nstar(d,q)}),\\
 \mu\{z:\operatorname{dist}(z,E)<\varepsilon\}&=O(\varepsilon).
\end{aligned}
\]
The constants may depend on the table, iterate, metric and compact
set. Also \(\mathcal H^{2d-3}(E)<\infty\). For related estimates on smooth
zero sets see \cite{BBH}.

Near each fixed point some displacement component has a pure
directional derivative of order \(k\le\Nstar(d,q)\) bounded away
from zero, by polarization and continuity. A finite collection of
such boxes covers \(E\), and on the remaining compact set the
displacement is bounded below. On any parallel slice where this
component has modulus at most \(C_0\varepsilon\) on a set of length
\(l>0\), choose \(k+1\)
points separated by \(h=l/(2k+2)\), deleting intervals of length
\(2h\) successively. The divided difference gives an intermediate
\(k\)-th derivative bounded in modulus by
\(k!(k+1)C_0\varepsilon/h^k\). Thus \(l=O(\varepsilon^{1/k})\).
Integration proves the first estimate.

For the second estimate we can choose independent coordinate directions
so close to the original one that every mixed derivative of order
\(k\) of the component is nonzero on a smaller closed box. Of the
\(L^{2m}\) equal boxes in a subdivision in dimension \(2m\), only
\(O(L^{2m-1})\) meet the component's zero set. Each of the \(2m(L+1)^{2m-1}\)
coordinate grid lines has at most \(k\) zeros by Rolle's theorem,
each incident to boundedly many boxes. In a box with no edge zero
all vertices have the same strict sign. If it contains a zero, some
first partial must vanish somewhere in the box, since otherwise
coordinatewise monotonicity places both extrema at vertices. Induction
applied to each first partial lowers the order by one, ending at order
zero with a nowhere vanishing function.

On a finite cover with \(L\asymp\varepsilon^{-1}\), enlarging the
selected boxes by \(\varepsilon\) proves the tube bound. The same
cover gives the Hausdorff measure estimate. The ball in
Proposition~\ref{prop:ch21-smooth-dim} attains the tube exponent.
For the planar square a disk of radius \(c\varepsilon^{1/3}\)
around the orbit consists of approximate fourth returns for small
fixed \(c>0\). Its measure is bounded below by a constant times
\(\varepsilon^{2/3}\). For the twice traversed chord the radius
\(c\varepsilon^{1/7}\) gives the lower bound
\(c'\varepsilon^{2/7}\). Both examples preclude a general
\(O(\varepsilon)\) bound for approximate fourth returns, even though
the tube about the exact fixed set satisfies this bound.
\section{Focal patterns}\label{app:focal}

Some restrictions on the pattern of focal pairs are visible before
the last cancellation in the proof of determination. It is useful
to compare them with the restrictions imposed by the return
differential alone at a single orbit.
\subsection{Stars and short recuts}
Two visits form a deficient pair when \(r_{ij}<2m\).
The intermediate estimates of \S\S\ref{sec:contacts}--\ref{sec:selection}
already exclude failure through period seven and give a safe recut at
period eight~\cite[\S\S6.1--6.2]{PWhigher}.
Proposition~\ref{prop:ch17-prefix-bits} treats every cut. To isolate
the role of the final cancellation, we return to the stage of the
argument preceding it. For \(m\ge2\), suppose provisionally that
\(b\) is the first omission at which determination fails. In the graph
whose edges join crossing active sites, the argument of
Lemma~\ref{lem:ch18-last-active} up to the neighbor condition gives
a nonempty set of vertices, none isolated. For \(\Delta\in U_i^{\rm term}\)
only an active neighbor \(l\) can have \(\rho_l^i\omega(V_l,\Delta)\ne0\).

No component is a star. In fact, suppose \(l\) is its center and
\(I\) the nonempty set of leaves. The map
\[
 \bigoplus_{j\in I} V_j\longrightarrow (U_l^{\rm term})^*,\qquad
 (z_j)\longmapsto
 \left[u\mapsto\sum_{j\in I}\rho_j^l\omega(u,z_j)\right]
\]
is onto. Otherwise a nonzero annihilator \(u\in U_l^{\rm term}\)
pairs to zero with every crossing \(V_j\), forcing determination
at \(l\) by \eqref{eq:ch17-paired-error}.

We order the sites with \(e_i=a_{b-}(i)=1\) in reverse selection order,
followed by those with \(e_i=0\) in selection order. For two
noncrossing sites \(i,j\) with \(i\) first in this order, \(\rho_j^i=0\).
Indeed for \(a<c\) in selection order one has \(\rho_c^a=e_c\).
If \(e_c=1\), noncrossing forces \(\rho_a^c=0\).

For the first leaf \(i\), fix \(0\ne\Delta\in U_i^{\rm term}\).
We evaluate \eqref{eq:ch17-paired-error} at \(i\) on separate
commutator changes with \(Z_j=z_j\in V_j\) for each leaf \(j\),
including \(i\). Both contact terms vanish and only the center
can contribute. Summation gives
\[
 \omega\left(T_l\left(\sum_{j\in I}\rho_j^l z_j,\Delta\right),
              \Delta\right)=0 .
\]
For any type \(i\) change with \(Z_i=z\), choose the \(z_j\) by
surjectivity so that \(D=\rho_i^l z-\sum_{j\in I}\rho_j^l z_j\)
annihilates \(U_l^{\rm term}\) under \(\omega\). So does \(\Delta\),
since both terminal images lie in \(\Lambda_b\). The cyclic identity
of Section~\ref{sec:contacts} gives \(\mathcal B_l(D,\Delta)=0\),
and \eqref{eq:ch17-reciprocity} gives
\(\rho_l^i\omega(T_l(D,\Delta),\Delta)=0\). Thus the sum can be
replaced by \(\rho_i^l z\). Equation~\eqref{eq:ch17-paired-error}
now gives determination at \(i\), a contradiction.

More generally fix an active \(i\) and allow \(j=i\) or \(\rho_j^i=0\).
For all active neighbors \(l\) of \(i\) consider the simultaneous map
\[
 (z_j)_j\longmapsto
 \left(u\mapsto\sum_{j\ne l}\rho_j^l\omega(u,z_j)\right)_l
 \quad\text{into }\bigoplus_l(U_l^{\rm term})^*,\qquad z_j\in V_j .
\]
Surjectivity again excludes failure at \(i\). Match the functional of
\(\rho_i^l z\) at every neighbor by one tuple. The differences at the
neighbors have zero paired tensor by the cyclic identity and reciprocity
as above. Summing the permitted commutator tests therefore gives zero
for the entire error for \(z\), irrespective of the image dimensions.

At the first omission no pair crosses. With one earlier omission
a crossing \(i<j\) requires \(e_j=1\) and a change of the earlier
coefficient after \(j\), hence \(e_i=0\). The graph is bipartite.
The same bipartition by \(e_i\) works if each active site has flipped
at most once after selection, since the earlier site in a crossing
must flip after the later selection. It also works for an initial
consecutive block of all selections, since \(a_{j-}(i)=1\) for \(i<j\).
With at most two selections any component with an edge is a star.

The last omission is determined by the closing contact. If only
one omission remains undetermined on a given type, the sum of the
contact forms over the closed word determines it too. Thus each
active site must be deficient with \(b\) and with some later
omission other than the last. At least four omissions are needed.
With exactly four, failure must occur at the second, and a bipartite
component which is neither isolated nor a star needs at least four
vertices. This excludes failure through period seven. For example,
if precisely the distance-three pairs are deficient at period seven,
the selections \(0,1,2\) give the successive sets of deficient
partners \(\{0\},\{0,1\},\{1,2\},\{2\}\). At the second omission
only \(1\) could still be undetermined.

At period eight, five or more selections leave at most three
omissions. With four selections and four omissions, all
selections must precede the second omission and be deficient with
both middle omissions. Adjacency forces the site just before the
second omission to be omitted. Thus all four omissions are consecutive.
Recut at the second. It and its successor are selected, so the old
four selections are omitted. If there are again four selections,
they cannot form the initial block of four.

With three selections and five omissions a triangle would be needed.
For selections \(i<j<k\) this requires \(e_j=e_k=1\) and
\(a_{k-}(j)=0\). Thus \(j\) must flip before \(k\) and again after
\(k\) before failure. The first two selections are consecutive, and
the first omission between \(j,k\) is adjacent to \(j\), so cannot
flip it. Counting two omissions between \(j,k\), one after \(k\),
the failure and two later omissions gives at least six.

\subsection{Odd consecutive pairings}
We turn to a single regular return, with visits indexed from zero.
For \(q=2s+1\ge5\) call the pairs \(\{i,i+s\}\) maximally separated,
with indices modulo \(q\).

\begin{theorem}[Dimension threshold for the odd cycle]
\label{thm:appC-odd-cycle}
Let \(d\ge2\) and \(q=2s+1\ge5\). At a regular \(q\)-return on a
\(C^2\) table with \(dB^q=I\), put
\(\delta_i=2m-\rank d(P_i,P_{i+s})\). Then
\[
 \delta_i+\delta_{i-s}\le m,\qquad
 2\sum_{i=0}^{q-1}\delta_i\le qm-1 .
\]
In dimension three some maximally separated pair has full rank.
Regular returns with all these pairs deficient form a null set in
that dimension. For every \(d\ge4\) and every such \(q\), a bounded
smooth table admits a primitive \(q\)-orbit with \(dB^q=I\),
deficiency one at each maximally separated pair and full rank at
every other pair of distinct visits.
\end{theorem}

The row-space argument for the obstruction follows
\cite[Appendix~B]{PWhigher}.

\begin{proof}[Proof of the obstruction]
The local inequalities come from intersections of the row spaces
\(\mathcal L_i\) of \(dP_i\) in the dual of the initial line tangent
space. For the strict global bound we also need a sign around the
cycle. These spaces are Lagrangian since their kernels are the
pencils through the marks, transported symplectically. In transverse
position and direction coordinates the pairing of rows is
\(xJ_0y^t\), where
\(J_0=\left(\begin{smallmatrix}0&I\\-I&0\end{smallmatrix}\right)\).
Write \([F_i,F_j]\) for the matrix of pairings of ordered row bases.
Consecutive spaces are complementary. The sign of
\(\prod_{i\bmod q}\det[F_i,F_{i+1}]\) is independent of the bases,
since each change contributes a squared determinant.

To compute this sign we propagate an orthonormal frame \(Q_0\) of
\(u_0^\perp\) by \(Q_i=R_iQ_{i-1}\), \(R_i=I-2n_i n_i^t\).
In the coordinates \(Y_i=Q_i^t dP_i,\ V_i=Q_i^t du_i\) the projected
position is unchanged at reflection. By \eqref{eq:appB-kick}
the successive pairs are canonical coordinates and
\[
 Y_{i+1}=Y_i+\ell_iV_i,\qquad [Y_i,Y_{i+1}]=\ell_i I .
\]
At the return \(Y_q=UY_0\), where \(U=Q_q^tQ_0\). The product
\(R_q\cdots R_1\) fixes \(u_0\) and has determinant \((-1)^q=-1\).
Thus \(\det U=-1\). Replacing \(Y_q\) in the last pairing by
\(Y_0\) makes the cyclic product negative.

Now \(I_i=\mathcal L_i\cap\mathcal L_{i+s}\) has dimension
\(\delta_i\). The spaces \(I_i,I_{i-s}\subset\mathcal L_i\)
are disjoint since \(i-s=i+s+1\bmod q\). This proves the local
inequalities. Equality throughout would give
\(\delta_i=\delta_{i-2s}=\delta_{i+1}=m/2\).
For even \(m\) stack bases \(E_i\) of \(I_i\) in
\(F_i=(E_i,E_{i-s})\). Then
\[
 [F_i,F_{i+1}]=
 \begin{pmatrix} A_i&*\\0&A_{i-s}\end{pmatrix},
 \qquad A_i=[E_i,E_{i+1}],
\]
because \(E_{i-s},E_{i+1}\) lie in \(\mathcal L_{i+s+1}\).
The product would be \((\prod_i\det A_i)^2>0\).
Hence at least one inequality is strict, giving the sum bound.

For \(m=2\) all \(\delta_i>0\) would force equality everywhere.
In particular for \(q=7\) this exclusion needs no assumption on the
two-flight pairs. For \(m=1\) the local inequalities alone suffice.
At density points of a measurable fixed set the differential of the
displacement vanishes. This gives the nullity assertion.
\end{proof}

\subsection{Sharp realization}
In dimension at least four we have three transverse coordinates
available. We assign each desired rank loss to one of them, with
no two pairs incident to the same vertex assigned the same coordinate.
\begin{proof}[Proof of the construction in Theorem~\ref{thm:appC-odd-cycle}]
On a regular planar \(q\)-gon of side one the maximally separated
pairs form a single cycle, since \(\gcd(s,2s+1)=1\). With radial
outward normals and the first transverse coordinate in the plane
of the polygon, \(U=\operatorname{diag}(-1,1,\ldots,1)\). Denote its
diagonal signs by \(\varepsilon_j\).

Coloring the first \(q-1\) edges of the cycle alternately 1 and 2
and the last edge 3 makes each color class a matching. Thus for
coordinate \(j\) we can assign labels \(x_i^j\) equal precisely at
the ends of pairs of color \(j\). For \(j>3\) all labels are distinct.
Consecutive vertices of the polygon always have different labels.
For instance at \(q=7\) the first three rows can be taken as
\[
 \begin{pmatrix}
 0&5&6&0&4&5&6\\
 0&1&2&3&1&2&3\\
 4&1&2&3&4&5&6
 \end{pmatrix}.
\]
The cyclic products of consecutive differences are \(720,6,6\)
before negating the first row.

Fix \(j\), suppress it in \(x_i\) and put \(D_i=x_{i+1}-x_i\).
Since \(q\) is odd, negating all labels in the row if necessary gives
\(\operatorname{sgn}\prod_i D_i=\varepsilon_j\). This is the sign
condition for solving
\[
 \lambda_i\lambda_{i+1}D_i=1,\qquad
 \lambda_q=\varepsilon_j\lambda_0 .
\]
In fact \(\lambda_q=C/\lambda_0\) for
\(C=\prod_{i\ {\rm odd}}D_i/\prod_{i\ {\rm even}}D_i\), starting
at zero, so \(\lambda_0=\sqrt{|C|}\) works. For
\(y_i=\lambda_i(1,x_i)\) extended by \(y_{i+q}=\varepsilon_j y_i\),
consecutive determinants are one. Taking determinants with \(y_i\)
gives \(y_{i-1}+y_{i+1}=\mu_i^j y_i\) for some real \(\mu_i^j\).

Stacking the rows on independent two-dimensional inputs and writing
\(M_i=\operatorname{diag}(\mu_i^j)\), we obtain
\[
 Y_{i-1}+Y_{i+1}=M_iY_i,\qquad Y_{i+q}=UY_i .
\]
Any pair of consecutive positions can be prescribed. In the transported
frames let \(T_i=Q_i^t|_{T_{P_i}\Gamma}\). By unit flight and
\eqref{eq:appB-kick} the recurrence holds for the symmetric forms
\[
 S_i=-(2\gamma_i)^{-1}T_i^t(M_i-2I)T_i .
\]
The diagonal matrices commute with \(U\), so the prescription is
consistent at the cut. Lemma~\ref{lem:appA-realization} realizes
these independent second forms at the distinct vertices. Refolding
undoes \(U\) for both \(Y_i\) and \(V_i=Y_{i+1}-Y_i\), giving the
identity derivative. Each coordinate loses one rank at a pair exactly
when its labels agree. The matching construction gives the required
pattern, and the distinct vertices ensure primitivity. This realizes
a first differential at one orbit. It gives no higher-order identity
or positive-measure family.
\end{proof}
\section{One unrestricted contact}\label{app:exception}

When the prescribed contacts lie on algebraic hypersurfaces, a
specialization of the initial line gives an independent proof of the
following case of Theorem~\ref{main:null}. It uses only membership
of the impact points in the hypersurfaces. No open patch of the wall
need be algebraic.

\subsection{Analytic reduction}
If the returns occupied a set of positive measure, the two lines
meeting at the unrestricted contact would allow us to recover a
local analytic mirror there.

\begin{theorem}[One unrestricted contact]\label{thm:appD-unrestricted-alg}
Let \(d\ge2\) and fix a countable list of real irreducible algebraic
hypersurfaces with smooth real points. For each defining irreducible
polynomial \(F\) of degree \(e\), suppose its highest homogeneous
part \(F_e\) is not divisible over \(\CC\) by \(\sum_j w_j^2\).
On a bounded Euclidean Lipschitz table the regular periodic states for
which all but at most one visit in a period lie on the regular loci
of members of the list have measure zero on the section and in the
interior. The exception is counted by occurrence.
\end{theorem}

Polynomial graph patches in orthonormal frames qualify. In degree
greater than one the top form omits the height variable, and a linear
form automatically satisfies the condition. Two unrestricted visits
to the same wall count twice.

For the specialization at an isotropic line we use
\cite[Theorem~A(1), \S\S1--2]{WPsnell}. Compare the argument
in~\cite[Appendix~C]{PWhigher}.

\begin{proof}
There are only countably many choices of the period, the exceptional
occurrence and a label for each other visit. If necessary we designate
any one visit as exceptional. Cutting just after this visit, indexed
by \(q\), gives a chart of oriented lines. Write \(m=d-1\). After
permuting axes we may fix the nonzero sign of \(u_{0,d}\) and write
the initial line as \((b+az,z)\), with \(a,b\in\RR^m\) and
\((a,1)=u_0/u_{0,d}\). These axes are independent of the graph chart
at the exceptional hit. Period one is impossible, and normal incidence
at the exception is a null angular set at each foot, which we discard.
Suppose a set of returns of positive measure remains.

On each labeled piece almost every tangent plane agrees with the
algebraic one, by differentiating the defining polynomial along
the Lipschitz graph at density points of the piece.
Lemma~\ref{lem:ch21-phase-flux} lets us require this at every
prescribed visit and gives a positive set of initial lines.
The first \(q-1\) labeled hypersurfaces give transverse analytic
intersection branches with reflection in their tangent planes.
We can restrict to a positive subset with the same local branches
throughout, since the implicit function theorem in the space of lines
and marked points requires only countably many choices. At the exception
the incoming and initial lines are nonparallel by transversality and
the exclusion of normal incidence. A nonzero two-coordinate minor
determines the two line parameters of their intersection.

We work on a connected chart where the minor stays nonzero and the
set of returns still has positive measure. The remaining coordinate
equations for the intersection hold on this set, hence throughout
the chart by the nullity of the zero set of a nonzero real analytic
function. This gives analytic marks \(P_1,\ldots,P_q\),
including the exception, and a closed polygon with unit edge
directions \(u_i\), \(u_q=u_0\). Near a retained density point every
directed length remains positive. The analytic perimeter satisfies
\[
 A=\sum_i u_i\cdot(P_{i+1}-P_i),\qquad
 dA=\sum_i(u_{i-1}-u_i)\cdot dP_i .
\]
At the exception write the wall locally as the graph of a Lipschitz
function \(f\), fixing the chart on a positive subset. The analytic
mark \((X_q,z_q)\) satisfies \(z_q-f(X_q)=0\) on this subset.
At its density points the difference is differentiable by regularity
of the hit and has zero differential. Hence \(dP_q\) is tangent to
the physical wall. Specularity thus kills every component of \(dA\)
there, including the contribution at \(q\).
Analyticity gives \(dA=0\) throughout. Hence \(A\) is a positive
constant.

At this point Theorem~\ref{main:action} would suffice even for
prescribed real analytic mirrors. Indeed the exceptional mark on
the initial line has the form \(P_q=(b+az,z)\) in slope and
intercept coordinates \((a,b)\). At fixed \(a\), projection along
the line recovers \(b\), so \(dP_q\) has rank at least \(m\).
Tangency gives rank at most \(m\) on the positive set of density
points, hence everywhere by analyticity of the minors. The analytic
constant rank theorem gives a local analytic mirror at the exception.
Its tangent plane agrees with the physical one on the retained
density points. Transversality persists near such a point and the
reflection equation holds throughout by analytic continuation.
We would have an identity of oriented lines with positive action.

We give a direct contradiction for the stated algebraic class,
independent of Theorem~\ref{main:action}.
Let \(\rho=1/u_{0,d}\), \(w=(a,1)=\rho u_0\) and
\(\Ddir=w\cdot w=1+\sum a_j^2\). In the analytic construction
\(k=\mathbb C\) and the ambient field is that of complexified analytic germs.
The line coordinates are independent, and adjoining
\(P_1,\ldots,P_{q-1}\) successively to \(\Kline{L_0}=k(a,b)\)
gives a finite tower with top field \(L\). Indeed each hit chooses
a root of a line polynomial. Reflection of the unnormalized direction
is rational in that direction and \(\nabla F\). The minor used above
also puts \(P_q\) in \(L\). All scaled directions \(\rho u_i\) belong
to \(L\), using \(w\) again at closure. Consequently
\[
 \rho A=\sum_i(\rho u_{i-1}-\rho u_i)\cdot P_i\in L,\qquad
 \rho\in L,\qquad \rho^2=\Ddir .
\]

\subsection{Specialization at an isotropic line}
The prescribed polynomials remain fixed in the passage from the
measurable set to the analytic mirrors. We shall arrange that the
squared length of the direction vector has valuation one while every
intersection along the path lifts. The top-form hypothesis keeps the leading coefficient nonzero at a
generic isotropic direction; for a sphere this coefficient vanishes
and one root escapes to infinity.

All scalar products in the specialization are bilinear. The projective
quadric \(\mathcal Q=\{[w]:w\cdot w=0\}\) is irreducible for \(d\ge3\).
For \(d=2\) either of its two conjugate points will do. At a generic
point of the corresponding component of \(\Ddir=0\) in line coordinates,
let \(k'\) be an algebraic closure of its function field over \(k\).
We keep the intercepts and all but one slope at their residue values.
For the remaining slope, chosen with nonzero residue, formal implicit
substitution solves \(1+\sum a_j^2=t\). This gives an embedding of
\(k(a,b)\) into \(k'((t))\), since the fixed entries are independent
and the last slope is transcendental over them because \(t\) is.
The residue is a generic affine isotropic line.

For each permitted \(F\), every intersection of such a line is
finite and simple, with nonisotropic normal. In fact \(F\) is
irreducible over \(\CC\), since otherwise conjugate factors would
make every real zero singular. This irreducibility persists over \(k\).
The marked incidence
\(F^{-1}(0)\times\mathcal Q_0\), with \(\mathcal Q_0\) any irreducible
component of \(\mathcal Q\), has dimension \(2d-3\) and is
irreducible. This is also the dimension of the corresponding space
of isotropic lines. The line polynomial has nonzero leading
coefficient \(F_e(w)\) at a generic direction of each component.
In the plane vanishing at either point would imply vanishing at
both by reality, contrary to the hypothesis. Projection to
lines is therefore dominant and generically finite. Every point over
a generic line avoids each prescribed proper closed exceptional
subset, by dimension. The normal has nonzero square generically by
the smooth real point. Transversality holds generically since the
null directions span \(k^d\) for \(d\ge3\), and in the plane neither
null direction is orthogonal to a nonzero real normal. This proves
the assertions for all roots. Reflection is a birational involution
on the union of the marked components, interchanging the two in the
plane. The reflected line is thus generic on its component.

We can now extend the embedding up the tower. At each step the line
polynomial has unit leading coefficient and splits into simple roots
in the residue field. Each root lifts to \(k'[[t]]\), exhausting the
degree. Thus even if earlier adjunctions have factored the polynomial,
the minimal factor of the chosen branch has a root in \(k'((t))\).
This root extends the embedding. Reflection is regular in the residue
and preserves genericity there. We obtain an embedding of
\(L\) in \(k'((t))\) sending \(\Ddir\) to \(t\), of valuation one.
This contradicts \(\rho^2=\Ddir\). The countable union is null,
and suspension as in Lemma~\ref{lem:ch21-phase-flux} gives interior
nullity.
\end{proof}

\emph{Alternative formal construction}. The measured first data and
lifts in the proof of Proposition~\ref{prop:adjacent} give another
way to construct the tower. We begin at the exceptional visit, using
its successor as the second visit. Before real specialization in
\S\ref{sec:integration} we may already form the tower over
\(k=\mathcal H^{\mathrm{alg}}\), an algebraic closure of the field
\(\Hmeas\) of one ultrafilter germ. Here \(k\) is the constant field
for ordinary formal derivatives. The prescribed polynomials have
constant real coefficients in \(\Hmeas\), so incidence and parallelism
of gradients with normals persist as field identities. The contact
equations give zero differential of the formal action, whose central
value is positive. Inverting at the cut after the exception gives
independent \(a,b\) over \(k\) by full rank. Thus \(\rho\in L\) over
\(k(a,b)\) as above, with the original polynomials unchanged. The
isotropic specialization works over this algebraically closed field
just as over \(k=\mathbb C\) in the analytic proof.

For the unit sphere the coefficient of \(z^2\) in
\(((b,0)+zw)\cdot((b,0)+zw)-1\) is \(\Ddir\). A generic isotropic
line loses one root to infinity. The argument lifting every branch
to a regular affine mark then fails. Theorem~\ref{main:null} needs
no condition at infinity. An arbitrary formal graph need not admit
a finite intersection polynomial over the line field at all.
\section*{Verification}
The accompanying scripts test finite examples of reflection words,
polynomial identities, truncated jets and spectral counts. They also
check the planar focusing derivatives symbolically and
compare the beta and Mellin formulas for selected boundary constants
with numerical quadrature. These tests do not certify the general
theorems or execute the uniform decision procedure.

The Lean 4 archive for Peng and Wu's earlier smooth billiards paper
(v2.1.0, DOI \doi{10.5281/zenodo.25514663}) exports
\texttt{Ivrii.Formal.Uniform.all\_spec}. In the numbering of that paper
this declaration combines Theorem B on formal optical action with a final
isometry, Theorem A on smooth dynamics and Theorem A.1 on uniform finite
order. The proof includes the cubic and quartic sign tests, the
norm-vanishing assertion for the quadric determinant span, the transfer
and power-norm interchange results for the sign products required by the
reduced-word induction, and the nonalgebraic free-end step.

The dynamical specification uses the cosine-weighted collision section and
its open-flight suspension with induced surface measure. It includes the
smooth hypersurface covers, the sharp dimension bounds and nullity of
first grazing and finite-time collision accumulation in both time
directions. Identification with a separately defined flow and comparison
with other measure normalizations lie outside that specification. The
archive accompanies the earlier paper. No Lean verification is claimed
for the present proofs, including the revised descent, the measured and
planar reductions, packet propagation and the Weyl law.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the
mathematical framework and proof strategy, reviewed and revised the
manuscript, and take responsibility for the content of the paper. AI
assistants (Antigravity and Codex) contributed to proof exploration,
verification scripting, and manuscript drafting.

\clearpage
\phantomsection

\end{document}